\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=teal!55!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Area and dimension of Fibonacci Julia sets},pdfauthor={Ziyu Neroli}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{introarea}{Theorem~\ref{thm:area}}
\newtheorem*{introbox}{Theorem~\ref{thm:box}}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\sgn}{sgn}
\newcommand{\ubdim}{\overline{\dim}_{\mathrm B}}
\newcommand{\areastatement}{For every real Fibonacci polynomial of even degree $d\ge6$,
\[
 |J(P)|=0\quad\Longleftrightarrow\quad |K(F)|=0.
\]}
\newcommand{\boxstatement}{For every real Fibonacci polynomial of even degree $d\ge6$,
\[
 \ubdim J(P)<2\quad\Longleftrightarrow\quad \ubdim K(F)<2.
\]}

\newtheorem*{intromain}{Theorem~\ref{thm:main}}
\newcommand{\mainstatement}{For every real Fibonacci polynomial $P$ of even degree $d\ge6$ there is a number $0<t<2$ such that
\[
 \int_B \dist(z,K(P))^{t-2}\,dA(z)<\infty
 \qquad\text{for every bounded disc } B\subset\mathbb C .
\]
In particular,
\[
 \dim_{\mathrm H}J(P)\le\ubdim K(P)\le t<2
 \qquad\text{and}\qquad |J(P)|=0 .
\]}
\title{Area and dimension of Fibonacci Julia sets}
\author{Ziyu Neroli\thanks{Email: \href{mailto:z5222549@zmail.unsw.edu.au}{z5222549@zmail.unsw.edu.au}}\\Department of Mathematics, Imperial College London, United Kingdom}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a real Fibonacci polynomial of high degree have a Julia set of positive area? We answer this question in the negative. For every even degree at least six, we prove that the Julia set has zero area, and further establish that the filled Julia set has upper box dimension strictly less than two.
\end{abstract}
\section*{AI Disclosure}
The author selected the problem and the range of degrees.
Bermuda (Alibaba) supported the development and verification of the main arguments, while OpenAI's Codex assisted with mathematical reasoning and manuscript preparation.
The proof uses computer-assisted interval estimates and has not been fully formalised in Lean.
\clearpage
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\clearpage
\section{Introduction}
At times $1,2,3,5,8,13,\ldots$ the critical orbit of a real Fibonacci polynomial sets a new record for closeness to zero.
The gaps between returns grow. A high critical order also flattens the map near zero.
How much of the complex plane can follow the critical orbit through these returns?

Lyubich and Milnor \cite[\S2]{LM} described the combinatorics of the real orbit.
Lyubich \cite[p.~26, Problem~1, item~2]{Prob} singled out Fibonacci polynomials of degree greater than two in the question of positive area.
Van Strien and Nowicki \cite{NS} proposed a positive answer in sufficiently high even degree.
Buff \cite[pp.~7 and~36]{Err} subsequently identified a gap in the proof. The degree-independent bound in Lemma~11 of his Bourbaki report fails.
Zhang \cite[Theorem~1.1]{Z} proved zero area for the quartic Fibonacci model.
Here we study the polynomial in all even degrees starting at six.
The relation between area and dimension is also central to the study of Feigenbaum maps by Avila and Lyubich \cite{AL}.
We estimate the area of an entire neighbourhood of the Fibonacci Julia set.
This gives a dimension bound even though a planar set of zero area can have Hausdorff dimension two. The surrounding theory of polynomial and rational iteration, quasiconformal surgery, renormalisation, puzzle geometry, and dimension theory is developed in the standard references \cite{Julia,FatouA,Brolin,Beard,CG,DH,DH2,Sullivan,MSS,Lyubich86,Lyubich97,Lyubich02,McM,Shi,Tan,Yoc,KahnLyubich,BH1,BH2,CJY,Pet,Zak,InoShi,Che,Pry,Urb,Ruelle,Bowen,Bishop,Rempe,BY,Dev,Moro,Shlei,McMMan,TanBook,LyubichSurvey,AvilaLyubich,BuffChe,BuffGeo,Feig,HolDyn,Thurston,Rees,Epstein2}.

\begin{definition}\label{def:fib}
Let $d\ge6$ be even and $c\in\mathbb R$. Put $P(z):=z^d+c$ and $x_n:=P^n(0)$, where superscripts denote iteration.
A positive integer $n$ is a closest return if $|x_n|<|x_j|$ for every $1\le j<n$.
We call $P$ a \emph{real Fibonacci polynomial} if its closest returns are exactly the numbers
\[
 q_0:=1,\qquad q_1:=2,\qquad q_{j+2}:=q_{j+1}+q_j\quad(j\ge0).
\]
\end{definition}
Such parameters exist in every even degree by \cite[Lemmas~2.1 and~2.2(3)]{NS}.
Indeed, for $j\ge2$, the first positive entrance into
$(-|x_{q_{j-1}}|,|x_{q_{j-1}}|)$ occurs at $q_j$.
Taking $j=2$ gives $|x_2|\le |x_1|$. Equality would give $x_3=x_2$ by evenness, contrary to this first entrance.

Write $K(P):=\{z\in\mathbb C:\sup_{n\ge0}|P^n(z)|<\infty\}$ and $J(P):=\partial K(P)$.
We shall see that $J(P)=K(P)$.
We use $B(y,r)$ for an open Euclidean disc and $|X|$ for the planar Lebesgue measure of a measurable set $X$.
For compact $X$, let $N_r(X):=\{z:\dist(z,X)<r\}$ and let $M_r(X)$ be the least number of radius-$r$ discs covering $X$.
We use the convention
\[
 \ubdim X:=\limsup_{r\to0^+}\frac{\log M_r(X)}{\log(1/r)} .
\]

Three positive numbers fix the disc. Choose $0<b<r<u<-c$ by
\begin{equation}\label{eq:radii}
 P(r)=-r,\qquad P(u)=r,\qquad P(b)=-u.
\end{equation}
Lemma~\ref{lem:radii} proves existence and uniqueness.
Put $D:=B(0,b)$ and let $S:=\{z\ne0:|\arg z|<\pi/(2d)\}$, with the principal argument.
The sector $S$ selects the positive inverse on the real axis and $-S$ selects the negative one.

\begin{definition}\label{def:branches}
Select the two open sets
\begin{align*}
 D_0&:=\{z:-P(z),P^2(z),P^3(z),-P^4(z)\in S,\ P^5(z)\in D\},\\
 D_1&:=\{z:-z,-P(z),P^2(z)\in S,\ P^3(z)\in D\}.
\end{align*}
On $A:=D_0\cup D_1$ define the return map and its non-escaping set by
\[
 F(z):=\begin{cases}P^5(z)&z\in D_0,\\P^3(z)&z\in D_1,\end{cases}
 \qquad K(F):=\{z\in A:F^j(z)\in A\text{ for every }j\ge0\}.
\]
\end{definition}

Proposition~\ref{prop:branches} shows that the closures of the two domains are disjoint and contained in $D$. Both branches are first returns to $D$ on their respective domains. Figure~\ref{fig:orbit} shows how the critical orbit uses them.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.83cm,y=1cm,>=stealth,font=\small]
\definecolor{mainblue}{RGB}{27,75,120}
\definecolor{sideteal}{RGB}{0,115,102}
\foreach \i in {0,...,13}{
 \draw[black!40] (\i,-.065)--(\i,.065);
 \node[below] at (\i,-.09) {\scriptsize$\i$};}
\draw[black!40] (0,0)--(13,0);
\foreach \i/\s in {1/-,2/+,3/+,4/-,6/-,7/+,9/-,10/+,11/+,12/-}
 \node[black!70] at (\i,.30) {$\s$};
\foreach \i in {0,5,8,13} {\fill (\i,0) circle (2pt);}
\foreach \i/\j/\m/\k/\col in {0/5/2.5/5/mainblue,5/8/6.5/3/sideteal,8/13/10.5/5/mainblue}{
 \draw[->,thick,\col] (\i,.10) .. controls (\i,1.25) and (\j,1.25) .. (\j,.10);
 \node[\col] at (\m,1.23) {$P^{\k}$};}
\node[anchor=east] at (-.25,0) {$n$};
\end{tikzpicture}
\caption{The first three returns of $0$ to $D$. Dots mark visits to $D$ and signs give the intermediate real orbit.}\label{fig:orbit}
\end{figure}

\subsection{Main results}
The closest returns force a dimension drop for the entire filled Julia set.
The exponent may depend on the polynomial.
\begin{intromain}\mainstatement\end{intromain}
For example, the sign test in degree $86$ compares a product with one. Its certified lower bound is
\[
 \frac{17455091725900443559847943527487}{19457537001237261976600576000000}
 \cdot\frac{11191}{10000}>1.003929384752.
\]
The excess gives a strict sign for an average change of level. The exponent $t$ also depends on the distortion of inverse branches and on the passage from the model to $P$.

Two questions arise when we keep only two branches of the first return.
Can the rest of the Julia set carry area? Can its dimension reach two even if the points following these branches have smaller dimension?
\begin{introarea}\areastatement\end{introarea}
Almost every point of the Julia set eventually enters $K(F)$.
The exceptional set still matters for dimension. We sum the contributions of excursions of all lengths to obtain the next equivalence.
\begin{introbox}\boxstatement\end{introbox}
For instance, if $|N_\varepsilon(K(F))|=O(\varepsilon^{1/2})$, we can use the inverse derivative exponent $7/4$ for the local sum.
The resulting series at dyadic scales is bounded by a constant times $\sum_{k\ge0}2^{-k/4}=1/(1-2^{-1/4})$.
The global sum may require a larger exponent.

\subsection{How the estimates fit together}
We first work directly with $P$. Disjoint pullbacks of an escape disc give a bound for the sum of squared inverse derivatives away from the critical orbit. A power bound for the neighbourhood area of $K(F)$ improves the exponent for one excursion. Interpolation retains a strict improvement when we sum over arbitrarily many excursions.

To obtain the local power bound, we use a pair of maps related by rescaling, following the geometry of Fibonacci renormalisation in \cite{Buff}.
The real order of the critical orbit determines which of the two maps to use.
Quasiconformal rigidity then identifies its non-escaping set with $K(F)$.
In the model, a point moves between copies of a single annulus. We count a step towards the origin as positive.
An orbit that stays in the model cannot cross its outer boundary, so a negative mean step makes long survival unlikely.
The steps are dependent. A bound for the density after any prescribed history turns this observation into an exponential estimate, which persists on small discs around surviving points.

Section~\ref{proof:main} completes the proof of Theorem~\ref{thm:main} using just one estimate from the rest of the paper. The mean change of level is strictly negative.
For $6\le d\le128$ we compare positive and negative contributions directly (Part~\ref{part:low}).
From $130$ onwards we integrate the contributions on four regions and bound a family of quadratic forms (Part~\ref{part:high}).
The parameter $128/d$ puts the infinitely many degrees from $8192$ onwards in a compact interval.
Appendix~\ref{model17:main} constructs the model. Appendices~\ref{model17:prior} and~\ref{root:complex} give the real and complex estimates in high degree.
Appendix~\ref{root:guide} lists the computations used in the proof and explains how to repeat them.

\part{From closest returns to the dimension bound}\label{part:proof}
\section{From two return branches to the whole Julia set}
\subsection{The return disc and its branches}

We first determine the signs that select the two inverse branches. We include the elementary argument for the precise closest-return convention in Definition~\ref{def:fib}, following the combinatorics of \cite[Lemma~2.1]{LM}.
There are infinitely many strict records, so the orbit never repeats and $x_j\ne0$ for $j>0$.
The second record implies $c<0$ and $P([c,-c])\subset[c,-c]$.
Since $P$ increases strictly with $|x|$ on the real line, $x_3<x_2$ and $|x_3|<|x_2|$ give $x_2>0$.
Similarly $x_4<x_3$, and the absence of a record at time four gives $x_4<0$.

\begin{lemma}\label{lem:signs}
For $j\ge0$ one has
\[
 \sgn x_{q_{j+1}+i}=\sgn x_i\quad(0<i<q_j),
 \qquad x_{q_j}x_{q_{j+2}}<0 .
\]
\end{lemma}
\begin{proof}
The first assertion is empty for $j=0$ and follows from $x_1,x_4<0$ for $j=1$.
Suppose it holds at $j$ and $j+1$. Denote five successive record times starting at $q_j$ by $a,b',k,m,p$, in that order.
As $0<|x_m|<|x_k|$, the point $x_{m+1}$ lies strictly between $x_1$ and $x_{k+1}$.
For $1\le i<b'$ the endpoints $x_i$ and $x_{k+i}$ have the same sign, so $P$ is strictly monotone between them. Iteration places $x_{m+i}$ strictly between $x_i$ and $x_{k+i}$ for $1\le i\le b'$.

At $i=b'$ the endpoints are $x_{b'}$ and $x_m$. Since $m<m+b'<p$, we have $|x_{m+b'}|\ge|x_m|$. Thus $x_{m+b'}$ has the sign of $x_{b'}$ and smaller modulus.
Repeating the argument now places $x_{m+b'+i}$ strictly between $x_i$ and $x_{b'+i}$ for $1\le i\le a$.
For $i<a$ these endpoints have the same sign. Together the two comparisons give the first assertion for $j+2$, since $k=a+b'$.
At $i=a$ the intermediate point is $x_p$ and the endpoints are $x_a,x_k$. Its modulus is smaller than both, so the endpoints have opposite signs.
\end{proof}

\begin{lemma}\label{lem:julia}
One has $K(P)=J(P)$.
\end{lemma}
\begin{proof}
If the signs were eventually periodic with period $p$, take $j$ so large that $1\le i<q_j$ contains a full period in the periodic tail.
Lemma~\ref{lem:signs} makes both $q_{j+1}$ and $q_{j+2}$ periods of that cyclic word. They are coprime, so the tail is constant, contrary to the second assertion of the lemma.
The critical orbit therefore cannot converge to a cycle. Indeed, such a cycle would be real, and it would avoid $0$ since $0$ is not periodic. Its successive signs would eventually determine those of the orbit.

By the classification of Fatou components and Sullivan's theorem \cite[Theorems~13.1 and 13.5]{M}, a nonempty interior of $K(P)$ would give a bounded periodic Fatou component. An attracting or parabolic cycle would attract a finite critical point \cite[Lemmas~10.2 and~10.3]{M}, necessarily $0$.
For a rotation domain of period $p$, Corollary~11.4 and Lemma~12.7 of \cite{M}, applied to $P^p$, put its boundary in the closure of the critical orbits of $P^p$.
By the chain rule each finite critical point of $P^p$ enters the real orbit of $0$ after one $P^p$-step. Thus the boundary would lie in the union of the real axis and a finite set.
Choose a nonreal interior point whose real part differs from those of the exceptional points. The vertical ray from it directed away from the real axis would miss the boundary, contradicting boundedness. This exhausts the possibilities.
\end{proof}

We now locate a sequence of visits to the disc. Let $E_j$ consist of all finite sums of $q_i$ with distinct, pairwise nonconsecutive indices $i\ge j$, including the empty sum.
For $n\in E_{j+1}$ we have $n+q_j\in E_j$. Indeed, if $q_{j+1}$ occurs, combine it with $q_j$ to make $q_{j+2}$ and repeat with the remaining terms, whose indices are at least $j+3$. Each such operation removes a term and in this case the result belongs to $E_{j+2}$.

For $j\ge1$ and $n\in E_j$, Lemma~\ref{lem:signs} gives
\begin{equation}\label{eq:copy}
 \sgn x_{n+i}=\sgn x_i\qquad(0<i<q_{j-1}).
\end{equation}
To see this, add the summands in increasing order of index. When adding $q_k$, the new offset is less than $q_k+q_{k-1}=q_{k+1}$, as required for the next summand.
Since $x_3>0$ and $x_5<0$ by Lemma~\ref{lem:signs}, we obtain the following rule for every $n\in E_3$.
\begin{itemize}
\item If the sum omits $5$, then $n\in E_4$. The next four signs are $-,+,+,-$ and $n+5\in E_3$.
\item If it contains $5$, the other terms sum to an element of $E_5$. Thus $x_n<0$ by \eqref{eq:copy} with $i=5$. The next two signs are $-,+$ and $n+3\in E_4$.
\end{itemize}

\begin{lemma}\label{lem:radii}
The numbers in \eqref{eq:radii} exist uniquely, and $|x_n|<b$ for every $n\in E_3$. Furthermore $b<x_3<r$.
\end{lemma}
\begin{proof}
The function $P(x)+x$ increases from a negative value at $0$ to a positive value at $-c$, giving $r$. As $P(x_2)=x_3>0>P(r)$, we have $P(-c)=x_2>r$. This gives $u\in(r,-c)$ and then $b\in(0,r)$ by strict monotonicity.

For every $n\in E_3$, the first two signs give $x_{n+1}<-r$ and hence $|x_n|<r$.
The third iterate is positive in the first case of the rule. In the second case $n+3\in E_4$, so the bound just proved gives $|x_{n+3}|<r$.
Thus $x_{n+3}>-r$ in either case. Working backwards gives $x_{n+2}>r$, $x_{n+1}<-u$ and $|x_n|<b$.
In particular $-b<x_5<0$. Since $x_4<0$, we obtain $-u<x_4<-r$ and then $b<x_3<r$.
\end{proof}

It remains to control the complex pullbacks with this same radius. Write $[a,e]_\circ$ for the closed disc of diameter $[a,e]$ and $R(z):=(z-c)^{1/d}$ for the principal root on $\Re z>c$.

\begin{lemma}\label{lem:root}
If $c<a<e$, then $R([a,e]_\circ)\subset [R(a),R(e)]_\circ$.
\end{lemma}
\begin{proof}
Put $w:=R(z)$ for $z\in[a,e]_\circ$ and write $U_v(w):=\sum_{i=0}^{d-1}w^iv^{d-1-i}$.
For $\alpha:=R(a)$ and $\beta:=R(e)$ we have
\[
 (z-a)\overline{(z-e)}
 =(w-\alpha)\overline{(w-\beta)}\,U_\alpha(w)\overline{U_\beta(w)} .
\]
Since $|\arg w|<\pi/(2d)$, both sums have positive real parts and their imaginary parts have the sign of $\Im w$ when $w$ is nonreal.
Their product with the second sum conjugated therefore has positive real part. Its imaginary part has the sign of $\Im w$ as well, since pairing terms of indices $i>j$ gives
\[
 (\alpha\beta)^{d-1-i}(\beta^{i-j}-\alpha^{i-j})|w|^{2j}\Im(w^{i-j}).
\]
The imaginary part of $(w-\alpha)\overline{(w-\beta)}$ is $(\alpha-\beta)\Im w$.
Thus the real part of the left side is at least the product of the real parts of the two factors on the right. As the left side has nonpositive real part, so does $(w-\alpha)\overline{(w-\beta)}$.
\end{proof}

\begin{proposition}\label{prop:branches}
The domains $D_0,D_1$ have disjoint closures compactly contained in $D$, and the restrictions of $F$ are proper onto $D$ of degrees $d$ and $1$, respectively.
The only critical point is $0$, which belongs to $K(F)$.
Every intermediate image before either return lies outside $\overline D$.
\end{proposition}
\begin{proof}
Starting with $\overline D$, apply $R,-R,-R$ in that order for the side branch.
For the central branch apply $-R,R,R,-R$, then take all solutions of $P(z)=w$.
The signs select exactly the sectors in Definition~\ref{def:branches}.
The table lists open intervals containing the diameters of the enclosing discs from Lemma~\ref{lem:root}. A dash indicates a step after return.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
 & $z$ & $P(z)$ & $P^2(z)$ & $P^3(z)$ & $P^4(z)$\\
\midrule
Central & $D$ & $(c-b^d,-u)$ & $(r,u)$ & $(b,r)$ & $(-u,-r)$\\
Side & $(-b,0)$ & $(c,-u)$ & $(r,u)$ & $\overline D$ & ---\\
\bottomrule
\end{tabular}
\end{center}
Indeed $R([-b,b])\subset(r,u)$, $R((-u,-r))=(b,r)$ and $R((b,r))\subset(r,u)$.
On the side branch $R(b)<R(x_3)=x_2$ and $R(x_2)=-c$, giving the two leftmost entries.
For the central branch the increasing concave function $R\circ R$ satisfies
\[
 R(R(r))+u=R(R(r))+R(R(-r))
 \le 2R(R(0))<2R(R(x_3))=-2c .
\]
Thus for $b<y<r$ we have $u<R(R(y))<-2c-u$.
The enclosing disc for the first image, translated by $-c$, lies strictly inside $B(0,b^d)$ since $c+b^d=-u$. All its $d$th roots lie inside $D$.

Every specified single-valued root extends across the relevant closed disc. The side domain is a univalent image of $D$.
On the central branch the four single-valued roots give a univalent image of $D$ containing $c$, by the itinerary of $0$ and $|x_5|<b$.
After translation by $-c$ its full preimage under the power map is connected, since paths to $0$ lift continuously up to their endpoint. This gives the asserted proper maps and degrees, with full ramification at $0$.
The third images separate the two closures. All intermediate images have real part of absolute value greater than $b$, by the table.
Finally, starting at the empty sum, the rule following \eqref{eq:copy} and Lemma~\ref{lem:radii} place every successive return of $0$ in the specified domain.
\end{proof}

\begin{example}
In degree six, the three returns in Figure~\ref{fig:orbit} have total length $5+3+5=13$. Pulling $D$ back in this order through the prescribed domains gives degree $6\cdot1\cdot6=36$. For a nonreal target in $D$ all $36$ preimages are distinct, since every critical value is real. These are precisely the solutions of $P^{13}(z)=y$ with $z\in D_0$, $P^5(z)\in D_1$ and $P^8(z)\in D_0$.
\end{example}

\subsection{Area outside the two returns}\label{sec:area}

We first show that almost every point of $K(P)$ eventually enters $K(F)$.
The estimate will also give the exponent from which we interpolate in Section~\ref{sec:dim}.

Throughout, an inverse orbit of length $m$ for $F$ must have all $m$ departure points in $A$.
Since $F$ is proper and $\overline A\subset D$, the sets $F^{-m}(\overline A)$ for $m\ge1$ are nested compact subsets of $A$.
Their intersection is $K(F)$. Each polynomial iterate of a point in $K(F)$ belongs to one of the finitely many bounded sets $P^j(A)$, $0\le j\le4$. Thus $K(F)\subset K(P)$.
Define the two orbit closures
\[
 E:=\overline{\{F^j(0):j\ge0\}},\qquad
 W:=\overline{\{P^j(0):j\ge0\}}.
\]
By Proposition~\ref{prop:branches} we have $E\subset K(F)$. Both $E$ and $W$ are compact subsets of the real axis, with $F(E)\subset E$ and $P(W)\subset W$. Each $E\cap D_i$ is compact because the two domains separate $E$. Grouping the critical orbit into complete returns gives
\begin{equation}\label{eq:orbit}
 W=\bigcup_{j=0}^4P^j(E\cap D_0)\ \cup\
    \bigcup_{j=0}^2P^j(E\cap D_1).
\end{equation}
Indeed, the right side is compact and contains the orbit. Conversely, every point of $E\cap D_i$ is a limit of returns in that same domain, so all the displayed images belong to $W$.

Consider the bounded open set
\[
 U:=A\cup\left(\{z:|z|>b\}\cap\bigcup_{j=1}^4P^{-j}(A)\right).
\]
Each intermediate point in \eqref{eq:orbit} lies outside $\overline D$ by Proposition~\ref{prop:branches}, and its remaining steps in the block take it to $E\subset A$ within four iterates.
Thus $W\subset U$, $W\cap\overline D=E$ and $U\cap D=A$.
An orbit remaining in $U$ reaches $A$ within four steps, counting a visit at time zero.
Once there, each prescribed return ends in $D$ and still belongs to $U$, hence ends in $A$. This proves
\begin{equation}\label{eq:stay}
 \{z:P^j(z)\in U\text{ for all }j\ge0\}
 \subset\bigcup_{j=0}^4P^{-j}K(F).
\end{equation}

Choose a large closed disc $\Delta$ centred at $0$ such that every point outside it escapes, $P^{-1}\Delta\subset\operatorname{int}\Delta$ and $\overline U\cup P(\overline U)\subset\operatorname{int}\Delta$.
We shall count visits to the compact set $Z:=\Delta\setminus U$.
It is disjoint from $W$. The chain rule places the finite critical values of $P^n$ among $P(0),\ldots,P^n(0)$, and those of $F^m$ among $F(0),\ldots,F^m(0)$.

\begin{lemma}\label{lem:chain}
For $G=P$ and $y\in\mathbb C\setminus W$, or $G=F$ and $y\in D\setminus E$, put
\[
 \mathcal P_p(G,y):=\sum_{n\ge0}\ \sum_{G^n(x)=y}|(G^n)'(x)|^{-p}
 \qquad(p>0).
\]
If this series is finite at one point of the indicated region, it is bounded on every compact subset of that region.
\end{lemma}
\begin{proof}
For $F$, successive pullback of compact subsets of $D$ proves properness of every iterate on its natural domain.
For $P$, the same assertion holds on $\mathbb C$.
Removing the indicated set of values and its full preimage leaves a finite unbranched covering for each iterate.
Over a disc in the remaining region the preimages therefore split into disjoint sheets, each given by a univalent inverse branch.
Continuation along a path pairs the branches at its endpoints bijectively, with the reverse path giving the inverse pairing.

In either region, the removed set lies in a closed real segment in the interior of the ambient disc or plane.
One can pass between the upper and lower halves around an endpoint of the segment, and any remaining real point can be joined to the upper half by a short vertical segment.
Join the base point to a target by a polygonal path and cover it in order by a finite chain of overlapping discs whose doubles stay in the region.
On each disc the Koebe distortion theorem compares the derivative moduli at any two points by a universal factor.
Here we apply distortion to the inverse of the entire iterate, so the resulting factor depends only on the chain, uniformly in the order.
The bound holds throughout the last disc, and finitely many such discs cover a compact target set.
\end{proof}

\begin{lemma}\label{lem:square}
There is a constant $C_2>1$ such that
\[
 1\le\mathcal P_2(P,y)\le C_2\qquad(y\in Z).
\]
\end{lemma}
\begin{proof}
Choose $B(y_0,a)$ compactly contained in $\operatorname{int}\Delta\setminus P^{-1}\Delta$.
Every point of an $n$th pullback stays in $\Delta$ through time $n$ and leaves it at time $n+1$, since $P^{-1}\Delta\subset\operatorname{int}\Delta$.
Thus the pullbacks are disjoint across orders, and the sheets at a fixed order are disjoint as well.
Each sheet of the disc, given by an inverse branch $h$, contains a disc of radius $a|h'(y_0)|/4$ by the Koebe quarter theorem.
Summing their areas inside $\Delta$ gives
\[
 \mathcal P_2(P,y_0)\le\frac{16|\Delta|}{\pi a^2}.
\]
Apply Lemma~\ref{lem:chain} to $Z$. The identity branch supplies the lower bound.
\end{proof}

\begin{theorem}\label{thm:area}
\areastatement
\end{theorem}
\begin{proof}
Partition $Z$ into finitely many Borel pieces, each contained in a disc missing $W$.
Changing variables on each inverse sheet and summing nonnegative terms gives
\[
 \sum_{n\ge0}|P^{-n}Z|
 =\int_Z\mathcal P_2(P,y)\,dA(y)\le C_2|Z|
\]
by Lemma~\ref{lem:square}.
The set of points visiting $Z$ infinitely often has area at most the tail of this series for every starting index, and hence has area zero.
Every other point of $K(P)$ eventually stays in $U$, so \eqref{eq:stay} gives
\[
 \left|K(P)\setminus\bigcup_{j\ge0}P^{-j}K(F)\right|=0 .
\]
Each polynomial iterate pulls null sets back to null sets. Away from its finitely many critical points one may use countably many local inverse charts with bounded derivative.
Thus $|K(F)|=0$ implies $|K(P)|=0$. The reverse implication follows from inclusion, and Lemma~\ref{lem:julia} identifies $K(P)$ with $J(P)$.
\end{proof}

\begin{example}
Take $\Delta=\overline{B(0,4)}$ in degree six. The second record gives $|c|^5<2$, so $|c|<2$.
As $b<|c|$, every point with modulus at least $2$ escapes with strictly increasing modulus. The definition of $U$ gives $\overline U\subset\overline{B(0,2)}$.
For points of $\overline A$ the next few iterates reach $\overline D$, and for the other points of $\overline U$ the same holds within four steps. Hence $P(\overline U)\subset\overline{B(0,2)}$.
The disc $B(3,1/2)$ lies in the escape region since $|P(z)|\ge(5/2)^6-2>4$ there. At this centre the preceding packing estimate gives
$\mathcal P_2(P,3)\le16\cdot 4^2/(1/2)^2=1024$.
The bound at other centres also involves distortion along the connecting chain.
\end{example}

\subsection{Excursions and dimension}\label{sec:dim}

For a compact planar set $X$, the inequality $\ubdim X<2$ is equivalent to a bound
$|N_\varepsilon(X)|\le C\varepsilon^\gamma$ for some $\gamma>0$ and all sufficiently small $\varepsilon>0$.
Indeed, if $\ubdim X<p<2$, enlarging a cover by $O(\varepsilon^{-p})$ discs of radius $\varepsilon$ to twice that radius gives the area bound with $\gamma=2-p$.
Conversely, the discs of radius $\varepsilon/2$ about a maximal $\varepsilon$-separated set in $X$ are disjoint and contained in $N_\varepsilon(X)$, while the discs of radius $\varepsilon$ cover $X$.

Suppose from now until Theorem~\ref{thm:box} that
\begin{equation}\label{eq:tube}
 |N_\varepsilon(K(F))|\le C\varepsilon^\gamma
 \qquad(0<\varepsilon<\varepsilon_0,\quad 0<\gamma\le1).
\end{equation}
We can decrease $\gamma$ to enforce the upper bound of one.
The aim is to lower the exponent in Lemma~\ref{lem:square}. The first step concerns just the orbits that stay within the two prescribed branches.

\begin{lemma}\label{lem:local}
If $2-\gamma<s<2$, then $\mathcal P_s(F,y)$ is bounded on each compact subset of $D\setminus E$.
\end{lemma}
\begin{proof}
Choose $B:=B(y_0,a)$ with $\overline{2B}\subset D\setminus\overline A$, where $2B$ has the same centre and twice the radius.
For an inverse branch $h$ of $F^m$, every point of $h(B)$ first leaves $A$ at time $m$.
This includes the identity at $m=0$. The sheets at each order are disjoint as well, so all the sets $h(B)$ are pairwise disjoint.

We need a point of $K(F)$ to which the same branches can be continued.
Since $F(0)=x_5\ne0$, the central branch has $d$ distinct preimages of $0$.
Definition~\ref{def:branches} makes $D_0$ invariant under multiplication by the $d$th roots of unity. Thus these preimages form a single orbit under the rotations, and we may choose a nonreal one, $v$.
Then $v\in K(F)\setminus E$.
Continue $h$ from $y_0$ to $v$ along a fixed polygonal path in $D\setminus E$.
The continued value $h(v)$ lies in $K(F)$, since the inverse orbit is legal and $v$ survives.
The disc chain in Lemma~\ref{lem:chain} bounds the derivative along the path by a fixed multiple of $|h'(y_0)|$. The same estimate on $B$ follows from distortion on $2B$.
Integrating along the path and the radii of $B$, and using the quarter theorem for the area, gives a constant $L\ge1$ independent of the order and branch such that
\[
 h(B)\subset N_{L|h'(y_0)|}(K(F)),\qquad
 |h(B)|\ge L^{-1}|h'(y_0)|^2.
\]
For large $k$ the branches with $2^{-k-1}<|h'(y_0)|\le2^{-k}$ therefore number at most
\[
 \frac{C(L2^{-k})^\gamma}{L^{-1}2^{-2k-2}}
 =4CL^{1+\gamma}2^{(2-\gamma)k}.
\]
Only finitely many derivatives can exceed a fixed positive threshold, by disjointness and bounded area. The remaining $s$th powers sum to a finite number because $s>2-\gamma$.
Lemma~\ref{lem:chain} completes the proof.
\end{proof}

An excursion ending at $y\in Z$ is an orbit segment $x,P(x),\ldots,P^n(x)=y$ of positive length with $P^i(x)\notin Z$ for $0<i<n$.
The initial point may belong to $Z$ or to $U$. In particular, the first positive returns from $Z$ are included.

\begin{lemma}\label{lem:excursion}
For $2-\gamma<s<2$ there exists $B_s\ge1$ such that
\[
 \sup_{y\in Z}\sum_{n\ge1}
 \sum_{\substack{P^n(x)=y\\P^i(x)\notin Z\ (0<i<n)}}
 |(P^n)'(x)|^{-s}\le B_s .
\]
\end{lemma}
\begin{proof}
Every preimage of $Z$ lies in $\Delta$.
For $1\le j\le5$ the derivative of $P^j$ is bounded away from zero on the compact set $P^{-j}Z$ because the critical values lie in $W$.
As there are at most $d^j$ inverse branches at length $j$, the sum for lengths at most five is uniformly bounded.

If $n>5$, the point $P(x)$ is in $U$ and hence reaches $A$ within four further steps.
Let $a$ be the first time in $A$, counting from time zero. Then $0\le a\le5<n$.
Starting there, take each prescribed $F$-step whose endpoint occurs strictly before $n$.
Every such endpoint lies in $D\cap U=A$, so the rule can be applied again.
Let $\ell$ be the first departure time at which the next prescribed step would end at or after $n$.
Then $1\le n-\ell\le5$ and $P^\ell(x)$ belongs to the compact set
\[
 H:=\overline A\cap\bigcup_{j=1}^5P^{-j}Z\subset D\setminus E,
\]
where the exclusion of $E$ follows from forward invariance of $W$.

Read the segment backwards.
The last one to five polynomial steps have bounded total inverse weight by the short-length estimate, including the case when the prescribed $F$-step ends exactly at time $n$.
The middle part is a legal inverse orbit of $F$ ending in $H$, empty when $\ell=a$. Its weight sum is bounded by Lemma~\ref{lem:local}.
Before the first visit to $A$, each departure point has modulus at least $\rho:=\dist(0,\mathbb C\setminus A)>0$.
Since $|P'(z)|=d|z|^{d-1}$, the initial part contributes at most
$\sum_{j=0}^5d^j(d\rho^{d-1})^{-js}$.
The middle orbit determines the duration of every complete block through its departure domain.
Thus the three pieces recover both the orbit and its polynomial length.
By the chain rule, the product of the three bounds controls the sum for $n>5$.
Adding the short segments proves the lemma.
\end{proof}

The last step is to allow arbitrarily many visits to $Z$. The identity branch in the square sum supplies a strict inequality for the returning part.

\begin{proposition}\label{prop:interpolate}
Let $2-\gamma<s<2$ and $0<\xi<1$ satisfy
\[
 B_s^\xi(1-1/C_2)^{1-\xi}<1 .
\]
Then $\mathcal P_{2(1-\xi)+s\xi}(P,y)$ is bounded uniformly for $y\in Z$.
\end{proposition}
\begin{proof}
For $p>0$ let $S_{p,N}(y)$ be the sum defining $\mathcal P_p(P,y)$ truncated at length $N$.
Let $A_{p,N}(y)$ be the subsum with no visit to $Z$ at times $0,\ldots,n-1$ for a segment of length $n$.
Both sums include the empty orbit.
Let $R_j(y)$ consist of the points of $Z$ making their first positive return to $Z$ at $y$ in $j$ steps.
Splitting at the last visit strictly before the endpoint gives
\begin{equation}\label{eq:renew}
 S_{p,N}(y)=A_{p,N}(y)+
 \sum_{j=1}^N\sum_{x\in R_j(y)}|(P^j)'(x)|^{-p}S_{p,N-j}(x).
\end{equation}
Every concatenation in this formula has the specified last visit, so each orbit of each length is counted once.
Visits at consecutive times correspond to $j=1$, and a visit at time zero allows the preceding segment to be empty.

Put $t:=2(1-\xi)+s\xi$ and $q:=B_s^\xi(1-1/C_2)^{1-\xi}$.
For $v\ge0$ we have $v^t\le v^s+v^2$.
Every nonempty segment in $A_{t,N}$ occurs in Lemma~\ref{lem:excursion}, so this inequality and Lemma~\ref{lem:square} give $A_{t,N}\le1+B_s+C_2$.
We prove by induction, uniformly on $Z$, that
\[
 S_{t,N}(y)\le M S_{2,N}(y)^{1-\xi},\qquad
 M:=\frac{1+B_s+C_2}{1-q}.
\]
This holds at $N=0$. With the induction hypothesis, H\"older's inequality bounds the double sum in \eqref{eq:renew} at exponent $t$ by
\begin{align*}
 &M\left(\sum_{j=1}^N\sum_{x\in R_j(y)}|(P^j)'(x)|^{-s}\right)^\xi
 \left(\sum_{j=1}^N\sum_{x\in R_j(y)}
 |(P^j)'(x)|^{-2}S_{2,N-j}(x)\right)^{1-\xi}\\
 &\qquad\le M B_s^\xi\big(S_{2,N}(y)-A_{2,N}(y)\big)^{1-\xi}
 \le Mq S_{2,N}(y)^{1-\xi}.
\end{align*}
The first bound uses Lemma~\ref{lem:excursion} for the returns and \eqref{eq:renew} at exponent two.
The second uses $1\le A_{2,N}(y)\le S_{2,N}(y)\le C_2$, hence
$S_{2,N}(y)-A_{2,N}(y)\le(1-1/C_2)S_{2,N}(y)$.
Adding back $A_{t,N}$ proves the induction step since $M(1-q)=1+B_s+C_2$ and $S_{2,N}(y)\ge1$.
Taking the supremum over $N$ gives the bound $MC_2^{1-\xi}$.
\end{proof}

\begin{lemma}\label{lem:integral}
For $t:=2(1-\xi)+s\xi$ as in Proposition~\ref{prop:interpolate} and every bounded disc $V$,
\[
 \int_V\dist(z,K(P))^{t-2}\,dA(z)<\infty .
\]
\end{lemma}
\begin{proof}
The tube estimate \eqref{eq:tube} and the proof of Theorem~\ref{thm:area} give $|K(P)|=0$.
Consider the compact set $Y:=\Delta\setminus P^{-1}(\operatorname{int}\Delta)$.
It lies in $Z$ since $P(\overline U)\subset\operatorname{int}\Delta$, and misses $K(P)$ since $K(P)\subset\operatorname{int}\Delta$ is forward invariant.
Every escaping orbit starting in $\Delta$ visits $Y$ immediately before leaving $\Delta$.

Choose $r_0>0$ such that every disc $B(y,r_0)$ with $y\in Y$ misses $K(P)$, hence also $W$.
For $P^n(x)=y$, the inverse branch taking $y$ to $x$ is univalent on this disc and its image misses $K(P)$ by forward invariance.
The Koebe quarter theorem gives
\[
 \dist(x,K(P))\ge (r_0/4)|(P^n)'(x)|^{-1}.
\]
As $t-2<0$, this bounds the integrand from above.
Changing variables on inverse sheets as in the proof of Theorem~\ref{thm:area}, we obtain
\[
 \begin{aligned}
 \int_{\Delta\setminus K(P)}\dist(x,K(P))^{t-2}\,dA(x)
 &\le \sum_{n\ge0}\int_{P^{-n}Y}\dist(x,K(P))^{t-2}\,dA(x)\\
 &\le (r_0/4)^{t-2}\int_Y\mathcal P_t(P,y)\,dA(y)<\infty .
 \end{aligned}
\]
The first inequality allows overlaps at the escape boundary.
In the second, the inverse Jacobian contributes $|(P^n)'(x)|^{-2}$, leaving exponent $-t$.
Finiteness follows from Proposition~\ref{prop:interpolate}.
Outside $\Delta$ the distance to $K(P)$ has a positive lower bound. This proves the claim on every bounded disc.
\end{proof}

\begin{theorem}\label{thm:box}
\boxstatement
\end{theorem}
\begin{proof}
If $\ubdim K(F)<2$, choose $\gamma$ in \eqref{eq:tube}, then $s\in(2-\gamma,2)$.
At $\xi=0$ the expression in Proposition~\ref{prop:interpolate} is $1-1/C_2<1$, so a small positive $\xi$ works.
Lemma~\ref{lem:integral} yields, for small $\varepsilon$,
\[
 |N_\varepsilon(K(P))|
 \le\varepsilon^{2-t}\int_\Delta\dist(z,K(P))^{t-2}\,dA(z).
\]
The covering argument at the start of the section yields
$\dim_{\rm H}J(P)\le\ubdim K(P)\le t<2$.
The reverse implication follows from $K(F)\subset K(P)=J(P)$.
\end{proof}

\section{A model for the two return branches}\label{root:model}
\subsection{The two phases of the model}

We now replace the two returns of the polynomial by maps for which a change of scale is exact. Fix the same degree $d$ throughout. We describe the data here and prove their existence in Section~\ref{model17:main}.

\begin{definition}\label{root:phase}
Choose the solution constructed in the appendix. Its scale is $0<\lambda<1$, and we write
\[
 s:=\lambda^d,\qquad L:=-\log s,\qquad
 f(z):=H(z^d),\qquad \kappa:=H^{-1},\qquad
 I:=\kappa/s,\qquad \omega:=\kappa(0).
\]
Here $H$ is the univalent factor of the central branch.
The inverse is real symmetric and takes the upper half-plane into the lower half-plane.
The equations in inverse coordinates are
\[
 I(1)=0,\qquad I(-\lambda^2)=1,\qquad
 I\big(I(-\lambda^2 w)^{1/d}\big)=s I(w)
\]
with the root chosen positive on the relevant real interval. In the original coordinate they give
\begin{equation}\label{root:fe}
 f(0)=1,\qquad f(\lambda f(\lambda z))=-\lambda^2 f(z).
\end{equation}
Let $V$ be the bounded real-symmetric quasidisc of Proposition~\ref{model17:geometry}. It contains $0$, is invariant under multiplication by each $d$th root of unity and satisfies $\lambda V\Subset V$.
Put
\[
 U^0:=\lambda V\cap f^{-1}(V),\qquad U^1:=f(\lambda^2 V).
\]
The two maps into $V$ are
\[
 \varphi_\epsilon(z):=
 \begin{cases}
 f(z) & z\in U^0,\\
 -\epsilon f(\lambda z)/\lambda & z\in U^1,
 \end{cases}
 \qquad \epsilon\in\{+1,-1\}.
\]
We write $K(\varphi_\epsilon)$ for the points whose iterates all stay in the two source domains.
\end{definition}

We record why these data give two proper branches.
The map $f:\lambda V\to V/\lambda$ is proper of degree $d$, ramified only at $0$.
We have $\lambda^2 V\Subset U^0\Subset\lambda V$, $1\in U^1\Subset V$, and $U^1\cap\lambda V=\varnothing$.
These statements and the biholomorphism $f:\lambda U^1\to\lambda V$ are part of Proposition~\ref{model17:geometry}.
The central preimage is a single disc since $V$ contains the critical value and the covering is fully ramified there. The side branch is a biholomorphism onto $V$.
The two closures are disjoint because $\overline{U^0}$ lies inside $\lambda V$.
The same solution of the inverse equation supplies both branches, the annulus in Section~\ref{erg17:main} and every enclosure used to estimate the mean. No uniqueness assertion about solutions of the equation is required.

The phase changes under a single rescaling. Indeed, a central step splits into two steps by \eqref{root:fe}, whereas a side step becomes a single central step.
The sign of the rescaling determines the order of the real points. We next check this order for the polynomial.

\subsection{The marked real orbits}\label{real17:main}

The two signs in the side branch of the model give the same sequence of branch visits. To choose between them we need the order of the critical orbit on the real line. This order will also determine how to lift the markings on the boundaries of the two discs.

Normalise the polynomial return map by
\[
 \widehat F(z):=\frac{F(x_5 z)}{x_5}.
\]
Its critical value is $1$. In each system label the central branch by $0$ and the side branch by $1$, and start the branch word at the critical point at time zero.

\begin{lemma}\label{real17:order}
The critical orbits of $\widehat F$ and $\varphi_+$ have the same branch word and the same real order. The word is the fixed word beginning with $0$ for the substitution $0\mapsto01$, $1\mapsto0$.
\end{lemma}
\begin{proof}
Recall the sets $E_j$ of sums of nonconsecutive Fibonacci numbers $q_i$ with $i\ge j$. Each nonnegative integer has a unique such expansion with indices at least zero. Indeed, the sums using indices below $j$ give each integer from $0$ to $q_j-1$ once, by induction according to whether the largest available index occurs. For $n>0$ write $m(n)$ for the least index of its expansion and put $m(0):=\infty$. By Lemma~\ref{lem:signs},
\[
 \operatorname{sgn}x_n=
 \begin{cases}
 -1 & m(n)\equiv0,3\pmod4,\\
  1 & m(n)\equiv1,2\pmod4
 \end{cases}
 \qquad(n>0).
\]
In fact the first identity of that lemma removes the largest summand whenever a smaller one is present, and the second gives the signs at the single summands.

Let $t_j(n)$ be obtained from $n$ by raising all indices by $j$, with $t_j(0):=0$. These are the elements of $E_j$ in increasing order, since the largest differing index decides the order of two sums. For $j\ge1$,
\[
 t_j(n+1)-t_j(n)=
 \begin{cases}
 q_j & m(n)>0,\\
 q_{j-1} & m(n)=0.
 \end{cases}
\]
In the first case a smaller positive increment appends digits of indices at most $j-1$ to a sum with indices at least $j+1$. In the second it appends digits of indices at most $j-2$ to a sum beginning at $j$. At the specified increment, combining consecutive indices until none remain gives an element of $E_j$.

The return rule of Proposition~\ref{prop:branches} now gives
\[
 \widehat F^n(0)=\frac{x_{t_3(n)}}{x_5},
 \qquad w_n:=\mathbf 1_{\{m(n)=0\}},
\]
where $w_n$ is its branch label, since the respective return times are $q_3=5$ and $q_2=3$. The zeros of $w$ occur at $t_1(n)$. The next zero is two places later when $w_n=0$ and one place later when $w_n=1$. This gives the claimed substitution.

For the model, multiplication by $\epsilon\lambda$ expands a step of $\varphi_{-\epsilon}$ into a block of steps of $\varphi_\epsilon$. On $U^0$ the starting point $\epsilon\lambda z$ belongs to $\lambda^2 V\subset U^0$, and its first image $f(\lambda z)$ belongs to $U^1$. The functional equation gives
\[
 \varphi_\epsilon^2(\epsilon\lambda z)
   =-\epsilon f(\lambda f(\lambda z))/\lambda
   =\epsilon\lambda\varphi_{-\epsilon}(z).
\]
On $U^1$ we have $f(\lambda z)\in\lambda V$, so $\epsilon\lambda z\in U^0$ and
\[
 \varphi_\epsilon(\epsilon\lambda z)=f(\lambda z)
 =\epsilon\lambda\varphi_{-\epsilon}(z).
\]
These are exactly the blocks $01$ and $0$. Starting with one step at $0$ and expanding repeatedly gives legal prefixes of unbounded length in each phase. Both critical orbits therefore persist and have word $w$. At the block starts,
\[
 \varphi_\epsilon^{t_1(n)}(0)=\epsilon\lambda\varphi_{-\epsilon}^n(0).
\]
The real trace of the side disc is positive. Indeed it contains $1$, misses $\lambda V$ and is an interval, by symmetry of a Riemann map normalised at a real point. Shifting down the indices of $n>0$ exactly $m(n)$ times ends at a side visit. The successive factors in the preceding identity alternate between $\lambda$ and $-\lambda$ when we start with $\epsilon=+1$. Hence
\[
 \operatorname{sgn}\varphi_+^n(0)
   =(-1)^{\lfloor m(n)/2\rfloor}
   =\operatorname{sgn}\frac{x_{t_3(n)}}{x_5}.
\]
The last equality uses $m(t_3(n))=m(n)+3$ and $x_5<0$.

In both systems the left and right halves of the central interval and the side interval occur in that order, with orientations $+,-,+$. For the model, $f$ decreases on the positive real half of $\lambda V$, since $f(\lambda)=-\lambda^2<f(0)$ and its derivative has no zero there. The side branch of $\varphi_+$ has the minus sign. For the polynomial, the coefficient of $z^d$ in $P^5(z)$ is $\prod_{j=1}^4 P'(x_j)>0$. Normalisation multiplies it by $x_5^{d-1}<0$, and the central branch has no other critical point. On the side branch the three derivative signs for $P^3$ are $-,-,+$.

To compare two positive times, observe that the prefix obtained by $j\ge2$ substitutions on $0$ has length $q_j$ and contains $q_{j-2}$ ones, by the Fibonacci recursion. Their frequencies have the irrational limit $(3-\sqrt5)/2$, so the word is not eventually periodic. Thus the two tails separate in finite time. At the first visit to distinct monotonicity intervals the order is the same in both systems, by the labels and signs. Following the preceding common intervals backwards gives the same initial order. The signs already give all comparisons with $0$.
\end{proof}

\subsection{The hypotheses for box mappings}

We use the rigidity theorem of Clark, Drach, Kozlovski and van Strien \cite[Theorem~6.1(3)]{CDKS}. Its combinatorial hypothesis concerns every way of reaching a puzzle piece by lifting marked curves. We first check the two dynamical hypotheses.

In the polynomial construction the central source $D_0$ is a Jordan disc. The boundary obtained from the four single-valued roots in Proposition~\ref{prop:branches}, translated by $-c$, winds once around $0$. Following a $d$th root through $d$ circuits therefore gives a single analytic Jordan curve.

In each system shrink the target to a real-symmetric analytic Jordan disc containing the closures of both source discs. One can take the image of a large concentric subdisc in real-symmetric Riemann coordinates. Restrict the branches to the full inverse image of the new target. The non-escaping set is unchanged, since each subsequent image of a non-escaping point belongs to the old source and hence to the new target. The central pullback is one disc. In Riemann coordinates at $0$ and its value $1$ the proper central branch is a power map up to rotation, by full ramification. The new boundaries are analytic and both branches extend across them.

Write $\Phi:X_0\cup X_1\to X$ for the restricted model, with subscripts indicating the two branch labels. Use tildes for the corresponding objects of the restricted $\widehat F$. These are complex box mappings in the sense of \cite[Definition~1.1]{CDKS}. We give the argument for $\Phi$ since the same hypotheses hold for $\widetilde\Phi$.

A puzzle piece of depth $m$ is a component of $\Phi^{-m}(X)$, with $X$ at depth zero. The pieces at each depth are finitely many Jordan discs with disjoint closures. Each positive-depth piece is compactly contained in its parent and maps properly onto a piece one depth lower. Indeed, $1$ belongs to the interior of a piece at every depth. Pulling that piece back through the central branch gives one disc, while each other piece gives $d$ disjoint discs. The side branch gives one disc over each piece. This proves the assertions inductively, using properness for compact containment. In particular $K(\Phi)$ is compactly contained in $X_0\cup X_1$, and contains the closed postcritical set.

\begin{lemma}\label{real17:natural}
Both restricted maps are dynamically natural and non-renormalisable.
\end{lemma}
\begin{proof}
Each branch covers the whole target and both annuli $X\setminus\overline{X_i}$ have positive modulus. This proves parts (1) and (3) of \cite[Definition~4.1]{CDKS}. For part (2), fix $m\ge1$ and a point $z\in K(\Phi)$ whose orbit avoids the depth-$m$ piece of $0$. At each step the depth-$(m+1)$ piece of the current point maps conformally onto the depth-$m$ piece of the next point, since the former contains no critical point. Regard its inverse as a map between the two depth-$m$ discs. It contracts their hyperbolic metrics by a common factor strictly less than one. Indeed, in unit disc coordinates each image is contained in a concentric subdisc of radius less than one. Apply Schwarz--Pick after rescaling that subdisc, and use finiteness at the fixed depth.

Consequently the $n$-step inverse carrying $\Phi^n(z)$ back to $z$ is univalent on the whole final depth-$m$ disc, and its derivative modulus $a_n$ at $\Phi^n(z)$ satisfies $\displaystyle\lim_{n\to\infty}a_n=0$. Here the endpoints lie in compactly contained children, where the hyperbolic and Euclidean metrics are uniformly comparable. In each depth-$m$ disc choose a closed disc of positive radius mapping under $\Phi^m$ into $X\setminus(\overline{X_0}\cup\overline{X_1})$, using surjectivity. By Koebe distortion its pullback under the $n$-step inverse lies in $B(z,Ca_n)$ and has area at least $c_0a_n^2$, for fixed $C,c_0>0$. For the distance estimate one can join the chosen disc to each child by a fixed path in the depth-$m$ disc and integrate the derivative along it. This pullback misses $K(\Phi)$, so $z$ is not an area density point of $K(\Phi)$. Every puzzle neighbourhood of $0$ contains a critical piece. The density theorem and a countable union over $m$ prove part (2).

To exclude the return condition of \cite[\S5.3]{CDKS}, fix $p\ge1$.
The pairs $(q_i,q_{i+1})$ are periodic modulo $p$ since the Fibonacci recurrence acts by a bijection on a finite set.
Continuing backwards gives $q_{-1}=1$, $q_{-2}=0$, $q_{-3}=1$ and $q_{-4}=-1$.
Hence $q_i\equiv-1\pmod p$ for some $i\ge2$.
At the positive multiple $1+q_i$ of $p$ the least index in the expansion is zero.
By Lemma~\ref{real17:order} the critical orbit then visits the side disc, whereas every positive-depth critical piece lies in the central disc.
No such piece can contain the critical orbit at every multiple of $p$.

We also check the polynomial-like formulation of \cite[\S5.3, Lemma~5.1]{CDKS}. Suppose an iterate $\Phi^p$ has a polynomial-like restriction of degree at least two with connected filled set $C$. Then $C\subset K(\Phi)$ and $\Phi^p(C)\subset C$. Each $\Phi^j(C)$ is connected and hence lies in one source disc, so all points of $C$ have the same $p$-periodic branch word. Let $Y_m$ be the depth-$m$ piece containing $C$. The map
\[
                 \Phi^p:Y_{m+p}\longrightarrow Y_m
\]
is univalent for all sufficiently large $m$. Otherwise infinitely many such proper maps between discs have a critical point. For some fixed $0\le j<p$, the piece $\Phi^j(Y_{m+p})$ would then contain $0$ for arbitrarily large $m$. Its depth is $m+p-j$. All points of this piece share their first $m+p-j$ labels, forcing the critical word to be periodic, contrary to Lemma~\ref{real17:order} and its proof. Yet every inverse image in the restriction of any point of $C$ belongs to $C$, giving at least two preimages counted with multiplicities in $Y_{m+p}$. This contradicts univalence.
\end{proof}

\subsection{Boundary maps and curve itineraries}

We now construct a single boundary correspondence and show that it identifies all the curve itineraries of the marked pieces. The order in Lemma~\ref{real17:order} lets us interpolate any finite part of the critical orbit while leaving the boundary correspondence fixed.

\begin{proposition}\label{real17:conjugacy}
There is a quasiconformal conjugacy from a neighbourhood of $K(\varphi_+)$ onto a neighbourhood of $K(F)$ carrying $0$ to $0$ and $K(\varphi_+)$ onto $K(F)$.
\end{proposition}
\begin{proof}
Choose an orientation-preserving real-symmetric smooth diffeomorphism from $\partial X$ to $\partial\widetilde X$ matching the right real endpoints. Lift it to both source boundaries by
\[
        \widetilde\Phi\circ\mathcal H=\mathcal H\circ\Phi
                    \quad\text{on }\partial X_0\cup\partial X_1,
\]
where $\mathcal H$ denotes the correspondence so obtained. On the side boundary the lift is unique. On the central boundary the two circle coverings have degree $d$. Choose the lift matching the right real endpoints, which both map to the left outer endpoints because the central branches have a maximum at $0$. Reflection gives the same lift by uniqueness with this marking. Thus the left endpoints also correspond. The side endpoints match in increasing order by monotonicity.

Interpolate increasingly and piecewise linearly on the real intervals and gaps, matching $0$ and $1$. This prescription extends to a real-symmetric quasiconformal homeomorphism $\mathcal H:\overline X\to\overline{\widetilde X}$. Indeed, the upper halves of the source discs and the remaining upper region are Jordan discs with analytic sides meeting at right angles. In conformal coordinates to round discs the boundary correspondences are bi-Lipschitz. To see this at a corner, a real-symmetric analytic chart straightens the boundary arc and preserves the real axis. Squaring opens the right angle, after which Schwarz reflection gives a nonzero boundary derivative for the conformal coordinate in the straightened half-disc. In the original variable its boundary speed is therefore comparable to distance from the corner on each side. These factors cancel in the correspondence since the prescribed side maps have positive one-sided speeds. Away from the corners use reflection directly. Extend the circle maps radially, reflect across the real line and glue along the finitely many smooth arcs. The same construction allows any additional finite list of real marks in the source intervals in the prescribed order.

The closed postcritical sets lie inside the sources. Choose a basepoint on $\partial X$ and a simple arc to each of its $d+1$ boundary preimages, with interior in $X\setminus(\overline{X_0}\cup\overline{X_1})$. Denote this family by $\Gamma$ and use $\mathcal H(\Gamma)$ in the other system. We check \cite[Definitions~5.3 and~5.4]{CDKS} for these fixed choices.

Fix $n,k\ge0$. Modify $\mathcal H$ inside the two source discs to a real-symmetric homeomorphism $\mathcal H_0$ matching $\Phi^r(0)$ with $\widetilde\Phi^r(0)$ for $0\le r\le k+n+1$, using the finite interpolation above. For $0\le i<n$ lift successively by
\[
 \mathcal H_{i+1}=\mathcal H\quad\text{on }\overline X\setminus(X_0\cup X_1),
 \qquad
 \widetilde\Phi\circ\mathcal H_{i+1}=\mathcal H_i\circ\Phi
             \quad\text{on }X_0\cup X_1 .
\]
As long as $\mathcal H_i$ matches $1$, the two punctured central discs cover their targets punctured at $1$ with equal degree. Their covering subgroups are both $d\mathbb Z$ in the respective fundamental groups. Thus the marked lift is a homeomorphism, extending across the puncture by $0\mapsto0$. Its boundary values are the prescribed ones by the right-endpoint marking, and reflection preserves this lift. The side lift is unique. Both lifts preserve real order. If $\mathcal H_i$ matches the critical orbit through time $r$, then $\mathcal H_{i+1}$ matches it through time $r-1$, by uniqueness of the real inverse on the corresponding monotonicity interval and the marking at $0$. This justifies every lift and gives $\mathcal H_n(\Phi^k(0))=\widetilde\Phi^k(0)$.

The lift equations and their inverses identify all depth-$n$ pieces under $\mathcal H_n$, in particular the pieces containing the two marked points at time $k$. For $n\ge1$ the curve itineraries have length $n$ since $\Phi^{-n}(X)=\Phi^{-(n-1)}(X_0\cup X_1)$. If a simple curve from the basepoint to the boundary of the marked piece consists of successive arcs $\gamma_0,\dots,\gamma_{n-1}$ with $\Phi^j(\gamma_j)\in\Gamma$, its image under $\mathcal H_n$ is simple and satisfies
\[
 \widetilde\Phi^{\,j}(\mathcal H_n(\gamma_j))
   =\mathcal H_{n-j}(\Phi^j(\gamma_j))
   =\mathcal H(\Phi^j(\gamma_j))\qquad(0\le j<n).
\]
Here the maps on boundary arcs are their continuous extensions. The last equality holds since all lifts agree with $\mathcal H$ on the fixed arcs. Applying the inverse homeomorphism gives the reverse inclusion of itineraries. At depth zero the sole piece has the empty word, and for $k=0$ all lifts fix the initial critical point. This proves combinatorial equivalence with respect to $\mathcal H$.

By Lemma~\ref{real17:natural} both maps meet the dynamical hypotheses. Theorem~6.1(3) of \cite{CDKS} gives a quasiconformal conjugacy of the restricted maps. It identifies their non-escaping sets and their unique critical points. Undoing the normalisation by multiplication by $x_5$ gives the asserted conjugacy.
\end{proof}

\section{From mean drift to a bound on dimension}\label{erg17:main}

A point that stays in the two branches can move to successively deeper
copies of the model. Its level can drop by at most two at a time, and it
can never pass the outermost level. We shall use this last restriction
for a finite number of steps. A negative mean change of level will then
give an area estimate for a whole neighbourhood of the survivor set.

Fix an even degree \(d\ge6\) and the model of
Section~\ref{model17:main}. All constants in this section may depend on
this model. We use the original domains \(V,U^0,U^1\) for sampling.
Restricting both branches to the full preimage of a smaller target
containing the closures of both source discs preserves the survivor set.
Indeed, the next image of a survivor lies in one of the source discs at
every step.

\subsection{Sampling and conditional densities}
\subsubsection*{Sampling an orbit}

\begin{definition}\label{erg17:annulus}
On the fundamental annulus
\(A_z:=\lambda V\setminus\overline{\lambda^2 V}\), define the integer
gain \(g(z)\) and the next representative \(Tz\) by
\[
                 f(z)=\lambda^{g(z)}Tz,\qquad Tz\in A_z .
\]
We leave this step undefined when \(f(z)\) is zero or lies on a scaled
boundary. For a defined segment of length \(n\) put
\(S_n(z):=\sum_{i=0}^{n-1}g(T^iz)\), with \(S_0(z):=0\).
\end{definition}

Since \(f(\lambda V)=V/\lambda\) and \(\lambda V\Subset V\), the
annuli \(\lambda^k A_z\) with \(k\ge-2\) partition the range up to
the scaled boundaries and zero. Thus the gain is unique and
\(g\ge-2\). The boundaries are quasicircles of area zero. All finite
pullbacks of the exceptional sets have area zero since each step has
countably many pieces given by nonconstant holomorphic maps. We use the
map modulo these null sets when discussing probability.

Write \(K(\varphi_\epsilon)\) for the set of points that stay in the two
source discs for all iterates of phase \(\epsilon\in\{1,-1\}\). This
set is compact in \(V\). Indeed, the preimage of the union of the two
closed source discs is compact in the open source by properness, and
the intersection of its successive full preimages, including itself,
is the survivor set.

\begin{lemma}\label{erg17:sample}
If \(m\in\mathbb Z\), \(\pm\lambda^m z\in K(\varphi_\epsilon)\) for one of the two signs
and \(z,Tz,\ldots,T^nz\) are defined in \(A_z\), then
\[
                         m+S_j(z)\ge-1\qquad(0\le j\le n).
\]
\end{lemma}

\begin{proof}
Recall the Fibonacci times \(q_0=1,\ q_1=2,\ q_{m+2}=q_{m+1}+q_m\).
For every \(z\in\lambda V\), both choices of sign and every \(m\ge1\),
the orbit in the fixed phase is defined through time \(q_m\) and satisfies
\begin{equation}\label{erg17:segment}
 \varphi_\epsilon^{q_m}(\pm\lambda^m z)
        =(-1)^{\lfloor m/2\rfloor}\epsilon^m\lambda^m f(z).
\end{equation}
For \(m=1\), the first point belongs to \(\lambda^2 V\subset U^0\)
and its image \(f(\lambda z)\) belongs to \(U^1\). The side branch
gives \(\epsilon\lambda f(z)\) by
\(f(\lambda f(\lambda z))=-\lambda^2 f(z)\).
For \(m=2\), the first case applied to \(\lambda z\) ends at
\(\epsilon\lambda f(\lambda z)\in\lambda V\). Its image under \(f\)
is \(-\lambda^2 f(z)\in\lambda V\), so the point belongs to
\(U^0=\lambda V\cap f^{-1}(V)\) and the last step is legal.
For \(m\ge3\), apply the formula at level \(m-1\) to \(\lambda z\).
The endpoint has the form
\(\lambda^{m-2}(\pm\lambda f(\lambda z))\), with the point in
parentheses in \(\lambda V\). Apply the formula at level \(m-2\) to
that point. Evenness of \(f\) and the functional equation reverse the
sign at level \(m-2\), giving \eqref{erg17:segment}.

The copies \(\lambda^m A_z\) in \(V\) have \(m\ge-1\). At level
zero a survivor must use the central branch, so \(f(z)\in V\) and
\(g(z)\ge-1\). At level \(-1\) the actual signed point belongs to
\(U^1\). Its image \(-\epsilon f(z)/\lambda\) belongs to \(V\), so
\(g(z)\ge0\). At the positive levels use \eqref{erg17:segment} and
\(g(z)\ge-2\). In all three cases the sampled endpoint has the form
\(\pm\lambda^{m+g(z)}Tz\) at a level at least \(-1\). Iteration
proves the assertion for every defined finite segment.
\end{proof}

\subsubsection*{Conditional densities of the representatives}

Give \(A_z\) its normalised Euclidean area law \(\mathbb P\).
A history of length \(n\) records just the gains
\((k_1,\ldots,k_n):=(g(z),\ldots,g(T^{n-1}z))\) in forward order.
The possible endpoints depend on the last gain. Put
\[
                   Y:=\lambda U^1,\qquad
                   X:=A_z\setminus\overline Y .
\]
For a history let \(E:=X\) if \(k_n=-1\) and \(E:=A_z\) otherwise,
including the empty history.

\begin{lemma}\label{erg17:conditional}
After every history of positive probability the conditional law of
\(T^nz\) is supported on \(E\) up to a null set. Its density with
respect to \(dA\) lies between \(1/(C|E|)\) and \(C/|E|\) there,
with one constant \(C\) for all histories.
\end{lemma}

\begin{proof}
First consider one inverse step \(f(w)=\lambda^k y\) with \(y\in A_z\).
All preimages in \(\lambda V\) of a point of \(U^1\) lie in
\(\lambda^2 V\). Indeed, \(f(\lambda^2 V)=U^1\), and the rotations of a
nonzero preimage by the \(d\)-th roots of unity exhaust the fibre.
The fibre over \(1\) consists of zero with multiplicity \(d\).
For each point of \(\partial U^1\), take a limit of preimages from
\(\lambda^2 V\). The limit lies on \(\partial(\lambda^2 V)\) and its
rotations give the whole fibre. Conversely, a point on this last curve maps
to \(\partial U^1\) by continuity and the interior fibre description.

For \(k=-2\) the value \(\lambda^k y\) lies outside \(\overline V\).
For \(k=-1\) it lies outside \(\overline{U^1}\) precisely on \(X\).
For \(k\ge0\) it lies in \(\lambda V\), which misses
\(\overline{U^1}\). Thus exactly \(d\) simple roots belong to \(A_z\)
at each allowed endpoint and no root belongs to \(A_z\) at an excluded
endpoint. At allowed endpoints both negative gains have all roots in \(X\), since
\(f(\overline Y)\subset\overline{\lambda V}\). For \(k\ge0\) there is
one root in each \(\zeta Y\), \(\zeta^d=1\), by the biholomorphism
\(f:Y\to\lambda V\). These open sets are disjoint by injectivity on
\(Y\), and the nontrivial rotations lie in \(X\).

Read the word backwards from \(y\in E\). At step \(i\) discard the
root in \(Y\) exactly when \(i>1,\ k_{i-1}=-1,\ k_i\ge0\).
This supplies the restriction on the endpoint needed at step \(i-1\).
Keep all other roots. Thus every retained chain is a genuine inverse
orbit. For instance, the word \((-1,0)\) has \(d(d-1)\) chains over
each point of \(A_z\), whereas \((0,-1)\) has \(d^2\) chains over
each point of \(X\).

To control the distortion of a whole chain we extend it through two
fixed slit domains. The map \(Q(z):=\lambda^2 f(z)\) has a polynomial-like
restriction of degree \(d\) with filled set \(\overline{\lambda V}\)
and sole critical point zero, by Proposition~\ref{model17:geometry}. Take a
real-symmetric Jordan disc \(W\) around that set, so close that
\[
                 Q^{-1}W\Subset W,\qquad \lambda W\Subset W .
\]
Here preimages are taken in the polynomial-like restriction. To obtain
such discs, start with a symmetric Jordan disc compactly in the target
and containing the closed source, and take successive full inverse
images. Each is a disc since the sole critical value belongs to the
filled set and has one preimage of multiplicity \(d\). The closures
are nested with intersection \(\overline{\lambda V}\), and
\(\overline{\lambda^2 V}\subset\lambda V\) gives the second inclusion.

Let \(R\) and \(r\) be the positive real endpoints of \(V\) and \(W\).
A real-symmetric Jordan disc containing zero meets the real axis in an
interval, and the real trace of its closure is the closed interval, by
the symmetric Riemann map. We have \(R>1\) and
\(\lambda R<f(\lambda^2)<1\), since \(1\in U^1\),
\(f([0,\lambda^2])\subset U^1\), and \(f\) decreases on the positive
real interval of \(\lambda V\). Taking \(W\) sufficiently close and
then \(\ell>\lambda^2\) sufficiently close to \(\lambda^2\), we obtain
\[
 \lambda R<r<f(\ell)<1,\qquad \ell<\lambda^2 R,\qquad
 \mathcal I:=[\lambda f(\ell),\lambda]\Subset Y,\qquad
 \lambda f(\mathcal I)\subset(-\ell,\ell).
\]
Here \([0,\ell]\subset\lambda^2 V\) puts
\(\mathcal I=\lambda f([0,\ell])\) in \(Y\).
For the last inclusion, the endpoint images at \(\ell=\lambda^2\) are
\(\lambda^5\) and \(-\lambda^3\), by \(f(\lambda)=-\lambda^2\) and
\(f(\lambda f(\lambda^2))=\lambda^4\).
The domains
\[
              \Omega:=W\setminus[-\ell,\ell],\qquad
              \Omega':=\Omega\setminus\mathcal I
\]
are path connected, with \(\overline{A_z}\Subset\Omega\) and
\(\overline X\Subset\Omega'\), since the slits lie respectively in
\(\lambda^2 V\) and \(Y\).

For each inverse step solve \(Q(w)=\lambda^{k+2}y\). Its right side
lies in \(W\), so every root lies in \(Q^{-1}W\).
For \(k=-2\), start in \(\Omega\). The critical value \(\lambda^2\)
is excluded, and \(Q\) sends both slits into \([-\ell,\ell]\).
All roots therefore lie in \(\Omega'\).
For \(k=-1\), start in \(\Omega'\). The critical endpoint \(\lambda\)
is excluded. Under \(\lambda f\) the first slit maps onto the second
and the second into the first. All roots again lie in \(\Omega'\).

For \(k\ge0\), the critical endpoint \(\lambda^{-k}\) is outside \(W\),
so we have \(d\) single-valued branches on \(W\). The first slit
contains no root, since there \(f(w)\ge f(\ell)>r\) whereas
\(\lambda^k y\in W\). Only the principal branch can meet
\(\mathcal I\). Indeed, \(w\in\mathcal I\) forces \(y\) real, and the
branch positive at \(y=0\) remains the unique positive root along the real
interval of \(W\), by simplicity and continuation. On \(\lambda V\)
it equals \((f|_Y)^{-1}(\lambda^k y)\) by agreement at zero and
analytic continuation. Thus all branches take \(\Omega\) into
\(\Omega\), and the nonprincipal ones take it into \(\Omega'\).

These inclusions allow us to continue every retained chain along any
path in \(\Omega\) for \(E=A_z\) or in \(\Omega'\) for \(E=X\).
On a simply connected subdisc each chain is a univalent map obtained
by successive lifts through unbranched coverings. A loop may permute
the negative roots, whose full fibres are retained. The only root we
ever discard is globally labelled on \(W\). Continuation and its
reverse thus give a bijection of the retained families.

Any two points of \(\overline E\) can be joined in the corresponding
slit domain by a path of uniformly bounded length and uniformly
positive distance from its boundary. To see this, cover the compact set
by finitely many interior discs and join their centres to a base point
by fixed polygonal paths. At each point of such a path, apply Koebe
distortion to the entire inverse chain \(h\) on the disc of radius
equal to the distance to the domain boundary. The logarithmic derivative
bound \(|h''/h'|\) at the centre is at most four divided by this radius.
Integration along the path bounds the ratio of the endpoint values of
\(|h'|^2\) independently of the length of the word.

By change of variables, the density on \(E\) of the pushforward of
area restricted to the history is \(\sum_h |h'|^2\).
Pairing the chains by continuation gives the same ratio bound for the
sum. Dividing by its integral over \(E\) proves the lemma.
\end{proof}

\subsection{The invariant probability}

Both gains \(j=0,1\) occur on open subsets of \(X\), namely
\(-(f|_Y)^{-1}(\lambda^j A_z)\). By Lemma~\ref{erg17:conditional},
each has probability at least some \(\delta>0\) after every history.
For \(k\ge0\), the targets of gains at least \(k\) fill
\(\lambda^{k+1}V\) up to a null set. Their preimages in \(A_z\) are
the \(d\) rotated copies of the preimage in \(Y\). Since
\((f|_Y)^{-1}\) is regular at zero, their total area is
\(O(\lambda^{2k})\). After any preceding history the same lemma gives
\begin{equation}\label{erg17:tails}
\begin{aligned}
 \mathbb P(g\ge k)&\le C\lambda^{2k},\\
 \mathbb P(\text{a specified word of length }n)&\le(1-\delta)^n,\\
 \mathbb P(\text{the next }n\text{ gains are negative})&\le(1-2\delta)^n .
\end{aligned}
\end{equation}
In the first line \(g\) denotes the next gain. For the last two lines,
condition successively on the actual preceding gains. At each step at
least one of the two gains \(0,1\) differs from the specified letter,
and both are excluded in a negative run.

\begin{proposition}\label{erg17:invariant}
The annulus map \(T\) admits an ergodic invariant probability equivalent
to area, with density bounded above and bounded away from zero.
\end{proposition}

\begin{proof}
The laws of \(T^nz\) under \(\mathbb P\) have a common upper density
bound by averaging Lemma~\ref{erg17:conditional}. For \(n\ge1\) the
words ending in gain zero have total probability at least \(\delta\).
Their endpoint domain is \(A_z\), so they give a common positive lower
bound there. A weak-star limit of a subsequence of Ces\`aro averages in
\(L^\infty(A_z,dA)\) retains both bounds and has mass one. Such a
subsequence exists by separability of \(L^1\). The limit is invariant,
since a bounded measurable test function and its composition with \(T\)
belong to \(L^1\) and the difference of their averaged integrals
telescopes.

Suppose that a set invariant modulo null sets and its complement both
have positive area. Choose a density point \(z\) of the set whose
orbit has infinitely many gains equal to zero. Almost every orbit has
this property, since after each history the probability of avoiding
zero for \(n\) steps is at most \((1-\delta)^n\). Fix a disc
\(\Delta\Subset A_z\) meeting the complement in positive area.

At each time \(n\) with \(g(T^{n-1}z)=0\), take the inverse germ
\(h_n\) sending \(T^nz\) to \(z\) along the actual orbit. Its squared
derivative is one term of the pushforward density for that word.
Hence Lemma~\ref{erg17:conditional} and \eqref{erg17:tails} give
\[
               |h_n'(T^nz)|^2\le C(1-\delta)^n .
\]
The bound holds at the endpoint by the continuous density formula in
the proof of the lemma. Use the paths constructed there to continue
this germ to \(\Delta\). The derivatives along the path and throughout \(\Delta\)
are within fixed factors of \(|h_n'(T^nz)|\), enlarging the path
family by the straight segments in \(\overline\Delta\). Integration gives
\[
              h_n(\Delta)\subset B\bigl(z,C|h_n'(T^nz)|\bigr).
\]
On \(\Delta\) the continued branch is univalent and is a genuine inverse
of \(T^n\). It carries almost every point of the complement back to
the complement by invariance modulo null sets and preservation of
null sets in both directions. The derivative lower bound puts at least
\(c|h_n'(T^nz)|^2\) area of the complement in the displayed disc, with
\(c>0\) independent of \(n\). This contradicts the choice of the
density point.
\end{proof}

Denote this probability by \(\eta\). For every absolutely continuous
initial probability, the Ces\`aro averages of its successive pushforwards
converge against bounded measurable tests to \(\eta\). Indeed, apply
Birkhoff's theorem to each test with respect to \(\eta\), then integrate
the time averages against the initial law using bounded convergence.
In particular \(\eta\) is the unique absolutely continuous invariant
probability. The positive tail in \eqref{erg17:tails} and \(g\ge-2\)
give \(g\in L^1(\eta)\).

\subsubsection*{The stationary measure in the power coordinate}

From here on \(A\) and \(U\) denote domains in the power coordinate of
the model. Write \(\pi_d(z):=z^d\), \(M:=\pi_d(\lambda V)\) and
\(A:=M\setminus\overline{sM}\), where \(s=\lambda^d\) and
\(L=-\log s\). Since \(f(z)=H(z^d)\) and all the annuli are invariant
under rotations by \(d\)-th roots of unity, the gain is the same on
each fibre of \(\pi_d\). We keep the notation \(g,T\) on \(A\), so
\(g(\pi_d(z))=g(z)\) and \(T(\pi_d(z))=\pi_d(Tz)\).
The logarithmic area element \(d\nu(x):=dA(x)/|x|^2\) satisfies
\[
   (\pi_d)_*\left(\frac{dA(z)}{|z|^2}\right)=\frac{1}{d}\,d\nu(x)
       \quad\text{on }A ,
\]
since each of the \(d\) inverse branches contributes \(1/d^2\).
For a small disc \(\Delta\) centred at zero and compactly contained
in \(sM\), scale invariance gives
\[
 \nu(A)=\nu(M\setminus\Delta)-\nu(sM\setminus\Delta)
       =\nu((\Delta/s)\setminus\Delta)=2\pi L .
\]
We use the invariant measure of this mass on \(A\), so
\begin{equation}\label{erg17:measure}
 \mu:=2\pi L\,(\pi_d)_*\eta,\qquad
 \int_A g\,d\mu=2\pi L\int_{A_z}g\,d\eta .
\end{equation}
The factor is ergodic since the pullback of an invariant set is
invariant. On \(A_z\) the logarithmic and Euclidean area elements have
bounded ratio in both directions. By the proof of
Proposition~\ref{erg17:invariant}, the densities of \((T^n)_*\nu\)
relative to \(\nu\) are uniformly bounded above and below by positive
constants. Their Ces\`aro averages converge against bounded measurable
tests to \(\mu\). In particular, the bounds in \eqref{erg17:tails}
hold up to a fixed factor for the corresponding events under \(\mu\).

To describe these densities, put
\[
 J(x):=sH(sx)^d,\qquad U:=J(M)=\pi_d(Y),\qquad P_-:=A\setminus U .
\]
The set \(U\) consists of the sources of nonnegative gains, up to
null sets. On \(P_-\) and \(U\) write \(p^{(n)}\) and \(u^{(n)}\),
respectively, for the two parts of the density of \((T^n)_*\nu\).
In particular \(p^{(0)}=u^{(0)}=1\).
In these coordinates \(T(x)=s^{-g(x)}H(x)^d\).
Solving \(T(x)=y\) with \(g(x)=k\) gives one choice for each
admissible root of \(s^k y\). The inverse steps on either open half-plane are
\begin{equation}\label{erg17:roots}
 h_{k,j}(y):=\kappa\bigl(\lambda^k e^{2\pi i j/d}y^{1/d}\bigr),
 \qquad k\ge-2,\quad 0\le j<d ,
\end{equation}
where \(y^{1/d}\) is the principal root. For a terminal point in
\(P_-\) keep all the roots, and for a terminal point in \(U\) omit
only \((k,j)=(-1,0)\). These conventions ignore the null boundaries.
Indeed, \(Y\) lies in \(|\arg z|<\pi/d\). It is connected, contains
\(\lambda\), and cannot meet either bounding ray, since a point there
and its conjugate would be distinct points of \(Y\) with the same image
under \(f\). Hence for \(y\in U\) precisely its principal root lies in
\(Y\). The omitted root is exactly the excluded step of gain \(-1\)
at that representative. Each retained root determines its source state
by the sign of \(k\).

\begin{lemma}\label{erg17:analytic}
On either open half-plane the densities \(p^{(n)}\) and \(u^{(n)}\)
have nonnegative real-analytic extensions whose Ces\`aro averages admit
a common locally uniformly convergent subsequence. The limits \(p,u\)
are real analytic and give \(d\mu/d\nu\) on their respective states.
\end{lemma}

\begin{proof}
In either half-plane, the list of allowed inverse histories is
determined by the terminal state and the successive choices in
\eqref{erg17:roots}. Every root in that formula sends the half-plane
into one open half-plane. Indeed, the input to \(\kappa\) is nonreal,
and by Section~\ref{model17:main} the univalent function \(\kappa\)
maps each half-plane into the opposite one.
Thus every inverse history \(h\), and also a holomorphic logarithm of
\(h\), is univalent in the terminal half-plane. Change of variables
expresses the corresponding density on the physical state as
\[
                         \sum_h |y(\log h)'(y)|^2 .
\]
For each state choose a small interior disc in the given half-plane.
Both states have such discs by the open inverse images of gains zero
and \(-2\) and conjugation symmetry. The preceding uniform bounds
control the sum at a point of the disc for every \(n\), by choosing
the point outside a countable union of exceptional null sets.
Koebe distortion for \(\log h\) compares each term there with its value
on any fixed compact subset of the half-plane. The comparison factor
is independent of the history. Thus for each \(n\) the series converges
locally uniformly, and the sums are locally bounded uniformly in \(n\).

Replace the summands by
\[
          y(\log h)'(y)\,\overline{\bar w(\log h)'(\bar w)}
\]
with \(w\) in the opposite half-plane. Cauchy--Schwarz gives the same
local bounds for these holomorphic kernels and local uniform convergence
of each series. Montel's theorem on the product domains gives a common
subsequence for the Ces\`aro averages of both kernels on both sides.
Restricting to \(w=\bar y\) gives the stated real-analytic limits.
Testing on the state interiors identifies them with the stationary
density almost everywhere, and the lower bound then holds throughout
each such interior by continuity.
\end{proof}

The density on \(U\) also has a continuous positive representative
near \(\omega=\kappa(0)\). Indeed the zero of \(f|_Y\) projects to
\(\omega\in U\). Choose \(d\) discs centred at the lifts of \(\omega\),
each compactly contained in its rotation of \(Y\) and small enough that
\(\pi_d\) is injective on it. Their images contain a common disc about
\(\omega\). On this common disc lift each argument to all \(d\) discs.
By the inverse Jacobian computation above, the density of \((T^n)_*\nu\)
relative to \(\nu\) is the arithmetic mean on these lifts of the
densities of \((T^n)_*(dA(z)/|z|^2)\) relative to \(dA(z)/|z|^2\).
Each chosen disc lies in \(Y\) or \(X\).
The chains of Lemma~\ref{erg17:conditional} therefore
extend across it for every allowed word, and have no
zeros there. Applying the same argument with their logarithms gives
real-analytic limits across the real interval after a further
subsequence. They agree on the two sides with the preceding limits,
and the common lower bound gives \(u(\omega)>0\).

\subsection{From negative drift to a neighbourhood estimate}

A survivor starting at level \(m\) must satisfy \(S_n\ge-m-1\)
whenever its first \(n\) steps are defined. Negative mean gain makes
this unlikely. To bound a neighbourhood of the survivor set we need
an exponential estimate, including the effect of points close to the
boundaries of the annulus.

\begin{lemma}\label{erg17:moment}
If \(\int_A g\,d\mu<0\), there exist \(0<\theta<-2\log\lambda\),
\(0<\rho<1\) and \(C<\infty\) such that, under normalised area on
\(A_z\),
\begin{equation}\label{erg17:exp}
                  \mathbb E\exp(\theta S_n)\le C\rho^n
                  \qquad(n\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Put \(a:=-\int_{A_z}g\,d\eta\), so \(a>0\) by
\eqref{erg17:measure}. Birkhoff's theorem and equivalence to area give
\(\displaystyle\lim_{n\to\infty}S_n/n=-a\) almost surely for
\(\mathbb P\). Take \(v>0\) with \(2v<-2\log\lambda\).
By Jensen's inequality, the uniform density bound for \(T^iz\) and
\eqref{erg17:tails},
\[
   \mathbb E\exp(2vS_n/n)
        \le\frac1n\sum_{i=0}^{n-1}\mathbb E\exp(2v g(T^iz))\le C .
\]
Consequently \(\exp(v S_n/n)\) converges to \(e^{-va}\) in
\(L^1(\mathbb P)\). Given any history of length \(j\), the conditional
law of \(T^jz\) has density bounded by a fixed constant relative to
\(\mathbb P\), by Lemma~\ref{erg17:conditional}. Hence
\[
 \left|\mathbb E\bigl(\exp(v S_n(T^jz)/n)\mid k_1,\ldots,k_j\bigr)
                   -e^{-va}\right|
 \le C\int_{A_z}\left|\exp(vS_n/n)-e^{-va}\right|\,d\mathbb P .
\]
The right side is independent of the history and tends to zero.
Choose a block length \(b\) large enough that with \(\theta:=v/b\)
the conditional expectation of \(\exp(\theta S_b(T^jz))\) is at most
some \(q<1\) after every history, including the empty one. For a
remainder of length \(r<b\) the same expectations are bounded by a
common constant, by Jensen's inequality with \(r\theta\le v\) and the
conditional density bound. The contribution of the earlier blocks is
measurable with respect to the gains already observed. Conditioning
backwards from the remainder thus gives
\(\mathbb E\exp(\theta S_n)\le Cq^{\lfloor n/b\rfloor}\).
This proves \eqref{erg17:exp} with \(\rho:=q^{1/b}\).
\end{proof}

We recall a local consequence of quasiconformal area distortion. If
\(E\) is compact and \(|N_r(E)|=O(r^\beta)\) for \(\beta>0\), then
for every \(K\)-quasiconformal homeomorphism \(\phi\) on a neighbourhood
of \(E\),
\begin{equation}\label{erg17:qc}
                       |N_r(\phi(E))|=O(r^{\beta/K^2}).
\end{equation}
Indeed, local \(1/K\)-H\"older continuity of \(\phi^{-1}\) on a
compact neighbourhood of \(\phi(E)\) takes the tube into
\(N_{Cr^{1/K}}(E)\). On a fixed compact neighbourhood of \(E\),
the area of the image of a Borel set of area \(t\) is \(O(t^{1/K})\),
by \cite[pp.~37--38, Theorem~1.1]{Ast}. To apply the disc version,
cover the neighbourhood by finitely many smaller concentric subdiscs
of discs compactly contained in the domain. Normalise each larger disc
and its image conformally to the unit disc, sending the centre and
its image to zero. The derivative of the conformal map back to the image
domain is bounded on the compact set corresponding to the smaller disc. Summing the
resulting bounds proves the local estimate and \eqref{erg17:qc}.
Since a circle has tube area \(O(r)\), applying \eqref{erg17:qc} to
the two quasicircles forming \(\partial A_z\) gives
\begin{equation}\label{erg17:boundary}
                      |N_r(\partial A_z)|\le Cr^\beta
                      \qquad\text{for some }\beta>0 .
\end{equation}

\begin{proposition}\label{erg17:tube}
If \(\int_A g\,d\mu<0\), there exists \(\gamma>0\) such that for all
sufficiently small \(r>0\),
\[
     |N_r(K(F))|+\sum_{\epsilon=\pm1}|N_r(K(\varphi_\epsilon))|
                           \le Cr^\gamma .
\]
\end{proposition}

\begin{proof}
Put \(L_f:=\max(1,\sup_{\overline{A_z}}|f'|)\), finite by the
holomorphic extension in Proposition~\ref{model17:geometry}.
Choose
\[
  B>1+\max\{\log L_f,2\log(1/\lambda)\},
             \qquad h_n:=e^{-Bn}.
\]
For \(n\) large the \(h_n\)-neighbourhood of either model survivor
set lies in \(V\). Up to a null set the points in \(V\) have unique
representations \(w=\lambda^m z\), where \(m\ge-1,\ z\in A_z\)
and all forward representatives are defined. At each level exclude the
two events
\begin{equation}\label{erg17:events}
 S_n(z)\ge-m-1,\qquad
 \min_{0\le j\le n}\dist(T^jz,\partial A_z)\le e^{-n}.
\end{equation}

For a point outside both events, \(m+S_n(z)\le-2\).
Since each remaining step can decrease the level by at most two,
\[
                   m+S_j(z)\le 2(n-j)-2\qquad(0\le j\le n).
\]
For any \(w'\) with \(|w'-w|<h_n\), start at \(z'_0:=\lambda^{-m}w'\)
and rescale using the gains of \(z\), setting
\(z'_{j+1}:=\lambda^{-g(T^jz)}f(z'_j)\). We claim that
\[
 \begin{split}
  |z'_j-T^jz|&< L_f^j\lambda^{-m-S_j(z)} h_n\\
              &\le \max\{L_f,\lambda^{-2}\}^{n}h_n<e^{-n}
                  \qquad(0\le j\le n).
 \end{split}
\]
The initial rescaling gives the claim at \(j=0\). At step \(j<n\)
the segment between the two representatives lies in the disc of
radius \(e^{-n}\) about \(T^jz\), hence in \(A_z\). Applying the
derivative bound along the segment and the prescribed rescaling gives
the next inequality. The new point lies in the open annulus, which
also proves by uniqueness that the prescribed gain was correct.
Thus every \(w'\) with \(|w'-w|<h_n\) has the indicated finite sequence of
representatives. If it survived in either phase, Lemma~\ref{erg17:sample}
would imply \(m+S_n(z)\ge-1\), a contradiction.

By \eqref{erg17:exp} and Markov's inequality the first event
in \eqref{erg17:events} has probability at most
\(Ce^{\theta(m+1)}\rho^n\). Cover the second event by visits to the
open tube \(N_{2e^{-n}}(\partial A_z)\). By \eqref{erg17:boundary}
and the uniform density bounds at each time, its probability is at
most \(C(n+1)e^{-\beta n}\). Scaling area and summing over all
initial levels gives
\[
 \begin{aligned}
 |N_{h_n}(K(\varphi_\epsilon))|
  &\le C\sum_{m=-1}^\infty\lambda^{2m}
          \bigl(e^{\theta(m+1)}\rho^n+(n+1)e^{-\beta n}\bigr)\\
  &\le C'\bigl(\rho^n+(n+1)e^{-\beta n}\bigr),
 \end{aligned}
\]
because \(\lambda^2e^\theta<1\). This gives a positive power of
\(h_n\), for example with exponent
\(\min\{-\log\rho,\beta/2\}/B\). The ratio \(h_{n+1}/h_n\) is
constant, so monotonicity gives the same estimate for all small
radii. The conjugacy of Proposition~\ref{real17:conjugacy} maps
\(K(\varphi_+)\) onto \(K(F)\) by a quasiconformal homeomorphism of
neighbourhoods. Applying \eqref{erg17:qc} completes the proof.
\end{proof}

\subsection{Proof of the dimension bound}\label{proof:main}
The two estimates we need concern the same measure $\mu$ in \eqref{erg17:measure}.
Part~\ref{part:low} proves Proposition~\ref{low17:sign} for the first $62$ even degrees starting at six.
Part~\ref{part:high} proves Proposition~\ref{high17:sign} for all remaining even degrees.
Both give
\[
                         \int_A g\,d\mu<0.
\]
We now deduce the dimension bound from this sign.

\begin{theorem}\label{thm:main}
\mainstatement
\end{theorem}
\begin{proof}
Fix $P$ as in Definition~\ref{def:fib}. The returns in Proposition~\ref{prop:branches} determine $F$.
Take the model of Section~\ref{root:model} in degree $d$.
Proposition~\ref{real17:conjugacy} identifies $K(F)$ with $K(\varphi_+)$ by a quasiconformal map on a neighbourhood.
For this model the stationary measure constructed from Proposition~\ref{erg17:invariant} has negative mean drift by the two propositions above.

Proposition~\ref{erg17:tube} now gives \eqref{eq:tube} for $K(F)$.
In particular this set has area zero, and so does $K(P)=J(P)$ by Theorem~\ref{thm:area} and Lemma~\ref{lem:julia}.
Use an exponent strictly between $2-\gamma$ and $2$ in Proposition~\ref{prop:interpolate}, with $\gamma$ as in \eqref{eq:tube}.
As in the proof of Theorem~\ref{thm:box}, a sufficiently small positive interpolation parameter gives $0<t<2$.
Lemma~\ref{lem:integral} gives the claimed integral for this $t$.
The covering estimate in Theorem~\ref{thm:box} proves the dimension bound.
\end{proof}

\begin{example}
Choose a disc $B$ containing $N_1(K(P))$ and denote the integral in Theorem~\ref{thm:main} by $C_B$.
On $N_{2^{-n}}(K(P))$ the integrand is at least $2^{n(2-t)}$. Hence for every integer $n\ge1$,
\[
   |N_{2^{-n}}(K(P))|\le C_B\,2^{-n(2-t)}.
\]
For instance, if $t=7/4$ is admissible, the bounds at radii $2^{-12}$ and $2^{-20}$ are $C_B/8$ and $C_B/32$.
\end{example}

\part{Negative drift in degrees 6 to 128}\label{part:low}
\section{Inverse histories and terminal discs}\label{low17:main}

We prove the sign of the mean gain by comparing the cost of a negative
excursion with the gain that precedes it. The comparison has two
parts. The first gives a pointwise inequality for every inverse history,
using univalence and rotation symmetry. The second bounds a single
weighted integral for each degree by summing over paths that reach
the nonnegative region within a prescribed number of steps.

\subsection{The cost of a string of negative gains}\label{low17:entry}

We compare the gains and losses for the same inverse history. The
map \(J\) increases the gain by two without changing
its next image under \(T\). This allows us to count all the gains by
pulling back a single measure. We then follow each string of negative
gains until it first reaches the nonnegative region.

Fix an even \(d\) with \(6\le d\le128\) and put \(\beta:=\lambda^2\).
We use the model of Section~\ref{model17:main} and the stationary
measure \(\mu\) of \eqref{erg17:measure}, obtained from the
invariant probability in Proposition~\ref{erg17:invariant}. In the value coordinate \(w=H(x)\)
write
\[
 \mathcal D:=V/\lambda,\qquad \mathcal U:=\lambda V,\qquad
 \mathcal P:=\mathcal D\setminus(\mathcal U\cup U^1),\qquad
 \mathcal R:=\mathcal D\setminus V .
\]
Here \(H\) maps \(M\) conformally onto \(\mathcal D\), with inverse
\(\kappa\). We omit the boundaries in these partitions, zeros at which
a gain is undefined, and their iterated preimages. The domain boundaries
have zero area by the quasidisc property and local conformal changes of
variable. Each map has countably many holomorphic pieces. Off the
isolated critical points, a countable cover by discs of injectivity
shows that pullback preserves null sets. The same convention applies
when we subdivide the domains into countably many levels.

For \(x\in M\) extend \(g,T\) by the normalisation
\(H(x)^d=s^{g(x)}T(x)\), \(T(x)\in A\). The functional equation gives
\[
 J(x)=sH(sx)^d=\kappa(-\beta H(x)),\qquad
 H(J(x))=-\beta H(x).
\]
Indeed, with \(z^d=x\) the latter identity reads
\(f(\lambda f(\lambda z))=-\beta f(z)\).
Consequently \(J\) maps \(M\) conformally onto
\(U=\kappa(\mathcal U)\), since \(-\beta\mathcal D=\mathcal U\).
As \(H(sM)=U^1\) and \(U^1\cap\mathcal U=\varnothing\), we have
\(U\subset A\) and \(H(P_-)=\mathcal P\) for \(P_-=A\setminus U\).
The definition of the gain now gives
\begin{equation}\label{low17:levels}
 \begin{aligned}
 g(Jx)&=g(x)+2, & T(Jx)&=T(x),\\
 g(sx)&=-1,     & T(sx)&=Jx .
 \end{aligned}
\end{equation}
On \(U\) the gain is nonnegative, and on \(P_-\) it is \(-1\)
or \(-2\).

\begin{definition}
For \(w\in\mathcal D\), let \(L_+(w)\) be the sum of the absolute
values of the negative gains starting at \(\kappa(w)\), stopped before
the first visit to \(U\). The sum is zero on \(\mathcal U\) and infinite
if there is no such visit.
\end{definition}

For a gain \(-c\) the next value is \(f(\lambda^c w)\). Thus
\begin{equation}\label{low17:cost}
 L_+(w)=
 \begin{cases}
  0,&w\in\mathcal U,\\
  1+L_+(f(\lambda w)),&w\in V\setminus\mathcal U,\\
  2+L_+(f(\lambda^2 w)),&w\in\mathcal R .
 \end{cases}
\end{equation}
In particular \(L_+=1\) on \(U^1\), by the second line of
\eqref{low17:levels}. The three regions are invariant under rotation
by the \(d\)-th roots of unity, and \(f(\zeta z)=f(z)\) when
\(\zeta^d=1\). Hence \(L_+(\zeta w)=L_+(w)\). Real symmetry also gives
\(L_+(\overline w)=L_+(w)\).

Let \(\rho\) be the Euclidean density on \(\mathcal U\) of the
image of \(\mu|_U\) under \(H\). The density of \(\mu\) with respect
to \(\nu\) is bounded above and bounded away from zero by the
conditional density bounds of Lemma~\ref{erg17:conditional}
and the construction in Section~\ref{erg17:main}. In the value coordinate
the change of reference measure contributes
\(\lvert\kappa'(w)/\kappa(w)\rvert^2\). This factor has positive
lower and finite upper bounds on \(\overline{\mathcal U}\), since
\(\overline{\mathcal U}\subset\mathcal D\) and
\(1\in U^1\) is the only zero of \(\kappa\).

\begin{lemma}\label{low17:balance}
The cost \(L_+\) is area integrable on \(\mathcal D\), and
\begin{equation}\label{low17:drift}
 \int_A g\,d\mu =
 \int_{\mathcal D}(2-L_+(w))
       \sum_{j\ge1}\beta^{2j}\rho((-\beta)^j w)\,dA(w).
\end{equation}
\end{lemma}

\begin{proof}
Define a measure on \(M\) by
\[
 \sigma(E):=\sum_{j\ge1}\mu(J^jE).
\]
Since each \(J^j\) is conformal, \(\sigma\) is absolutely continuous.
The sets \(J^jM\) decrease to \(\{\omega\}\), since \(H\) sends them
onto \((-\beta)^j\mathcal D\). A point of
\(J^m(M\setminus U)\), \(m\ge1\), occurs exactly \(m\) times in
\(\sigma(M)\). Its gain is at least \(2m-2\), so integrability of \(g\)
gives \(\sigma(M)<\infty\). Writing the point as \(J^m x\), with
\(x\in M\setminus U\), its gain is \(2m+g(x)\). Summing these two
contributions over the disjoint layers yields
\begin{equation}\label{low17:layersum}
 \int_U g\,d\mu=2\sigma(M)+\int_{M\setminus U}g\,d\sigma .
\end{equation}

For a finite measure \(\tau\) on \(P_-\) put
\[
 (\mathcal N\tau)(E):=\tau(P_-\cap T^{-1}E),\qquad E\subset P_- .
\]
Invariance of \(\mu\) and \(T(J^j x)=T(x)\) give
\[
 \mu|_{P_-}=\mathcal N\bigl(\mu|_{P_-}+\sigma|_{P_-}\bigr).
\]
Indeed, the preimages from \(U\) are obtained by applying \(J^j\),
\(j\ge1\), to \(P_-\cap T^{-1}E\). All layers over \(sM\) map
directly into \(U\). Iterating, we obtain
\[
 \mu|_{P_-}+\sigma|_{P_-}
   =\sum_{n\ge0}\mathcal N^n(\sigma|_{P_-}).
\]
The remainder after \(n\) substitutions is the image of the part of
\(\mu|_{P_-}+\sigma|_{P_-}\) that stays in \(P_-\) for the next
\(n\) steps. Its mass tends to zero by absolute continuity and the
negative string estimate of \eqref{erg17:tails}. Integrating
\(-g\) and using monotone convergence now gives
\[
 \int_{P_-}(-g)\,d(\mu+\sigma)
       =\int_{P_-} L_+(H(x))\,d\sigma(x).
\]
Each summand counts one step before the first visit to \(U\).
The restriction to \(P_-\) ends this count at the first visit to
\(U\), even if the orbit later returns to \(P_-\).

Adding the contribution of \(P_-\) to \eqref{low17:layersum} gives
\[
 \int_A g\,d\mu=2\sigma(M)-\sigma(sM)
                       -\int_{P_-} L_+(H(x))\,d\sigma(x).
\]
As \(L_+\circ H\) equals one on \(sM\) and zero on \(U\), this is
the integral of \(2-L_+\circ H\) against \(\sigma\). Changing variables
by \(H\) in each summand of \(\sigma\) gives \eqref{low17:drift}.
The first summand of the density there is bounded away from zero
on \(\mathcal D\). Since the cost integral against \(\sigma\) is
finite, \(L_+\) is area integrable.
\end{proof}

\subsubsection*{Inverse histories on a slit domain}

The layers in \eqref{low17:drift} use the same density \(\rho\) at
different scales. To compare these values, start with \(d\nu\) on
\(A\) and take the Ces\`aro averages
\[
 \mu_N:=\frac1N\sum_{n=0}^{N-1}(T^n)_*\nu .
\]
Write \(\rho_N\) for the Euclidean density of the image of
\(\mu_N|_U\) under \(H\). These densities converge to
\(\rho\) in the weak star topology of \(L^\infty(\mathcal U)\).
Indeed, the convergence against bounded measurable tests following
\eqref{erg17:measure} passes to the value coordinate. The uniform
density bound there extends the convergence to every \(L^1\) test
by truncation.

Let \(m_V\) denote the positive real endpoint of \(V\).
Since \(f(\lambda^2)\) and \(1\) belong to the real interval in
\(U^1\), which is disjoint from \(\mathcal U\), strict monotonicity
on the positive real axis gives
\[
  \lambda<\lambda m_V<f(\lambda^2)<1.
\]
We use the two slit domains
\[
 \begin{aligned}
 \Sigma_x&:=\mathbb C\setminus
   \bigl((-\infty,s^2]\cup[(\lambda m_V)^d,\infty)\bigr),\\
 \Sigma_w&:=\mathbb C\setminus
   \bigl((-\infty,-f(\lambda^2)]\cup[f(\lambda^2),\infty)\bigr).
 \end{aligned}
\]
They are simply connected. The univalent anti-Pick continuation of
\(\kappa\) from Section~\ref{model17:main} sends \(\Sigma_w\) into
\(\Sigma_x\). In fact, nonreal points have nonreal images. On the
real interval in \(\Sigma_w\), the inverse is decreasing,
\(\kappa(f(\lambda^2))=s^2\), and its values have positive real
\(d\)-th roots in \(\lambda V\). Since \(\mathcal U=\lambda V\subset\Sigma_w\), we have
\(U=\kappa(\mathcal U)\subset\Sigma_x\), in particular
\(\omega\in\Sigma_x\).

\begin{lemma}\label{low17:history}
On \(\mathcal U\) the density \(\rho_N\) has the representation
\begin{equation}\label{low17:squares}
 \rho_N(w)=\frac1N\sum_{n=0}^{N-1}\ \sum_{\text{inverse branches of length } n}
               |h'(w)|^2 ,
 \qquad h=\ell\circ\kappa ,
\end{equation}
where each \(\ell\) is univalent on \(\Sigma_x\) and the index set
is independent of \(w\). We count each inverse branch of a gain
history separately.
\end{lemma}

\begin{proof}
Start at \(x_n=x\in U\). For gains \(k_1,\ldots,k_n\ge-2\),
read \eqref{erg17:roots} backwards, choosing at step \(i\)
\begin{equation}\label{low17:inverse}
 y_i^d=x_i,\qquad x_{i-1}:=\kappa(\lambda^{k_i}y_i).
\end{equation}
For \(x_i\in A\) every root belongs to \(A_z\), so
\(\lambda^{k_i}y_i\in\mathcal D\). A predecessor belongs to the
excluded set \(sM\) precisely when \(\lambda^{k_i}y_i\in U^1\).
This requires \(k_i=-1\) and \(y_i\in\lambda U^1\). As
\(f:\lambda U^1\to\mathcal U\) is conformal, such a root exists
exactly for \(x_i\in U\) and is unique there. It is the branch
positive over the real interval of \(U\). For all retained roots,
\(x_{i-1}\in U\) exactly when \(k_i\ge0\). Thus we delete one root
at step \(i\) precisely when \(k_i=-1\) and either \(i=n\) or
\(k_{i+1}\ge0\). The gains and root choices are recovered from the
forward orbit, since \(y_i=\lambda^{-k_i}H(x_{i-1})\). This proves
that we count each inverse image once.

We next continue every retained chain to \(\Sigma_x\). For the roots
in \eqref{low17:inverse} use the domains
\[
 \begin{aligned}
 \widehat\Omega&:=\{y:\operatorname{Im}y\ne0\}
       \cup\{y\in\mathbb R:\lambda^2<|y|<\lambda m_V\},\\
 \widehat\Omega'&:=\widehat\Omega\setminus[\lambda f(\lambda^2),\lambda].
 \end{aligned}
\]
The original annulus \(A_z\) lies in \(\widehat\Omega\), since its
real points satisfy \(\lambda^2 m_V<|y|<\lambda m_V\).
Initially all roots of \(x\in\Sigma_x\) are in \(\widehat\Omega\).
After removing the branch positive on the real interval, the others
are in \(\widehat\Omega'\). We show that a step of gain \(k\) can start from
\(\widehat\Omega\) if \(k\ne-1\) and from \(\widehat\Omega'\) if \(k=-1\).

For nonreal \(y\), \(\kappa(\lambda^k y)\) and all its roots are
nonreal. For real \(y\) in the indicated domain,
\(|\lambda^k y|<m_V/\lambda\). The roots of
\(\kappa(\lambda^k y)\) therefore belong to \(\lambda V\).
If a real root \(z\) had \(|z|\le\lambda^2\), then
\(\lambda^k y=f(z)\in[f(\lambda^2),1]\).
For \(k=-2\) this forces \(|y|\le\lambda^2\), for \(k=-1\) it
places \(y\) in the deleted interval, and for \(k\ge0\) it contradicts
\(|\lambda^k y|<\lambda m_V\). Thus the new roots lie in \(\widehat\Omega\)
and none is zero. If \(z\in[\lambda f(\lambda^2),\lambda]\), then
\[
 -\lambda^2=f(\lambda)\le f(z)\le
 f(\lambda f(\lambda^2))=\lambda^4 .
\]
For \(k=-2,-1\) this would give \(|y|<\lambda^2\). For \(k\ge0\)
only the positive branch can meet the deleted interval. This branch
is single valued, since \(\kappa(\lambda^k y)\) avoids the nonpositive
real axis for \(y\in\widehat\Omega\), and it agrees on actual targets with
the inverse into \(\lambda U^1\) by continuation from the real axis.
The deletion rule therefore puts every root needed for a subsequent
backward step of gain \(-1\) in \(\widehat\Omega'\).

At each step we take the roots of a nonvanishing holomorphic
function on the simply connected parameter domain \(\Sigma_x\).
Every selected root is injective, since taking the \(d\)-th power
recovers its argument and the preceding maps are injective. This
also proves injectivity of \(x_0(x)\). Take
\(\ell(x):=\log x_0(x)\) with any holomorphic determination. It is
univalent, including for the empty history, when \(x_0(x)=x\).
The pullback of \(dA(x_0)/|x_0|^2\) to the value coordinate is
\(|(\ell\circ\kappa)'(w)|^2\,dA(w)\). Summing these nonnegative
terms gives \eqref{low17:squares}.
\end{proof}

Choose \(R,Q\) so that
\[
 \mathcal D\subset\{|w|<R\},\qquad
 0<Q<1,\qquad \frac{\beta R}{Q}\le f(\lambda^2).
\]
For each term of \eqref{low17:squares} define
\begin{equation}\label{low17:normalise}
 b(z):=\frac{h((\beta R/Q)z)-h(0)}{(\beta R/Q)h'(0)} .
\end{equation}
This map is univalent on
\(\mathbb C\setminus((-\infty,-1]\cup[1,\infty))\), with
\(b(0)=0\) and \(b'(0)=1\). For \(w\in\mathcal U=\beta\mathcal D\),
the input \(Qw/(\beta R)\) has modulus at most \(Q\). Koebe distortion
on the unit disc therefore gives
\begin{equation}\label{low17:distortion}
 \rho_N(w)\le\left(\frac{1+Q}{(1-Q)^3}\right)^2\rho_N(0).
\end{equation}
Here \(\rho_N(0)\) is the sum in \eqref{low17:squares} evaluated
at zero. The mean value inequality on a fixed disc about zero in
\(\mathcal U\) bounds this sum by \(\nu(A)\) divided by the disc area.

In degrees \(80\) to \(128\) we use a further restriction on the
first two nonconstant coefficients of \(b'\). Write \(\mathcal S h:=h'''/h'-(3/2)(h''/h')^2\) for the Schwarzian
derivative. Choose \(a>0\) with
\([\omega-a,\omega+a]\subset(s^2,(\lambda m_V)^d)\). The map
\(v\mapsto\omega+2av/(1+v^2)\) sends the unit disc conformally into
\(\Sigma_x\) and has Schwarzian \(-6\) at zero. Indeed, the two
solutions of \(2v/(1+v^2)=z\) are reciprocal for \(z\ne0\), and
for real \(|z|\ge1\) they lie on the unit circle.
For a univalent map with affine normalisation
\(v+c_2v^2+c_3v^3+\cdots\), the area theorem applied to its
reciprocal at \(1/v\) gives \(|c_2^2-c_3|\le1\).
Its Schwarzian at zero thus has real part at least \(-6\).
Applying this to the composition with \(\ell\) on the left gives
\((2a)^2\operatorname{Re}\mathcal S \ell(\omega)-6\ge-6\).
Since \(\kappa'(0)\) is real and \(I=\kappa/s\), the chain rule
in \eqref{low17:normalise} yields
\begin{equation}\label{low17:historyS}
 \frac12\operatorname{Re} \mathcal S b(0)
 =\frac12\left(\frac{\beta R}{Q}\right)^2
   \left(\mathcal S I(0)+\kappa'(0)^2\operatorname{Re}\mathcal S \ell(\omega)\right)
 \ge\frac12\left(\frac{\beta R}{Q}\right)^2 \mathcal S I(0).
\end{equation}

\subsubsection*{Pairing the two outer annuli}

For \(w\in\mathcal R\) put \(H_*(w):=L_+(f(\lambda^2w))\).
This is the cost remaining after the first step of gain \(-2\).
In particular it is nonnegative and integrable. By \eqref{low17:cost},
\[
 L_+(w)=2+H_*(w),\qquad L_+(\lambda w)=1+H_*(w).
\]
The rest of \(\mathcal D\) after removing \(\mathcal R\) and
\(\lambda\mathcal R\) is \(\beta\mathcal D=\mathcal U\), where the
cost vanishes.

For \(b\) as in \eqref{low17:normalise}, write
\(a_n:=[z^n]b'(z)\) and define
\begin{equation}\label{low17:PN}
 \begin{aligned}
 P_b(w)&:=\frac1d\sum_{\zeta^d=1}\sum_{k\ge0}\beta^k
        \left|b'(\zeta\lambda^k Qw/R)\right|^2,\\
 N_b&:=\sum_{n\ge0}
    \frac{Q^{2n}\beta^{n+1}|a_n|^2}{(n+1)(1-\beta^{n+1})}.
 \end{aligned}
\end{equation}
We allow \(G_b=0\), or any nonnegative lower bound for the integral
added when the domains \(\lambda^k\mathcal D\) are enlarged to discs,
so that
\begin{equation}\label{low17:defect}
 0\le G_b\le \frac1{\pi R^2}\sum_{k\ge1}
  \int_{\{|w|<\lambda^k R\}\setminus\lambda^k\mathcal D}
              |b'(Qw/R)|^2\,dA(w).
\end{equation}
For \(0\le t\le1\) define the weighted moment
\begin{equation}\label{low17:moment}
 M_d:=\frac1{\pi R^2}\int_{\mathcal R}
       \bigl[t+(1-t)|w/R|^2\bigr]H_*(w)\,dA(w).
\end{equation}

\begin{proposition}\label{low17:criterion}
If there is an \(\varepsilon>0\) such that every normalised inverse
branch \eqref{low17:normalise} satisfies
\begin{equation}\label{low17:comparison}
 \frac1{\pi R^2}\int_{\mathcal R}H_*(w)P_b(w)\,dA(w)
                   \ge N_b-G_b+\varepsilon ,
\end{equation}
then \(\int_A g\,d\mu<0\).
\end{proposition}

\begin{proof}
First replace \(\rho\) in \eqref{low17:drift} by \(\rho_N\)
and reverse the sign of the integral. For a branch \(h\), factor
out \(\beta^2|h'(0)|^2/N\) and shift the index \(j\) by one.
Since \(d\) is even, the changes of variable \(w\mapsto-w\)
preserve \(\mathcal D\) and \(L_+\). They remove the alternating
signs from the arguments of \(b'\) in the integral. The resulting identity is
\begin{equation}\label{low17:pairing}
\begin{aligned}
 &\int_{\mathcal D}(L_+(w)-2)
    \sum_{j\ge0}\beta^{2j}|b'(\beta^j Qw/R)|^2\,dA(w)\\
 &\quad=\int_{\mathcal R}H_*(w)P_b(w)\,dA(w)
    -\sum_{k\ge1}\int_{\lambda^k\mathcal D}
                                     |b'(Qw/R)|^2\,dA(w).
\end{aligned}
\end{equation}
Indeed, the \(H_*\) terms from the two annuli have exponents
\(k=2j\) and \(k=2j+1\), respectively. Averaging over the \(d\)-th
roots of unity leaves their integrals unchanged. For each \(j\)
the subtractions have multiplicity one on \(\lambda\mathcal R\)
and two on \(\beta\mathcal D\). These are the combined indicators
of \(\lambda\mathcal D\) and \(\lambda^2\mathcal D\).
Rescaling by \(\beta^j\) gives the domains on the right of
\eqref{low17:pairing}. All these operations are absolutely
convergent by \(Q<1\), Koebe distortion and integrability of \(L_+\).

On replacing \(\lambda^k\mathcal D\) by the disc of radius
\(\lambda^k R\), orthogonality of the monomials gives
\[
 \frac1{\pi R^2}\sum_{k\ge1}
   \int_{|w|<\lambda^k R}|b'(Qw/R)|^2\,dA(w)
 =\sum_{n\ge0}\frac{Q^{2n}|a_n|^2}{n+1}
       \sum_{k\ge1}\beta^{k(n+1)}=N_b .
\]
By \eqref{low17:defect}, the original sum divided by \(\pi R^2\)
is at most \(N_b-G_b\), which is strictly positive. Thus the left side of
\eqref{low17:pairing} is bounded below by
\(\pi R^2\varepsilon\). Restoring the factors and summing gives
\begin{equation}\label{low17:finite}
 \int_{\mathcal D}(L_+(w)-2)
    \sum_{j\ge1}\beta^{2j}\rho_N((-\beta)^j w)\,dA(w)
  \ge \pi R^2\beta^2\varepsilon\rho_N(0).
\end{equation}
We can sum the positive and negative parts separately by Tonelli's
theorem and \eqref{low17:distortion}.

To pass to the stationary measure, change variables in each summand
on the left of \eqref{low17:finite}. The resulting integral tests
\(\rho_N\) on \(\mathcal U\) against the fixed function
\[
 \sum_{j\ge1}\mathbf 1_{(-\beta)^j\mathcal D}(v)
                 \bigl(L_+((-\beta)^{-j}v)-2\bigr),
\]
with each term extended by zero outside its indicated domain.
Its \(L^1\) norm is at most
\(\sum_{j\ge1}\beta^{2j}\int_{\mathcal D}|L_+-2|\,dA\).
Weak star convergence and \eqref{low17:drift} therefore identify the
limit with \(-\int_A g\,d\mu\). Integrating \eqref{low17:distortion}
over \(\mathcal U\) before passing to the limit gives
\[
 -\int_A g\,d\mu
 \ge\pi R^2\beta^2\varepsilon
   \left(\frac{(1-Q)^3}{1+Q}\right)^2
   \frac{\mu(U)}{|\mathcal U|}>0 ,
\]
since \(\mu\) is equivalent to area and \(U\) is open and nonempty.
\end{proof}

A sufficient condition for \eqref{low17:comparison} is
\(\alpha M_d\ge1\) together with the pointwise inequality
\begin{equation}\label{low17:product}
 P_b(w)\ge\alpha\bigl[t+(1-t)|w/R|^2\bigr](N_b-G_b)+\varepsilon_0
 \qquad(w\in\mathcal R)
\end{equation}
for some \(\alpha,\varepsilon_0>0\) independent of the branch.
Indeed \(N_b-G_b>0\), so integration against \(H_*\,dA/(\pi R^2)\)
gives \eqref{low17:comparison} with
\[
 \varepsilon:=\frac{\varepsilon_0}{\pi R^2}
    \int_{\mathcal R}H_*\,dA>0.
\]

\subsection{Terminal discs and continuation of inverse branches}\label{low17:geometry}

We integrate over discs in \(\mathcal U\) at the end of a negative
excursion. The area estimate requires two different inclusions. Each
disc must lie in the terminal domain, and the inverse branches
on it must extend to a larger disc on which we can control the
quadrature error.

For each even \(6\le d\le128\), take \(R,r_V,r,T_0,\ell_0,h_0\)
from the respective fields
\texttt{D\_outer}, \texttt{V\_inner}, \texttt{U\_inner},
\texttt{f\_lambda2\_lo}, \texttt{cut\_left}, \texttt{cut\_right}
of the geometric data. Read these fields and the bounds
\(\beta_-,\beta_+\) as exact decimal rationals.
The four tables have filenames beginning with \texttt{area491\_geom}
and ending in \texttt{.json}, \texttt{\_more\_arcs.json},
\texttt{\_mid\_arcs.json} and \texttt{\_large\_arcs.json}.
The two entries for \(d=48\) agree, including the arc counts. We use the same centre as in
Section~\ref{model17:low} at every degree, including
\texttt{I96\_cert.json} at \(d=96\).

\subsubsection*{Real bounds and the outer disc}

By Lemmas~\ref{model17:hardy} and~\ref{model17:lowglobal} we may
evaluate the model inverse \(I\) in the fixed chart
\eqref{model17:lowchart}. Use the stored binary64 values for \(B\),
the chart scale and the coefficients of \(G_0\) as exact dyadic
rationals. Here \(r\) denotes the radius of the main terminal disc.
We enclose \(\beta\) separately by \(B\pm10^{-10}\) and use
\(s=\beta^{d/2}\). The following are the scalar tests for the discs
and the cuts.
\begin{equation}\label{low17:cuts}
\begin{aligned}
 &1<R,\qquad \beta_+ R<T_0<1,\qquad
       0<r_V<1,\qquad 0<r<\sqrt{\beta_-}\,r_V,\\
 &-\sqrt{\beta_-}<\ell_0<-\beta_+,\qquad
       \beta_+^2<h_0<\sqrt{\beta_-},\qquad \sqrt{\beta_+}<T_0,\\
 &\max\{-I(R),I(-R)\}<sR^d,\qquad
       I(T_0)>s,\qquad I(h_0)<T_0^d .
\end{aligned}
\end{equation}
To verify the last line, bound \(I-I_0\) on \(|w|\le R\) by
\eqref{model17:lowdisk}, and use the lower endpoint for \(s\) in the
first inequality and the upper endpoint in the second.
The resulting lower bounds for \(sR^d+I(R)\), \(sR^d-I(-R)\),
\(I(T_0)-s\) and \(T_0^d-I(h_0)\) exceed \(1\), \(10^{-5}\),
\(4\cdot10^{-9}\) and \(8\cdot10^{-7}\), respectively.
Since \(I(f(\lambda^2))=s\) and \(I\) decreases on its real interval,
\(T_0<f(\lambda^2)\).

Write \(\Lambda\) for the plane cut along
\((-\infty,-1/\beta]\) and \([1/\beta^2,\infty)\).
By Proposition~\ref{model17:geometry},
\(\mathcal D\subset\Lambda\) and \(I(\mathcal D)=V^d=s\mathcal D^d\),
where powers of sets denote their pointwise images. In particular
\(V^d\) is simply connected. On \(I(\Lambda)\) the map
\(J(y)=s(I^{-1}(y))^d\) satisfies
\[
  J(sI(w))=sI(-\beta w)\qquad(w\in\Lambda)
\]
by the inverse equation. It maps \(V^d\) into itself and fixes
\(\omega=sI(0)\in sV^d\subset V^d\) with multiplier \(-\beta\).
Mapping this domain conformally to the unit disc with \(\omega\)
at the origin, Schwarz's lemma gives
\(\displaystyle\lim_{n\to\infty}J^{\circ n}(y)=\omega\)
for every \(y\in V^d\).
Conversely, if \(y\in I(\Lambda)\) and \(J(y)\in V^d\), then
\((I^{-1}(y))^d\in\mathcal D^d\). Rotation symmetry gives
\(I^{-1}(y)\in\mathcal D\), whence \(y\in V^d\).
For \(w\in\Lambda\), the inverse equation gives
\(sI(w)\in I(\Lambda)\) and the successive images
\(sI((-\beta)^n w)\) converge to \(\omega\). Starting from an iterate
in \(V^d\) and applying the converse at each preceding step proves
\begin{equation}\label{low17:pullback}
 sI(\Lambda)\subset V^d,\qquad
 \{y\in I(\Lambda):J(y)\in V^d\}\subset V^d .
\end{equation}

We next show that \(I\) sends the closed disc of radius \(R\) into
the closed disc of diameter \([I(R),I(-R)]\). For a real interval
\((a,b)\), the map
\[
 w\longmapsto\sqrt{(w-a)/(b-w)}
\]
takes the plane slit along the two exterior real rays to the right
half-plane and the disc of diameter \([a,b]\) to
\(|\arg z|<\pi/4\). Apply this change of variables on the source
interval \((-R,R)\) and the target interval \((I(R),I(-R))\).
The resulting holomorphic self-map of the right half-plane commutes
with conjugation, since \(I\) is real symmetric and takes nonreal
values off the real axis. The pseudohyperbolic distance between \(z\)
and \(\bar z\) is \(|\sin(\arg z)|\). Schwarz--Pick therefore gives
the disc inclusion, with the endpoints included by continuity.

For \(y\in V^d\) we now have
\[
 |J(y)|\le sR^d \quad\Longrightarrow\quad
 |I^{-1}(y)|\le R \quad\Longrightarrow\quad
 |y|\le\max\{-I(R),I(-R)\}<sR^d.
\]
As \(0<I(0)<I(-\beta)=1\), the bound on \(|J(y)|\) holds along
the tail of every orbit in \(V^d\). Applying this estimate backwards
gives a common bound strictly smaller than \(sR^d\) on \(V^d\).
Thus \(\sup_{w\in\mathcal D}|w|<R\).

The same diameter estimate also locates part of the area outside
\(\mathcal D\). At \(R\), enclose the chart coordinate \(z(R)\)
of \eqref{model17:lowchart} between positive multiples of \(2^{-96}\)
by taking integer square roots outwards. The coordinate increases
with the first square root and decreases with the second.
Let \(z_+\) be its upper bound and \(C_+\) the upper bound for
\(G_0(z(R))\) obtained by interval Horner evaluation with endpoints
rounded outwards to this grid. Take \(a\) to be the following number
rounded up to the next multiple of \(10^{-8}\), allowing equality,
\[
 \frac{R-1}{\beta_-^{d/2}R^d}
 \left(C_++\frac{10^{-10}}
 {2^{-96}\lfloor 2^{96}\sqrt{1-z_+^2}\rfloor}\right).
\]
The Hardy bound at this single point and \(I(\mathcal D)=s\mathcal D^d\)
give the inclusions needed for the moment estimate,
\begin{equation}\label{low17:gap-geometry}
\begin{gathered}
 0<\frac{-I(R)}{sR^d}\le a<1,\qquad I(-R)<sR^d,\\
 (\mathcal D/R)^d
 \subset\left\{z:\left|z-\frac{1-a}{2}\right|\le\frac{1+a}{2}\right\}.
\end{gathered}
\end{equation}
The scalar calculation in \texttt{review491/geom\_gap.py} checks
\(z_+<1\), positivity of the denominator and \(a<1\) in all 62 cases.

\subsubsection*{A finite test for the terminal discs}

We certify closed arcs by enclosing each one in a closed disc in
the \(y\)-plane and enclosing successive images under \(J\).
For every integer \(-15\le j\le20\), take \(x:=jR/21\).
By the Koebe quarter theorem and \eqref{low17:pullback}, the open disc
\[
 B\left(sI(x),\frac{s|I'(x)|}{4}\bigl(\beta_+^{-1}-|x|\bigr)\right)
 \subset sI(\Lambda)\subset V^d
\]
is a stopping region. If the current enclosure \(E\) lies strictly
inside any of these 36 discs, stop. Otherwise choose a candidate
preimage \(v\) with \(|v|<R\) and test
\begin{equation}\label{low17:disc-test}
 0<e<\rho\le\beta_+^{-1}-|v|,\qquad
 \sup_{y\in E}|y-I(v)|<
 \frac{|I'(v)|e}{(1+e/\rho)^2}.
\end{equation}
The Koebe growth theorem on \(B(v,\rho)\) puts
\(I(\partial B(v,e))\) outside the disc in the second inequality.
Thus \(E\subset I(B(v,e))\), and a disc enclosing
\(sB(v,e)^d\) encloses \(J(E)\). By \eqref{low17:pullback},
a successful chain of tests proves that the initial arc lies in \(V^d\).
If a test fails, bisect the original parameter interval and start
again on each half.

For the main disc use both signs in
\[
 y(u):=r_V^d\,\frac{\pm(1-u^2)+2iu}{1+u^2},\qquad 0\le u\le1 .
\]
The image of a parameter interval lies in the disc about the image
of its midpoint with radius \(r_V^d\) times the interval length,
since \(|y'(u)|\le2r_V^d\). The tests cover the upper semicircle
in 5402 accepted arcs over all 62 degrees, with at most 11 bisections
along a branch and at most 67 applications of \(J\).
Conjugation gives the full circle. Simple connectivity of \(V^d\)
fills in the enclosed disc, and rotation symmetry and
\eqref{low17:cuts} give
\[
 \overline{B(0,r_V)}\subset V,\qquad
 \overline{B(0,r)}\subset\mathcal U .
\]

For \(98\le d\le128\), each integer triple \((X,Y,A)\) in
\texttt{area491\_disks}\(\langle d\rangle\)\texttt{.json} adds the
following closed disc and all its rotations by \(d\)th roots of unity,
\begin{equation}\label{low17:extra-discs}
 \overline{B\left(r\left(1+\frac{X+iY}{1000d}\right),
                      \frac{rA}{1000d}\right)} .
\end{equation}
There are 361 triples and 40820 discs, including the rotations.
The tests on each triple and each pair of distinct triples at the
same degree are
\[
\begin{aligned}
 &X\ge A>0,\qquad |Y|+A<3140,\qquad
 r\left(1+\frac{X+|Y|+A}{1000d}\right)<T_0,\\
 &(X-X')^2+(Y-Y')^2\ge(A+A')^2 .
\end{aligned}
\]
Before rotation the interior lies in \(\Re w>r\) and
\(|\arg w|<3.14/d\). The discs therefore have disjoint interiors,
avoid the interior of the main disc and lie in \(B(0,T_0)\).

To check inclusion in \(\mathcal U\), parametrise the boundary of a
disc of centre \(c\) and radius \(a_0\) in \eqref{low17:extra-discs} by
\[
 w(u):=c+a_0\,\frac{\pm(1-u^2)+2iu}{1+u^2},
 \qquad -1\le u\le1 .
\]
Use the midpoint enclosure with radius \(a_0\) times the interval
length. Apply the preceding test to \(y=w^d/s\), now also stopping
inside \(B(0,r_V^d)\). This last disc was verified independently
by the main circle test. Conjugation allows us to take \(Y\ge0\)
and to use only \(0\le u\le1\) when \(Y=0\).
With these stopping regions, the numbers of accepted arcs in
increasing order of the sixteen degrees are
\[
 \begin{array}{c|rrrrrrrr}
 d&98&100&102&104&106&108&110&112\\
 \text{arcs}&148&171&183&234&209&195&207&212\\
 d&114&116&118&120&122&124&126&128\\
 \text{arcs}&231&196&240&288&205&204&206&88
 \end{array}
\]
The 3217 arcs require at most eight successive bisections and seven
applications of \(J\). Since \(w^d/s\in V^d\) is equivalent to
\(w\in\mathcal U\), simple connectivity and rotation symmetry of
\(\mathcal U\) give the required inclusion of all the closed discs.

\subsubsection*{Arithmetic of the disc test}

The two geometric tests use \path{area491_geom.py} for the main disc
and \path{area491_extra.py} for the supplementary discs.
The driver \path{verification/low17_geom.py} uses the options
\texttt{--root . --main --extra --omit-polygon} to perform the circle
and supplementary disc tests above. It compares all six geometric
fields with the arc tables and matches the centre files and the
terminal discs to the inputs of the area calculation.

Centres and radii have common denominator \(2^{105}\).
Round each coordinate of an initial centre down, round the radius
up and add two grid units. Enclose a modulus by the two successive
grid values given by the integer square root and its successor.
For addition and subtraction add the radii. For a product of
two discs of centres \(z,w\) and radii \(u,v\), round the product
centre down in both coordinates, bound the radius by
\(|z|v+|w|u+uv\) using upper moduli, round down and add three units.
These cover the centre error of less than \(\sqrt2\) units and
the radius error of less than one unit.
For division, bound the error in a proposed quotient by the modulus
of the residual divided by the positive lower modulus of the
denominator. For the square root of \(z\) in the right half-plane,
a candidate \(p\) with \(\Re p>0\) has error at most
\(|p^2-z|/\Re p\). Both bounds are rounded up.
Approximate inverse images and trial radii in \eqref{low17:disc-test}
are accepted only after the integer comparisons in that test.

Evaluate \((1-w)G_0(z(w))\) and its derivative by Horner's rule
and add the errors in \eqref{model17:lowdisk}.
For speed, one can evaluate the polynomial and its derivative only
at the centre of the coordinate disc. With \(n\) coefficients, the
rounding errors at this centre are at most \(4n\) and \(4n(n+1)\)
grid units. Indeed, the coordinate has modulus less than one, each
multiplication and coefficient conversion contributes less than
two units, and the derivative recursion adds the previous polynomial
error at each step. If the coordinate disc has radius \(u\) and
upper modulus \(q<1\), and \(C\) bounds the coefficient moduli,
add respectively
\[
 \frac{Cu}{(1-q)^2},\qquad \frac{2Cu}{(1-q)^3}
\]
rounded upwards. These are the bounds obtained by differentiating
the geometric series once and twice. In the stopping tests the
uncertainty in the centre \(sI(x)\) is added to the distance,
and a lower bound is used for the stopping radius.

\subsubsection*{The inverse branches}

The two costs have inverse roots
\begin{equation}\label{low17:roots}
 r_{1,j}(v):=e^{2\pi ij/d}I(v)^{1/d},\qquad
 r_{2,j}(v):=\lambda^{-1}r_{1,j}(v),\qquad 0\le j<d.
\end{equation}
On \(\mathcal U\) and on \(B(0,T_0)\) take the principal root.
Indeed the real trace of \(\mathcal U\) is an interval containing
zero and disjoint from \(1\in U^1\). This follows by taking a
real-symmetric Riemann map normalised at zero. Hence \(I\) avoids
the nonpositive real axis on both domains, by its strict decrease
on the real line and the anti-Pick property.
The inverse of \(f(\lambda\,\cdot):U^1\to\mathcal U\) takes zero
to the positive root \(I(0)^{1/d}\), since this preimage is real
by uniqueness and the real interval in \(U^1\) contains \(1\)
and avoids zero. Thus \(r_{1,0}\) is the branch in \(U^1\) on
all of \(\mathcal U\). In particular its label on every supplementary
disc agrees with the principal root on \(B(0,T_0)\).

For the intermediate inverse steps define
\[
 \Omega:=\mathbb C\setminus
 \bigl((-\infty,-R]\cup[\ell_0,h_0]\cup[T_0,1]\cup[R,\infty)\bigr).
\]
An inverse word is a finite nonempty composition of the roots
\eqref{low17:roots} chosen by continuation from a base point.
We call the first root applied to the argument the first step.

\begin{lemma}\label{low17:slits}
Every inverse word and its pointwise square are univalent on each
disc in \(\Omega\). They are also univalent on \(B(0,T_0)\) when
the first step omits \(r_{1,0}\).
\end{lemma}
\begin{proof}
All roots of a nonreal input are nonreal, and the same holds for
\(1<v<R\), since \(I(v)<0\) and \(d\) is even.
For \(-R<v<T_0\) we have \(s<I(v)<sR^d\).
Thus the real roots of the first family have modulus in
\((\lambda,\lambda R)\), and those of the second have modulus in
\((1,R)\). Only the positive first root can meet a slit.
If it belongs to \([T_0,1]\), then
\[
 I(h_0)<T_0^d\le I(v)\le1=I(-\beta).
\]
Consequently \(-\beta\le v<h_0\), which lies in the excluded
interval \([\ell_0,h_0]\). This proves that all inverse roots
preserve \(\Omega\). On \(B(0,T_0)\) the exceptional positive
first root is already omitted, so every retained root takes values
in \(\Omega\).

We may therefore take successive holomorphic roots on the original
disc, since it is simply connected and no argument of a root vanishes.
For a fixed word, equality of the squares of two final values implies
equality of their \(d\)th powers. By \eqref{low17:roots} and the
injectivity of \(I\), the preceding values agree. Repeating this
argument recovers the original input and proves both assertions.
\end{proof}

\section{Comparing entrance weights by rotation}
\label{low17:rotation}

The two terms in \eqref{low17:PN} involve the same univalent function.
Circular integration in \(N_b\) separates the Taylor coefficients of
\(b'\). The \(d\) rotations in \(P_b\) separate only their residue
classes modulo \(d\). We keep the first coefficient of each
class in both estimates. Near the outer circle the remaining terms can
cancel this coefficient, and there we also use a lower bound for the
geometric mean of the derivatives.

\subsubsection*{Coefficients on the slit plane}

The inverse of \(v\mapsto 2v/(1+v^2)\) from the unit disc onto the
plane slit along \((-\infty,-1]\) and \([1,\infty)\) is
\[
 \chi(z):=\frac{z}{1+\sqrt{1-z^2}},
\]
where the square root has positive real part. Indeed,
\(\chi(z)^2=(1-\sqrt{1-z^2})/(1+\sqrt{1-z^2})\) has modulus less
than one. The two roots of the inverse quadratic are reciprocal and
both have modulus one on the slits. The function
\(\Psi(v):=b(2v/(1+v^2))/2\) is therefore normalised and univalent
on the disc. By de Branges' theorem \cite{dB}, the coefficient of
\(v^j\) in \(\Psi\) has modulus at most \(j\). The Taylor coefficients
of \(\chi(z)=(1-\sqrt{1-z^2})/z\) are nonnegative. Thus
\(b(z)=2\Psi(\chi(z))\) is majorised coefficient by coefficient by
\[
 2\sum_{j\ge1}j\chi(z)^j=\frac{2\chi(z)}{(1-\chi(z))^2}
                        =\frac{z}{1-z}.
\]
In the notation of \eqref{low17:PN} this gives
\begin{equation}\label{low17:coeff}
 a_0=1,\qquad |a_n|\le n+1 \quad(n\ge1).
\end{equation}

Choose the logarithms of \(b'\) and \(\Psi'\) that vanish at zero.
For even \(N\ge6\) and \(0<a<1\) we claim that
\begin{equation}\label{low17:log-coeff}
\begin{aligned}
 |[z^N]\log b'(z)|
 &\le \frac{1+2^{-N}\binom{N}{N/2}}{N}\\
 &\quad+\frac{2\sqrt{4-a^2}}{N(1-a^2)}
 \left(\sum_{\substack{2\le j\le N\\ j\ {\rm even}}}
  \left(2^{-N}\binom{N}{(N-j)/2}\right)^2 a^{2-2j}\right)^{1/2}.
\end{aligned}
\end{equation}
To see this, write \(\log\Psi'(v)=\sum_{j\ge1}\ell_jv^j\). Precompose
\(\Psi\) with the disc automorphism \(z\mapsto (v+z)/(1+\bar v z)\)
and normalise its value and derivative at zero. The second coefficient
bound for the resulting function gives
\[
 \left|(1-|v|^2)\frac{\Psi''(v)}{\Psi'(v)}-2\bar v\right|\le4 .
\]
On \(|v|=a\) the two terms are orthogonal, since the first has only
nonnegative Fourier modes. Taking the mean square yields
\[
 \sum_{j\ge1}j^2|\ell_j|^2a^{2j-2}
 \le \frac{4(4-a^2)}{(1-a^2)^2}.
\]
Lagrange inversion applied to \(2\chi=z(1+\chi^2)\) gives
\([z^N]\chi^j=(j/N)2^{-N}\binom{N}{(N-j)/2}\) for even
\(2\le j\le N\), and zero for all other \(j\ge1\).
Also
\[
 z\frac{d}{dz}\log(2\chi'(z))
  =(1-z^2)^{-1/2}-1+\frac{z^2}{1-z^2}.
\]
Use \(\log b'=\log\Psi'(\chi)+\log(2\chi')\) and apply
Cauchy--Schwarz to the first term to obtain \eqref{low17:log-coeff}.

For \(a:=1-1/N\), the square root of the sum in
\eqref{low17:log-coeff} is at most \(a^{1-N}/2<3/2\). Indeed,
the binomial probabilities in the sum have total mass at most
one half, and \(a^{1-N}=(1+1/(N-1))^{N-1}<e\).
The right hand side is then less than
\(2/N+6/(2-1/N)<5\). For the tail we use the weaker bound \(9\).
For \(N=d,2d,\ldots,8d\), let \(c_N\) be the minimum of \(9\) and
the upper bounds from \eqref{low17:log-coeff} specified below.

\subsubsection*{Two bounds for the rotational mean}

If \(|z|^d\le u<1\), averaging \(\log b'(\zeta z)\) over
\(\zeta^d=1\) retains only powers divisible by \(d\). Taking real
parts and comparing arithmetic and geometric means gives
\begin{equation}\label{low17:log-mean}
 \frac1d\sum_{\zeta^d=1}|b'(\zeta z)|^2
 \ge \exp\left\{-2\left(\sum_{j=1}^8c_{jd}u^j+
                       \frac{9u^9}{1-u}\right)\right\}.
\end{equation}
A second estimate uses the distance to the slits. On a disc centred at
\(v\) and of radius equal to that distance, the second coefficient
bound gives \(|b''(v)/b'(v)|\) at most four divided by the radius.
For \(0<a<1\) the nearest point of either slit to \(ae^{i\theta}\)
is one of its two finite endpoints. Consequently
\[
\begin{aligned}
 \frac1{2\pi}\int_0^{2\pi}
  \left|\frac{b''(ae^{i\theta})}{b'(ae^{i\theta})}\right|d\theta
 &\le\frac8\pi\int_0^{\pi/2}
       \frac{d\theta}{\sqrt{(1-a)^2+4a\sin^2(\theta/2)}}\\
 &\le\frac4{\sqrt{2a}}\operatorname{arsinh}
                  \frac{\sqrt{2a}}{1-a}.
\end{aligned}
\]
The last step uses \(\sin(\theta/2)\ge\sqrt2\,\theta/\pi\) on the
interval of integration. Cauchy's formula for the logarithmic
derivative bounds \(|[z^N]\log b'|\) by this last expression times
\(a^{1-N}/N\). Summing over \(N=jd\) and taking the geometric mean
as before, for \(|z|^d\le u<a^d\) we obtain
\begin{equation}\label{low17:slit-mean}
 \frac1d\sum_{\zeta^d=1}|b'(\zeta z)|^2
 \ge\left(1-\frac{u}{a^d}\right)^{
       (4\sqrt{2a}/d)\operatorname{arsinh}(\sqrt{2a}/(1-a))}.
\end{equation}

We use rational lower bounds for these two expressions.
Throughout the calculation \(S:=10^{15}\) and rounding up or down
means rounding to a multiple of \(1/S\), unless another grid is given.
For \eqref{low17:log-coeff} take \(a:=p/100\), where
\[
 p:=\max\{1,\min\{99,100-\lfloor m/\sqrt N\rfloor\}\},\qquad
 m\in\{64,72,79,84,89,94,98,102\}.
\]
After extracting \(a^{2-2N}\), the sum under the square root is a
polynomial in \(a^4\). Evaluate it by Horner's rule in order
\(j=2,4,\ldots,N\), rounding the coefficients and each product up on
the grid \(S^{-5}\). The first summand of \eqref{low17:log-coeff}
is rounded up separately. For the second, include the squared
prefactor under the radical. If the resulting radicand has upper
bound \(x\), use \((1+\lfloor\sqrt{\lfloor S^2x\rfloor}\rfloor)/S\).
This gives the upper bounds defining \(c_N\).

For \eqref{low17:log-mean} round the nonnegative quantity in the
exponent after removing the minus sign upwards, calling the result
\(x\). When \(x<2\) take the Taylor polynomial of degree \(15\) of
\(e^{-x}\) at zero. Its remainder is nonnegative. Bound each
\(x^j/j!\) recursively from both sides by multiplication by \(x/j\)
with outward rounding, using lower bounds for even terms and upper
bounds for odd terms. For \(x\ge2\) use zero.
For \eqref{low17:slit-mean} and \(m=1,\ldots,14\) take
\[
 y:=\min\{20,dm/5.657\},\qquad
 a:=\frac1S\left\lfloor S\left(1-\frac{2.829}
                  {\sum_{j=0}^{52} y^j/j!}\right)\right\rfloor.
\]
Equal values of \(y\) need only be considered once. For \(a>0\),
\[
 \operatorname{arsinh}\frac{\sqrt{2a}}{1-a}
 =\log\frac{\sqrt{2a}+\sqrt{1+a^2}}{1-a}
 \le\log\frac{2.829}{1-a}\le y.
\]
Since \(4\sqrt{2a}<5.657\), the exponent in
\eqref{low17:slit-mean} is at most \(m\). Round \(a^d\) down and,
when the result exceeds \(u\), compute \((1-u/a^d)^m\) from below
using this smaller denominator. Write \(\mathcal J_d(u)\) for the
maximum of zero and all the resulting lower bounds. Each is valid for
every \(z\) with \(|z|^d\le u\).

\subsubsection*{A radial interval}

Use the lower and upper bounds \(\beta_-\le\beta\le\beta_+\) rounded
outwards, and the outer radius \(R\) rounded up. In every row
\(S\beta_-,S\beta_+,SR\) are integers. Thus the radial and
Schwarzian tests use the same scale. With \(T_0\) the
lower bound for \(f(\lambda^2)\), the value of \(Q\) used in
\eqref{low17:PN} is \(\lceil S\beta_+R/T_0\rceil/S<1\).
Fix \(0\le l\le |w|/R\le h\le1\). For \(0\le n<d\) and
\(k=0,1,2,3\), put
\begin{equation}\label{low17:tau}
 u_k:=(Qh)^d\beta_+^{kd/2},\qquad
 \tau_{nk}(h):=\frac{(n+1)u_k}{1-u_k}
                     +\frac{d u_k}{(1-u_k)^2}.
\end{equation}
For \(|z|<1\), orthogonality of the characters of the rotation group
gives
\[
 \frac1d\sum_{\zeta^d=1}|b'(\zeta z)|^2
 =\sum_{n=0}^{d-1}|z|^{2n}
       \left|a_n+\sum_{j\ge1}a_{n+jd}z^{jd}\right|^2 .
\]
When \(|z|^d\le u_k\), the inner sum over \(j\ge1\) has modulus at
most \(\sum_{j\ge1}(n+1+jd)u_k^j=\tau_{nk}(h)\) by
\eqref{low17:coeff}. This bound applies to \(z=\lambda^k Qw/R\).
For every scale \(k\ge3\) we can use the common threshold
\(\tau_{n3}(h)\).

Choose \(p_0,p_1,p_2\in[0,1]\) and put \(p_3:=0\). At the first
three scales give the logarithmic estimate weight \(p_k\) and the
residue class estimate weight \(1-p_k\). The factor \(\beta^k\) in
\(P_b\) combines with \(\lambda^{2nk}\) to give \(\beta^{k(n+1)}\).
Hence, on summing the geometric series for \(k\ge3\), we obtain
\begin{equation}\label{low17:pointwise}
 P_b(w)\ge
 \sum_{k=0}^2p_k\beta_-^k\mathcal J_d(u_k)
 +\sum_{n=0}^{d-1}Q^{2n}\sum_{k=0}^3
       A_{nk}\bigl(|a_n|-\tau_{nk}(h)\bigr)_+^2,
\end{equation}
where \(x_+:=\max\{x,0\}\) and
\[
 A_{nk}:=(1-p_k)l^{2n}
 \begin{cases}
 \beta_-^{k(n+1)},&0\le k\le2,\\[2pt]
 \beta_-^{3(n+1)}/(1-\beta_-^{n+1}),&k=3.
 \end{cases}
\]
For \(N_b\), bound the coefficients with \(n\ge d\) by
\eqref{low17:coeff} and their denominators \(1-\beta^{n+1}\) from
below by \(1-\beta_+^{d+1}\). This gives
\begin{equation}\label{low17:tail}
\begin{aligned}
 &N_b\le
 \sum_{n=0}^{d-1} Q^{2n}
    \frac{\beta_+^{n+1}|a_n|^2}{(n+1)(1-\beta_+^{n+1})}
 + \frac{\beta_+}{1-\beta_+^{d+1}}\sum_{n=d}^{\infty}(n+1)(\beta_+Q^2)^n,\\
 &\sum_{n=d}^{\infty}(n+1)y^n
 =\frac{y^d(1+d(1-y))}{(1-y)^2}\qquad (0\le y<1).
\end{aligned}
\end{equation}
The series shows that the closed form increases with \(y\).
Thus an upper bound for \(\beta_+Q^2\) can be substituted throughout
the closed form, including in \(1+d(1-y)\).

\subsubsection*{An exact test for the comparison}

First take \(G_b=0\) in \eqref{low17:product}. From the right hand
side of \eqref{low17:pointwise} subtract the bound in
\eqref{low17:tail} multiplied by \(\alpha[t+(1-t)h^2]\).
This gives a lower bound for the difference in \eqref{low17:product}
throughout the closed interval, since \(0\le t\le1\).
For each \(n<d\), after taking out \(Q^{2n}\), the terms depending
on \(x:=|a_n|\) have the form
\begin{equation}\label{low17:quadratic}
 \sum_i A_i(x-T_i)_+^2-\mathcal L x^2-2B_0x,\qquad
 A_i,T_i,\mathcal L,B_0\ge0 .
\end{equation}
In this quadratic the pairs are \((A_{nk},\tau_{nk}(h))\),
\[
 \mathcal L:=\alpha[t+(1-t)h^2]\,
       \frac{\beta_+^{n+1}}{(n+1)(1-\beta_+^{n+1})},
 \qquad B_0:=0.
\]
The linear term allows for the constraint on the first two
coefficients used below. Keeping the same \(x\) in both bounds
retains the dependence of the two integrals on the same history.

For \(n=0\) evaluate at \(x=1\). For \(n\ge1\) minimise
\eqref{low17:quadratic} on \([0,n+1]\). Its minimum is nonpositive
since \(x=0\) is admissible. For \(x>0\) its derivative divided by
\(2x\) is
\[
 \sum_i A_i(1-T_i/x)_+-\mathcal L-B_0/x ,
\]
a nondecreasing function. Insert the terms in order of increasing
\(T_i\), writing the active quadratic as \(Ax^2-2Bx+C\). On each
piece check whether \(A>0\) and \(B/A\) belongs to the piece. The
first such vertex gives the global minimum \(C-B^2/A\).
If there is no such vertex, the polynomial is nonincreasing up to
\(n+1\) and we evaluate there. Indeed, on the first piece its
derivative is initially nonpositive unless the minimum is at the
vertex \(0\). At each later knot the derivative is continuous, so a
change to positive sign requires a vertex. This also covers repeated
thresholds and flat pieces.

The finite test uses integers with denominator \(S\). Round \(u_k\)
and \(\tau_{nk}(h)\) upwards, using the rounded \(u_k\) in both
lower bounds and checking \(u_k<1\). Round the positive weights and
the logarithmic contribution downwards, and round the subtracted
coefficients and the tail upwards. Powers of nonnegative numbers
are computed by directed multiplication. In the geometric series
\(\beta_-^{3(n+1)}/(1-\beta_-^{n+1})\) use the same lower bound
for \(\beta_-^{n+1}\) in both places. For the quadratic write
\(X:=Sx\), so that each term multiplied by \(S^3\) has integer
coefficients in \(X\). At a vertex subtract the ceiling of the
quotient of the squared linear half-coefficient by the leading
coefficient. Divide the resulting integer by \(S^2\) and round down
to obtain a lower bound in units of \(1/S\). For \(n\ge1\) multiply
this nonpositive bound by an upper bound for \(Q^{2n}\) and round
down. For \(n=0\) the multiplier is exactly one.

Let \(r_V\) be the certified inner radius of \(V\). To cover
\(\mathcal R\) with \(m\) intervals, take consecutive endpoints
\[
 e_0:=\lfloor S r_V/R\rfloor,\qquad
 \frac1S\left(e_0+\left\lfloor\frac{i(S-e_0)}m\right\rfloor\right),
 \qquad 0\le i\le m .
\]
The first endpoint is at most \(r_V/R\) and the last is \(1\).
The interval data consist of these two consecutive endpoints, the
three percentages \(100p_k\) for \(0\le k\le2\), and a lower bound
in units of \(1/S\). We reconstruct the endpoints, check that each
percentage is an integer in \([0,100]\), and recompute the lower
bound on the entire interval. The three percentages weight
different scales and can be chosen independently.

\subsubsection*{The comparison for degrees up to \(78\)}

The following table specifies \(t\) and \(\alpha\) in
\eqref{low17:product}. Each row lists the even degrees in increasing
order.
\begin{center}
\small
\begin{tabular}{@{}rcl@{}}
\toprule
Degree range & \(100t\) & \(10^4\alpha\)\\
\midrule
  \(6\)--\(12\) & 100 & 18048, 15967, 14841, 14119 \\
  \(14\)--\(18\) & 50 & 13580, 13248, 12944 \\
  \(20\)--\(30\) & 25 & 12771, 12621, 12490, 12406, 12316, 12192 \\
  \(32\)--\(42\) & 25 & 12068, 11956, 11855, 11764, 11681, 11629 \\
  \(44\)--\(54\) & 25 & 11570, 11508, 11450, 11395, 11344, 11297 \\
  \(56\)--\(64\) & 25 & 11213, 11080, 10955, 10833, 10720 \\
  \(66\)--\(78\) & 0 & 11075, 11048, 11020, 10993, 10918, 10819, 10787 \\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{low17:basic}
For every even \(6\le d\le78\), every normalised history \(b\)
in \eqref{low17:normalise} and every \(w\in\mathcal R\),
\[
 P_b(w)-\alpha\bigl[t+(1-t)|w/R|^2\bigr]N_b
 \ge \frac{35082075919}{10^{15}}.
\]
\end{proposition}

\begin{proof}
We give the finite verification with the geometric enclosures for
these degrees. The supplement contains the following pairs of input
tables, with the common filename prefix \texttt{area491\_} and suffix
\texttt{.json} suppressed.
\begin{center}
\small
\begin{tabular}{@{}lllr@{}}
\toprule
Even degrees & Geometry & Intervals & \(m\)\\
\midrule
\(6\)--\(32\), \(48\), \(64\) & \texttt{geom} & \texttt{pair\_rows} & 32\\
\(34\)--\(62\) except \(48\) & \texttt{geom\_more} & \texttt{pair\_more} & 32\\
\(66\)--\(76\) & \texttt{geom\_mid} & \texttt{pair\_mid} & 32\\
\(78\) & \texttt{geom\_mid} & \texttt{pair\_mid\_fine} & 128\\
\bottomrule
\end{tabular}
\end{center}
For each \(d\) select the record with the indicated \(100t\), and check
its degree, \(R\) and \(10^4\alpha\). The calculation in \path{area491_pair_general.py}
uses only the radial weight shown in the table. Run
\path{area491_validate.py} with \texttt{--last 78} to evaluate
these bounds. The largest scale parameter is
\(Q=983958454924342/S\).
The least lower bound among the \(36\cdot32+128=1280\) intervals
occurs for \(d=48\) on the last interval. Its data, including the
recomputed lower bound, are
\[
\begin{aligned}
 &(Sl,Sh,100p_0,100p_1,100p_2,S\cdot\text{lower bound})\\
 &\qquad=(995014509117726,S,100,95,0,35082075919).
\end{aligned}
\]
This proves the assertion.
\end{proof}

To illustrate the precision needed for \eqref{low17:comparison},
take \(d=78\). The lower bound for \(M_d\) in \eqref{low17:moment}
from the inverse branch integration in \eqref{low17:quadrature}
uses \(4096\) nodes,
inner radius \(r=0.898094\) and outer radius \(R=1.056872\). With
the coefficient from the \(128\) intervals, the exact comparison is
\[
\begin{aligned}
 \alpha M_{78}
 &\ge \frac{10787}{10000}
       \frac{999999\cdot363382112397622}{10^6\cdot4096\cdot2^{36}}
       \left(\frac{898094}{1056872}\right)^2\\
 &=\frac{395200415549964358628851071752524287}
         {393001844987239542428794880000000000}
   >1.005594.
\end{aligned}
\]

\subsubsection*{The first two coefficients and the area outside the model domain}

For \(80\le d\le128\) we use the weight \(|w/R|^2\). Two features of the problem sharpen the coefficient comparison. A common inverse branch constrains the first two coefficients of every entrance history. Also, the outer discs used to obtain \(N_b\) contain a region whose contribution we can subtract.

The first constraint follows from \eqref{low17:historyS}. Since \(b''(0)=a_1\) and \(b'''(0)=2a_2\), we have
\begin{equation}\label{low17:schwarz}
 |a_2|+\tfrac34|a_1|^2
 \ge \Re\bigl(a_2-\tfrac34a_1^2\bigr)
 =\tfrac12\Re \mathcal S b(0)
 \ge \tfrac12(\beta R/Q)^2 \mathcal S I(0).
\end{equation}
We first describe how to obtain a positive rational lower bound \(\sigma_d\) for the last expression.

Write \(\beta_0,r_0\) for the parameters \(B,r\) in \eqref{model17:lowchart}. Rationalising the numerator of the chart in Lemmas~\ref{model17:hardy} and~\ref{model17:lowglobal} gives the expansion
\[
 I(z)=(1-z)\sum_{j\ge0}c_j
 \left(\frac{(\beta_0+\beta_0^2)z}
 {r_0(\sqrt{1+\beta_0z}+\sqrt{1-\beta_0^2z})^2}\right)^j .
\]
Each of \(c_0,\ldots,c_3\) lies within \(10^{-10}\) of its stored value. Treat the binary input values as exact rationals. The Taylor coefficients \(I_j:=[z^j]I(z)\), \(1\le j\le3\), are linear functions of these four real coefficients. Expand to degree three at all sixteen vertices of their box. At each vertex \(I_1<0\), so at every convex combination of the vertices, \(I_j/I_1\) is a convex combination of the corresponding ratios. Indeed, multiply each weight by the value of \(I_1\) at its vertex and divide by the weighted sum of the denominators. As
\(\mathcal S I(0)=6(I_3/I_1-(I_2/I_1)^2)\), we take \(\sigma_d\) to be
\[
 3(\beta_-R/Q)^2
 \left(\min_{\mathrm{vertices}}\frac{I_3}{I_1}
       -\max_{\mathrm{vertices}}\left|\frac{I_2}{I_1}\right|^2\right)
\]
rounded down to a multiple of \(10^{-4}\). The computation in
\texttt{area491\_schwarz.py} checks positivity for every degree in this range.

For each radial interval choose a nonnegative multiplier \(\xi\). Adding
\(\xi(\sigma_d-|a_2|-\tfrac34|a_1|^2)\) to the difference in the pointwise comparison preserves a lower bound. The constant term increases by \(\xi\sigma_d\). After removing the factor \(Q^{2n}\) in \eqref{low17:quadratic}, increase \(\mathcal L\) by \(3\xi/(4Q^2)\) at \(n=1\) and \(B_0\) by \(\xi/(2Q^4)\) at \(n=2\). Both changes have the sign required by that minimisation.

For \(80\le d\le86\) take \(G_b:=0\). For \(88\le d\le128\), use the disc of real diameter \([-a,1]\) in \eqref{low17:gap-geometry}. Write \(\varrho(\theta)\) for the radius of its boundary along the ray of argument \(\theta\). The circle equation
\(\varrho^2-(1-a)\varrho\cos\theta-a=0\) gives
\[
 0<\varrho(\theta)\le1,\qquad \varrho(\theta)\varrho(\theta+\pi)=a.
\]
Let \(\mathbb D\) denote the unit disc. For \(v>0\), expanding the nonnegative product
\((1-\varrho(\theta)^v)(1-\varrho(\theta+\pi)^v)\) bounds the sum of the two powers by \(1+a^v\). Every point of \(\mathcal D/R\) of argument \(\phi\) has modulus at most \(\varrho(d\phi)^{1/d}\). Integrating first in the radial direction and then pairing opposite directions in the power plane gives
\begin{equation}\label{low17:gap}
 \frac1\pi\int_{\mathbb D\setminus(\mathcal D/R)}|z|^{2n}\,dA(z)
 \ge \frac{1-a^{2(n+1)/d}}{2(n+1)}
 \qquad (n\ge0).
\end{equation}

At scale \(k\ge1\) substitute \(w=\lambda^kRz\) in the excess integral in \eqref{low17:defect}. Its domain in \(z\) is invariant under multiplication by the \(d\)-th roots of unity. Hence we may use the residue classes of \(b'\) as in \eqref{low17:pointwise}. In the class of \(n\), the square of the leading power, including the Jacobian and the normalisation, contributes the factor \(Q^{2n}\beta^{k(n+1)}|z|^{2n}/\pi\). Use \eqref{low17:tau} with \(h=1\), bound all cutoffs for \(k\ge3\) by \(\tau_{n3}(1)\) and sum the geometric series. By \eqref{low17:gap} we may take
\begin{equation}\label{low17:correction}
\begin{aligned}
 G_b:=\sum_{n=0}^{d-1} Q^{2n}
 \frac{1-a^{2(n+1)/d}}{2(n+1)}
 \bigg[&
 \sum_{k=1}^2\beta_-^{k(n+1)}
      \bigl(|a_n|-\tau_{nk}(1)\bigr)_+^2\\
 &+\frac{\beta_-^{3(n+1)}}{1-\beta_-^{n+1}}
      \bigl(|a_n|-\tau_{n3}(1)\bigr)_+^2\bigg].
\end{aligned}
\end{equation}
On \(l\le |w|/R\le h\), we subtract \(\alpha h^2\) times the upper bound for \(N_b\) in \eqref{low17:tail} and add \(\alpha l^2 G_b\). Each coefficient thus acquires three further nonnegative terms of the form in \eqref{low17:quadratic}.

The following table gives \(\alpha\) in increasing order of the even degrees within each range.
\begin{center}
\small
\begin{tabular}{@{}rl@{}}
\toprule
Degree range & \(10^4\alpha\)\\
\midrule
\(80\)--\(86\) & 11375, 11312, 11250, 11191\\
\(88\)--\(96\) & 11978, 11976, 11974, 11973, 11972\\
\(98\)--\(126\) & 11900 at every degree\\
\(128\) & 12009\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{low17:advanced}
For each even \(80\le d\le128\), every normalised entrance history and every \(w\in\mathcal R\), \eqref{low17:product} holds with the indicated \(\alpha\), \(t=0\) and \(\varepsilon_0=74227938341/10^{15}\).
\end{lemma}

\begin{proof}
Use the same radial partition with \(m=32\) for each degree. We list the input tables with the common prefix \texttt{area491\_} and extension \texttt{.json} suppressed.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Even degrees & Geometry & Intervals\\
\midrule
\(80\)--\(86\) & \texttt{geom\_mid} & \texttt{pair\_mid\_schwarz}\\
\(88\)--\(94\) & \texttt{geom\_large} & \texttt{pair\_large\_gap}\\
\(96,128\) & \texttt{geom} & \texttt{pair\_96\_gap}\\
\(98\)--\(126\) & \texttt{geom\_large} & \texttt{pair\_gap\_uniform}\\
\bottomrule
\end{tabular}
\end{center}
Select the record for \(d\) and \(t=0\), checking \(R\), \(10^4\alpha\), \(\sigma_d\) and, when present, \(a\).
Each row specifies
\[
 (Sl,Sh,100p_0,100p_1,100p_2,S\xi,
             S\cdot\text{lower bound}).
\]
Check the first two entries against the successive endpoints, the next three against \([0,100]\), and the sixth for nonnegativity. Recompute the last entry as follows.

Start with \eqref{low17:pointwise}, including the indicated fractions of the logarithmic bounds. Subtract the tail of \eqref{low17:tail} multiplied by \(\alpha h^2\), add \(\xi\sigma_d\) and minimise the remaining terms separately for each \(n<d\) as in \eqref{low17:quadratic}. Round positive contributions down and penalties up. In the integer polynomial in \(Sx\), scaled by \(S^3\), the two increases in the penalty coefficients are
\[
 \left\lceil\frac{3S\xi}{4Q^2}\right\rceil
 \quad\text{and}\quad
 \left\lceil\frac{S^2\xi}{2Q^4}\right\rceil
\]
respectively, using the exact rational \(Q\) in both denominators. For \eqref{low17:correction} take the least positive integer \(j\) with \((j/S)^{d/2}\ge a\). Round \((j/S)^{n+1}\) up to a multiple of \(1/S\) before subtracting it from one. Round the resulting moment bound and its positive multipliers down, round the cutoffs \(\tau_{nk}(1)\) up, and sort all terms by increasing cutoff before minimising. The modified minima for \(n>0\) are still nonpositive by testing \(x=0\), so the upper rounding of \(Q^{2n}\) remains valid.

Run \path{area491_enhanced.py} with \texttt{--last 128 --moments}
to carry out these tests. It calls \texttt{verify} in
\path{area491_pair_general.py} for the first range and in
\path{area491_pair_gap.py} for all later ranges.
In order of the four degree ranges in the table of \(\alpha\), the minima of the recomputed final entries are
\[
 591576977080,\qquad 74227938341,\qquad
 176807588982,\qquad 1521335254417 .
\]
Dividing the least of these integers by \(S\) gives the stated bound.
\end{proof}

\section{The radial moment and the sign of the drift}\label{root:lowsign}
\subsection{A lower bound for the radial moment}\label{low17:quad}

We estimate the moment \(M_d\) in \eqref{low17:moment} by retaining
only the first visits to \(\mathcal U\) within a finite time. The cost \(H_*(w)\)
starts at \(f(\lambda^2w)\). Thus the first map on \(\mathcal R\)
transports the initial density \(t+(1-t)|w/R|^2\) without adding any
cost. We use the inverse roots in \eqref{low17:roots} to compute the
density at the first visit.

\subsubsection*{First visits}

The full preimage of \(U^1=f(\lambda^2V)\) under \(f(\lambda\,\cdot)\)
in \(V\) is \(\mathcal U\). Indeed, \(I\) is injective and
\(\mathcal U\) is invariant under the \(d\)th roots of unity.
Consequently both steps in \eqref{low17:cost} have image in
\(\mathcal P\cup\mathcal U\), up to the null boundaries.
For \(v\in\mathcal P\cup\mathcal U\) the first family of inverse roots
lies in \(V\setminus\mathcal U\), and the second in \(\mathcal R\).
Since \(f(\lambda\,\cdot)\) maps \(U^1\) conformally onto \(\mathcal U\),
all \(2d\) roots at \(v\in\mathcal P\) lie in \(\mathcal P\).
At \(v\in\mathcal U\), the principal branch identified after
\eqref{low17:roots} gives the unique root \(r_{1,0}(v)\) in \(U^1\).
At this terminal point the charged steps have \(2d-1\)
admissible roots. We omit \((1,0)\) there and retain both full
families at every preceding point.

Let \(A_n\) be the transported area density after the initial map and
\(n\) further steps, restricting the states before those \(n\) steps
to \(\mathcal P\). Let \(B_n\) be the corresponding density weighted by
their total cost. The \(d\) initial inverse roots have equal moduli and
equal derivative moduli. Changing variables at each step gives
\begin{equation}\label{low17:push}
\begin{aligned}
 A_0(v)&=d|r_{2,0}'(v)|^2
       \bigl(t+(1-t)|r_{2,0}(v)/R|^2\bigr),\qquad B_0(v)=0,\\
 A_n(v)&=\sum_{c,j}|r_{c,j}'(v)|^2 A_{n-1}(r_{c,j}(v)),\\
 B_n(v)&=\sum_{c,j}|r_{c,j}'(v)|^2
    \bigl(B_{n-1}(r_{c,j}(v))+c A_{n-1}(r_{c,j}(v))\bigr).
\end{aligned}
\end{equation}
For any union \(E\) of the chosen terminal discs in \(\mathcal U\) and any
positive integer \(N\), we obtain
\begin{equation}\label{low17:first-visits}
 M_d\ge \frac{1}{\pi R^2}\int_E\sum_{n=1}^N B_n(v)\,dA(v).
\end{equation}
Indeed, a starting point determines the first visit time, the
successive costs and the inverse choices on each terminal disc. These
sets of starting points are disjoint. An immediate visit costs zero,
and all the discarded contributions are nonnegative.

\subsubsection*{Interpolation of the inverse sums}

Every term in \eqref{low17:push} comes from an inverse word including
the uncharged inverse root. If \(G\) denotes the resulting map, then
\[
 |G'|^2\bigl(t+(1-t)|G/R|^2\bigr)
 =t|G'|^2+\frac{1-t}{4R^2}|(G^2)'|^2.
\]
By Lemma~\ref{low17:slits}, both \(G\) and \(G^2\) are univalent on
each disc in the slit domain \(\Omega\) for the full sums, and on
\(|v|<T_0\) for the terminal sums with the prescribed omission.
Continuation around a slit can only permute the branches. The full
sums are single-valued and symmetric under conjugation. We can therefore
evaluate the full sums at grid vertices in \(\Omega\) even when the
vertices are outside \(\mathcal P\). At every grid vertex we use
all inverse words, including when the vertex happens to lie in
\(\mathcal U\). Only the sampling rows have the prescribed omission.

Consider any one of these univalent functions \(G\) on \(B(z,\delta)\).
The coefficient theorem of de Branges~\cite{dB} gives
\[
 \frac{G'(z+\delta w)}{G'(z)}
   =\sum_{m\ge0} \gamma_m w^m,\qquad \gamma_0=1,\qquad |\gamma_m|\le(m+1)^2.
\]
Let \(z\) have fractional coordinates \(u,v\) in a square of side
\(h\), with \(\sqrt{2}h<\delta/25\). Choose a random vertex \(Z\)
with the bilinear weights, so that the horizontal and vertical choices
are independent with respective probabilities \(u,v\) of taking the
larger coordinate. For \(X:=(Z-z)/\delta\),
\[
\begin{aligned}
 \mathbb E X&=0,\\
 \mathbb E|X|^2&=(h/\delta)^2\bigl(u(1-u)+v(1-v)\bigr),\\
 \mathbb E X^2&=(h/\delta)^2\bigl(u(1-u)-v(1-v)\bigr).
\end{aligned}
\]
In the squared modulus of the normalised derivative, the linear terms
average to zero and the quadratic terms have mean at most
\(16\mathbb E|X|^2+18|\mathbb E X^2|\). The absolute sum of the terms
of degree at least three is at most \(6|X|^2\). In fact,
\[
 \frac{(1+x)^2/(1-x)^6-1-8x}{x^2}-34
 \le \frac{220401529}{47775744}<6
 \qquad (0<x\le 1/25),
\]
since the series on the left has nonnegative coefficients and the
fraction is its value at \(1/25\).

If the true inverse root \(y\) satisfies \(|y-z|\le e<\delta\),
the Koebe distortion theorem at \(z\) now yields
\begin{equation}\label{low17:interpolation}
 |G'(y)|^2\ge
 \frac{(1-e/\delta)^2}{(1+e/\delta)^6}
 \frac{\mathbb E |G'(Z)|^2}
      {1+22\mathbb E|X|^2+18|\mathbb E X^2|}.
\end{equation}
Here \(z\) is the centre of the root enclosure and \(\delta\) is a
lower bound for the distance from \(z\) to the cuts. We reflect the
centre and root together when the centre is in the lower half-plane.
This uses conjugation symmetry of the full sums in
\eqref{low17:push}. The inequality applies to each term before the
vertex values are replaced by lower bounds. Multiplying the four
resulting weights by a lower bound for \(|r_{c,j}'|^2\) gives the
contribution of this root to the discrete recurrence. Any root for
which the tests fail may be discarded.

\subsubsection*{Quadrature on the terminal discs}

On the main disc \(B(0,r)\), write the derivative expansion above with
\(z=0\) and \(\delta=T_0\). Its exact circular mean satisfies
\[
 \frac{1}{2\pi}\int_0^{2\pi}
  \frac{|G'(\rho e^{i\theta})|^2}{|G'(0)|^2}\,d\theta
  =\sum_{m\ge0}|\gamma_m|^2(\rho/T_0)^{2m},\qquad 0\le\rho\le r.
\]
The right side is at least one and is convex in \(\rho^2\).
Equal subintervals in \(\rho^2\) have equal area, so averaging the
circular means at their midpoints gives a lower bound for the disc
mean.

Use \(2n_\theta\) equally spaced angular midpoints on each circle.
In the difference between the discrete and continuous means, the
two indices must differ by a nonzero multiple of \(2n_\theta\).
The larger index is therefore at least \(2n_\theta\). With \(x:=r/T_0\),
the error in the normalised mean is bounded by
\begin{equation}\label{low17:angular}
\begin{aligned}
 &2\sum_{i\ge0}(i+1)^2x^i \sum_{j\ge 2n_\theta}(j+1)^2x^j\\
 &\quad=\frac{2(1+x)x^{2n_\theta}}{(1-x)^3}
   \left(\frac{(2n_\theta+1)^2}{1-x}
      +\frac{2(2n_\theta+1)x}{(1-x)^2}
      +\frac{x(1+x)}{(1-x)^3}\right)\\
 &\quad<10^{-7}.
\end{aligned}
\end{equation}
The last inequality is the rational test for choosing \(n_\theta\).
The discrete mean is thus at most \(1+10^{-7}\) times the exact mean.
Multiplication by \(999999/10^6\) gives a lower bound. After summing
the words, conjugation symmetry allows us to use the \(n_\theta\)
upper semicircle nodes alone.

For the main disc use the \(n_r n_\theta\) points
\[
 r\sqrt{\frac{2k+1}{2n_r}}\,
 \exp\!\left(\frac{(2j+1)\pi i}{2n_\theta}\right),
 \qquad 0\le k<n_r,\quad 0\le j<n_\theta,
\]
each with weight one. For every additional disc in
\eqref{low17:extra-discs}, including each of its rotations, use the
centre with weight \(n_r n_\theta A^2/(10^6d^2)\).
Indeed, the disc has radius \(rA/(1000d)\), and the submean inequality
for \(|G'|^2\) bounds its mean from below by the centre value. The
interiors of all these discs are disjoint. Applying the same angular
factor to their contributions only reduces the bound. Let \(p_0\)
be the column of these weights, or any componentwise nonnegative
lower bounds for them, extended by zero on the grid vertices.
Regard \(A_n,B_n\) as columns of their exact values at all sample
points and grid vertices. Then \eqref{low17:first-visits} gives
\begin{equation}\label{low17:quadrature}
 M_d\ge
 \frac{999999}{10^6 n_r n_\theta}
 \left(\frac rR\right)^2\sum_{n=1}^N p_0^\top B_n .
\end{equation}

\subsubsection*{The transpose and the radial bins}

Index each sample point separately from every grid vertex, even at a
coincidence. The sample rows omit the principal first root. Every
vertex row uses the full sum. Form the nonnegative matrix \(W\) by
putting the lower weights from \eqref{low17:interpolation}, including
the inverse Jacobian, in the row of the evaluation point and the
columns of the four vertices. Sum contributions to the same entry.
Form \(C\) in the same way with each contribution multiplied by its
cost \(c\). All nonzero entries have vertex columns, and
\[
 A_n\ge W A_{n-1},\qquad
 B_n\ge W B_{n-1}+C A_{n-1}
\]
componentwise. For \(6\le d\le94\) we apply this recurrence directly
to lower bounds for \(A_0,B_0\).

For \(96\le d\le128\) the moment has \(t=0\). We can leave the factor
\(|r_{2,0}/R|^2\) in \(A_0\) unevaluated until the last multiplication.
Starting with the sampling weights \(p_0\) and \(q_0:=0\), take
nonnegative columns satisfying
\begin{equation}\label{low17:transpose}
 p_{i+1}\le W^\top p_i,\qquad
 q_{i+1}\le W^\top q_i+C^\top p_i .
\end{equation}
For \(0\le i<n\), the preceding componentwise inequalities give
\[
 p_i^\top B_{n-i}+q_i^\top A_{n-i}
 \ge p_{i+1}^\top B_{n-i-1}+q_{i+1}^\top A_{n-i-1}.
\]
Thus \(p_0^\top B_n\ge q_n^\top A_0\). In particular, downward rounding
in the transposed recurrence preserves the lower bound at every step.

For each terminal vertex \(v\) of this recurrence, retain at most one
integer \(1\le j\le1998\) for which
\[
 \frac{j}{2000}\le \frac{|r_{2,0}(v)|}{R}
              \le \frac{j+2}{2000}.
\]
Discard a contribution if the radius test fails. Let \(2^{-36}J_j\)
be a lower bound for the sum of \(q_n(v)d|r_{2,0}'(v)|^2\) over
the retained vertices with index \(j\) and \(1\le n\le N\).
The intervals may overlap since each contribution is assigned only
once. Equation~\eqref{low17:quadrature} now gives
\begin{equation}\label{low17:bins}
 M_d\ge\sum_{j=1}^{1998} m_j\left(\frac{j}{2000}\right)^2,
 \qquad
 0\le m_j\le
 \frac{999999 J_j}{10^6 n_r n_\theta\,2^{36}}
 \left(\frac rR\right)^2 .
\end{equation}
Interpolation and quadrature apply to the
complete sums of squared derivatives. The interval test enters only
when we bound the remaining factor in \(q_n^\top A_0\).

\subsubsection*{Certified arithmetic for the inverse branches}

The same transition weights serve both recursions
\eqref{low17:push} and \eqref{low17:transpose}.  The programs
\path{area491_multi.cpp}, \path{area491_masses.cpp} and
\path{area491_aux.cpp} use these weights for the direct sum
through degree \(94\), the transposed sum at degree \(96\), and the
transposed sum with additional discs from degree \(98\) to \(128\),
respectively.  The corresponding Python programs convert the integer
sums to rational lower bounds.

Write \(J_{\rm sum}\) for the sum of the integer costs over all
sampling points and all retained times in the direct calculation.
In the transposed calculation, \(J_j\) counts the integer contributions
assigned to the interval \([j/2000,(j+2)/2000]\).  For \(1\le j\le1998\)
put
\[
 m_j:=10^{-12}\left\lfloor
 \frac{10^{12}\cdot999999\,J_j}{10^6 n_r n_\theta\,2^{36}}
 \left(\frac rR\right)^2\right\rfloor .
\]

\begin{lemma}\label{low17:numerics}
With the enclosures and integer operations below, the integral \(M_d\)
satisfies
\[
 M_d\ \ge\
 \begin{cases}
 \displaystyle
 \frac{999999\,J_{\rm sum}}{10^6 n_r n_\theta\,2^{36}}
 \left(\frac rR\right)^2, & 6\le d\le94,\\[6pt]
 \displaystyle\sum_{j=1}^{1998}m_j\left(\frac{j}{2000}\right)^2,
 &96\le d\le128 .
 \end{cases}
\]
\end{lemma}

\begin{proof}
We first enclose a single transition.  We use binary64 arithmetic
with rounding to nearest, gradual underflow, correctly rounded real
square roots and decimal input, and with reassociation and contraction
of products and sums disabled.  The programs require assertions,
a \(53\)-bit significand and rounding to nearest.  We enclose each
input by its two adjacent floating-point numbers.  The fixed chart
data are the binary64 numbers of the model certificate, written in
round-trip decimal form.  For the geometric data we check that the
interval contains the prescribed decimal rational.  The integer
parameters are exact.

For each real arithmetic operation we move each computed endpoint
one floating-point number outwards.  Multiplication takes the
extremes of the four products, squaring takes lower endpoint zero
when the interval contains zero, and division uses reciprocals with
a strictly positive denominator.  Complex rectangles use these
operations on the two coordinates.  For complex division we multiply
by the conjugate and divide by the squared modulus.  For a square
root of \(w\) we require \(\Re w>0\) and compute its real part as
\(\sqrt{(|w|+\Re w)/2}\), then divide \(\Im w\) by twice this real
part to obtain its imaginary part.

We use the fixed chart \eqref{model17:lowchart}, writing
\(\beta_0,r_0\) for its stored parameters \(B,r\) and reserving
\(r\) for the integration disc.  Lemma~\ref{model17:hardy} allows an error of \(10^{-10}\)
both in \(\beta\) and in the Hardy norm of the series.  We enclose
\(\lambda\) by taking the square root of the interval about \(\beta_0\)
with radius \(1.001\cdot10^{-10}\).  We evaluate the centre
polynomial and its derivative together by Horner's rule.  At each
argument we require the upper endpoint of \(|z(w)|^2\) to be less
than one.  By \eqref{model17:hardyeval} the two errors are bounded by
\[
 \frac{10^{-10}}{\sqrt{1-|z(w)|^2}},
 \qquad
 \frac{10^{-10}\sqrt{1+|z(w)|^2}}{(1-|z(w)|^2)^{3/2}} .
\]
The programs use \(1.00000001\cdot10^{-10}\) in both numerators.
Differentiating the chart gives
\[
 z'(w)=
 \frac{\beta_0(1+\beta_0)(1-r_0^2 z(w)^2)}
 {4r_0(1+\beta_0 w)(1-\beta_0^2w)} .
\]
We propagate the errors through
\(I(w)=(1-w)G(z(w))\) and
\(I'(w)=(1-w)G'(z(w))z'(w)-G(z(w))\) by the triangle
inequality, enlarging each coordinate by the resulting modulus bound.

The complex power function supplies a candidate \(p\) for a root.
We retain it only if interval arithmetic gives a positive lower
bound for \(|p^d|\) and an upper bound \(\eta\le0.0009\) for
\(|I(w)-p^d|/|p^d|\).  On \(|u|\le0.0009\) the derivative of the
principal branch of \((1+u)^{1/d}\) has modulus less than \(2/d\).
Integration from zero to \(I(w)/p^d-1\) encloses one root within
\(2|p|\eta/d\) of \(p\).  The same test with \(1\) in place of \(I(w)\)
gives \(d\) pairwise disjoint rectangles for the roots of unity.
The first lies within \(0.001\) of \(1\), so it contains \(1\) since
the separation is at least \(4/d\).  At a sampling point the root
rectangle must satisfy \(\Re z>0\) and
\(|\Im z|<(3/d)\Re z\) throughout.  This places the root in
\(|\arg z|<\pi/d\) and identifies the branch to omit from the
first family.  At all other vertices every rotation is available.
The squared derivative used for each branch is
\[
 |r_{c,j}'(w)|^2
 =\frac{|r_{c,j}(w)|^2\,|I'(w)|^2}{d^2|I(w)|^2}.
\]
Thus passing from the first family to the second divides the
squared derivative by \(\beta\).  The initial mass in the direct
calculation contains the additional factor
\(d\bigl(t+(1-t)|r_{2,0}(w)/R|^2\bigr)\) multiplying
\(|r_{2,0}'(w)|^2\).  The transposed calculation keeps
\(d|r_{2,0}'(w)|^2\) and applies the radial weight at the end.

The angular nodes come from repeated half-angle square roots
starting at \(i\), followed by the odd powers of
\(\exp(i\pi/(2n_\theta))\).  We use distinct indices for these
samples, the additional disc centres and the mesh vertices, even
when their coordinates coincide.  Hence a column reached by
interpolation always uses the full set of branches.  We discard a
row if the input is not certified to lie in \(|w|<R\) or if the
root residual exceeds the threshold.

For each retained image we choose a floating-point centre and
bound its distance from every point of the image rectangle by \(e\).
Conjugation reflects both the centre and the rectangle when needed.
To obtain \(\delta\), we take the minimum horizontal distance to
the real cuts, bounded below by zero, and combine it with the
imaginary coordinate by the Euclidean norm, taking the lower
endpoint.  We discard edges whose centres lie too close to a cut,
using the specified distance threshold. We also discard an edge
if the computed modulus of its centre exceeds the upper endpoint
for \(R\). For the other centres
we take the binary exponent of the floating-point product of
\(2^{23}\delta\) and the specified mesh ratio as the integer \(k\).
The mesh size is \(h:=2^{k-23}\), with \(0\le k\le20\).
We retain only edges for which \(e<0.011\delta\) and
\(2(h/\delta)^2<16/10000\).  The first bound allows for rounding
in the test against \(0.01\delta\).
Division of the centre coordinates by \(h\) is an exact binary
shift.  Subtracting the integer parts rounded towards minus infinity
encloses the fractions \(u,v\) in \eqref{low17:interpolation}.
We bound the absolute difference
\(|u(1-u)-v(1-v)|\) by the larger absolute endpoint of its interval.
Each of the four weights is the product of the branch derivative
squared, the correction factor in \eqref{low17:interpolation} and
the corresponding bilinear weight.  We take the positive part of
its lower endpoint.  In particular a small negative endpoint at
a mesh line gives a valid zero weight.

The index bounds can be checked before converting to signed
integers.  The input tables give \(R<2\), \(\beta_0>0.37\) and a sum
of absolute polynomial coefficients below \(2.1\).  The gap between
one and the upper endpoint of \(|z(w)|^2\) is at least \(2^{-53}\).
Hence \(|I(w)|<3(2.1+0.01)=6.33\), and every branch value has
modulus less than \(6.33^{1/6}/0.6<2.3\).  Since zero lies on a cut,
\(\delta\) is at most the modulus of the chosen centre.  Thus the
centre has modulus below \(2.3/(1-0.011)<2.4\).  Adding at most
\(1/8\) in either coordinate leaves the integer indices in units
of \(2^{-23}\) smaller than \(2^{25}\) in absolute value.
The second index is non-negative, so using stride \(2^{26}\)
for the first gives distinct signed \(64\)-bit keys.

We round the four edge weights down in units of \(2^{-44}\), and
the initial or terminal masses down in units of \(2^{-36}\).
Both integers are capped at \(2^{55}\).  Binary scaling of a
non-negative lower bound followed by truncation and capping
preserves the inequality.  A direct update sums at most \(2d\)
edges with four vertices each, with a cost of at most two.
Before shifting right by \(44\) places and capping at \(2^{55}\),
its integer sum is bounded by
\(3\cdot256\cdot4\cdot2^{110}<2^{122}\).  Each update reads the
preceding arrays and writes a separate row.  At most \(400\)
times and \(128\cdot1024\) original samples give
\(J_{\rm sum}<2^{81}\).

In \eqref{low17:transpose} the propagated integers have unit
\(2^{-34}\) and cap \(2^{59}\).  A main-disc sample starts with
integer mass \(2^{34}\), and a centre of an additional disc of
radius \(rA/(1000d)\) starts with
\(\lfloor 2^{34}n_r n_\theta A^2/(10^6d^2)\rfloor\) for each
rotation.  The latter numerator is less than \(2^{78}\) and the
quotient is below \(2^{53}\), since \(A\le10000\) and \(d\ge6\).
The initial costs vanish.  Adding at most twice the mass to the
cost gives at most \(3\cdot2^{59}\) in an unsigned \(64\)-bit
integer.  Each of at most four threads sums into its own arrays,
capping after each addition at \(2^{103}\).  The largest intermediate
sum is at most \(2^{103}+3\cdot2^{114}<2^{116}\).  Combining the
four arrays gives at most \(2^{105}\), followed by a right shift
of \(44\) places and the cap \(2^{59}\).  A partial sum already at
\(2^{103}\) forces the final cap regardless of the other summands.

At each time we multiply the propagated cost by the terminal mass
and shift right by \(34\) places.  Each contribution is at most
\(2^{59+55-34}=2^{80}\).  The bounds of \(2^{21}\) vertices and
\(2^9\) times give a total below \(2^{110}\).
All products and accumulated sums thus fit in unsigned \(128\)-bit
integers.  A contribution enters interval \(j\) only when the
lower endpoint of the enclosure of \(2000|r_{2,0}(w)|/R\) has
integer part \(j\) with \(1\le j\le1998\), and its upper endpoint
is at most \(j+2\).  All other contributions go to bin zero,
which we discard.  Overlap of intervals causes no duplication,
since each contribution has one index.

Every operation on the non-negative sums either preserves their
value or decreases it.  The Python drivers perform the final
normalisation using exact fractions.  In units of \(10^{-6}\)
the retained intervals have left endpoint \(500j\) and width
\(1000\).  Rounding their masses down in units of \(10^{-12}\)
gives precisely the stated \(m_j\).  The two bounds now follow
from \eqref{low17:quadrature} and \eqref{low17:bins}.
\end{proof}

\subsection{The sign of the mean gain}\label{low17:assembly}

\begin{proposition}\label{low17:sign}
For every even \(d\) with \(6\le d\le128\), the measure
\(\mu\) of \eqref{erg17:measure} satisfies
\[
 \int_A g\,d\mu<0 .
\]
\end{proposition}

\begin{proof}
It remains to show that \(\alpha M_d\ge1\) for the choices
in Proposition~\ref{low17:basic} and Lemma~\ref{low17:advanced}.
We give the parameters for the finite sums in
Lemma~\ref{low17:numerics}. The number of charged steps is \(N\).
The mesh ratio determines the dyadic side length, and the last
column is the minimum allowed value of the distance bound \(\delta\)
in \eqref{low17:interpolation}.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Even degrees & \(N\) & \(n_r\) & Mesh ratio & Minimum distance\\
\midrule
\(6\)--\(30\) & 90 & 16 & 0.028 & 0.00050\\
\(32\)--\(62\) except \(48\) & 90 & 16 & 0.026 & 0.00050\\
\(48,64\) & 100 & 16 & 0.020 & 0.00030\\
\(66\)--\(80\) & 125 & 16 & 0.019 & 0.00015\\
\(82\)--\(86\) & 140 & 16 & 0.017 & 0.00010\\
\(88\)--\(94\) & 140 & 16 & 0.016 & 0.00010\\
\(96\) & 130 & 48 & 0.019 & 0.00010\\
\(98\)--\(126\) & 130 & 32 & 0.020 & 0.00010\\
\(128\) & 150 & 48 & 0.019 & 0.00010\\
\bottomrule
\end{tabular}
\end{center}
Use the smallest power of two \(n_\theta\ge32\) satisfying
\eqref{low17:angular}. This gives \(32,64,128,\allowbreak256,512\)
on the respective even ranges
\(6\)--\(8\), \(10\)--\(18\), \(20\)--\(40\),
\(42\)--\(78\) and \(80\)--\(128\).
The largest value on the left of the angular test is less than
\(8.133\cdot10^{-8}\), at \(d=78\).

For clarity, the following procedure specifies the finite summation
from the geometric data. Use the geometry and coefficient rows
selected in Proposition~\ref{low17:basic} and
Lemma~\ref{low17:advanced}. Include the discs of
\eqref{low17:extra-discs} for \(d\ge98\).
\begin{enumerate}
\item Start with the sampling points of \eqref{low17:quadrature}.
For each point form its initial mass and outgoing weights by
Lemma~\ref{low17:numerics}. Append each new grid vertex once,
processing the vertices in turn until no more are added. A point
with a failed input or power test has zero mass and no outgoing
weights. The bound on the vertex indices gives finiteness. The
largest numbers of points and retained root contributions in any
one calculation are \(220512\) and \(47388428\), respectively.
\item For \(d\le78\) take the parameter \texttt{mix} to be \(100t\)
as in Proposition~\ref{low17:basic}. Set it to zero for \(80\le d\le94\).
Starting with the initial masses and zero cost, update both arrays
simultaneously by the rounded form of \eqref{low17:push}.
After each of the \(N\) updates add the cost integers at all
sampling points to \(J_{\rm sum}\), starting the sum at zero.
\item For \(d\ge96\) take \texttt{mix} equal to \(100\) to store the
initial mass without its radial factor. Use \eqref{low17:transpose}
for \(N\) steps, starting from the rounded sampling weights and zero
cost. After each update multiply the cost at each vertex by its
stored mass with the shift of Lemma~\ref{low17:numerics} and add
the result to its bin. Retain the \(2657\) nonempty positive bins
over these seventeen degrees. Apply \eqref{low17:bins}, which
supplies the radial factor for \(t=0\). The line labelled
\texttt{RESULT} gives the total before the radial weight. We use
\texttt{HIST}, multiplying each rounded mass by the square of its
left endpoint. In particular the data at \(d=96\) and \(128\) come
from \path{area491_mass96.log} and \path{area491_aux128.log},
respectively.
\item In each degree multiply the rational lower bound of
Lemma~\ref{low17:numerics} by the indicated rational \(\alpha\).
\end{enumerate}
Use \path{area491_multi.py} for the direct sums,
\path{area491_masses.py} for the transpose at \(d=96\), and
\path{area491_aux.py} for the remaining degrees. Each takes the degrees and
geometry file as inputs, with options \texttt{--steps},
\texttt{--ratio}, \texttt{--cut} and \texttt{--mix} as above.
The last two use \texttt{--radial} for \(n_r\), and the last also
takes \texttt{--disks} for the file of triples in
\eqref{low17:extra-discs}.

The table records the minimum of the products in each range,
rounded down to twelve decimal places.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Even degrees & Number & Minimising \(d\) & Lower bound for \(\alpha M_d\)\\
\midrule
\(6\)--\(64\) & 30 & 62 & \(1.096131311455\)\\
\(66\)--\(78\) & 7 & 78 & \(1.005594300868\)\\
\(80\)--\(86\) & 4 & 86 & \(1.003929384752\)\\
\(88\)--\(94\) & 4 & 94 & \(1.030165434968\)\\
\(96\)--\(128\) & 17 & 96 & \(1.005385337317\)\\
\bottomrule
\end{tabular}
\end{center}
In the closest case, \(d=86\), the direct sum is
\(J_{\rm sum}=680131363789344\). Thus
\[
 \alpha M_{86}\ge
 \frac{11191}{10000}
 \frac{999999\cdot680131363789344}{10^6\cdot16\cdot512\cdot2^{36}}
 \left(\frac{906233}{1051681}\right)^2
 >1.003929384752.
\]
For \(d=96\), the \(178\) retained bins give
\[
 \alpha M_{96}\ge
 \frac{11972}{10000}\,
 \frac{3359122410015574039}{4\cdot10^{18}}
 >1.005385337317 .
\]
In particular, all products exceed one. The positive uniform margin
for each fixed degree in \eqref{low17:product} now gives
\eqref{low17:comparison}. Proposition~\ref{low17:criterion} proves
the sign of the integral.
\end{proof}

\part{Negative drift in degrees 130 and above}\label{part:high}
\section{Acceleration and the four charts}\label{green17:main}

For \(d\ge130\) we shall reduce the sign of the drift to four
inequalities for normalised univalent functions. The reduction uses
two features of the inverse branches. The negative steps can be
grouped so that the same list of roots works at every target. Also,
the logarithm of a finite inverse history continues univalently in
one of four disc coordinates. The first property puts the drift on
a strip. The second allows us to use Green's identity before knowing
the invariant density explicitly.

The two columns containing real roots require a separate estimate.
Their contribution outside the region where we apply Green's identity
is at most \(.42\,u(\omega)\). Truncating both horizontal rays at the
same abscissa costs at most another \(.233\,u(\omega)\). The limiting
vertical integral at the right end will be retained in the finite
calculation.

\subsection{The accelerated system}\label{green17:tower}

Fix an even degree \(d\ge130\). The inverse branches of gain \(-1\)
depend on the target. We shall group certain strings of negative gains
into a single step so that the resulting list of inverse branches works
on the whole fundamental domain. To keep the original drift we must
also count the time spent at every point of such a string.

We work in the power coordinate with the measure \(\mu\) of
\eqref{erg17:measure} and the common Ces\`aro limits \(p,u\) of
Lemma~\ref{erg17:analytic}. Thus
\[
 d\mu=(p\mathbf{1}_{P_-}+u\mathbf{1}_U)\,d\nu,\qquad
 \mu(A)=\nu(A)=2\pi L .
\]
We use the extensions of \(p,u\) on the two open half-planes.
Throughout this subsection we omit the real axis, the boundaries of
the original domains and their iterated preimages. The inverse branches
are conformal off these exceptional sets, so the countably many changes
of variables preserve null sets in both directions.

\subsubsection*{A periodicity identity}

For a branch \(h\) write
\[
 (h^*a)(y):=a(h(y))\left|\frac{yh'(y)}{h(y)}\right|^2,\qquad
 K_k:=\sum_{j=0}^{d-1}h_{k,j}^*,\qquad R:=h_{-1,0}^* .
\]
The two principal negative branches are related by scaling. Put
\begin{equation}\label{green17:psi}
 \psi(y):=s^{-1}\kappa(\lambda^{-1}y^{1/d}),\qquad
 \chi(y):=\kappa((y/s^2)^{1/d}).
\end{equation}
In particular \(h_{-1,0}(y)=s\psi(y)\) and
\(h_{-2,0}(y)=\chi(y)=s\psi(y/s)\). We use the principal root
before rotation and read \(j\) modulo \(d\). For nonreal \(y\)
we extend the notation of \eqref{erg17:roots} to all \(k\in\mathbb Z\)
by the same formula
\[
                h_{k,j}(y)=\kappa(\lambda^k e^{2\pi i j/d}y^{1/d}).
\]
The argument of \(\kappa\) is nonreal for every such pair.

\begin{lemma}\label{green17:periodicity}
On both open half-planes,
\[
                  p(sy)=p(y),\qquad p=u+\psi^*p .
\]
\end{lemma}

\begin{proof}
The step of gain \(-1\) loses precisely its principal root at targets
in \(U\). The full negative columns have sources in \(P_-\), and
the nonnegative columns have sources in \(U\). Thus the finite-time
densities satisfy
\begin{equation}\label{green17:recurrence}
 \begin{aligned}
 p^{(n+1)}&=K_{-2}p^{(n)}+K_{-1}p^{(n)}
                         +\sum_{k\ge0}K_k u^{(n)},\\
 u^{(n+1)}&=p^{(n+1)}-Rp^{(n)} .
 \end{aligned}
\end{equation}
Here \(p^{(0)}=u^{(0)}=1\), and we put \(p^{(-1)}:=0\).
The recurrences hold for the extensions by the locally uniform
convergence of the history sums in Lemma~\ref{erg17:analytic}.

Substitute \(w=-\lambda^{-2}v\) in
\(I(I(-\lambda^2w)^{1/d})=sI(w)\). Since \(I=\kappa/s\), we get
\begin{equation}\label{green17:shift}
 \psi(\kappa(v))=\kappa(-\lambda^{-2}v)\qquad(v\notin\mathbb R).
\end{equation}
In particular \(h_{-1,0}\circ h_{0,j}=s h_{-2,j+d/2}\).
Writing \((a\circ s)(y):=a(sy)\), we obtain
\[
 K_0Ra=K_{-2}(a\circ s),\qquad (K_ka)(sy)=(K_{k+1}a)(y)
\]
by the chain rule and invariance of logarithmic area under scaling.
Subtracting \eqref{green17:recurrence} at \(y\) and \(sy\) cancels
all columns of gain at least one. The column of gain zero contributes
\(-K_0Rp^{(n-2)}\) to the difference at time \(n\). Hence for \(n\ge1\),
\[
 p^{(n)}-p^{(n)}\circ s
       =K_{-2}\bigl(p^{(n-1)}-p^{(n-2)}\circ s\bigr).
\]
Summation gives
\[
 \sum_{n=1}^N(p^{(n)}-p^{(n)}\circ s)
 =K_{-2}\left(\sum_{n=1}^{N-1}(p^{(n)}-p^{(n)}\circ s)
                          +p^{(N-1)}\circ s\right)\ge0 ,
\]
where the inequality follows by induction on \(N\). Divide by \(N\)
and take the common subsequence. The last term divided by \(N\)
vanishes locally uniformly, and \(K_{-2}\) has just \(d\) terms. Thus
\[
 0\le p-p\circ s=K_{-2}(p-p\circ s)\le K_{-2}^n p
 \qquad(n\ge1)
\]
by iteration. All branches of \(K_{-2}^n\) on \(A\) start in the
physical state \(P_-\). The negative-string estimate
\eqref{erg17:tails} and the bounded density of the invariant measure
therefore give
\[
 \lim_{n\to\infty}\int_A K_{-2}^n p\,d\nu
 =\lim_{n\to\infty}\mu\{x:g(T^jx)=-2\text{ for }0\le j<n\}=0 .
\]
This proves periodicity almost everywhere on \(A\), and real
analyticity extends it to both half-planes. Averaging the second
identity in \eqref{green17:recurrence} now gives
\(p-u=Rp=\psi^*p\).
\end{proof}

\subsubsection*{The negative strings}

For \(x\in P_-\) both \(s\psi(x)\) and \(s\psi(x/s)\) are
original preimages in \(P_-\). Consequently
\[
 \psi(P_-\cup(P_-/s))\subset P_-/s,\qquad
 J(\psi(x))=x\quad(x\in P_-\cup(P_-/s)).
\]
Indeed \(J(y)=sH(sy)^d\) is defined whenever \(sy\in M\), and
\(H(s\psi(x))=\lambda^{-1}x^{1/d}\) on this union. The sets
\(s\psi^n(P_-)\), \(n\ge1\), are pairwise disjoint. An intersection
would give a point of \(P_-\cap(P_-/s)\) after cancelling the common
iterates of \(\psi\). For \(z\in P_-\) and \(n\ge1\),
\[
 T^j(s\psi^n z)=s\psi^{n-j}z\quad(0\le j<n),\qquad
 T^n(s\psi^n z)=z .
\]
Indeed, the first \(n-1\) steps reverse the branch \(h_{-2,0}\)
and the last reverses \(h_{-1,0}\).

For measurable \(E\subset P_-\) put
\(\mathcal F(E):=\bigsqcup_{n\ge1}s\psi^n(E)\).
Disjointness and injectivity show that \(\mathcal F\) preserves
differences and disjoint unions. The sets \(\mathcal F^j(P_-)\)
decrease, and every point of the \(j\)-th set makes at least \(j\)
consecutive negative steps. Their intersection is null. Therefore
\[
 P_0:=\bigsqcup_{j\ge0}
   \bigl(\mathcal F^{2j}(P_-)\setminus\mathcal F^{2j+1}(P_-)\bigr),
 \qquad P_1:=\mathcal F(P_0)
\]
partition \(P_-\) modulo null sets, since \(P_1\) consists of the
odd differences.
We discard the null intersection and all its images and preimages
under finite compositions of the branches and their inverses.
These compositions form a countable family of locally conformal
maps, so the exceptional set remains null.

\begin{definition}\label{green17:acceleration}
Replace each representative \(x\in P_1\) by \(x/s\) and leave the
others fixed. This defines a bijection \(\iota\) from \(A\) onto
\[
 B:=U\sqcup P_0\sqcup(P_1/s),\qquad
 P_1/s=\bigsqcup_{n\ge1}\psi^n(P_0).
\]
Set \(\tau(s\psi^n z):=n+1\) for \(z\in P_0,\ n\ge1\), and
\(\tau(x):=1\) for \(x\in U\sqcup P_0\). The accelerated map is
\(T_B(\iota x):=\iota(T^{\tau(x)}x)\).
\end{definition}

Each scaling orbit still has exactly one representative in \(B\)
up to the omitted null sets. We call a pair \(k\in\mathbb Z\),
\(0\le j<d\) admissible if
\begin{equation}\label{green17:branches}
 (k,j)\ne(-1-2n,nd/2\bmod d)\qquad\text{for every }n\ge0 .
\end{equation}

\begin{lemma}\label{green17:inverse}
The inverse branches of \(T_B\) at almost every \(y\in B\) are
precisely \(h_{k,j}(y)\) with \((k,j)\) admissible, each occurring once.
\end{lemma}

\begin{proof}
Write \(w:=\iota^{-1}y\). The last original step of a segment ends
at \(w\) and has its source in \(U\sqcup P_0\). A source \(z\in U\)
gives just \(z\) as an accelerated preimage. A source \(z\in P_0\)
gives every \(\psi^n z\), \(n\ge0\).

To find the excluded sources, observe that a point
\(s\psi^m z\in P_1\), \(z\in P_0\), maps to \(z\) when \(m=1\)
and to \(s\psi^{m-1}z\in P_1\) otherwise. The representation in
Definition~\ref{green17:acceleration} is unique. Thus for \(w\in U\)
there is no such preimage and the \(-1\) principal root is already
absent. For \(w\in P_0\) the only excluded source is
\(s\psi(w)=h_{-1,0}(w)\). For \(w\in P_1\) it is
\(s\psi(w/s)=h_{-2,0}(w)\).

In the last case \(w=sy\), so all last-step gains increase by one
when expressed at \(y\). For a retained original source
\(z=h_{r,j}(w)\) of negative gain, \eqref{green17:shift} gives
\[
 \psi^n z=h_{r+\mathbf{1}_{P_1}(w)-2n,\,j+nd/2}(y)
 \qquad(n\ge0).
\]
For \(w\in U\sqcup P_0\), the original gains \(-2,-1\) thus fill
the negative even and odd indices, respectively. For \(w\in P_1\)
they fill the negative odd and nonpositive even indices. In both cases
the original nonnegative gains supply the remaining indices. The
omitted principal root always starts at the new index \(-1\), so
its prefixes remove exactly the pairs excluded by
\eqref{green17:branches}. The starting
point in \(B\) determines the prefix length and the final source,
which in turn determine the original branch. This gives uniqueness
and disjointness of the branch images.
\end{proof}

\subsubsection*{Occupation in the original time}

Define \(k_B(h_{k,j}(y)):=k\) on the branch images. A prefix of
length \(n\ge1\) has total original gain \(-2(n-1)-1=1-2n\).
The shift of the target in \(P_1\) increases the index by one.
Including also the one-step segments, we get
\begin{equation}\label{green17:levels}
 k_B(\iota x)=\sum_{j=0}^{\tau(x)-1}g(T^jx)
       +\mathbf{1}_{P_1}(T^{\tau(x)}x)-\mathbf{1}_{P_1}(x).
\end{equation}
We now identify the weight of a starting point in \(B\) by accounting
separately for the last step and the preceding negative steps.

\begin{lemma}\label{green17:occupation}
For every nonnegative measurable function \(a\) on \(A\),
\begin{equation}\label{green17:time}
 \int_A a\,d\mu
   =\int_B\sum_{j=0}^{\tau(\iota^{-1}y)-1}
               a(T^j\iota^{-1}y)u(y)\,d\nu(y).
\end{equation}
\end{lemma}

\begin{proof}
Iterate \(p=u+\psi^*p\) on \(E=P_0\) or \(E=P_1/s\).
Periodicity and scale invariance give the following bound for the
integral of the remainder after \(N\ge1\) steps,
\[
 \int_E(\psi^N)^*p\,d\nu
 =\int_{s\psi^N(E)}p\,d\nu
 \le \mu\{x:g(T^jx)<0\text{ for }0\le j<N\}.
\]
Indeed \(s\psi^N(E)\) lies in \(P_-\). For \(E=P_0\) its points
have \(N-1\) gains of \(-2\) followed by one gain of \(-1\).
For \(E=P_1/s\) its points have the form \(s\psi^{N+m}z\) with
\(z\in P_0,\ m\ge1\), so the first \(N\) gains are all \(-2\).
The bound tends to zero by \eqref{erg17:tails}. Monotonicity of the
partial sums yields
\[
 p=\sum_{j\ge0}(\psi^j)^*u\qquad
                 \text{almost everywhere on }P_0\sqcup(P_1/s).
\]
Applying Tonelli's theorem and changing variables in each term gives
\begin{align*}
 \int_{P_0} a\,p\,d\nu
    &=\sum_{n\ge0}\int_{\psi^n(P_0)}a(J^n y)u(y)\,d\nu(y),\\
 \int_{P_1} a\,p\,d\nu
    &=\int_{P_1/s}a(sx)p(x)\,d\nu(x)\\
    &=\sum_{j\ge0}\int_{\bigsqcup_{n>j}\psi^n(P_0)}
                   a(sJ^j y)u(y)\,d\nu(y).
\end{align*}
In the last line we used
\(\psi^j(P_1/s)=\bigsqcup_{n>j}\psi^n(P_0)\).
For \(y=\psi^n z\), \(z\in P_0\), the first sum counts the final
source \(J^n y=z\). The second counts the earlier sources \(sJ^j y\)
for \(0\le j<n\), once at each time. Adding the one-step contribution
on \(U\) proves \eqref{green17:time}.
\end{proof}

Taking \(a=1\) gives
\(\int_B(\tau\circ\iota^{-1})u\,d\nu=2\pi L\).
In particular \(u\,d\nu\) is finite on \(B\).
Taking \(a=|g|\) proves absolute integrability of the segment sum
in \eqref{green17:levels}. As the two indicators differ by at most one,
\[
 \int_B |k_B|u\,d\nu\le\int_A |g|\,d\mu+2\pi L .
\]
For a bounded measurable function \(Q\)
on \(B\), apply \eqref{green17:time} by linearity to
\(a:=Q\circ\iota\circ T-Q\circ\iota\). The left side vanishes by
invariance of \(\mu\), and the right side telescopes to
\[
                  \int_B(Q\circ T_B-Q)u\,d\nu=0 .
\]
Thus \(u\,d\nu\) is invariant under \(T_B\). With
\(Q:=\mathbf{1}_{P_1}\circ\iota^{-1}\) this cancels the two
level corrections in \eqref{green17:levels}, yielding
\(\int_A g\,d\mu=\int_B k_B u\,d\nu\).

\subsubsection*{Passage to the strip}

The function \(y\mapsto\log|y|/L\) is bounded on \(B\), since
\(B\subset A\cup(A/s)\). Its difference between the start and end
of a step also integrates to zero. Add this difference to \(k_B\)
and change variables on the branches of Lemma~\ref{green17:inverse}.
With a prime denoting the restriction \eqref{green17:branches},
\begin{equation}\label{green17:drift}
 \int_Ag\,d\mu
 =\int_B\sum_{k,j}'\!
  \left(k+\frac{\log|h_{k,j}(y)|-\log|y|}{L}\right)
  (h_{k,j}^*u)(y)\,d\nu(y).
\end{equation}
The sum is absolutely integrable by \eqref{green17:levels}
and Lemma~\ref{green17:occupation}.

On the cylinder of imaginary period \(2\pi d\), take
\[
 q:=\operatorname{Log}y-kL+2\pi i j,\qquad q=X+iY
\]
for \(y\in B\) and an admissible pair. Let \(\mathcal D\) be the
part of this set in \(0<Y<\pi d\).
For \(q\) in this half-strip put
\[
 x(q):=\kappa(e^{q/d}),\qquad
 \Phi(q):=\operatorname{Log}x(q),\qquad
 t(q):=\Re\Phi(q)-X .
\]
Here \(e^{q/d}\) is in the upper half-plane and \(x(q)\) in the
lower half-plane, so the principal logarithm is holomorphic.

\begin{proposition}\label{green17:strip}
The drift in the original time is given by the absolutely convergent
integral
\begin{equation}\label{green17:integral}
        \int_A g\,d\mu
           =\frac{2}{L}\int_{\mathcal D}t(q)\,|\Phi'(q)|^2
                                u(x(q))\,dX\,dY .
\end{equation}
\end{proposition}

\begin{proof}
With all pairs allowed, \(q\) ranges once over the cylinder of
imaginary period \(2\pi d\), up to a null set. Indeed \(e^q=s^k y\)
determines \(y\) and \(k\) by the fundamental domain property of \(B\).
The lift of \(q\) then determines \(j\) modulo \(d\). Consequently
restricting the pairs simply removes the corresponding pieces
from the cylinder. In the upper half we have
\[
 x(q)=h_{k,j}(y),\qquad
 \Phi'(q)=\frac{y h'_{k,j}(y)}{h_{k,j}(y)},\qquad
 dX\,dY=d\nu(y).
\]
Since \(X=\log|y|-kL\), the weight in \eqref{green17:drift} is
\(t(q)/L\). Conjugation preserves \(B\) by its construction,
preserves \(u\) by the finite-time recurrences and interchanges
\(j\) with \(-j\) modulo \(d\). The omitted indices
\(nd/2\bmod d\) are fixed under this interchange. The two halves
therefore give equal contributions, proving \eqref{green17:integral}.
\end{proof}

\subsection{Univalent histories on four discs}\label{green17:histories}

The strip integral still contains the unknown density \(u\). We shall
express it as an average of squared derivatives of univalent functions.
The first inverse step determines how far one can continue a history,
and hence which disc to use for the coefficient estimates.

We expand the original two-state transfer \eqref{green17:recurrence}
backwards from \(U\).
In row \(u\) we omit \((-1,0)\), and in row \(p\) we retain every
root. A step of gain \(k\geq0\) takes us to row \(u\), whereas a step
of gain \(-1\) or \(-2\) takes us to row \(p\).
Write \(m\) for the root index in \(h_{k,m}\) and \(j\) for the chart
index. We use \(\chi\) from \eqref{green17:psi} and put
\[
 h:=I(\lambda^4),\qquad
 \mathcal D_*:=\mathbb C\setminus
 \big((-\infty,s^2]\cup[h,\infty)\big).
\]
Lemma~\ref{model17:scales} gives \(4.01<L<4.24\),
\(.37789<I(0)<.40101\) and \(h/s>4.45\).
In particular \(s^2<\omega<s<h<I(0)\).
For the two charts with algebraic coordinates define
\[
 v_1(x):=\left(\frac{x/h}{(1+\sqrt{1-x/h})^2}\right)^{1/d},
 \qquad
 v_3(x):=\sqrt{\frac{\sqrt{x}-s^{3/2}}{.99-\sqrt{x}}}.
\]
In defining the four chart coordinates we take principal powers and
logarithms on \(\mathcal D_*\). We group the first steps as follows.
\begin{equation}\label{green17:charts}
 \begin{array}{ccl}
 j & (k,m) & \text{disc coordinate}\\[2pt]
 \hline
 1 & k\geq0,\ \text{all }m &
 \displaystyle p_1(x):=\frac{v_1(\omega)-v_1(x)}
                               {1-v_1(\omega)v_1(x)}\\[8pt]
 3 & k=-1,-2,\ m=d/2 &
 \displaystyle p_3(x):=\frac{v_3(x)-v_3(\omega)}
                               {v_3(x)+v_3(\omega)}\\[8pt]
 4 & k=-1,-2,\ m\ne0,d/2 &
 \displaystyle p_4(x):=\tanh\left(\frac{\operatorname{Log}(x/\omega)}8\right)\\[6pt]
 5 & k=-2,\ m=0 &
 \displaystyle p_5(x):=\tanh\left(\frac{\operatorname{Log}(\chi(x)/\chi(\omega))}4\right).
 \end{array}
\end{equation}
We take \(0\leq m<d\) and write \(g_j(x):=xp_j'(x)\).

\begin{lemma}\label{green17:slits}
Each \(p_j\) maps \(\mathcal D_*\) univalently into the unit disc,
is real symmetric, and satisfies \(p_j(\omega)=0\) and
\(\lvert g_j(\omega)\rvert>1/14\).
\end{lemma}

\begin{proof}
The map \(w\mapsto4hw/(1+w)^2\) sends the disc conformally onto
\(\mathbb C\setminus[h,\infty)\), as one sees by solving for \(w\)
with the principal square root. Its inverse is \(v_1(x)^d\) and avoids
the nonpositive axis on \(\mathcal D_*\). For Chart~3 the principal
square root of \(x\) lies in the plane cut along
\((-\infty,s^{3/2}]\) and \([.99,\infty)\). The fractional linear
map in \(v_3\) takes this cut plane onto the plane slit along the
nonpositive axis, so the outer square root maps it onto the right
half-plane. The last transformations defining \(p_1,p_3\) now give
the assertion about their images and injectivity. The map
\(\xi\mapsto\tanh(\xi/8)\) takes \(\lvert\Im\xi\rvert<2\pi\)
conformally onto the disc, which proves the corresponding assertion
for Chart~4. For \(s^2<x<h\) we have
\(1<(x/s^2)^{1/d}<\lambda^{-4}\), so \(\chi(x)<0\).
For nonreal \(x\), \(\chi(x)\) is nonreal by the anti-Pick property.
Thus \(\chi(x)/\chi(\omega)\) avoids the nonpositive axis. The map
\(\xi\mapsto\tanh(\xi/4)\) takes \(\lvert\Im\xi\rvert<\pi\)
conformally onto the disc, which proves the assertion for Chart~5.
The formulas give real symmetry and the stated values at \(\omega\).

Set \(w(x):=\operatorname{Log}(v_1(x)^d)\).
Since \(xw'(x)=1/\sqrt{1-x/h}\), differentiation gives
\begin{equation}\label{green17:derivatives}
\begin{aligned}
 g_1(x)&=\frac{\sinh(w(\omega)/d)}
 {2d\sqrt{1-x/h}\,\sinh^2((w(x)+w(\omega))/(2d))},\\
 g_3(x)&=\frac{(1-p_3(x)^2)\sqrt{x}\, (.99-s^{3/2})}
 {8(\sqrt{x}-s^{3/2})(.99-\sqrt{x})},\\
 g_4(x)&=\frac{1-p_4(x)^2}{8},\qquad
 g_5(x)=\frac{1-p_5(x)^2}{4}\,\frac{x\chi'(x)}{\chi(x)} .
\end{aligned}
\end{equation}
As \(0<-w(\omega)<\log(4h/\omega)<L+\log4<5.7\), we get
\(\lvert g_1(\omega)\rvert^{-1}<2d\sinh(5.7/d)<12\).
Also \(g_3(\omega)>1/8=g_4(\omega)\).
For the last chart put \(v:=(\omega/s^2)^{1/d}\).
Subtracting the value at \(1\) in the anti-Pick representation
expresses \(v(v-1)I'(v)/I(v)\) as a weighted average of \(v\) and
the numbers \(v(a-1)/(a-v)\) for
\(a\leq-\lambda^{-2}\) or \(a\geq\lambda^{-4}\).
Indeed the weights before normalising are the nonnegative linear
coefficient of \(-I\) and its representing measure divided by
\((a-v)(a-1)\). Every number in this average is at least one.
Since \(\log(\omega/s^2)=L+\log I(0)<3.4\), we have
\[
 d(v-1)\leq\frac{3.4}{1-3.4/128}<3.5,\qquad
 g_5(\omega)=\frac{vI'(v)}{4dI(v)}
 \geq\frac1{4d(v-1)}>\frac1{14}.\qedhere
\]
\end{proof}

The image of \(\mathcal D_*\) occupies only part of each disc.
We need to continue the individual inverse histories to the whole
disc in order to use sharp univalent function estimates.

\begin{lemma}\label{green17:lift}
Fix one of the two open half-planes. For each nonempty finite
inverse history from row \(u\) on that half-plane, a logarithm of
its source extends univalently to the unit disc in its chart
coordinate. At every nonreal \(x\) these continuations enumerate
all allowed histories with their original multiplicities, up to
a permutation of the root labels.
\end{lemma}

\begin{proof}
We first find the real inputs that can occur after the first step.
The inverse equation gives
\[
 h_{-2,d/2}(x)=\kappa(-\lambda^{-2}x^{1/d})
             =I\big(I(x^{1/d})^{1/d}\big)\quad(0<x<1),
 \qquad \kappa(h^{1/d})=s^2 .
\]
In particular \(h_{-2,d/2}(s^4)=s\).
For \(0<v<1\), the function \(v(-I'(v))\) is increasing. In the
anti-Pick representation each point \(a\) of the support contributes
the positive kernel \((a+v)/(a-v)^3\) to its derivative, and the
linear term contributes a nonnegative constant.
Consequently \(I(e^{-t/d})\) is increasing and concave for \(t\geq0\).
The chord from \(0\) to \(4L\) gives
\[
 I(.9801^{1/d})\geq\frac{-\log(.9801)}{4L}\,h>s^3 h>s^4 ,
\]
where \(s<.02\). Take the positive \(d\)-th root and apply \(I\).
Since \(I\) is decreasing, \(h_{-2,d/2}(.9801)<h\). We obtain
\begin{equation}\label{green17:negative-root}
 s<h_{-2,d/2}(x)<h\qquad(s^4<x<.9801).
\end{equation}

We claim that the following restrictions persist at each subsequent
step. Row \(u\) has real inputs only in \((s^2,h)\). Row \(p\)
has positive inputs only in \((s,h)\) and may have negative inputs.
For \(0<x<h\) and \(k\geq0\), the positive root gives a value in
\((s^2,\omega)\) by \(\kappa(h^{1/d})=s^2\). The negative root
gives \(h_{-2,d/2}(s^{k+2}x)\in(\omega,h)\) by monotonicity and
\eqref{green17:negative-root}. Both pass to row \(u\).
For \(k=-2,-1\) the negative roots have images
\(h_{-2,d/2}(x)\) and \(h_{-2,d/2}(sx)\) in \((s,h)\) whenever
\(s^3<x<.9801\). The positive root for \(k=-2\) has negative
image for \(s^2<x<h\). The positive root for \(k=-1\) occurs
only in row \(p\) and has negative image for \(s<x<h\). These
negative gains pass to row \(p\). All real arguments of \(\kappa\)
used here lie in \((-\lambda^{-2},\lambda^{-4})\).
Since \(d\) is even, negative inputs have only nonreal roots.
Nonreal inputs also have only nonreal roots, and \(\kappa\)
maps nonreal arguments to nonreal values.

We now check the first step on the whole disc of each chart.

\smallskip\noindent
\emph{Chart~1.}
Undo the real disc automorphism in \(p_1\) and use the disc
parameter \(\zeta\), so that \(x=4h\zeta^d/(1+\zeta^d)^2\).
The argument of \(\kappa\) in the first step is
\[
 \lambda^k e^{2\pi i m/d}(4h)^{1/d}
 \frac{\zeta}{(1+\zeta^d)^{2/d}} .
\]
If two arguments agree for a fixed branch, taking their \(d\)-th
powers first recovers \(\zeta^d\) by injectivity of
\(w\mapsto4hw/(1+w)^2\). Substitution then recovers \(\zeta\).
A real argument requires \(0\leq x<h\), since its \(d\)-th
power is \(s^kx\). The value at \(\zeta=0\) is sent to \(\omega\)
by \(\kappa\). Thus the first image satisfies the restriction for
row \(u\), including at the branch point of the projection to \(x\).

\smallskip\noindent
\emph{Chart~3.}
Use the whole plane of \(t=\sqrt{x}\) cut along
\((-\infty,s^{3/2}]\) and \([.99,\infty)\).
The first argument is \(-\lambda^k t^{2/d}\). The principal
power is injective since the imaginary range of
\((2/d)\operatorname{Log}t\) has width \(4\pi/d<2\pi\).
It takes nonreal inputs to nonreal values.
On the real gap we have \(s^3<t^2<.9801\), so
\eqref{green17:negative-root} puts both images in \((s,h)\).

\smallskip\noindent
\emph{Chart~4.}
Use \(\lvert\Im\xi\rvert<2\pi\), with \(x=\omega e^\xi\).
The first argument \(\lambda^k\omega^{1/d}\exp((\xi+2\pi i m)/d)\)
is injective since its imaginary period is \(2\pi d\).
For \(m\ne0,d/2\) its values stay in a single open half-plane.

\smallskip\noindent
\emph{Chart~5.}
Here the first image \(y=\chi(x)\) goes to row \(p\).
The disc parameter \(z\) gives
\[
 y=\chi(\omega)e^\xi
  =\chi(\omega)\left(\frac{1+z}{1-z}\right)^2,
 \qquad |\Im\xi|<\pi .
\]
This maps the disc conformally onto
\(\mathbb C\setminus[0,\infty)\). For an empty remaining history,
the source logarithm is \(\xi\) plus a constant.
For a nonempty remaining history the next argument of \(\kappa\) is
\[
 \lambda^k \lvert\chi(\omega)\rvert^{1/d}
       \exp\big((\xi+(2m+1)\pi i)/d\big).
\]
This argument is injective and has angle in
\((2\pi m/d,2\pi(m+1)/d)\), so it stays off the real axis.
Relative to the principal root of \(y\) its index is \(m\)
for \(\Im\xi<0\) and \(m+1\) modulo \(d\) for \(\Im\xi>0\).
Row \(p\) contains the complete column. Since the next state depends
only on \(k\), the change of index pairs all the remaining histories
on the two sides of the negative real axis.

\smallskip
On the principal sheets the first three formulas agree with the
specified roots on the real gap, hence on \(\mathcal D_*\) by
analytic continuation. Every subsequent output is nonzero by the
restrictions just proved.
On the simply connected parameter disc we can therefore take a
holomorphic logarithm and all \(d\) distinct roots at each step.
In row \(u\) the input avoids \((-\infty,0]\), so the omitted
root stays the principal one. In row \(p\) continuation may permute
the roots, all of which occur once. Induction gives the asserted
multiplicities. Equality of the final values of a fixed history
recovers each preceding input by injectivity of \(\kappa\) and
taking \(d\)-th powers. The initial injectivity checks recover the
disc parameter. Taking a logarithm preserves this injectivity.
\end{proof}

Let \(\mathcal S\) be the family of univalent functions \(b\) on the
unit disc with \(b(0)=0\) and \(b'(0)=1\), with the topology of
locally uniform convergence. It is compact by the Koebe growth
theorem, Montel's theorem and Hurwitz's theorem, since the
derivative at zero excludes constant limits. Write
\(b^*(z):=\overline{b(\bar z)}\).

\begin{proposition}\label{green17:representation}
There are finite positive measures \(\sigma_j\) on \(\mathcal S\),
invariant under \(b\mapsto b^*\), for which the density \(u\)
extends to \(\mathcal D_*\) with
\begin{equation}\label{green17:density}
 \begin{aligned}
 u(x)&=\sum_{j=1,3,4,5}
   \left|\frac{g_j(x)}{g_j(\omega)}\right|^2
   \int_{\mathcal S}|b'(p_j(x))|^2\,d\sigma_j(b),\\
 u(\omega)&=\sum_{j=1,3,4,5}\sigma_j(\mathcal S)>0 .
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Use the germs on the upper half-plane. For each history \(\gamma\)
of length \(n\geq1\) in Chart~\(j\), let \(B_\gamma\) be a logarithm
of its source in the disc coordinate.
By Lemma~\ref{green17:lift} the function
\[
 b_\gamma(z):=\frac{B_\gamma(z)-B_\gamma(0)}{B_\gamma'(0)}
\]
belongs to \(\mathcal S\). For the averages of the first \(N\)
pushforwards assign the measures
\[
 \sigma_{j,N}:=\frac1N\sum_{n=1}^{N}
 \sum_{\substack{|\gamma|=n\\\gamma\ \text{in Chart }j}}
     |g_j(\omega)B_\gamma'(0)|^2\,\delta_{b_\gamma}.
\]
The logarithmic Jacobian of the history at \(x\) is
\(\lvert g_j(x) B_\gamma'(p_j(x))\rvert^2\).
Thus the chain rule gives the first line of
\eqref{green17:density} for the finite-time averages and
\(\sigma_{j,N}\). This identity holds for countable nonnegative
sums before any bound on the masses.

Choose a closed disc \(K\) of positive radius contained in
\(U\cap\{\Im x>0\}\). On \(K\times\mathcal S\) the factor
\[
 \left|\frac{g_j(x)}{g_j(\omega)}\right|^2 |b'(p_j(x))|^2
\]
is bounded above and bounded away from zero, since \(g_j\) never
vanishes on \(\mathcal D_*\) and Koebe distortion gives
\[
 \frac{1-|z|}{(1+|z|)^3}\le |b'(z)|\le
 \frac{1+|z|}{(1-|z|)^3}.
\]
Integrating over \(K\) bounds the masses uniformly in \(N\), as the
total mass of each pushforward is \(\nu(A)\).
They are also bounded away from zero for each fixed \(d\).
Indeed, in Charts~\(1,3,4,5\) retain just the first branch
\((0,0),(-2,d/2),(-2,1),(-2,0)\), respectively, with all its
successors. Its logarithmic Jacobian is positive and continuous
on \(K\), and its source belongs to the prescribed state \(U\)
or \(P_-\). The uniform positive lower bound for the original
pushforward densities on \(A\) gives a positive lower bound for
this branch's contribution integrated over \(K\).
The upper distortion estimate on \(K\) then gives the claim.

Along the subsequence of Ces\`aro averages in
Lemma~\ref{erg17:analytic} giving \(p,u\), take a
further subsequence for which all four measures converge weakly.
The shift from times \(0,\ldots,N-1\) to \(1,\ldots,N\) costs at
most \(2\nu(A)/N\) in \(L^1(A,d\nu)\), and the local bounds on
the half-planes also make the shift negligible there.
Conjugation gives a germ on the lower half-plane. By
Lemma~\ref{green17:lift} the same germ occurs there in the continued
list, possibly with different root labels. Uniqueness of continuation
then pairs \(b_\gamma\) with \(b_\gamma^*\) in the same chart, with
equal masses. This symmetry passes to the limits \(\sigma_j\).

Evaluation of \(b'\) is jointly continuous in \(b\) and the disc
variable. On compact subsets of \(\mathcal D_*\), Cauchy's formula
gives uniform bounds for each higher derivative as well.
Thus the four integrals converge locally uniformly with all
derivatives. Their real analyticity follows by replacing
\(\lvert b'(p_j(x))\rvert^2\) by
\(b'(p_j(x))\overline{b'(p_j(y))}\) and treating the prefactors in
the same way. The resulting integrals are holomorphic in \(x\)
and antiholomorphic in \(y\).
On each open half-plane their diagonal sum agrees with the limit
\(u\) of the original averages. At \(x=\omega\), the identities
\(p_j(\omega)=0\) and \(b'(0)=1\) give the second line of
\eqref{green17:density}. Here \(\omega\) lies in the actual state
\(U\), since \(H(\omega)=0\) and \(H(U)=\lambda V\).
\end{proof}

For the real-root estimate we will need the whole contribution of
Chart~5. At \(y\in\mathbb C\setminus[0,\infty)\) put
\(z:=\tanh(\operatorname{Log}(y/\chi(\omega))/4)\).
The change of variable in Chart~5 gives \(d\log y/dz=4/(1-z^2)\).
After the first step the remaining histories of lengths
\(0,\ldots,N-1\) give precisely the corresponding averages in
row \(p\). Hence, passing to the same subsequence,
\begin{equation}\label{green17:fifth}
 p(y)=\frac{|1-z^2|^2}{16|g_5(\omega)|^2}
            \int_{\mathcal S}|b'(z)|^2\,d\sigma_5(b).
\end{equation}
This formula continues the complete row across the negative axis.
Lemma~\ref{green17:periodicity} and continuity give \(p(sy)=p(y)\)
throughout this slit plane.
Combining \eqref{green17:fifth} with \eqref{green17:derivatives}
identifies the fifth summand of \eqref{green17:density} as
\(\lvert x\chi'(x)/\chi(x)\rvert^2p(\chi(x))\).
The periodicity will be used after integrating over \(\sigma_5\).

\section{The two real root columns}\label{green17:real}

The two columns meeting the real axis have different deleted levels.
We first locate the parts of these columns on which we can keep the sign
of the integrand in~\eqref{green17:integral}. Only a short interval of the
positive root column will require a separate estimate. For the fifth chart
this estimate uses the periodicity of the complete density \(p\).

\subsubsection*{The real model estimates}

Write \(a:=-\log c\) and use the model parameter \(\beta=\lambda^2\).
For the positive real branch we use the functions
\[
 U_+(w):=I(e^{-w/d}),\qquad Z(w):=2d\tanh(w/(2d)).
\]
Denote the random variable of~\eqref{model17:positivekernel} by
\(\eta\) in this section and its mean and variance by \(m_\eta\)
and \(v_\eta\). Thus \(m_\eta=m\) in the notation of
Section~\ref{model17:prior}, and
\[
 \frac{U_+(w)}{sc}=1+\frac{Z(w-a)}{\beta}
             \mathbb E_\eta\frac{1}{1+\eta Z(w-a)} .
\]
We recentre this formula at the zero \(U_+(0)=0\). Put \(b_0:=Z(a)\) and
let \(\xi\) have the distribution of
\[
 \frac{\eta-b_0/(4d^2)}{1-b_0\eta}
 \quad\text{under the probability measure with relative density}\quad
 \frac{(1-b_0\eta)^{-2}}{\mathbb E_\eta(1-b_0\eta)^{-2}} .
\]
Indeed \(\mathbb E_\eta(1-b_0\eta)^{-1}=\beta/b_0\). Subtracting the
formula at zero and substituting
\(Z(w-a)=(Z(w)-b_0)/(1-b_0Z(w)/(4d^2))\) gives
\begin{equation}\label{green17:rmoment}
 U_+(w)=sc\,C Z(w)\,\mathbb E_\xi\frac1{1+\xi Z(w)},\qquad
 C:=\frac{1}{b_0\mathbb E_\xi(1+b_0\xi)^{-1}} ,
\end{equation}
where the normalisation uses \(U_+(a)=sc\).
If \(t\) is the integration variable in~\eqref{model17:kernel},
then \(\eta=(1+te^{-a/d})/(2d(1-te^{-a/d}))\) and
\(\xi=(1+t)/(2d(1-t))\). Since \(-\beta\le t\le\beta^2\) and
Lemma~\ref{model17:scales} gives \(4.01<L<4.24\) and \(a<.974\), we have
\(b_0\eta\le a/(4L+a)+a(4L+a)/(12d^2)<.06\) and
\[
 0\le\xi\le \frac{\coth(2L/d)}{2d}
 \le \frac1{4L}+\frac{L}{3d^2}<.0634 .
\]
These identities extend from the real interval to the complex
neighbourhoods used below by analyticity. In each case the real part of
\(1+\xi Z(w)\) is positive.

Let \(m_\xi\) and \(v_\xi\) be the mean and variance under the new law.
We will use the estimates
\begin{equation}\label{green17:rscalars}
\begin{gathered}
 4.01<L<4.24,\quad .915<a<.974,\quad .374<c<.407,\quad 1<C<1.16,\\
 1.684<cCL<1.804,\qquad .110<m_\xi L<.1237,\qquad v_\xi<.00032,\\
 (m_\xi-20v_\xi)L>.084,\qquad m_\xi+5v_\xi<.031,\qquad
 3<.99994(L-a),\quad (L-a)/d<.0243,\\
 \frac{L-a}{L}\bigl(1-.99994m_\xi(L-a)\bigr)<.709,\\
 \frac{L-a}{1-m_\xi(L-a)}
 \left(1+\frac{v_\xi(L-a)^2}
 {(1-m_\xi(L-a))(1-.0634(L-a))}\right)<3.63 .
\end{gathered}
\end{equation}

Here are the details of the scalar interval check. Since
\(a-.00001<b_0\le a\), the change of probability measure gives
\begin{align*}
 m_\xi-\frac{m_\eta-b_0/(4d^2)}{1-b_0m_\eta}
 &=
 \frac{(1-b_0^2/(4d^2))\operatorname{Cov}_\eta
 (\eta,(1-b_0\eta)^{-3})}
 {(1-b_0m_\eta)\mathbb E_\eta(1-b_0\eta)^{-2}} .
\end{align*}
The denominator is at least one by Jensen's inequality. Using two
independent copies of \(\eta\) to write the covariance as half the mean
of a product of differences bounds it between zero and
\(3(.94)^{-4}v_\eta\). Bound the new variance by the second moment about
the image of \(m_\eta\). Subtracting that image introduces the factor
\((1-b_0^2/(4d^2))/((1-b_0\eta)(1-b_0m_\eta))\) multiplying
\(\eta-m_\eta\). Jensen's inequality for the normalising denominator
then gives \(v_\xi\le(.94)^{-4}v_\eta\). Thus
\[
 \frac{m_\eta-.000016}{1-(a-.00001)m_\eta}\le m_\xi
 \le\frac{m_\eta}{1-am_\eta}+3.85v_\eta,\qquad
 v_\xi\le1.281v_\eta .
\]
The exact expansion
\begin{equation}\label{green17:rvariance}
 \mathbb E_\xi\frac1{1+\xi z}
 =\frac1{1+m_\xi z}
 \left(1+\frac{z^2}{1+m_\xi z}
             \mathbb E_\xi\frac{(\xi-m_\xi)^2}{1+\xi z}\right)
\end{equation}
at \(z=b_0\) and Jensen's inequality yield
\[
 \frac{1/a+m_\xi}{1+v_\xi}\le C\le\frac1{a-.00001}+m_\xi .
\]

For reproducibility, divide \(128/d\in[0,1]\) into sixteen equal intervals
and each of these into \(128\) equal subintervals. Evaluate the centre
curve of Section~\ref{model17:prior} by the Chebyshev recurrence on each
subinterval, intersecting every Chebyshev value with \([-1,1]\).
Write \(p_j^*:=b_j/1.6^j\) for the coefficients in ordinary powers
of the uncorrected derivative polynomial of~\eqref{model17:central}.
The two derivatives of the corrected centred profile \(q_*\) at zero are
\[
 \begin{aligned}
 q_*''(0)&=2(\beta_*-a_*)+
        \sum_{j\ge2}\frac{j(j-1)}{j+1}p_j^* c_*^{j+1},\\
 q_*'''(0)&=\sum_{j\ge2}j(j-1)p_j^* c_*^{j+1}.
 \end{aligned}
\]
These follow by eliminating the constant and linear coefficients using
the two normalising conditions. Compute the centre values of \(m_\eta\)
and of the negative half Schwarzian at zero as
\[
 \frac{q_*''(0)}{2\beta_*^2},\qquad
 \frac34\left(\frac{q_*''(0)}{\beta_*}\right)^2
      -\frac{q_*'''(0)}{2\beta_*}.
\]
For \(L,a,m_\eta\) and the negative half Schwarzian, enlarge the
intervals by the respective radii
\[
 (8\cdot10^{-7})(1,.14,.12,.006).
\]
Indeed Lemma~\ref{model17:solution} gives \(D<2.55\cdot10^{-11}\)
in~\eqref{model17:distance} and \(|a-a_*|<3.78\cdot10^{-12}\).
In particular \(\|Q-Q_*\|_\infty\le.030D<.006\cdot8\cdot10^{-7}\).
Recompute \(\beta\) with
the enlarged \(L\). If \(Q(0)\) denotes the resulting interval for the
negative half Schwarzian, differentiation of the endpoint representation
gives \(v_\eta=(Q(0)/\beta^2+1/(4d^2))/3\).
Take the hull of each block of \(128\) subintervals, rounding outwards
to multiples of \(10^{-7}\), retaining just the upper endpoint for
\(v_\eta\).

The program \path{review491/chi_input.py} implements these operations
with outward rounding at \(10^{-12}\) before the final hull. It encloses
the decimal and binary64 values of the input coefficients. For
\(-\log c_*\) it takes the first eighteen odd terms of
\(2\operatorname{arctanh}((1-c_*)/(1+c_*))\), with error at most
\(2(.47)^{37}/(37(1-.47^2))<10^{-12}\). The positive exponential
arguments in the computation of \(\beta\) are below \(1\), so the
degree \(36\) Taylor remainder is below \(10^{-12}\).
The resulting seven integers per row give the two endpoints for
\(L,a,m_\eta\) and the upper bound for \(v_\eta\) in
\path{review491/chi_input.txt}. Substitution of these sixteen rows in
the preceding inequalities gives~\eqref{green17:rscalars}.
The rational comparisons in \path{area491_chi.py} use the degree \(24\)
Taylor polynomial for \(e^v\) on \(0\le v\le2\), with upper remainder
\(2v^{25}/25!\). Taking the extreme endpoints of the table also gives
\begin{equation}\label{green17:rows}
 \begin{gathered}
 4.01<L<4.24,\qquad .9159<a<.973,\qquad
 .0267<m_\eta<.0277,\qquad v_\eta<.00025,\\
 L<4.02344\qquad\text{if }128/d>15/16 .
 \end{gathered}
\end{equation}
The full table gives
\[
 .9159730\le a\le.9729465,\qquad .0267934\le m_\eta\le.0276465 .
\]
The last row gives \(L\le4.0234320\) and \(v_\eta\le.0002490\).

\subsubsection*{The admissible part of each column}

We first prove
\begin{equation}\label{green17:rsupport}
                 1.05s^3<|y|<.407\qquad (y\in B)
\end{equation}
up to sets of zero area. We use Lemma~\ref{model17:disc}, with
\(J_0:=I(\{|w|<1/\beta\})\). In particular \(M=sV^d\subset c\mathbb D\),
and \(I(w)\in V^d\) whenever \(w^d\in J_0\).
Every \(z\in M\) has the form \(sI(w)\) for \(w\in V/\lambda\).
By \eqref{model17:inverse} and the principal choice of the inner root,
\[
 J(z)=sI(-\beta w),\qquad
 H(J(z))^d=s^2w^d\in M,\qquad \psi(J(z))=z .
\]

For \(|y|\le1.05s^3\) the equations \(U_+(v)=y/s\) and \(U_+(w)=y/s^2\)
have solutions with \(|v|<.057\) and \(|w|<3.5\), respectively. Indeed,
on \(|r|=\delta\) for these two radii, \eqref{green17:rmoment} gives
\[
 \frac{|U_+(r)|}{sc}\ge
 \frac{.999\delta}{1+.0634\cdot1.001\delta}.
\]
Here \(.999\delta\le|Z(r)|\le1.001\delta\) follows by integrating
\(Z'-1=-\tanh^2(r/(2d))\) and using
\(|\tanh z|\le\sinh|z|/\cos|z|\) for \(|z|<\pi/2\).
We also used \(\Re(1+z)^{-1}\ge1/(1+|z|)\) for \(|z|<1\).
The two lower bounds exceed \(1.05s/c\) and \(1.05/c\).
The only zero of \(U_+\) in either disc is a simple zero at the origin,
so Rouch\'e's theorem applies.

Since \(e^{.057}-1<.05866<sL\), the disc about \(1\) in
Lemma~\ref{model17:disc} contains \(e^{-v}\). Thus \(y\in M\).
Put \(y':=J(y/s)\). Applying the inverse identity to
\(y/s=sI(e^{-w/d})\), with \(|e^{-w/d}|<1/\beta\), gives
\[
 y'=sH(y)^d=se^{-v}=sI(-\beta e^{-w/d}).
\]
As \(|(-\beta e^{-w/d})^d|\le s^2e^{3.5}<scL/2\), the disc about
zero in the same lemma gives \(y'\in M\).
Moreover \(|y'|>.94s>cs\), whence \(y'\in A\).
Since \(|H(y)^d|=|y'|/s>c\), we have \(y\notin U\).

The disc just found in \(M\) and \(B\subset A\cup(A/s)\) give
\(s^4<|x|<c/s\) for \(x\in B\). The number
\(r:=-\operatorname{Log}(x/s)\) then satisfies
\(-2L<\Re r<3L\), \(|\Im r|\le\pi\) and \(|r|<13.23\).
Integrating \(|Z'|\le1.001\) horizontally and radially gives
\(\Re Z(r)\ge-1.001\cdot8.56\) and \(|Z(r)|\le1.001|r|\).
Consequently
\[
 |\psi(x)|=|U_+(r)|\le
 \frac{.01926\cdot.407\cdot1.16\cdot1.001\cdot13.23}
 {1-.0634\cdot1.001\cdot8.56}<.27 .
\]
Since \(P_1/s=\psi(P_0\cup P_1/s)\), this proves the outer bound
in~\eqref{green17:rsupport} and \(y'\notin P_1\).
If \(y\in B\), then \(y\in M\setminus U\) forces \(y\in P_0\).
We have \(\psi(y')=y/s\) because \(|\Im v|<.057\).
If \(y'\in U\), the principal inverse on \(J(M)\) gives
\(\psi(y')\in M\), hence \(y\in sM\).
If \(y'\in P_0\), then \(y=s\psi(y')\in P_1\).
Both conclusions contradict \(y\in P_0\).
This proves~\eqref{green17:rsupport}.

The positive real root loses only the levels \(k=-1-4n\), and the
negative real root only \(k=-3-4n\), for \(n\ge0\).
An excluded level with \(X\le-2L\) in the first column or \(X\le0\)
in the second would give \(|y|=e^{X+kL}\le s^3\), contrary to
\eqref{green17:rsupport}. The nonreal columns retain all levels.
Thus \(\mathcal D\) contains, up to null sets, the open region
\begin{equation}\label{green17:omega}
 \Omega:=
 \{0<Y<\pi d,\ X<-2L\}
 \ \cup\ \{\pi<Y<\pi d-\pi\}
 \ \cup\ \{\pi<Y<\pi d,\ X<0\}.
\end{equation}
The overlap in this union makes the common edges interior.
In particular, the negative root retains the entire interval
\(-2L<X<0\). At its real endpoint \(X=-2L\) the image is
\(\kappa(-\lambda^2)=s\), so \(t=L>0\) there and on a one-sided
neighbourhood.

The image of the lower real edge belongs to \((s^2,\omega)\).
At \(X=-2L\) it is \(\kappa(\lambda^2)>\kappa(h^{1/d})=s^2\),
since \(s^2<h\). On the upper edge the image belongs to
\((\omega,h)\), since its largest value is
\(\kappa(-1)=I(U_+(2L)^{1/d})<h\).
This is~\eqref{green17:negative-root} at \(x=s^2\).
Both edges therefore map into the real gap of \(\mathcal D_*\).
In the fifth chart \(\chi(x)<0\) there, so
\(\chi(x)/\chi(\omega)>0\) and the logarithm continues across the gap.
The full row \(p\) continues across the negative real axis
by~\eqref{green17:fifth}. All four coordinates are real symmetric at both edges.
Consequently \(t\) and every squared potential averaged with its
conjugate partner have zero normal derivative on these edges.

\subsubsection*{Where the omitted part can be positive}

For \(X\ge0\), an admissible branch has \(x(q)\in B\), hence
\(t<0\) by~\eqref{green17:rsupport}. In the positive root column
write \(r:=-X\). For \(0\le r\le1.6L\), \(0\le Y\le\pi\),
the real part of \(Z(r+iY)\) is nonnegative. Thus
\[
 \frac{|x(q)|}{s^2}\le
 .407\cdot1.16\cdot1.001
 \sqrt{(1.6\cdot4.28)^2+3.142^2}<3.57<e^{.4L},
\]
which again gives \(t<0\).
For \(1.6L\le r\le2L\) we may integrate the positive part over
the entire rectangle, including the deleted levels.
By conjugation we take \(x:=sU_+(r+iY)\) in this calculation.
For each chart let \(u_j\) denote its summand in~\eqref{green17:density}.
Its contribution from \(\mathcal D\setminus\Omega\) is bounded above by
\begin{equation}\label{green17:rrect}
 \frac{2}{L}\int_{1.6L}^{2L}\int_0^\pi
    (\rho-\delta)_+
    \left|\frac{U_+'(r+iY)}{U_+(r+iY)}\right|^2 u_j(x)\,dY\,dr ,
\end{equation}
where \(\rho+i\theta:=\operatorname{Log}(x/s^2)\) and
\(\delta:=2L-r\). The factor \(2\) includes the conjugate half.

Write \(z:=Z(r+iY)\). From the formula for the hyperbolic tangent,
\[
 \begin{split}
 .99958r&\le\Re z\le1.00016r,\qquad
 .9987Y\le\Im z\le1.00016Y,\\
 |Z'(r+iY)|&\le1.00016,\qquad
 \frac{\Im z}{\Re z}=\frac{\sin(Y/d)}{\sinh(r/d)}\le\frac Yr .
 \end{split}
\]
For the real part use the minimum at \(Y=0\) and
\(\tanh v\ge v-v^3/3\) for \(v\ge0\).
For the imaginary part use
\(2d\sin(Y/d)/(\cosh(r/d)+\cos(Y/d))\) with \(r\le8.48\).
The upper bounds follow by integrating
\(|Z'|\le\sec^2(3.142/256)\).
As \(0\le\arg z<\pi/4\), the correction in parentheses
in~\eqref{green17:rvariance} has real part at least one.
For the upper estimate replace \(z\) by \(\Re z\) in the reciprocal
and use~\eqref{green17:rvariance} again. This gives
\begin{equation}\label{green17:rrho}
 \frac{cC|z|}{|1+m_\xi z|}\le e^\rho\le
 \frac{cC|z|}{1+m_\xi\Re z}
 \left(1+\frac{v_\xi(\Re z)^2}{1+m_\xi\Re z}\right).
\end{equation}
With \(v:=r/L\), equations~\eqref{green17:rscalars}
and~\eqref{green17:rrho} imply
\[
 \frac{1.676v}{1+.124v}\le e^\rho\le
 \frac{1.847\sqrt{v^2+.785^2}}{1+.109v}.
\]
Indeed \(|1+m_\xi z|\le1.0035(1+.124v)\) since
\(\pi/L<.785\), and the variance correction on the right is at most
\(1+.00032(8.48\cdot1.00016)^2\).
The upper bound increases on \([1.6,2]\) and is below \(e^{1.19}\)
at \(2\). Hence \(\rho>\delta\) implies
\(v>2-1.19/4.01>1.70\). The lower bound at \(1.70\) now gives
\begin{equation}\label{green17:rwindow}
 .85<\rho<1.19,\qquad 0\le\delta<1.19,\qquad Y/r<.462 .
\end{equation}

For complex \(z\) in the range at hand denote by \(m(z)\) the mean of
\(\xi\) with weights \(|1+\xi z|^{-2}\) normalised to total mass one.
The weight is decreasing and convex on the support, since
\(\Re z>|\Im z|\). Its secant slopes in absolute value from \(m_\xi\)
are bounded by the slope in absolute value to zero.
Using the covariance with \(\xi\) and Jensen's inequality in the
denominator gives
\[
 m_\xi-(2\Re z+m_\xi|z|^2)v_\xi\le m(z)\le m_\xi .
\]
In fact the ratio of this maximal slope to the weight at \(m_\xi\)
is \(2\Re z+m_\xi|z|^2\). The latter is less than \(20\)
on our rectangle. By~\eqref{green17:rmoment},
\[
 z\,\mathbb E_\xi(1+\xi z)^{-1}
 =(z+|z|^2m(z))\,\mathbb E_\xi |1+\xi z|^{-2}.
\]
The derivative of \(z\,\mathbb E_\xi(1+\xi z)^{-1}\) is
\(\mathbb E_\xi(1+\xi z)^{-2}\). Bounding its modulus by the mean
weight gives, on the positive support,
\begin{equation}\label{green17:rder}
 \begin{aligned}
 \tan\theta&=\frac{\Im z}{\Re z+|z|^2m(z)},&
 0\le\theta&\le\frac{Y/r}{1+.083v}\le\frac{Y/r}{1.141}<.406,\\
 \left|\frac{U_+'(r+iY)}{U_+(r+iY)}\right|
 &\le\frac{1.00016}{|z|(1+.083v)},&
 |z|^2&\ge .9987^2(r^2+Y^2).
 \end{aligned}
\end{equation}
Here \(m(z)\Re z>.083v\) by~\eqref{green17:rscalars}.

The function \(v^{-2}(1+.083v)^{-2}\) is decreasing and convex.
Use \(v\ge2-\delta/4.01\) and the chord on \(0\le\delta\le1.19\).
At both endpoints direct substitution gives
\begin{equation}\label{green17:rchord}
 \frac{1}{v^2(1+.083v)^2}\le .184+.069\delta .
\end{equation}
Thus the integral in~\eqref{green17:rrect} with density \(1\) is at most
\begin{equation}\label{green17:rmass}
 \frac{2\cdot3.142}{4.01^3}
 \left(\frac{1.00016}{.9987}\right)^2
 \left(.184\,\frac{1.19^2}{2}+.069\,\frac{1.19^3}{6}\right)<.0147 .
\end{equation}
We used \((\rho-\delta)_+\le(1.19-\delta)_+\) before integration.

\subsubsection*{Distortion in the first three charts}

On the positive support, \eqref{green17:rwindow} gives
\[
 3<\frac{\omega}{|x|}=ce^{L-\rho}<12.1,\qquad
 \sqrt{|x|}<.034,\qquad \sqrt\omega<.087,\qquad
 \frac{s^{3/2}}{\sqrt{|x|}}<.089 .
\]
For each \(j\), the Koebe derivative bound in~\eqref{green17:density}
bounds the ratio \(u_j(x)/u_j(\omega)\) by
\begin{equation}\label{green17:rkoebe}
 \left(\frac{|g_j(x)|}
 {(1-|p_j(x)|^2)|g_j(\omega)|}\right)^2
 \left(\frac{1+|p_j(x)|}{1-|p_j(x)|}\right)^4 .
\end{equation}
A zero centre mass gives the zero summand.

In Chart \(1\), let
\[
 w(x):=\operatorname{Log}\frac{x/h}{(1+\sqrt{1-x/h})^2},
 \qquad \Delta:=w(\omega)-\Re w(x).
\]
Since \(\omega/h<.085<1/9\) by Lemma~\ref{model17:scales},
we have \(-w(\omega)>3.5\). The inequalities
\(\Re\sqrt{1-x/h}\ge\sqrt{1-|x|/h}\) and
\(|1-x/h|\le1\), the latter following from \(|\arg x|<.406\), give
\[
 1<\log(\omega/|x|)\le\Delta
 \le\log(12.1)+2\log\frac{2}{1+\sqrt{8/9}}<\log(12.1)+.06 .
\]
Along the circular arc from \(|x|\) to \(x\) we have
\(|xw'(x)|=|1-x/h|^{-1/2}<1.1\), whence \(|\Im w(x)|<1.1\cdot.406\).
The chart is the quotient of the hyperbolic sines with arguments
\((w(x)-w(\omega))/(2d)\) and \((w(x)+w(\omega))/(2d)\).
Using \(|\sinh(u+iv)|^2=\sinh^2u+\sin^2v\) and the monotonicity of
\(\sinh u/u\) for positive \(u\), we obtain
\[
 |p_1(x)|\le
 \frac{\sqrt{\Delta^2+(1.1\cdot.406)^2}}{7+\Delta}<.28 .
\]
The upper bound increases for \(\Delta>1\).
The first factor before squaring in~\eqref{green17:rkoebe} is
\[
 \frac{\sinh(-w(\omega)/d)}{\sinh(-\Re w(x)/d)}
 \sqrt{\frac{1-\omega/h}{|1-x/h|}}\le1 .
\]
Thus the density ratio is less than \((1.28/.72)^4<10\).

For Charts \(3\) and \(4\) write \(p_j=\tanh(W_j/4)\),
where \(W_j(\omega)=0\). Then
\[
 \frac{|1-p_j^2|}{1-|p_j|^2}=\frac1{\cos(\Im W_j/2)},\qquad
 \frac{1+|p_j|^2}{1-|p_j|^2}
 =\frac{\cosh(\Re W_j/2)}{\cos(\Im W_j/2)} .
\]
If \(e^{|\Re W_j|/2}\le V_0\), \(\cos(\Im W_j/2)\ge C_0>0\) and
\(|x W_j'(x)/(\omega W_j'(\omega))|\le F_0\), then
\eqref{green17:rkoebe} is at most
\[
 \frac{F_0^2}{C_0^2}
 \left(A_0+\sqrt{A_0^2-1}\right)^4,\qquad
 A_0:=\frac{V_0+1/V_0}{2C_0}.
\]
In Chart \(4\), \(W_4(x)=\operatorname{Log}(x/\omega)/2\).
We can take \(V_0=1.87\), \(C_0=.993\) and \(F_0=1\), giving
a density ratio less than \(13.1\).

In Chart \(3\),
\[
 W_3(x)=
 \operatorname{Log}\frac{\sqrt x-s^{3/2}}{.99-\sqrt x}
 -\log\frac{\sqrt\omega-s^{3/2}}{.99-\sqrt\omega}.
\]
Here \(\Re W_3(x)<0\), because
\(\sqrt{|x|/\omega}<1/\sqrt3\), \(s^{3/2}/\sqrt\omega<.032\)
and \(|.99-\sqrt x|\ge.99-\sqrt\omega\).
By differentiation,
\[
 \left|\frac{xW_3'(x)}{\omega W_3'(\omega)}\right|
 \le\frac{1-e^{-4.24}/\sqrt{.407}}{1-.089}<1.074 .
\]
As \(|.99-\sqrt x|\le .99\), we also have
\[
 e^{|\Re W_3(x)|/2}
 \le\left(\sqrt{12.1}\cdot1.074\,\frac{.99}{.99-.087}\right)^{1/2}
 <2.025 .
\]
Integrating along the circular arc from \(|x|\) to \(x\) gives
\[
 |\Im W_3(x)|\le
 \frac{.406}{2}\left(\frac1{1-.089}+\frac{.034}{.99-.034}\right),
 \qquad \cos(\Im W_3(x)/2)>.993 .
\]
Using \(V_0=2.025\), \(C_0=.993\), \(F_0=1.074\)
bounds the ratio by \(20.7\).
Multiplying by~\eqref{green17:rmass} bounds~\eqref{green17:rrect}
for Charts \(1,3,4\) by \(.147,.30429,.19257\), respectively,
times the corresponding mass \(u_j(\omega)\).

\subsubsection*{Periodic distortion in Chart 5}

Combining~\eqref{green17:fifth} with~\eqref{green17:derivatives} gives
\[
 u_5(x)=\left|\frac{x\chi'(x)}{\chi(x)}\right|^2 p(\chi(x)).
\]
The function
\(p(-e^\tau)\) is real analytic on \(|\Im\tau|<\pi\), symmetric about
the real axis and \(L\)-periodic in the real direction. We establish
separate bounds for its horizontal and vertical variation.

At \(\tau\in\mathbb R\), a nonempty history has source logarithm
\(G(\tau)=\mathcal H(v)\), where
\[
 v:=\lambda^k\exp((\tau+(2j+1)\pi i)/d),\qquad
 \alpha:=\arg v .
\]
Since \(d\) is even, \(|\sin\alpha|\ge\sin(\pi/d)\).
The remaining operations, starting with \(\kappa\) and ending with
the logarithm, give a univalent function \(\mathcal H\) on the
half-plane of \(v\). Indeed every successive image is nonreal, every
root lifts there, and the last value recovers each preceding input.
Normalise this function on the unit disc by
\[
 f_0(z):=
 \frac{\mathcal H(v+2i\Im(v)z/(1-z))-\mathcal H(v)}
 {2i\Im(v)\mathcal H'(v)}
 =z+b_2z^2+b_3z^3+\cdots .
\]
The exterior function \(1/\sqrt{f_0(1/z^2)}\), with leading term \(z\),
is odd and univalent. Equal values would force equal arguments up to
sign, and oddness excludes opposite arguments. The area theorem gives
\[
 \frac{|b_2|^2}{4}
 +3\left|\frac{b_3}{2}-\frac{3b_2^2}{8}\right|^2\le1 .
\]
For \(B_2:=\Re(e^{i\alpha}b_2)\) and
\(B_3:=\Re(e^{2i\alpha}(b_3-b_2^2))\), this implies
\[
 B_3+\frac{B_2^2}{2}
 =\Re(e^{2i\alpha}(b_3-3b_2^2/4))+\frac{|b_2|^2}{4}
 \le 2\sqrt{\frac{1-|b_2|^2/4}{3}}+\frac{|b_2|^2}{4}\le\frac43 .
\]
Writing \(\mathfrak S\) for the Schwarzian derivative, the chain rule
and \(b_2=1+i\Im(v)\mathcal H''(v)/\mathcal H'(v)\) give
\[
 \Im\frac{G''}{G'}=\frac{\cos\alpha-B_2}{d\sin\alpha},\qquad
 \Re\mathfrak S G=-\frac1{2d^2}
             -\frac{3B_3}{2d^2\sin^2\alpha}.
\]
Since
\(3B_3/2+(\cos\alpha-B_2)^2/2\le5/2+|B_2|-B_2^2/4\le7/2\)
and \(d\sin(\pi/d)>3.1412\), we have
\begin{equation}\label{green17:rschwarz}
 \Re\mathfrak S G-\tfrac12(\Im(G''/G'))^2
 \ge-\frac1{2d^2}-\frac7{2d^2\sin^2(\pi/d)}>-.355.
\end{equation}
The empty history is affine and satisfies the same inequality.

For any finite positive sum of the squared moduli \(|G'|^2\),
let \(w\) be its power \(-1/4\), restricted to the real axis.
Use the terms of the sum divided by the sum itself as probability
weights. Twice differentiating gives
\[
 \frac{w''}{w}
 =-\frac12\mathbb E\left[\Re\mathfrak S G
          -\frac12(\Im(G''/G'))^2\right]
      -\frac54\operatorname{Var}(\Re(G''/G'))
 \le .1775<.422^2 .
\]
First take finite partial sums for each \(N\), then let \(N\) tend
to infinity along our subsequence. Indeed, \eqref{green17:fifth}
already holds for the average at times \(0,\ldots,N-1\) with
\(\sigma_{5,N}\). On compact subsets of \(|\Im\tau|<\pi\), the
coordinate \(z=\tanh((\tau-\log|\chi(\omega)|)/4)\) stays in a
compact subdisc. The mass bound, Koebe distortion and Cauchy's
formula give local uniform convergence of the polarised kernels
and their derivatives in both limits. This passes the inequality
to \(w(\tau):=p(-e^\tau)^{-1/4}\).
Positivity follows from the lower Koebe bound and the nonzero row mass.
On an interval of length \(L\) the endpoint values of \(w\) agree.
Comparison with the solution of \(w''=.422^2 w\) with these endpoint
values gives, for \(0\le b\le A\le L/2\),
\begin{equation}\label{green17:rperiod}
 \frac{p(-e^{\tau\pm b})}{p(-e^\tau)}
 \le\left(\frac{\cosh(.422 L/2)}
                {\cosh(.422(L/2-A))}\right)^4 .
\end{equation}
Indeed a negative interior minimum of the difference from that solution
would contradict the differential inequality. The comparison uses
periodicity after summing the histories.

For the vertical displacement \(i\gamma\), write
\(r_0:=\tan(|\gamma|/4)\). The map \(4\operatorname{arctanh}z\)
sends the disc onto \(|\Im\tau|<\pi\).
Normalise each history at \(\tau\) in this disc.
By the coefficient theorem for univalent functions~\cite{dB},
the positive majorant for its normalised derivative is
\(\sum_{j\ge1}j^2r_0^{j-1}=(1+r_0)/(1-r_0)^3\).
Averaging the squared moduli at \(ir_0\) and \(-ir_0\) cancels the
cross terms between the even and odd powers.
Bounding the two resulting squares separately, and using the inverse
coordinate derivative and symmetry of \(p\), gives
\begin{equation}\label{green17:rvertical}
 \frac{p(-e^{\tau+i\gamma})}{p(-e^\tau)}
 \le(1+r_0^2)^2
        \frac{(1+r_0)^8+(1-r_0)^8}{2(1-r_0^2)^6}
 \le 1+\frac94\tan^2\gamma\qquad (|\gamma|<\pi/2).
\end{equation}
For the last step, in the variable \(v_0:=\tan^2(\gamma/2)\) the
middle expression is \(1+9v_0+16v_0^2+8v_0^3\), at most
\(1+9v_0/(1-v_0)^2\).

\subsubsection*{The fifth integral}

On the positive support in~\eqref{green17:rrect},
\[
 \chi(x)=sU_+(-\rho-i\theta),\qquad \chi(\omega)=sU_+(-(L-a)).
\]
Let \(z_1:=Z(\rho+i\theta)\).
Integrating \(Z'-1\) as before and using~\eqref{green17:rwindow}
and~\eqref{green17:rder} gives
\[
 \begin{gathered}
 |z_1-(\rho+i\theta)|<.00005,\quad
 .84995<\Re z_1<1.191,\quad |z_1|<1.30,\\
 T_1:=\frac{\Im z_1}{\Re z_1}\le\frac{\theta}{\rho}
                     \le\frac{Y/r}{.85\cdot1.141}.
 \end{gathered}
\]
The weight \(|1-\xi z_1|^{-2}\) is at least one and its derivative
in \(\xi\) lies between \(0\) and \(5\), since
\(2\Re z_1/(1-.0634\Re z_1)^4<5\).
Thus \(m_\xi\le m(-z_1)\le m_\xi+5v_\xi<.031\).
Also \(|Z'(\rho+i\theta)|\le1\) because \(\rho>\theta\).
Applying the calculation of~\eqref{green17:rder} at \(-z_1\)
gives
\[
 \left|\frac{x\chi'(x)}{\chi(x)}\right|
 \le\frac1{|z_1|(1-.031\Re z_1)},\qquad
 \left|\tan\arg(-\chi(x))\right|
 \le\frac{T_1}{1-.031\Re z_1(1+T_1^2)}\le1.049T_1 .
\]
Here \(\Re(-\chi(x))>0\), since
\(\Re z_1-m(-z_1)|z_1|^2>0\).
At the reference point \(Z(L-a)\ge .99994(L-a)\).
Cauchy--Schwarz followed by Jensen's inequality for
\((1-\xi Z(L-a))^{-1}\) yields
\[
 \left|\frac{\chi(\omega)}{\omega\chi'(\omega)}\right|
 \le d\sinh((L-a)/d)(1-m_\xi Z(L-a))
 \le 1.00010\cdot.709L ,
\]
using \(\sinh(.0243)/.0243<1.00010\).

To bound the horizontal displacement, use~\eqref{green17:rvariance}
at \(-z_1\) and \(-Z(L-a)\). Since \(|1-m_\xi z_1|\le1\),
\[
 \begin{aligned}
 \frac{|\chi(x)|}{s^2cC}
 &\ge |z_1|
 \left(1-\frac{v_\xi |z_1|^2}
 {(1-m_\xi\Re z_1)(1-.0634\Re z_1)}\right)>.849,\\
 \frac{|\chi(x)|}{s^2cC}
 &\le \frac{|z_1|}{1-.0634\Re z_1}<1.5,\qquad
 3<\frac{|\chi(\omega)|}{s^2cC}<3.63 .
 \end{aligned}
\]
The last lower bound follows from \(Z(L-a)>3\), and the upper bound
is the last line of~\eqref{green17:rscalars}.
The horizontal displacement is at most \(\log(3.63/.849)<1.46\).
The right side of~\eqref{green17:rperiod} increases with \(L\).
It is therefore bounded by
\[
 \left(\frac{\cosh(.422\cdot2.12)}{\cosh(.422\cdot.66)}\right)^4<3.58 .
\]

The angular part of~\eqref{green17:rvertical} combines with the factors
\(|z_1|^{-2}\) and \(|z|^{-2}\) in the two squared logarithmic
derivatives. Indeed
\[
 \frac{1+(9/4)1.049^2 T_1^2}
 {(1+T_1^2)(1+(Y/r)^2)}
 \le1+.64(Y/r)^2 ,
\]
because \(((9/4)1.049^2-1)/(.85\cdot1.141)^2<1.64\).
For fixed \(r>1.70L\) the mean of this last upper bound over
\(0\le Y\le\pi\) is at most \(1+.64\cdot.462^2/3<1.046\).
The remaining factors of the two squared derivatives, including the
normalisation at \(\omega\), are bounded by
\[
 \left(\frac{.712}{.963}\right)^2
      \frac1{v^2(1+.083v)^2\rho^2},\qquad v=r/L .
\]
In fact \(1-.031\cdot1.191>.963\) and
\(.709\cdot1.00010\cdot(1.00016/.9987)(.85/.84995)<.712\).

To use the angular average, first remove the dependence of \(\rho\)
on \(Y\) by taking
\[
 E(\delta):=\max_{.85\le y\le1.19}\frac{(y-\delta)_+}{y^2}.
\]
The maximum is attained at \(2\delta\) projected onto \([.85,1.19]\).
Integrating over the three resulting intervals gives
\[
 \begin{aligned}
 \int_0^{1.19}E(\delta)\,d\delta
 &=\frac12+\frac14\log\frac{1.19}{.85}<.585,\\
 \int_0^{1.19}\delta E(\delta)\,d\delta
 &=\frac{5\cdot1.19-.85}{24}<.213 .
 \end{aligned}
\]
We can now use the full angular interval in the positive majorant.
By~\eqref{green17:rchord}, the integral~\eqref{green17:rrect}
for Chart \(5\), divided by \(u_5(\omega)\), is at most
\[
 \frac{2\cdot3.142}{4.01}
 \left(\frac{.712}{.963}\right)^2
 \cdot3.58\cdot1.046\cdot
 \bigl(.184\cdot.585+.069\cdot.213\bigr)<.392439 .
\]

\begin{lemma}\label{green17:realcolumns}
For every even \(d\ge130\) the admissible region outside
\(\Omega\) satisfies
\begin{equation}\label{green17:realbound}
 \frac2L\int_{\mathcal D\setminus\Omega}
     t_+|\Phi'|^2 u(x(q))\,dX\,dY
 \le .42\,u(\omega).
\end{equation}
\end{lemma}
\begin{proof}
The four estimates for~\eqref{green17:rrect} apply to the positive
part itself. Their respective coefficients
\(.147,.30429,.19257,.392439\) are all below \(.42\).
Sum them with their corresponding centre masses
\(u_j(\omega)=\sigma_j(\mathcal S)\) and use~\eqref{green17:density}.
\end{proof}

\section{The boundary formula for the drift}\label{root:green}
\subsection{Green's identity and the right endpoint}
\label{green17:ends}

The area integral in \eqref{green17:integral} has a harmonic weight
\(t=\Re\Phi-X\).  For each chart in \eqref{green17:density} the
remaining factor is a Laplacian.  To apply Green's identity we need the
real traces of the charts and the limit of \(x(q)=\kappa(e^{q/d})\)
at the right end of the strip.  The latter contributes a positive
boundary term.

Write \(c:=I(0)\), so \(\omega=sc\).
For the two vertical sides use the translated coordinates
\(z:=q+2L\) and \(z:=q-i\pi d\), respectively, and write
\[
 x_+(z):=\kappa(\lambda^2e^{z/d}),\qquad
 x_-(z):=\kappa(-e^{z/d}).
\]
The vertical segments in these coordinates run from \(0\) to
\(i\pi\) and from \(0\) to \(-i\pi\).

\begin{lemma}\label{green17:verticalslits}
Both \(x_+\) and \(x_-\) are univalent on
\[
 \{z:|\Im z|<\pi d\}\setminus[5.25,\infty)
\]
and take values in the common chart domain \(\mathcal D_*\)
of Lemma~\ref{green17:slits}.
\end{lemma}
\begin{proof}
By Lemma~\ref{model17:scales}, \(4.01<L<4.238\), \(h/s>4.45\)
and \(.37789<c<.40101\).  Thus \(2L+\log h=L+\log(h/s)>5.25\).
Equation \eqref{model17:inverse} at \(-\lambda^2\) gives \(I(h^{1/d})=s\).
For real \(X<5.25\) we obtain
\[
 s^2=\kappa(h^{1/d})<x_+(X)<\omega .
\]
Also \(2L-5.25>-\log c\), so
\[
 I(\lambda^2e^{X/d})>I(\lambda^2e^{5.25/d})
       >I(c^{1/d})=\omega>s^4 .
\]
Applying the inverse equation at \(-e^{X/d}\) now gives
\[
 \omega<x_-(X)=I\big(I(\lambda^2 e^{X/d})^{1/d}\big)
            < I(\lambda^4)=h .
\]
All real arguments of \(\kappa\) here belong to its real gap
\((-\lambda^{-2},\lambda^{-4})\).  For nonreal \(z\) in the
strip the arguments are nonreal and so are their images.  The
exponential is one-to-one on this strip after division of the
variable by \(d\), and \(\kappa\) is univalent on its slit domain.
\end{proof}

It follows that \(\operatorname{Log}x_\pm\) and \(p_j(x_\pm)\)
are holomorphic on the indicated slit strip.  At every point of
either segment the open disc of radius \(5.25\) lies in this strip.
Since \(x_\pm\) omit zero, Koebe's quarter theorem gives
\(\lvert x_\pm'/x_\pm\rvert\le4/5.25\) there.  The real anchors
lie in \((s^2,h)\subset(0,1)\), so on both segments
\begin{equation}\label{green17:vertical-log}
 \bigl|\log|x_\pm|\bigr|\le 2L+4\pi/5.25<11 .
\end{equation}

\subsubsection*{The endpoint in the lower half-plane}

Recall from \eqref{green17:psi} that \(\psi(x)=I((x/s)^{1/d})\).
One application of \(\psi\) interchanges half-planes and two
applications advance the argument \(q\) by \(4L\).  The equation
for the endpoint thus involves conjugation.  We also need an enclosure
that retains its precision when the endpoint approaches \(\omega\).

\begin{lemma}\label{green17:endpoint}
For every finite even \(d\ge128\) there is a unique \(x_\infty\)
in the lower half-plane satisfying
\(\psi(x_\infty)=\overline{x_\infty}\).  For each such \(d\)
in a parameter interval accepted by the endpoint calculation,
the two complex rectangles returned by \texttt{endpoint491.hpp} contain
\[
 x_\infty \quad\text{and}\quad
 \sqrt d\,\operatorname{Log}(x_\infty/\omega),
\]
respectively.
\end{lemma}
\begin{proof}
We use \(1/d\) as a real parameter \(\varepsilon\) and
\(\lambda^2=e^{-2\varepsilon L}\).  With \(y=-\log c+v\),
the positive endpoint representation \eqref{model17:positivekernel} reads
\begin{equation}\label{green17:positive-end}
 \frac{I(c^{1/d}e^{-v/d})}{\omega}
 =1+\lambda^{-2}\int\frac{Y}{1+rY}\,d\rho_+(r),
 \qquad Y:=\frac{2}{\varepsilon}\tanh\frac{\varepsilon v}{2}.
\end{equation}
In this proof \(Y\) is the kernel argument and \(\rho_+\) is the
law of \(\xi\) in \eqref{model17:positivekernel}.  Its mean satisfies
\(.019\le m<.03\) by \eqref{model17:priorBox} and
Lemma~\ref{model17:scales}.
The support is nonnegative and its upper endpoint is bounded by
\[
 \frac1{4L-\log c}+\frac{4L-\log c}{12d^2}
 <\frac1{4\cdot4.0099+.9}+\frac{21}{12\cdot128^2}<.05915 .
\]
Compress multiplication by \(r\) in \(L^2(\rho_+)\) to the
orthogonal complement of the constants, and let \(\sigma\) be its
spectral measure at \(r-m\).  This compression has spectrum in
\([0,.05915]\).  Its spectral measure has total mass
\(\int(r-m)^2\,d\rho_+(r)\le .05915^2/4<.000901\).
The constant block of multiplication by \(1+rY\) is \(1+mY\)
and the block from the constants to their complement sends \(1\)
to \(Y(r-m)\).  Taking the Schur complement gives
\begin{equation}\label{green17:schur}
 \left(\int\frac{Y}{1+rY}\,d\rho_+(r)\right)^{-1}
 =\frac1Y+m-K(Y),\qquad
 K(Y):=\int\frac{Y}{1+rY}\,d\sigma(r)
\end{equation}
for \(0<|Y|<1/.05915\).

We seek \(x_\infty=\omega e^{\bar\zeta}\) with
\[
 \zeta:=\varepsilon a_\infty+i\theta,\qquad
 \theta:=\sqrt{\varepsilon(N_\infty-\varepsilon a_\infty^2)},
 \qquad
 18\le a_\infty\le32,\quad74\le N_\infty\le110 .
\]
Throughout the rectangle,
\(N_\infty-\varepsilon a_\infty^2\ge66\) and
\(|\zeta|^2=\varepsilon N_\infty<.86\).  Hence \(0<\theta<1\)
and the principal root in \(\psi\) gives \(v=-\bar\zeta\) in
\eqref{green17:positive-end}.  The identity extends to these \(v\)
by analyticity along the segment from \(0\) to \(v\).  Indeed
\(\Re(-\log c+v)>0\), the argument of \(I\) stays in the unit disc,
and \(|Y|<.93\) along the segment by the estimate below.
By \eqref{green17:schur} the required equation is
\[
 \frac1{e^\zeta-1}=\lambda^2\left(\frac1Y+m-K(Y)\right).
\]
To separate the poles define
\[
 C(z):=\tfrac12\coth(z/2)-1/z,\qquad C(0):=0,\qquad
 M_\infty:=C(\zeta)+\lambda^2\big(K(Y)-\varepsilon C(\varepsilon v)\big).
\]
Since \(1/Y=1/v+\varepsilon C(\varepsilon v)\), the equation becomes
\[
 \frac{(1+\lambda^2)a_\infty}{N_\infty}
 -i\theta\,\frac{1-\lambda^2}{\varepsilon N_\infty}
 =\tfrac12+\lambda^2m-M_\infty .
\]
After division by \(\theta\), the imaginary part determines the
first coordinate of the map.  Substitution in the real part gives
the second.  The map is
\begin{equation}\label{green17:end-map}
 \widetilde N_\infty:=
 \frac{(1-\lambda^2)/\varepsilon}{\Im M_\infty/\theta},
 \qquad
 \widetilde a_\infty:=
 \frac{\widetilde N_\infty}{1+\lambda^2}
 \big(\tfrac12+\lambda^2 m-\Re M_\infty\big).
\end{equation}

We first show that this map takes the rectangle into its interior.
For \(\mathcal J(u):=\sum_{k\ge0}u^k/(2k+1)!\) one has
\[
 C(z)=\frac{z\mathcal J'(z^2/4)}{2\mathcal J(z^2/4)},\qquad
 \mathcal J'(u)-\mathcal J(u)/6
 =-\sum_{k\ge1}\frac{k u^k}{3(2k+3)(2k+1)!}.
\]
On \(|u|\le.215\) the first series gives
\(|\mathcal J|>.963\) and \(|\mathcal J'|<.171\).
In the last series keep the linear term and bound the coefficients
for \(k\ge2\) by \(1/(3(2k+1)!)\).  The series and its derivative
then have respective upper bounds
\[
 \frac{.215}{90}+\frac{.215^2}{360(1-.215/42)}<.00252,
 \qquad
 \frac1{90}+\frac{2\cdot.215}{360(1-1.5\cdot.215/42)}<.01234 .
\]
Substitution and differentiation give
\[
 |C(z)-z/12|\le .00131|z|,
 \qquad |C'(z)-1/12|<.0043
 \quad (|z|^2\le.86).
\]
For \(|v|^2\le.86\), both \(\mathcal J(\varepsilon^2v^2/4)\)
and \(\cosh(\varepsilon v/2)\) differ from \(1\) by less than
\(10^{-5}\), by their power series.  Multiplying their quotient by
\(v\) gives \(|Y|<.93\), and
\(|dY/dv|=|1-\varepsilon^2Y^2/4|<1.000014\).  Hence
\[
 |K(Y)|\le\frac{.000901\cdot.93}{1-.06\cdot.93}<.0011,
 \qquad
 \left|\frac{dK(Y)}{dv}\right|
 \le\frac{.000901\cdot1.000014}{(1-.06\cdot.93)^2}<.0011 .
\]
Both \(\varepsilon C(\varepsilon v)\) and its derivative have modulus
below \(10^{-5}\).  Using \(\Re\zeta\le.25\) for the real part
and integrating the derivative bounds vertically from the real axis
for the imaginary part gives
\[
 |\Re M_\infty|<.024,\qquad
 \left|\frac{\Im M_\infty}{\theta}-\frac1{12}\right|<.00541 .
\]
Since \(4.0099<L<4.2381\), we have
\(\lambda^2>.935\) and
\(7.75<2L(1-.0663/2)\le(1-\lambda^2)/\varepsilon<8.477\).
Thus \eqref{green17:end-map} is continuous and gives
\(87<\widetilde N_\infty<109\) and
\(20<\widetilde a_\infty<32\).
Brouwer's fixed point theorem gives the desired solution.

The map \(\psi^2\) is a holomorphic self-map of the lower half-plane
fixing this point, since \(\psi\) commutes with conjugation.
At the real fixed point \(\omega\),
\eqref{green17:positive-end} gives \(\psi'(\omega)=-\lambda^{-2}\).
In particular \((\psi^2)'(\omega)=\lambda^{-4}>1\).
An automorphism fixing an interior point and a boundary point would
be the identity.  Schwarz's lemma in a disc coordinate centred at
\(x_\infty\) therefore gives uniqueness.

\smallskip
\noindent\emph{Moments needed for the enclosure.}
Write \(\mathfrak q(w):=\ell(c(1+w))+\log c\) for the normalised
profile of Section~\ref{model17:prior}, using a different letter from
the strip variable \(q\).  Its constant and linear coefficients are
\(0,\lambda^2\).  For \(E\) in \eqref{model17:central} the profile
\(\mathfrak q_*(w):=E(c_*(1+w))+\log c_*\) has the corresponding
normalisation with \(L_*\) in place of \(L\).  We claim that
\begin{equation}\label{green17:jet}
 \big|[w^j](\mathfrak q-\mathfrak q_*)\big|
 <2.6\cdot10^{-10}\qquad(2\le j\le5).
\end{equation}
We estimate the derivative through degree four.  Let \(Q\) be
minus one half of the Schwarzian derivative of \(\mathfrak q\),
and use a star for the central quantities.
Write \(\Delta\) for actual minus central values in
this estimate.  In the distance \eqref{model17:distance},
Lemma~\ref{model17:solution} gives \(D<2.55\cdot10^{-11}\).
Together with \eqref{model17:realQ} and \eqref{model17:complexQ}
this implies
\[
 \begin{aligned}
 |\Delta L|&\le3\cdot10^{-10},&
 |\Delta m|&\le3.6\cdot10^{-11},\\
 \max(|Q|,|Q_*|)&\le.0011,&
 |\Delta Q|&\le9\cdot10^{-12}
                    &&\text{on }[-1,1.7],\\
 \max(|Q|,|Q_*|)&\le.2&&
                    &&\text{on }|w|\le8.6 .
 \end{aligned}
\]
Under \(w=.35+.675(\xi+\xi^{-1})\) the unit circle covers the
real interval, and \(|\xi|=12\) maps inside \(|w|\le8.6\).
The ellipse with \(|\xi|=12^{1/12}\) contains \(|w|\le1/4\).
Indeed the sum of distances to \(-1,1.7\) in that disc is at most
\(2.7\sqrt{1+1/(16\cdot1.7)}\) by Cauchy--Schwarz, less than
\(2.7\cosh((\log12)/12)\).
The three-circles theorem with exponent \(1/12\) gives on this disc
\[
 \max(|Q|,|Q_*|)<.002,\qquad |\Delta Q|<7.2\cdot10^{-11}.
\]

Use the sum of the absolute coefficients as norm in
\(\mathbb C[w]/(w^5)\).  This norm is submultiplicative.
The function \(y:=\sqrt{\lambda^2/\mathfrak q'}\), with \(y(0)=1\),
satisfies \(y''=Qy,\ y'(0)=-\lambda^2m\).  The corresponding
relations hold at the centre.  By Cauchy's estimate the norm of
the operator sending \(f\) to the twice integrated \(Qf\) with
zero initial data is at most
\[
 .002\sum_{i=0}^2\frac{4^i}{(i+1)(i+2)}=.005 .
\]
For the difference of the two operators the bound is
\(1.8\cdot10^{-10}\). Since \(|m|,|m_*|<.03\), we obtain
\[
 \max(\|y\|,\|y_*\|)\le1.03/.995<1.036 .
\]
The estimate \(|\Delta(\lambda^2)|\le|\Delta L|/64<4.7\cdot10^{-12}\)
then gives \(|\Delta y'(0)|<3.62\cdot10^{-11}\).
Subtracting the integral equations gives
\[
 \|\Delta y\|
 \le\frac{3.62\cdot10^{-11}+1.8\cdot10^{-10}\cdot1.036}{.995}
 <2.25\cdot10^{-10}.
\]
Both inverse norms are at most \(1/.964\), by the geometric series
applied to \(1-y\) and \(1-y_*\).  Thus
\[
 \|\Delta\mathfrak q'\|
 \le\frac{4.7\cdot10^{-12}}{.964^2}
     +\frac{2\cdot2.25\cdot10^{-10}}{.964^3}<5.2\cdot10^{-10}.
\]
Integrating the coefficients of degrees one to four proves
\eqref{green17:jet}.

The coefficient array in \texttt{green\_coeff.hpp} represents
the derivative \(E'\) after the quadratic correction in the model
construction.  The endpoint routine integrates each monomial, then
substitutes \(c_*(1+w)\) using an interval containing both \(c_*\)
and \(c\).  The enclosures of \(L\) and \(c\) enlarge the respective
central intervals by \(2.2\cdot10^{-11}\) and \(1.54\cdot10^{-12}\),
by \eqref{model17:complexL} and \eqref{model17:complexc}.
The routine inserts the exact constant and linear terms
\(0,\lambda^2\) and enlarges each
of the next four coefficients by \(5\cdot10^{-10}\).  By
\eqref{green17:jet} these intervals contain the coefficients of
the true profile.

For \(T(w):=2\tanh(\varepsilon\mathfrak q(w)/2)/\varepsilon\),
the inverse relation in \eqref{green17:positive-end} gives
\[
 T(w)\big(1-\lambda^2mw+\lambda^2 w K(T(w))\big)=\lambda^2w .
\]
Modulo \(w^6\) we have
\[
 T=\mathfrak q-\varepsilon^2\mathfrak q^3/12
                    +\varepsilon^4\mathfrak q^5/120 .
\]
Write \(T_j:=[w^j]T(w)\) and \(s_j:=\int r^j\,d\sigma(r)\).
Comparing coefficients gives the formulas used by \texttt{Moments}.
\begin{align*}
 m&=T_2/\lambda^4,\\
 s_0&=(mT_2-T_3/\lambda^2)/\lambda^4,\\
 s_1&=(T_4/\lambda^2-mT_3+2\lambda^2T_2s_0)/\lambda^6,\\
 s_2&=\big(mT_4-T_5/\lambda^2-s_0(2\lambda^2T_3+T_2^2)
                         +3\lambda^4 T_2s_1\big)/\lambda^8 .
\end{align*}
The bounds on the mean, support and variance justify intersecting
these intervals with \([.019,.04001]\), \([0,.000901]\),
\([0,.06001\sup s_0]\) and \([0,.06001\sup s_1]\), where the
suprema are the preceding interval upper endpoints.  The nearest
binary64 value of \(.019\) is below the exact decimal.

\smallskip
\noindent\emph{Iteration with interval bounds.}
To evaluate \eqref{green17:end-map} even on intervals meeting
\(\varepsilon=0\), store a complex value as \(A+i\theta B\).
The product of \((A,B)\) and \((D,E)\) is
\((AD-\theta^2BE,AE+BD)\).  Division multiplies by the conjugate
and divides by \(D^2+\theta^2 E^2\).  In particular the second
component of \(M_\infty\) gives \(\Im M_\infty/\theta\) directly,
including its continuous value at \(\theta=0\).

For \(u=z^2/4\) the routine checks \(|u|<.4\) and
\(|\Im u|/\theta<.3\).  It retains terms through \(k=10\)
in \(\mathcal J(u)\) and \(\cosh\sqrt u\) and differentiates
the truncated series for \(\mathcal J\).
The two components of \(u^k\) have absolute bounds
\(.4^k\) and \(.3k\cdot.4^{k-1}\), by factoring
\(u^k-\bar u^k\).  In each series the first omitted term in
either component has bound \(3.4\cdot10^{-25}\), using the
same bounds for \(ku^{k-1}/(2k+1)!\) in the derivative.
The successive majorants have ratio below \(.002\).  The routine
enlarges both components by \(10^{-19}\).  In
\((1-\lambda^2)/\varepsilon\) it evaluates
\[
 2L\left(\sum_{j=0}^{10}\frac{(-2\varepsilon L)^j}{(j+1)!}
                         +\delta\right),
 \qquad |\delta|\le .0663^{11}/12!<10^{-18}.
\]

For \(K\), set \(z:=Y/(1+.03Y)\).  The routine checks
\(|z|^2<1.4399\) and \(|\Im z|/\theta<1.15\).  Expanding
\(z/(1+(r-.03)z)\) gives the retained polynomial
\[
 s_0 z-(s_1-.03s_0)z^2+(s_2-.06s_1+.0009s_0)z^3.
\]
Since \(|r-.03|<.0305\), the absolute remainders in the
two components are bounded respectively by
\[
 .000901\cdot1.2\sum_{n\ge3}(.0305\cdot1.2)^n
       <5.51\cdot10^{-8},\qquad
 1.15\cdot.000901\sum_{n\ge3}(n+1)(.0305\cdot1.2)^n
       <2.14\cdot10^{-7}.
\]
Thus the enlargement by \(3\cdot10^{-7}\) in each component
includes the omitted terms.

Starting with the stated rectangle in \((N_\infty,a_\infty)\),
each of the fourteen steps takes its intersection with the interval
image under \eqref{green17:end-map}.  The routine tests positivity
of \(N_\infty-\varepsilon a_\infty^2\) and of the second component
of \(M_\infty\), and requires the first image to lie strictly inside
the initial rectangle.  Each intersection retains the fixed point.
The output uses the lower half-plane sign,
\begin{equation}\label{green17:end-scaled}
 \sqrt d\,\operatorname{Log}(x_\infty/\omega)
 =\sqrt\varepsilon\,a_\infty
        -i\sqrt{N_\infty-\varepsilon a_\infty^2}.
\end{equation}
Multiplying by \(\sqrt\varepsilon\), exponentiating and multiplying
by \(\omega\) recovers the first output.  At \(\varepsilon=0\)
the normalised imaginary component of \(M_\infty\) is \(1/12+s_0\)
and the real component is zero.  The formulas then give
\(N_\infty=2L/(1/12+s_0)\) and the scaled value
\(-i\sqrt{N_\infty}\).  All interval operations therefore apply
also to the finite degrees in the interval adjacent to zero.
\end{proof}

\subsubsection*{The limiting boundary integral}

The inverse equation gives
\[
 \psi(\kappa(v))=\kappa(-v/\lambda^2),\qquad
 x(q+4L)=\psi^2(x(q)).
\]
The first identity extends from a neighbourhood of zero to each
open half-plane.  To quantify convergence in the second, conjugate
\(\psi^2\) to a disc map fixing zero as in the proof of
Lemma~\ref{green17:endpoint}.  The quotient of this map by the disc
coordinate, with the removable value at zero, has maximum modulus
strictly less than one on each closed concentric subdisk.
Enlarge \(0\le X\le4L,\ \pi\le Y\le\pi d-\pi\) slightly within
\(0<Y<\pi d\).  Its image under \(x\) is compact in the lower
half-plane.  The disc estimate on the enlarged rectangle and
Cauchy's estimate on the original one give some \(\eta_d>0\) with
\begin{equation}\label{green17:right-convergence}
 |x(q)-x_\infty|+|x'(q)|=O_d(e^{-\eta_d X})
 \qquad(X\ge0,\ \pi\le Y\le\pi d-\pi).
\end{equation}
The same proof on every closed angular subsector of the upper
half-plane gives the nontangential limit \(x_\infty\) of \(\kappa\)
at infinity.  At the left end, analyticity at zero gives
\(|x(q)-\omega|+|x'(q)|=O_d(e^{X/d})\) uniformly in \(0\le Y\le\pi d\).

Fix a chart and a normalised univalent function \(b\) in
\eqref{green17:density}.  Pair it with \(b^*\) and put
\begin{equation}\label{green17:potential}
 W(q):=\frac{|b(p_j(x(q)))|^2+|b^*(p_j(x(q)))|^2}
                   {2|g_j(\omega)|^2}.
\end{equation}
Let \(W(\infty)\) denote the same expression evaluated at
\(x_\infty\).  The chain rule and
\(\Delta|f|^2=4|f'|^2\) for holomorphic \(f\) give
\[
 \frac{\Delta W}{4}
 =|\Phi'|^2\left|\frac{g_j(x)}{g_j(\omega)}\right|^2
     \frac{|b'(p_j(x))|^2+|(b^*)'(p_j(x))|^2}{2}.
\]
Conjugation invariance of \(\sigma_j\) thus recovers the integrand
of \eqref{green17:integral} after multiplication by \(2t/L\),
integration against \(\sigma_j\) and summation over the four charts.

Let \(\Gamma_\Omega\) consist of the following four pieces of the
boundary of \(\Omega\) in \eqref{green17:omega}, with the outward
unit normal \(n\) written as a complex number.
\[
 \begin{array}{ccc}
 \text{line}&\text{range}&n\\ \hline
 X=-2L&0<Y<\pi&1\\
 X=0&\pi d-\pi<Y<\pi d&1\\
 Y=\pi&-2L<X<\infty&-i\\
 Y=\pi d-\pi&0<X<\infty&i
 \end{array}
\]
The contribution of this pair to the integral over \(\Omega\) is
\begin{equation}\label{green17:boundary}
 \frac{1}{2L}\int_{\Omega}t\,\Delta W\,dA(q)
 =
 \frac{1}{2L}\int_{\Gamma_\Omega}
           (t\,\partial_n W-W\,\partial_n t)\,d\ell
 +\frac{\pi(d-2)}{2L}W(\infty).
\end{equation}

To prove the identity, truncate at both ends and apply Green's
second identity, using \(\Delta t=0\).  The common sides of adjacent
rectangles cancel.  Lemma~\ref{green17:verticalslits} gives real
analytic continuation on the two real sides \(Y=0,\pi d\).
Reflection across each side interchanges the two terms in \(W\)
and leaves \(t\) unchanged.  Thus both normal derivatives vanish.

For fixed \(d\), the image of the closed region with its two limiting
values adjoined is compact in \(\mathcal D_*\), by the end estimates,
the real-side inequalities and the half-plane property in the interior.
Compactness of \(\mathcal S\) gives uniform bounds for all the
functions and their derivatives on the resulting compact subsets
of the four discs.  As \(b(0)=0\), at the left end
\[
 |W|+|\nabla W|+|\Delta W|=O_d(e^{2X/d}).
\]
At the right end, \eqref{green17:right-convergence} gives
\[
 |W-W(\infty)|+|\nabla W|=O_d(e^{-\eta_d X}),\qquad
 |\Delta W|=O_d(e^{-2\eta_d X}).
\]
Since \(t=O_d(1+|X|)\) and
\(\partial_n t=\Re(n(\Phi'-1))\), the left vertical integral
vanishes in the limit.  On the two rightward rays,
\(\partial_n t=O_d(e^{-\eta_d X})\).
The area and ray integrals converge absolutely with bounds
independent of \(b\), which justifies integration against the finite
measures \(\sigma_j\).  On the right vertical segment \(n=1\),
and uniformly in \(Y\) we have
\[
 \lim_{X\to\infty}\partial_n t=-1,\qquad
 \lim_{X\to\infty}t\,\partial_n W=0 .
\]
Its length is \(\pi(d-2)\), giving the positive term in
\eqref{green17:boundary}.

\subsubsection*{The two horizontal rays}

Take as initial segments \(-2L\le X\le0\) on the lines
\(Y=\pi\) and \(Y=\pi d-\pi\).  The exponential arguments of
\(\kappa\) are \(e^{(X+i\pi)/d}\) and \(-e^{(X-i\pi)/d}\),
both in the upper half-plane.  For \(k\ge0\),
\[
 \psi^k(x(q))
 =\kappa\big((-1)^k e^{(q+2kL)/d}\big).
\]
For odd \(k\) the factor \((-1)^k\) adds \(\pi d\) to the ordinate.
Conjugation carries the image back to the lower half-plane, changing
the strip coordinate to \(\bar q+2kL+i\pi d\) modulo \(2\pi i d\).
This interchanges the two rays.  The physical normal on
the other ray is the conjugate of the initial normal.  Reflection
of the paired potential therefore allows the use of the initial
normal at every step.  In the original strip coordinate the weight
is \(\log|\psi^k(x(q))|-X-2kL\).

Take \(N:=380\).  The lower initial segment contributes for
\(0\le k<N\), the upper one for \(1\le k<N\).  Each \(1\le k<N\)
covers both rays
once over \(2L(k-1)<X<2Lk\).  The two half-segments are parametrised by
\(X=2L(k+(v+2l-3)/4)\), \(l=0,1\), \(-1<v<1\).  Their normalised
length element is \(dv/4\), while the two vertical segments use
\(\pi\,dv/(4L)\).  Retain both vertical segments, the rays up to
their common cutoff and the term at infinity.
By \eqref{green17:rows}, \(758L>758\cdot4.01=3039.58\).
The separate interval evaluations of \(L\) in
Section~\ref{high17:coverage} give \(758L>3042\).
Define
\begin{equation}\label{green17:cutoff}
 \begin{aligned}
 R&:=2L(N-1)=758L>3000,\\
 J_j(b)&:=\frac{1}{2L}\int_{\Gamma_\Omega\cap\{X\le R\}}
     (t\,\partial_n W-W\,\partial_n t)\,d\ell
        +\frac{\pi(d-2)}{2L}W(\infty).
 \end{aligned}
\end{equation}
The difference between \eqref{green17:boundary} and \(J_j(b)\)
is the sum of the two ray integrals over \(X>R\).

\subsection{Cancellation on the two horizontal rays}\label{green17:tails}

The contraction at the right end of the strip degenerates as the
degree grows.  In particular, a bound for the absolute value of each
normal derivative separately loses the cancellation between the two
rays.  We shall compare their images in a coordinate centred at the
attracting point.  For \(d\ge2000\) it will also be useful to keep
the sign of the quadratic term in the Green integral.

\subsubsection*{The local coordinate and its multiplier}

In the estimates of the tails write
\[
 k:=\lambda^2=e^{-2L/d},\qquad \epsilon:=1-k,\qquad
 \ell:=-\log c,\qquad \beta_{\infty}:=\frac{k(1/2-m_\eta)}{1+k},
\]
where \(\eta\) has law \(\rho_+\) in \eqref{green17:positive-end}.
Thus \(\ell\) is the real parameter \(a\) in
\eqref{green17:rows}.  We make the change of coordinate
\[
 z=\frac{1}{1-x/\omega}-\beta_{\infty},\qquad
 \mathcal L(z):=\frac{1}{1-\psi(x)/\omega}-\beta_{\infty} .
\]
The translation by \(\beta_{\infty}\) makes the constant term at infinity
vanish.  In the strip put
\[
 \widehat T(w):=\frac{1}{1-\kappa(w)/\omega}-\beta_{\infty},\qquad
 \mathcal T(q):=\widehat T(e^{q/d}),\qquad v(q):=\frac1{\mathcal T(q)} .
\]
Then \(\widehat T(-w/k)=\mathcal L(\widehat T(w))\) for nonreal
\(w\), by \eqref{green17:shift}.  The map \(\mathcal T\) is univalent
on \(0<\Im q<\pi d\) with values in the lower half-plane.  Its limit
on every closed substrip as \(X\) tends to \(+\infty\) is
\[
 \zeta:=\frac{1}{1-x_\infty/\omega}-\beta_{\infty}=p_*-iy_*,\qquad y_*>0 ,
 \qquad \mathcal L(\zeta)=\bar\zeta .
\]
The limit follows from \eqref{green17:right-convergence} and its proof.
Since \(\mathcal T(q+4L)=\mathcal L^{\circ2}(\mathcal T(q))\),
univalence excludes the value \(\zeta\) at any finite point of the strip.

\begin{lemma}\label{green17:modelinput}
We have
\[
 k>.938,\qquad .2235<\beta_{\infty}<.2389,\qquad
 0<\delta:=-\log\big(\kappa(k^2)/\omega\big)<1.7286 .
\]
There are finite positive measures \(\sigma,\widehat\sigma\) with
\begin{equation}\label{green17:localmeasure}
 \mathcal L(z)=-kz+\int_{[-.24,.78]}\frac{d\sigma(t)}{z-t},\qquad
 \mathcal L^{\circ2}(z)=k^2z-\int_{[-1,1]}\frac{d\widehat\sigma(t)}{z-t}.
\end{equation}
Writing \(m_j:=\int t^j\,d\sigma(t)\), we have
\[
 .07816<m_0<.08425,\qquad m_0\ge\frac{k(1-d^{-2})}{12},
 \qquad .260<\frac{m_1}{m_0}<.2765,\qquad
 \frac{m_2}{m_0}<.145 .
\]
For \(Q_*:=\sqrt{m_0/\epsilon}\) the coordinates of \(\zeta\) satisfy
\begin{equation}\label{green17:height}
 \begin{gathered}
  |p_*|<.015,\qquad |p_*|/Q_*<.014,\qquad
  .9358<y_*/Q_*\le1,\\
  \frac1{|\zeta|^2}\le\frac{\epsilon}{m_0(1-2\epsilon)}<.952^2,
  \qquad |p_*|/|\zeta|<.0143 .
 \end{gathered}
\end{equation}
For \(d\ge1000\) we have the sharper estimates
\[
 |p_*|<.00169,\quad |p_*|/Q_*<.0006,\quad y_*/Q_* >.991,\qquad
 1/|\zeta|<.325,\quad |p_*|/|\zeta|<.0006 .
\]
Finally, the logarithm of the reciprocal multiplier of
\(\mathcal L^{\circ2}\) at \(\zeta\) satisfies
\begin{equation}\label{green17:multiplier}
 b_*:=-\log|\mathcal L'(\zeta)|^2
 \ \ge\ \frac{4L}{d}\left(2-\frac{\Gamma L}{d}\right),
 \quad
 \Gamma=\begin{cases}7& (130\le d\le1000),\\
                      5.25& (d\ge1000).
         \end{cases}
\end{equation}
Both bounds hold at the common endpoint.
\end{lemma}

\begin{proof}
For \(d\ge134\), \(k>e^{-8.48/134}>.938\).  The last row of
\eqref{green17:rows} gives \(k>e^{-8.04688/130}>.938\) for the
remaining degrees.  Thus \(.228<\beta_{\infty}<.23665\).
The inverse equation gives \(\kappa(h^{1/d})=s^2\), with
\(h=\kappa(k^2)/s=ce^{-\delta}\) and \(0<h<c\).
Taking \(v=\delta\) in \eqref{green17:positive-end} and applying
Jensen's inequality gives
\[
 e^\ell\ge1+\frac{Y}{k(1+m_\eta Y)},\qquad
 Y=2d\tanh\frac{\delta}{2d}
 \le\frac{k(e^\ell-1)}{1-km_\eta(e^\ell-1)}<1.725 .
\]
Here \(\ell<.973\) and \(m_\eta<.0277\), so
\(\delta\le260\operatorname{arctanh}(1.725/260)<1.7286\).

The real M\"obius change above conjugates \(\psi\) to a univalent
map interchanging the two half-planes.  On the real interval
\(0<x/\omega<e^{4L+\ell}\), the equation \(\psi(x)=\omega\)
has just the solution \(x=\omega\).  Consequently the representing
measure for the Herglotz function \(-\mathcal L\) is supported in
\[
 [-\beta_{\infty}-(e^{4L+\ell}-1)^{-1},1-\beta_{\infty}]\subset[-.24,.78].
\]
To compute the coefficients at infinity, set
\(u:=2d\tanh(\operatorname{Log}(x/\omega)/(2d))\).  By
\eqref{green17:positive-end},
\[
 \mathcal L(z)=\frac{k}{u\,\mathbb E_\eta(1-u\eta)^{-1}}-\beta_{\infty} .
\]
The identity
\(\operatorname{Log}(x/\omega)=-2\operatorname{arctanh}
 (1/(2z+2\beta_{\infty}-1))\) gives
\[
 \frac1u=-(z+\beta_{\infty}-\tfrac12)
 +\frac{1-d^{-2}}{12(z+\beta_{\infty}-\tfrac12)}
 +\frac{1/180-1/(144d^2)+1/(720d^4)}{(z+\beta_{\infty}-\tfrac12)^3}
 +O(z^{-5}).
\]
The constant in \(\mathcal L\) is \(k(1/2-\beta_{\infty}-m_\eta)-\beta_{\infty}=0\).
Expanding the reciprocal expectation gives the first formula of
\eqref{green17:localmeasure} with
\begin{equation}\label{green17:localmoments}
 \begin{aligned}
 m_0&=k\big((1-d^{-2})/12+v_\eta\big),\\
 m_1&=(1/2-\beta_{\infty})m_0-k\mathbb E_\eta[\eta(\eta-m_\eta)^2],\\
 m_2&=(1/2-\beta_{\infty})^2m_0
      -2(1/2-\beta_{\infty})k\mathbb E_\eta[\eta(\eta-m_\eta)^2]\\
    &\quad+k\left(\frac1{180}-\frac1{144d^2}+\frac1{720d^4}
                 +\frac{1-d^{-2}}{12}v_\eta
                 +\mathbb E_\eta[\eta^2(\eta-m_\eta)^2]-v_\eta^2\right).
 \end{aligned}
\end{equation}
Here \(0\le\eta<.06\) by the support estimate following
\eqref{green17:positive-end}.  With \(v_\eta<.00025\) we get
\[
 .08332<m_0/k<.083584,\quad
  .26335-\frac{.06\cdot.00025}{.08332}<m_1/m_0<.272,
\]
and
\[
 m_2/k<.272^2\cdot.083584+1/180+.00025(1/12+.06^2)<.01177 .
\]
These imply the stated moment bounds, using the exact lower bound
\(m_0\ge k(1-d^{-2})/12\) for the first one.
The inequalities \(\mathcal L(-1)\ge k-m_0/.76>.78\) and
\(\mathcal L(1)\le-k+m_0/.22<-.24\), and monotonicity beyond
these points, put the support for the second iterate in \([-1,1]\).
Its linear and constant terms follow by composition. This proves
\eqref{green17:localmeasure}.

Taking imaginary and real parts at \(\zeta\) gives
\begin{equation}\label{green17:fixedheight}
 \epsilon=\int\frac{d\sigma(t)}{(p_*-t)^2+y_*^2},\qquad
 2kp_*=-\int\frac{t\,d\sigma(t)}{(p_*-t)^2+y_*^2}.
\end{equation}
In particular \(|p_*|\le.78\epsilon/(2k)<.026\).  Write
\(E:=m_0^{-1}\int(p_*-t)^2\,d\sigma(t)\).  Then
\(E<.145+2\cdot.026\cdot.2765+.026^2<.172\).
Jensen's inequality in the first integral and Cauchy--Schwarz
in the second give
\[
 Q_*^2-E\le y_*^2\le Q_*^2,\qquad
 |p_*|\le\frac{\sqrt{m_0m_2}}{2ky_*^2}
 \le\frac{\epsilon\sqrt{.145}}{2k(1-.172\epsilon/m_0)}<.015 .
\]
Reinsertion gives \(E<.15352<2m_0\) and hence
\eqref{green17:height}.  For \(d\ge1000\) we have
\(k>e^{-.00848}>.99155,\ \epsilon<.00845,\ m_0>.08261\).
The same inequalities give \(|p_*|<.00169\), then
\(E/m_0<(.145+2\cdot.00169\cdot.2765+.00169^2)/.08261<1.767\).
The sharper bounds follow.

For \(r=(p_*-t)^2\), the functions
\(r/(y_*^2+r)\) and \(1/(y_*^2+r)\) are respectively increasing
and decreasing, so their covariance is nonpositive.  The first
is concave.  Thus
\[
 \int\frac{r\,d\sigma(t)}{(y_*^2+r)^2}
 \le \frac{\epsilon E}{y_*^2+E}\le\epsilon^2 E/m_0 .
\]
The integral of \((\zeta-t)^{-2}\) against \(\sigma\) has modulus
at most \(\epsilon\) and real part at most \(2\epsilon^2 E/m_0-\epsilon\).
In particular \(|\mathcal L'(\zeta)|\ge k-\epsilon\), and expansion
of the squared modulus gives
\[
 (1-2\epsilon)^2\le|\mathcal L'(\zeta)|^2
 \le (k-\epsilon)^2+4k\epsilon^2 E/m_0
 =k^4+\epsilon^2(1-2k-k^2+4kE/m_0).
\]
Using \(\epsilon=(1+k)\tanh(L/d)\le(1+k)L/d\) and
\(\log(1+x)\le x\), the correction to \(-4\log k\) in the lower
bound for \(b_*\) is at most \(4\Gamma L^2/d^2\).  Indeed for
\(E/m_0<2\) the function
\((1+6k-k^2)(1+k)^2/(4k^4)\) decreases on \([.938,1]\)
from a value less than \(7\).  For \(E/m_0<1.767\) and
\(k>.9914\) one can use \((4\cdot1.767-2)/.9914^4<5.25\).
This proves \eqref{green17:multiplier}.
\end{proof}

\subsubsection*{The fixed point in the squared coordinate}

We now take \(d\ge2000\).  To follow the two horizontal edges we
square the coordinate at the fixed point and use the same branch on
both edges.  Put
\[
 Q(q):=-\mathcal T(q)^2,\qquad Z:=-\zeta^2,\qquad P:=\Re Z,\qquad
 w(q):=1-Q(q)/Z,\qquad \rho:=k^4 .
\]
Here \(0<\Im q<\pi d\), and \(\mathcal T\) takes values in the lower
half-plane.  The inverse equation gives
\begin{equation}\label{green17:petalshift}
 \mathcal T(\bar q+2L+i\pi d)=\overline{\mathcal L(\mathcal T(q))},
 \qquad
 \mathcal T(q+4L)=\mathcal L^{\circ2}(\mathcal T(q)).
\end{equation}
Indeed, the argument of \(\kappa\) on the left of the first identity
is \(-\lambda^{-2}e^{\bar q/d}\), so that the inverse equation
applies to the conjugate branch.  The second identity follows by
applying the first twice.

We use \(3.918<L<4.297\), \(.9066<\ell<.9776\),
\(.2235<\beta_{\infty}<.2389\) and \(0\le\eta\le.06037\).  In particular
\(k>.9957\), \(7.82/d<\epsilon<8.594/d\), and \(\rho>.9829\).
The lower bound on \(d\epsilon\) follows from
\(1-e^{-u}\ge u-u^2/2\) at \(u=2\cdot3.918/d\).
The moment formulae above and
\(\operatorname{Var}\eta\le.06037^2/4\) yield
\begin{equation}\label{green17:petalmoments}
 .08333<m_0/k<.08425,\qquad 0<m_1<.0234,\qquad
 m_2<.0123 .
\end{equation}
For the last estimate, the upper bound on \(m_2/k\) is
\[
 .2765^2\cdot.08425+\frac1{180}
 +\left(\frac1{12}+.06037^2\right)\frac{.06037^2}{4}.
\]

Taking imaginary and real parts in
\(\mathcal L(p_*-iy_*)=p_*+iy_*\) gives
\[
 \epsilon=\int\frac{d\sigma(t)}{y_*^2+(t-p_*)^2},\qquad
 2kp_*=-\int\frac{t\,d\sigma(t)}{y_*^2+(t-p_*)^2}.
\]
First \(|p_*|\le.78\epsilon/(2k)<.0017\).  Jensen's inequality
applied to the first integral gives
\[
 \frac{m_0}{\epsilon}-.155\le y_*^2\le\frac{m_0}{\epsilon},
 \qquad
 \frac1{m_0}\int(t-p_*)^2\,d\sigma(t)
 \le\frac{.0123}{.9957\cdot.08333}+1.56\cdot.0017+.0017^2<.155 .
\]
Hence \(\epsilon y_*^2>.082305\).  Applying Cauchy--Schwarz to
\(\int |t|\,d\sigma(t)\) sharpens the second estimate to
\(|p_*|\le\sqrt{m_0m_2}/(2ky_*^2)<.20\epsilon\).  We obtain
\begin{equation}\label{green17:petalZ}
 \begin{gathered}
 |p_*|<.20\epsilon,\qquad .082305<\epsilon y_*^2\le m_0,\qquad
 .00955d<P<.0108d,\\
 |\Im Z|<.0077,\qquad |\arg Z|<.82/d,\qquad (1-\rho)P>.32 .
 \end{gathered}
\end{equation}
Indeed, \(P=y_*^2-p_*^2\),
\(|\Im Z|\le.40\sqrt{.08425\epsilon}\), and
\[
 (1-\rho)P
 \ge(1+k+k^2+k^3)(.082305-.04\epsilon^3)>.32 .
\]

The same equations control the multiplier.  Differentiating the
integral representation gives
\[
 -\Re\mathcal L'(\zeta)
 =1-2\epsilon+2\int\frac{(t-p_*)^2}{|\zeta-t|^4}\,d\sigma(t),
 \qquad
 |\Im\mathcal L'(\zeta)|
 \le\frac{2\sqrt{.08425\cdot.0124}}{y_*^3}.
\]
Here \(\int(t-p_*)^2\,d\sigma(t)
 \le.0123+.40\epsilon\cdot.0234+.04\epsilon^2\cdot.08425<.0124\).
The integral with its factor \(2\) is at most
\(2\cdot.0124/y_*^4<3.67\epsilon^2\), and the imaginary part is
bounded by \(2.83\epsilon^{3/2}\).  Thus
\begin{equation}\label{green17:petalmult}
 -4\log k-b_*\le5.8\epsilon^2,\qquad
 \left|\arg\left(\frac{\bar\zeta}{\zeta}
              \overline{\mathcal L'(\zeta)}\right)\right|<2.5/d .
\end{equation}
For the first inequality, apply \(\log u\le u-1\) to
\(u=|\mathcal L'(\zeta)|^2/k^4\).  Since
\(-\Re\mathcal L'(\zeta)\le k^2+2.67\epsilon^2\), this gives
\[
 \log u\le
 \frac{5.34+2.67^2\epsilon^2+2.83^2\epsilon}{.9957^4}\epsilon^2.
\]
For the second one, the argument in absolute value is at most
\[
 \frac{2|p_*|}{y_*}+
 \frac{2.83\epsilon^{3/2}}{1-2\epsilon}
 \le\left(\frac{.40}{\sqrt{.082305}}+
          \frac{2.83}{1-2\epsilon}\right)\epsilon^{3/2}<2.5/d .
\]

\subsubsection*{Two steps in the right half-plane}

For \(\Re z>0\) take the principal square root and define
\[
 G(z):=-\bigl(\mathcal L^{\circ2}(-i\sqrt z)\bigr)^2,\qquad
 C(z):=\frac{G(z)-G(Z)}{z-Z},\qquad C(Z):=G'(Z)=e^{-b_*}.
\]
As \(\Im\mathcal T<0\), whenever \(\Re Q(q)>0\) the root
\(-i\sqrt{Q(q)}\) equals \(\mathcal T(q)\).  In particular
\begin{equation}\label{green17:petalstep}
 Q(q+4L)=G(Q(q)),\qquad w(q+4L)=C(Q(q))w(q).
\end{equation}
We first estimate these two functions down to \(\Re z=1\).
The subsequent comparison with the linearising coordinate uses
derivative bounds further to the right.

Write \(\widehat m_j:=\int t^j\,d\widehat\sigma(t)\) for the moments
of the measure in \(\mathcal L^{\circ2}\).  Expanding the composition
at infinity gives
\[
 \begin{aligned}
 \widehat m_0&=(k+k^{-1})m_0,&
 \widehat m_1&=(k-k^{-2})m_1,\\
 \widehat m_2&=(k+k^{-3})m_2+k^{-2}m_0^2 .
 \end{aligned}
\]
In particular
\[
 .16594<\widehat m_0<.1685,\qquad
 2k^2\widehat m_0>.329,\qquad
 |\widehat m_1|<.072\epsilon,\qquad \widehat m_2<.032 .
\]
For \(a:=-i\sqrt z\), \(H:=|\Im a|\) and \(r:=\Re z\ge1\) we have
\(H^2\ge r\).  The Cauchy integral
\(\widehat J(a):=\int(a-t)^{-1}\,d\widehat\sigma(t)\) satisfies
\[
 G(z)-\rho z=2k^2a\widehat J(a)-\widehat J(a)^2,\qquad
 |a\widehat J(a)-\widehat m_0|
 \le\frac{.072\epsilon}{H}+\frac{.032}{H^2}.
\]
The latter estimate follows by expanding \(a/(a-t)\) to first
order with remainder \(t^2/(a(a-t))\).  Since
\(|\widehat J(a)|\le\widehat m_0/H\), it follows that
\begin{equation}\label{green17:petalcoarse}
 \Re G(z)\ge\rho r+.23,\qquad
 |C(z)-\rho|\le\frac{.096}{rP}\qquad (r\ge1).
\end{equation}
To see the second inequality, form the difference at \(a,\zeta\)
and divide by \(z-Z=-(a-\zeta)(a+\zeta)\).
The first term has kernel \(t/((a-t)(\zeta-t))\), up to sign,
before division by \(a+\zeta\).  Use
\[
 \left|\frac1{(a-t)(\zeta-t)}-\frac1{a\zeta}\right|
 \le |t|\left(\frac1{H^2y_*}+\frac1{Hy_*^2}\right).
\]
For the square use
\(|\widehat J(a)-\widehat J(\zeta)|
 \le\widehat m_0|a-\zeta|/(Hy_*)\).
Together with \(|a+\zeta|\ge H+y_*\) this gives
\[
 |C(z)-\rho|\le
 \frac{.144\epsilon}{Hy_*(H+y_*)}
 +\frac{.064+\widehat m_0^2}{H^2y_*^2}
 \le\frac{.144\sqrt{.08425\epsilon}+.064+.1685^2}{rP}.
\]
The estimate at \(Z\) follows by continuity.

For the derivative bounds we use the Laurent expansion of the same
integral.  The support of \(\widehat\sigma\) is contained in
\([-1,1]\), so for \(|a|>1\) we have
\[
 G(z)=\rho z+2k^2\widehat m_0+\sum_{j\ge1} e_j a^{-j},\qquad
 e_j=2k^2\widehat m_j-\sum_{\ell'+n=j-2}\widehat m_{\ell'}\widehat m_n ,
\]
where both indices in the sum are nonnegative.  We claim
\begin{equation}\label{green17:petalcoef}
 \begin{gathered}
 |e_1|\le.144\epsilon,\quad |e_2|\le.039,\quad
 |e_3|\le.005,\quad |e_4|\le.043,\\
 |e_j|\le.050+.0012(j-5)\qquad(j\ge5).
 \end{gathered}
\end{equation}
Indeed, the next two coefficients of the composition are
\[
 \begin{aligned}
 \widehat m_3&=(k-k^{-4})m_3+(k^{-2}-2k^{-3})m_0m_1,\\
 \widehat m_4&=(k+k^{-5})m_4+(k^{-2}+3k^{-4})m_0m_2
                   +k^{-3}(m_0^3-2m_1^2).
 \end{aligned}
\]
Use \(|m_3|\le.78m_2\), \(m_4\le.78^2m_2\) and
\(m_0\le.08425k\) to obtain \(|\widehat m_3|<.00225\)
and \(0\le\widehat m_4<.020\).  For the latter the upper bound is
\[
 (1+.9957^{-5})\,.78^2\cdot.0123+
 (.9957^{-2}+3\cdot.9957^{-4})\,.08425\cdot.0123+.08425^3 .
\]
For \(e_2\) use
\(-.1685^2\le e_2\le.064-.16594^2\).
The two subtracted terms in \(e_4\) are
\(2\widehat m_0\widehat m_2+\widehat m_1^2\), between \(0\) and
\(2\cdot.1685\cdot.032+(.072\epsilon)^2\).  For \(j\ge5\),
\(|\widehat m_j|\le\widehat m_4\), and the convolution is bounded by
\[
 2\cdot.1685\cdot.020+2\cdot.072\epsilon\cdot.032
 +(j-5)\cdot.032^2 .
\]
This proves \eqref{green17:petalcoef}.

For \(9\le r=\Re z\le2P\) we obtain
\begin{equation}\label{green17:petalder}
 \begin{gathered}
 \rho r+.31\le\Re G(z)\le\rho r+.35,\qquad
 |G'(z)-\rho|\le.065/r^2,\qquad |G''(z)|\le.147/r^3,\\
 |\Im G''(z)|\le.108\epsilon/r^{5/2}+.080/r^{7/2}
                              +.53|\Im z|/r^4,\\
 |C(z)-\rho|\le.065/(rP),\qquad |C(z)|\le\rho^{.97},\qquad
 \min\{\Re C(z),\Re G'(z)\}>.98 .
 \end{gathered}
\end{equation}
On \(17\le r\le2P\) the second derivative bounds improve to
\begin{equation}\label{green17:petalder17}
 \begin{aligned}
 |G''(z)|&\le.111/r^3,\\
 |\Im G''(z)|&\le.108\epsilon/r^{5/2}+.048/r^{7/2}
                                     +.365|\Im z|/r^4 .
 \end{aligned}
\end{equation}
Here are the sums giving the constants.  The majorant for
\(j\ge2\) in \eqref{green17:petalcoef} is
\[
 B(t):=.039t^2+.005t^3+.043t^4+
       \frac{.050t^5}{1-t}+\frac{.0012t^6}{(1-t)^2}.
\]
For \(r\ge R\), the \(n\)-th derivative of this part of the
Laurent series is bounded in modulus by \(r^{-1-n}\) times
\[
 R\left.\left[\prod_{j=0}^{n-1}
       \left(\frac t2\frac{d}{dt}+j\right)\right]B(t)
 \right|_{t=1/\sqrt R}.
\]
The empty product acts as the identity.  Substitution in this
rational function gives the following upper bounds.  The last
column uses \(n=2\), replaces \(B(t)\) by
\((B(t)-B(-t))/2\), and includes a factor \(\sqrt R\).
\[
 \begin{array}{c|cccc|c}
 R&0&1&2&3&\text{odd terms}\\ \hline
 9 &.04826&.05882&.14263&.51606&.07979\\
 17&.04370&.04841&.10711&.35511&.04765
 \end{array}
\]
For \(j=1\) use \(\epsilon\sqrt r\le\epsilon\sqrt{2P}<.0283\).
For the imaginary part, only the odd terms contribute at \(r\)
on the real axis.  Integrating the third derivative along the vertical
segment from \(r\) to \(z\) gives the terms proportional to
\(|\Im z|\).  The bounds on \(\Re G\) show that
\(9\le\Re z\le2P\) is invariant by \eqref{green17:petalZ}.
Integrating \(G'-\rho\) along the segment from \(z\) to \(Z\)
gives \(|C(z)-\rho|\le.065/(rP)\).  For the contraction use
\[
 \frac{.065}{9P\rho}<\frac{.78}{d}
 <.03\frac{8L}{d}=-.03\log\rho .
\]
We shall also use both endpoint remainders
\begin{equation}\label{green17:petalres}
 \begin{aligned}
 C(z)-e^{-b_*}&=(z-Z)\int_0^1 tG''((1-t)z+tZ)\,dt,\\
 |C(z)-e^{-b_*}|&\le\frac{.147|z-Z|}{2rP^2},\qquad
 |C(z)-G'(z)|\le\frac{.147|z-Z|}{2r^2P}.
 \end{aligned}
\end{equation}
Indeed, the integral of \(t/((1-t)r+tP)^3\) from \(0\) to \(1\)
is \(1/(2rP^2)\).  Interchanging the endpoints gives the other
bound.  For \(17\le r\le2P\) we may use \(.111\) in both places.

\subsubsection*{Entry from either horizontal edge}

The first few iterates can be close to the real axis in the
\(\mathcal T\)-plane.  The logarithm of the height then compensates
for a possible decrease of \(\Re Q\).  Once \(\Re Q\) reaches \(1\),
\eqref{green17:petalcoarse} applies at every subsequent double step.

\begin{lemma}\label{green17:petal}
For \(q=X+iY\) with \(X\ge3000\) and \(Y\in\{\pi,\pi d-\pi\}\)
there is a nonnegative integer \(N\) such that
\[
 X-447\le4LN\le X,\qquad
 \Re Q(q-4LN)\ge1,\qquad |w(q-4LN)|\le1 .
\]
\end{lemma}
\begin{proof}
Choose \(n\) even for the lower edge and odd for the upper edge,
with \(-2L\le X-2Ln\le2L\).  Starting at \(q_0:=X-2Ln+i\pi\),
iterate \(q_{j+1}:=\bar q_j+2L+i\pi d\), so \(q_n=q\).  We write
\(a_j:=\mathcal T(q_j)=p_j-ih_j\), with \(h_j>0\).  By
\eqref{green17:petalshift},
\(a_{j+1}=\overline{\mathcal L(a_j)}\).

We first bound \(a_0\).  Put
\[
 \xi:=2d\tanh\frac{q_0+\ell}{2d},\qquad
 B_0:=\frac{\kappa(e^{q_0/d})}{\omega}
      =s\left(1-\frac1k\mathbb E\frac{\xi}{1-\xi\eta}\right).
\]
Substitute \(y=-q_0\) in \eqref{model17:positivekernel}.
Along the segment from \(0\) to \(q_0\), the exponential
\(e^{q_0/d}\) stays in the slit domain of \(I\), and the bound
on \(|\xi|\) below holds on the entire segment. Hence
\(\Re(1-\xi\eta)>0\), and the identity holds up to
\(\Im q_0=\pi\). We have
\[
 -7.70<\Re\xi<9.574,\qquad
 3.14<\Im\xi<3.143,\qquad |\xi|<10.10.
\]
Indeed \(|q_0+\ell|<10.08\) and
\(|\xi-(q_0+\ell)|<.000022\).  For the latter inequality use
\[
 |u\cosh u-\sinh u|\le |u|^3\cosh|u|/3,\qquad
 |\cosh u|\ge2-\cosh|u|
\]
at \(u=(q_0+\ell)/(2d)\).  The first bound follows by integrating
\(u\sinh u\) on a radius.

If \(\Re\xi\ge1\), then \(\Re\xi\ge.06037|\xi|^2\), as follows
by concavity of \(x-.06037(x^2+3.143^2)\) on \([1,9.574]\).
Consequently \(\Re B_0\le s<.02\), and
\[
 |B_0|\le.02\left(1+
   \frac{10.10}{.9957(1-.06037\cdot9.574)}\right)<.502,\qquad
 |1-\xi\eta|^2\le1+(.06037\cdot3.143)^2 .
\]
If \(\Re\xi<1\), then \(|\xi|<8.32\), so
\[
 |B_0|\le.02\left(1+
    \frac{8.32}{.9957(1-.06037)}\right)<.198,\qquad
 |1-\xi\eta|^2\le(1+.06037\cdot7.70)^2+(.06037\cdot3.143)^2 .
\]
In this case \(\Re(\xi/(1-\xi\eta))\le(1-.06037)^{-2}\), giving
\(\Re B_0>-.003\) and \(|1-B_0|^2<1+.006+.198^2\).
In the first case we use \(|1-B_0|^2<1.502^2\).
Thus, in both cases,
\[
 |p_0|=\left|\Re\frac1{1-B_0}-\beta_{\infty}\right|\le1.025,\qquad
 h_0=\frac{s\Im\xi}{k|1-B_0|^2}\,
              \mathbb E|1-\xi\eta|^{-2}>.017 ,
\]
using \(s>e^{-4.297}\).  We also have \(h_0\le1/.802\).

We next control the real part during iteration.  For \(a=p-ih\)
with \(h\ge.017\), write
\[
 J(a):=\int\frac{d\sigma(t)}{a-t},\qquad
 \alpha:=\int\frac{d\sigma(t)}{|a-t|^2}.
\]
We show that \(|\Re J(a)|<.566\) and \(|J(a)|<1\).
Inverting the coordinate gives
\(u:=a+\beta_{\infty}\), \(z:=\operatorname{Log}(1-1/u)\).
With \(\xi=2d\tanh(z/(2d))\) the probability representation gives
\[
 \frac{J(a)}k=\left(\frac1z+u-\frac12\right)
       +\left(\frac1\xi-\frac1z\right)
       +\mathbb E\eta-\frac{\mathbb E[\eta/(1-\xi\eta)]}{\mathbb E[1/(1-\xi\eta)]}.
\]
Here \(|\Re z|\le\log(1+1/h)<4.1\), since both
\(|1-1/u|\) and its reciprocal are at most \(1+1/h\).
Hence \(|z|<5.2\), \(|\xi|<5.3\), and
\(|1/\xi-1/z|<10^{-6}\) by the preceding hyperbolic estimates
and \(|\sinh v|\ge |v|(2-\cosh|v|)\) at \(v=z/(2d)\).

As a function of \(u\), the first parenthesis has real part in
\([-.5,.5]\) and imaginary part of modulus at most \(1/\pi\).
On the real axis outside \([0,1]\) this follows from
\[
 -1/z=\int_0^1 u(1-1/u)^t\,dt\in[u-1,u].
\]
On \((0,1)\) the two real parts \(\Re(1/z)\) and \(u-1/2\)
have opposite signs or both vanish, and \(|\Re(1/z)|\le1/(2\pi)\).
The one-sided boundary limits at \(0,1\) exist, and the
parenthesis tends to zero at infinity.  The maximum principle
now applies to the real and imaginary parts.  Finally the weights
\((1-\xi\eta)^{-1}\) all lie in one quadrant with positive real
part.  Multiplying the quotient by the conjugate of its denominator
in numerator and denominator shows that its real part is a weighted
average of \(\eta\) with nonnegative weights.  Its modulus is at most
\(\sqrt2\cdot.06037\), by projecting the weights on the bisector of
their quadrant.  This proves the two bounds on \(J\).

Write \(p'-ih':=\overline{\mathcal L(a)}\).  If \(|p|\ge.78\),
then \(p\Re J(a)\ge0\) by the support of \(\sigma\).  Thus
\[
 |p'|\le\max\{k|p|,.78+.566\},\qquad h'=h(k+\alpha).
\]
For \(|p|\le1.35\) and \(.017\le h\le1\),
\(\alpha\ge m_0/(1+2.13^2)>\epsilon\).  For \(h>1\) we have
\(h'>k\).  Induction gives \(|p_j|\le1.35\) and \(h_j\ge.017\).
We also have \(h_j^2\le1.2P\) throughout.  In fact for \(h<.8\)
we have \(h'<1.8\) by the bound on \(J\), while for \(h\ge.8\)
we have \(h'\le kh+m_0/h\) and
\[
 (h')^2\le k^2h^2+2km_0+m_0^2/.64,\qquad
 \frac{2km_0+m_0^2/.64}{1-k^2}
 \le\frac{2+.08425/.64}{1+.9957}(P+.156)<1.2P .
\]
Here \(m_0/\epsilon\le P+.156\) follows from the estimate for
\(y_*^2\), and \(P>19.1\).

Consider the function
\(\mathcal V(p-ih):=h^2-p^2+.65\log h\).  We claim that
\begin{equation}\label{green17:petalpotential}
 \mathcal V(p'-ih')\ge k^2\mathcal V(a)
      +1.5km_0+.65\log k+.65(1-k^2)\log h .
\end{equation}
Expanding the square reduces this to
\[
 2k\Re(aJ(a))-\Re(J(a)^2)+.65\log(1+\alpha/k)\ge1.5km_0 .
\]
By Cauchy--Schwarz,
\(2k\Re(aJ(a))\ge2km_0-2k\sqrt{m_2\alpha}
\ge2km_0-.223\sqrt\alpha\), and \(|J(a)|^2\le m_0\alpha\).
When \(\alpha\le1\), use
\(.223\sqrt\alpha\le km_0/2+.303\alpha\) and
\(\log(1+\alpha)\ge.69\alpha\).
For \(1\le\alpha\le11\), the concavity of \(\log(1+t^2)\)
on \([1,\sqrt{11}]\) gives
\(\log(1+\alpha)\ge.69\sqrt\alpha\).
Also \(\Re(J(a)^2)\le\min(m_0\alpha,.566^2)\le.165\sqrt\alpha\).
For \(\alpha\ge11\), use
\(\Re(aJ(a))=p\Re J(a)+h^2\alpha\ge-.78\cdot.566\), so the
left side is at least \(.65\log12-1.56\cdot.566-.566^2>1.5km_0\).
This proves \eqref{green17:petalpotential}.

Initially \(\mathcal V(a_0)>-3.70\).  Substituting
\(k>.9957\), \(m_0>.08333k\) and \(h\ge.017\) in
\eqref{green17:petalpotential} gives a gain greater than \(.0983\)
over \(k^2\mathcal V(a)\).  While the function is negative this
increases it by at least \(.0983\) at every step.  From step \(38\)
onwards it is nonnegative, whence \(h>.55\) and the gain over
\(k^2\mathcal V(a)\) exceeds \(.1177\).  Therefore for \(j\ge50\)
\[
 \mathcal V(a_j)\ge.1177\sum_{i=0}^{11}.9957^{2i}>1.347
 >1+.65\log\sqrt{1+1.35^2}.
\]
It follows that \(r:=\Re Q(q_j)=h_j^2-p_j^2\ge1\).  Moreover
\[
 |\Im(Q(q_j)-Z)|^2
 \le\left(2.7\sqrt{r+1.35^2}+.0077\right)^2<r(2P-r).
\]
Indeed the middle expression divided by \(r\) decreases.  It is
less than \(21\) at \(r=1\) and less than \(14.2\) at \(r=2\).
On \(1\le r\le2\) use \(2P-r>36\), and on
\(2\le r\le1.2P\) use \(2P-r\ge.8P>15\).
Consequently \(|Q(q_j)-Z|\le P\), giving \(|w(q_j)|\le1\).

Choose \(n_0\in\{50,51\}\) of the same parity as \(n\).  Then
\(N:=(n-n_0)/2\) is nonnegative and \(q_{n_0}=q-4LN\).
The horizontal displacement satisfies
\[
 0\le X-4LN=\Re q_0+2Ln_0\le104L<447 .
\]
\end{proof}

\section{Linearisation on the strip}

Translation by \(4L\) on the strip \(0<\Im q<\pi d\) acts on
\(\mathcal T(q)\) by \(\mathcal L^{\circ 2}\), as in
\eqref{green17:petalshift}.  The same inverse equation gives this
identity for every \(d\ge130\).  We first estimate the
oscillation of a logarithm which turns this translation into an additive
period.  Its mean argument will determine the signs on the two horizontal
edges.

For \(d\ge130\) put
\[
 \theta(z):=\frac{z-\zeta}{z-\bar\zeta},\qquad
 \mathfrak h:=\frac{\pi d}{4L},\qquad \tau:=\frac q{4L}.
\]
The univalent disc map \(\theta\circ\mathcal L^{\circ2}\circ\theta^{-1}\)
fixes the origin with multiplier \(e^{-b_*}\in(0,1)\).
Its iterates converge to zero locally
uniformly by Schwarz's lemma.  In a sufficiently small disc their
moduli decrease at each step by a factor at most \(a\), where
\(e^{-b_*}<a<e^{-b_*/2}\).  Multiplying the \(n\)-th iterate by
\(e^{nb_*}\) gives a convergent sequence there, since successive
differences are \(O((e^{b_*}a^2)^n)\) by Taylor's formula.  The limit
is the Koenigs function \(g_*\), characterised by \(g_*(0)=0\), \(g_*'(0)=1\)
and
\[
     g_*\circ\theta\circ\mathcal L^{\circ2}=e^{-b_*}g_*\circ\theta .
\]
Iteration extends \(g_*\) to the whole disc.  If two points have the same
image, their sufficiently late iterates coincide by local injectivity,
so they coincide by injectivity of the disc map.  This also gives
uniqueness with the prescribed derivative by taking the limit of the
linearising equation.

The function \(g_*\circ\theta\circ\mathcal T\) is univalent and omits zero,
since a zero would recur after translation by \(4L\).  On
\(0<\Im \tau<\mathfrak h\) choose a branch
\[
 \mathcal B(\tau):=\log g_*(\theta(\mathcal T(4L\tau))).
\]
We have \(\mathcal B(\tau+1)-\mathcal B(\tau)=-b_*+2\pi i n\) for a fixed
integer \(n\).  The image of the open rectangle \(0<\Re \tau<1\),
\(0<\Im \tau<\mathfrak h\), under \(\mathcal B\) has disjoint translates
by the lattice generated by this increment and \(2\pi i\).  Indeed,
exponentiating any coincidence and applying univalence shows that the
two preimages differ by an integer, which must be zero in this rectangle.
Thus the image has area at most \(2\pi b_*\).  Cauchy--Schwarz on each
horizontal interval of length one gives
\[
  (b_*^2+4\pi^2 n^2)\mathfrak h\le
  \int_0^{\mathfrak h}\!\!\int_0^1|\mathcal B'(x+iy)|^2\,dx\,dy
  \le 2\pi b_* .
\]
As \(\mathfrak h>23\), we obtain \(n=0\) and \(b_*\le8L/d\).
Subtracting the mean derivative on each interval and using
\(b_*\ge(4L/d)\alpha_*\), with \(\alpha_*=2-\Gamma L/d\), gives
\begin{equation}\label{green17:area}
 \int_0^{\mathfrak h}\!\!\int_0^1|\mathcal B'(x+iy)+b_*|^2\,dx\,dy
 \le b_*^2\left(\frac{2\pi}{b_*}-\mathfrak h\right)
 \le b_*^2\frac{\Gamma\pi}{4\alpha_*}.
\end{equation}

Write \(\mathcal B_0\) for the constant Fourier coefficient of
\(\mathcal B(\tau)+b_*\tau\), and \(a_j\) for its coefficient of
\(e^{2\pi ij\tau}\) when \(j\ne0\).  The contribution of the pair
\(j,-j\), \(j>0\), to the integral in \eqref{green17:area} is
\[
 \pi j(1-e^{-4\pi j\mathfrak h})
       \bigl(|a_j|^2+e^{4\pi j\mathfrak h}|a_{-j}|^2\bigr).
\]
For any upper bound \(A_{\mathrm F}\) on \(\Gamma\pi/(4\alpha_*)\),
Cauchy--Schwarz with these weights gives, for \(m=0,1\) and \(y=\Im \tau\),
\begin{equation}\label{green17:fouriersum}
 \frac{|(\mathcal B(\tau)+b_*\tau-\mathcal B_0)^{(m)}|^2}{b_*^2}
 \le\frac{A_{\mathrm F}(2\pi)^{2m}}{\pi}
 \sum_{j\ge1}j^{2m-1}
 \frac{e^{-4\pi jy}+e^{-4\pi j(\mathfrak h-y)}}{1-e^{-4\pi j\mathfrak h}} .
\end{equation}
On \(y=\mathfrak h/2\) both square roots on the left are less than
\(10^{-25}\), since \(e^{-2\pi\mathfrak h}<e^{-46\pi}\).
For \(y=\pi/(4L)\) and \(\mathfrak h-\pi/(4L)\) the square roots
are bounded by \(e_0,e_1\), respectively for \(m=0,1\), as follows.
\begin{equation}\label{green17:smallerrors}
 \begin{array}{c|cccc}
 d&\Gamma&A_{\mathrm F}&e_0&e_1\\ \hline
 130\le d\le1000 &7&3.12&.326&2.22\\
 d\ge1000 &5.25&2.09&.266&1.81
 \end{array}
\end{equation}
Indeed, use \(\alpha_*>1.765,1.977\), respectively, in
\eqref{green17:area}.  In \eqref{green17:fouriersum} replace each
denominator by \(1-e^{-4\pi\mathfrak h}\) and sum the two series using
\(-\log(1-r)\) and \(r/(1-r)^2\).  The larger of the two values of
\(r\) is \(e^{-\pi^2/L}<.100575\), and the smaller is below \(10^{-120}\).

\subsubsection*{The argument on the centre line}

For \(d\ge2000\) we also use the normalisation adapted to the square
coordinate,
\[
 \chi_*(z):=-\frac{2(\zeta-\bar\zeta)}{\zeta}\,g_*(\theta(z))
 =\lim_{n\to\infty}e^{nb_*}
       \left(1-\frac{(\mathcal L^{\circ 2n}(z))^2}{\zeta^2}\right)
       \qquad(\Im z<0).
\]
The convergence is locally uniform by expansion at \(\zeta\), where
\(\chi_*'(\zeta)=-2/\zeta\).  In this normalisation take
\(\mathcal B(\tau):=\log\chi_*(\mathcal T(4L\tau))\) and use its corresponding
\(\mathcal B_0\).  Both quantities change by the same constant, so
\eqref{green17:area}--\eqref{green17:smallerrors} hold in either
normalisation.

The antiholomorphic map \(z\mapsto\overline{\mathcal L(z)}\) fixes
\(\zeta\) and commutes with \(\mathcal L^{\circ 2}\).  By uniqueness
of the linearisation and comparison of the first derivatives,
\[
 \chi_*(\overline{\mathcal L(z)})
 =\frac{\bar\zeta}{\zeta}\overline{\mathcal L'(\zeta)}
       \,\overline{\chi_*(z)}.
\]
Using \(\mathcal T(\bar q+2L+i\pi d)=\overline{\mathcal L(\mathcal T(q))}\),
we see that \(\mathcal B(\bar \tau+1/2+i\mathfrak h)-\overline{\mathcal B(\tau)}\)
is a constant logarithm of the factor on the right.  Taking horizontal
means after adding the linear terms yields
\begin{equation}\label{green17:reflection}
 \begin{aligned}
 2\Im\mathcal B_0-b_*\mathfrak h
 &\equiv\arg\!\left(\frac{\bar\zeta}{\zeta}
                   \overline{\mathcal L'(\zeta)}\right)\pmod{2\pi},\\
 \mathcal B(\bar \tau+1/2+i\mathfrak h)+b_*(\bar \tau+1/2+i\mathfrak h)
      -\mathcal B_0
 &=\overline{\mathcal B(\tau)+b_*\tau-\mathcal B_0}.
 \end{aligned}
\end{equation}
By \eqref{green17:petalmult}, the first relation determines
\(\Im\mathcal B_0-b_*\mathfrak h/2\) to within \(1.25/d\) modulo
\(\pi\).  We determine the sign at one point on the centre line.

By \eqref{green17:petalZ}, \(y_*>4.37\) and \(|p_*|<.001\).
The region
\[
               |\Re z|\le.78,\qquad |\Im z|\ge y_*/2
\]
is invariant under \(\mathcal L\).  In fact, at fixed
\(h:=|\Im z|\ge y_*/2\) the derivative of the real part with respect
to \(\Re z\) is at most \(-k+m_0/h^2<0\).  At \(\Re z=\pm.78\) the
integral in \(\mathcal L\) has real part of the corresponding sign
by the support of \(\sigma\), giving the required real bounds.  Also
\[
 |\Im\mathcal L(z)|\ge h\left(k+\frac{m_0}{h^2+1.56^2}\right).
\]
The right side increases for \(h\ge y_*/2\), and at \(y_*/2\) it is
larger than \(y_*/2\) since \(y_*^2/4+1.56^2<y_*^2\le m_0/\epsilon\).

On \(q=X+i\pi d/2\), the Laurent expansion of \(\widehat T\) at zero
gives
\[
 \mathcal T(q)=\frac{i\omega}{\kappa'(0)}e^{-X/d}+O(e^{X/d})
 \quad(X\to-\infty).
\]
Here \(\kappa'(0)<0\), and the constant term vanishes by comparison in
\(\widehat T(-w/k)=\mathcal L(\widehat T(w))\).
Translating from the left by multiples of \(4L\) places the whole
centre line in the invariant region.  Its image tends to \(\zeta\) at
the right end by local uniform convergence of the iterates on the
image of a compact segment of length \(4L\).  Thus there is a point
where \(z=\mathcal T(q)\) has \(\Im z=-3y_*/2\).  At this point
\[
 |\theta(z)|^2\le .04+\left(\frac{.781}{2.5y_*}\right)^2<.213^2,
 \qquad |\arg\theta(z)|\le\arctan\frac{.781}{.5y_*}<.344 .
\]
The coefficient theorem of de Branges \cite{dB} gives
\(
 |g_*(\theta(z))/\theta(z)-1|\le(1-.213)^{-2}-1<.615.
\)
As \(|\arg((\zeta-\bar\zeta)/\zeta)|<.001\), the argument of
\(\chi_*(z)\) lies within \(.344+\arcsin(.615)+.001<1.02\) of
\(\pi\) modulo \(2\pi\).  The centre line error in
\eqref{green17:fouriersum} now selects the class near \(\pi\).

\subsubsection*{Extension across the real interval}

The derivative bound in \eqref{green17:smallerrors} allows too much
rotation for the sign estimate.  We exploit the continuation of the
first inverse branch to control the logarithmic derivative directly.
For the remainder of this argument use the \(\chi_*\) normalisation
and \(d\ge2000\).

\begin{lemma}\label{green17:fourier}
The mean satisfies
\[
 \Im\mathcal B_0-b_*\mathfrak h/2\equiv\pi+\gamma\pmod{2\pi},
 \qquad |\gamma|<1.25/d .
\]
On \(\Im \tau=\pi/(4L),\,\mathfrak h-\pi/(4L)\) we have
\[
 |\Im(\mathcal B(\tau)+b_*\tau-\mathcal B_0)|\le.061b_*,
 \qquad |\mathcal B'(\tau)|\le1.465b_*,
 \qquad |\arg(-\mathcal B'(\tau))|<.686 .
\]
\end{lemma}

\begin{proof}
The first assertion was proved above.  Set
\[
 \xi:=e^{2\pi i\tau},\qquad
 \mathfrak f(\xi):=\exp(-2\pi i\mathcal B(\tau)/b_*).
\]
The relation \(\mathcal B(\tau+1)=\mathcal B(\tau)-b_*\) makes \(\mathfrak f\) single-valued
with winding number one about zero on \(e^{-2\pi\mathfrak h}<|\xi|<1\).
It has a zero-free univalent continuation to
\[
 \{e^{-2\pi\mathfrak h}<|\xi|<e^{2\pi\mathfrak h}\}\setminus[1,\infty).
\]
To see this, take \(0<\Re \tau<1,\ |\Im \tau|<\mathfrak h\), adding the
representatives \(\Re \tau=0,\ 0<\Im \tau<\mathfrak h\) on the positive radius.
In the open rectangle the ratio \(\kappa(e^{4L\tau/d})/\omega\) avoids
\([0,\infty)\).  On the real interval this follows from
\(1<e^{4L\tau/d}<k^{-2}\) and \(\kappa(1)=0\), and off it from the
half-plane mapping property.  In the formula for \(\mathcal L(z)\)
choose the \(d\)-th root of \(1-1/(z+\beta_{\infty})\) with argument in
\((-2\pi/d,0)\).  The resulting map \(\widetilde{\mathcal L}\)
is univalent on the preimage of the slit plane and takes values in
the upper half-plane.  On the lower half-plane it agrees with
\(\mathcal L\).  Hence \(\mathcal L\circ\widetilde{\mathcal L}\)
is univalent, takes values in the lower half-plane and fixes \(\zeta\).
The point \(\mathcal T(4L\tau)\) cannot equal \(\zeta\), by univalence
and the translation identity on the upper half of the rectangle, and
by the sign of its imaginary part elsewhere.  Thus
\[
 b_*+\log\chi_*\bigl(\mathcal L(\widetilde{\mathcal L}
                  (\mathcal T(4L\tau)))\bigr)
\]
extends \(\mathcal B\) across the real interval by matching the branch
on its upper side.

If two representatives give the same value of \(\mathfrak f\), order
them so that \(\mathcal B(\tau_1)=\mathcal B(\tau_2)-mb_*\) with an integer
\(m\ge0\).  Put \(z_j:=\mathcal T(4L\tau_j)\).  Injectivity of \(\chi_*\)
gives
\[
 (\mathcal L\circ\widetilde{\mathcal L})(z_1)
 =\mathcal L^{\circ 2m}\bigl((\mathcal L\circ\widetilde{\mathcal L})(z_2)\bigr).
\]
If \(m>0\), use the equality of \(\widetilde{\mathcal L}\) and
\(\mathcal L\) on the lower half-plane to cancel the two outer maps.
This gives \(z_1=\mathcal L^{\circ(2m-2)}
((\mathcal L\circ\widetilde{\mathcal L})(z_2))\) in the lower half-plane,
so \(\Im \tau_1>0\).  Substitute
\(z_1=\mathcal L^{\circ 2m}(\mathcal T(4L(\tau_1-m)))\).
Cancelling all common factors now gives
\(\mathcal T(4L(\tau_1-m))=\mathcal T(4L\tau_2)\), also the direct conclusion
for \(m=0\).  The exponential and \(\kappa\) are injective on the
respective domains here, so \(\tau_1-m=\tau_2\).  The chosen representatives
force \(m=0\).

Write \(\xi=4u/(1+u)^2\), which maps the unit disc conformally onto
the plane slit along \([1,\infty)\).  Take
\(\delta:=10^{-100}\), \(r_0:=1-10^{-20}\).  Since \(\mathfrak h>365\),
the image of \(\delta\le|u|\le r_0\) is inside the continuation domain,
as follows from \(4|u|/(1+|u|)^2\le|\xi|\le4|u|/(1-|u|)^2\).
The image of \(|u|=r_0\) under \(\mathfrak f(\xi)\) is an analytic
Jordan curve winding once about zero, by deformation to \(|u|=\delta\).
Its bounded component contains the open annular image by orientation
and injectivity.  Let \(g_0\) map the unit disc conformally onto that
component with \(g_0(0)=0\).  Then \(p(u):=g_0^{-1}(\mathfrak f(\xi))\)
extends across the outer circle by reflection, has modulus one there
and has winding number one.  We claim
\begin{equation}\label{green17:annulus}
 \begin{aligned}
 \mathfrak f(4u/(1+u)^2)&=g_0(p(u)),\qquad
 p(u)=\frac{u}{r_0}e^{h(u)},\qquad \Re h_0=0,\\
 |h(u)-h_0|+|uh'(u)|&<10^{-60}
                 \qquad(10^{-30}\le|u|\le.2),
 \end{aligned}
\end{equation}
where \(h\) is a single-valued logarithm of \(r_0p(u)/u\) and \(h_0\)
its constant Laurent coefficient.  Such a logarithm exists by the winding
number.  Write \(h(u)=\sum_{j\in\mathbb Z}h_j(u/r_0)^j\).
The outer boundary condition \(\Re h=0\) gives
\(h_{-j}=-\bar h_j\).  Thus the circular mean of \(\Re h\) vanishes
throughout.  On the inner circle \(\Re h\le\log(r_0/\delta)\), so the
mean of \(|\Re h|\) is at most \(2\log(r_0/\delta)\).  Its Fourier
coefficients give
\[
 |h_{\pm j}|\le
 \frac{4\log(r_0/\delta)}{(r_0/\delta)^j-(\delta/r_0)^j}
 \qquad(j\ge1).
\]
Summing with the factors \(1+j\) proves \eqref{green17:annulus},
since \(\delta/|u|\le10^{-70}\) and
\(\delta|u|/r_0^2<10^{-100}\) in the stated range.

On the lower edge \(|\xi|=e^{-\pi^2/(2L)}<.31714\) and
\[
 u=\frac{1-\sqrt{1-\xi}}{1+\sqrt{1-\xi}},\qquad
 |u|\le\frac{1-\sqrt{1-|\xi|}}{1+\sqrt{1-|\xi|}}<.096,\qquad
 \frac{u}{\xi}\frac{d\xi}{du}=\sqrt{1-\xi}.
\]
Here the square root has positive real part, and the bound follows by
writing \(u=\xi/(1+\sqrt{1-\xi})^2\).  In fact \(.05<|u|<.0951\),
using \(3.918<L<4.297\), so \(|p(u)|<.096\)
by \eqref{green17:annulus}.  For \(p=p(u)\) we have
\begin{equation}\label{green17:logder}
 -\frac{\mathcal B'(\tau)}{b_*}
 =\frac{\xi\mathfrak f'(\xi)}{\mathfrak f(\xi)}
 =\frac{p g_0'(p)}{g_0(p)}\frac{1+uh'(u)}{\sqrt{1-\xi}} .
\end{equation}
Apply the Koebe growth bounds at \(-p\) to
\(g_0((z+p)/(1+\bar p z))-g_0(p)\), normalising by its derivative
at zero.  This puts \(|p g_0'(p)/g_0(p)|\) between
\((1-|p|)/(1+|p|)\) and its reciprocal.  Consequently
\[
 \frac{|\mathcal B'(\tau)|}{b_*}\le
 \frac{1}{1-|\xi|}+10^{-16}<1.465 .
\]
For the logarithm of \(p g_0'(p)/g_0(p)\) vanishing at the origin the
absolute real part is at most \(\log3\) on \(|p|\le1/2\).
The Fourier coefficients of that real part bound the modulus of the
logarithm by \(2\log3\cdot.096/(.5-.096)<.523\) on \(|p|\le.096\).
Thus \eqref{green17:logder} gives
\[
      |\arg(-\mathcal B'(\tau))|
      \le .523+\tfrac12\arcsin(.31714)+10^{-16}<.686 .
\]

To estimate the imaginary part, apply the Koebe growth bounds to
\(g_0(p)/(g_0'(0)p)\) and use \(4u/\xi=(1+u)^2\).
On the lower edge and on \(|u|=10^{-30}\) this gives
\[
 \left|\log\left|\frac{\mathfrak f(\xi)}{\xi}\right|
              -\log\frac{|g_0'(0)|}{4r_0}\right|
 \le 2\log\frac{1+|u|}{1-|u|}+10^{-16}
 \le-\log(1-|\xi|)+10^{-16}.
\]
The first logarithm is \(2\pi\Im(\mathcal B(\tau)+b_*\tau)/b_*\).
On the small circle \(|\xi|<5\cdot10^{-30}\), so
\eqref{green17:fouriersum} bounds the Fourier remainder by
\(10^{-27}b_*\).  Hence \(\log(|g_0'(0)|/(4r_0))\) differs from
\(2\pi\Im\mathcal B_0/b_*\) by less than \(10^{-15}\).  On the lower
edge we obtain the desired bound from
\((-\log(1-.31714)+10^{-14})/(2\pi)<.061\).
Reflection by \eqref{green17:reflection} transfers all three estimates
to the upper edge.
\end{proof}

\subsubsection*{The quadratic term on the horizontal rays}

For large \(d\) the multiplier at the attracting fixed point is close
to one. To estimate the Green integral we keep the sign of the term
coming from \((\log\omega-X)\partial_n|v|^2\). The two rays have
opposite outward normals. We shall see that the arguments of \(Q/Z\)
also have opposite signs there.

\begin{lemma}\label{green17:largeinput}
Let \(d\ge2000\), \(q=X+iY\), \(Y\in\{\pi,\pi d-\pi\}\) and
\(X\ge3000\). Then
\[
 0<|w(q)|\le e^{-1.60X/d},\qquad
 |\arg w(q)|<71/d,\qquad
 |w'(q)|\le (3.03/d)|w(q)|.
\]
For every \(R\ge3000\) both integrals in
\begin{equation}\label{green17:quadraticsign}
 I_R:=\frac1{2L}\sum_{Y\in\{\pi,\,\pi d-\pi\}}
  \int_R^\infty (X-\log\omega)\,\partial_n|v(X+iY)|^2\,dX>0
\end{equation}
are positive, with \(n=-i\) on the lower ray and \(n=i\) on the upper ray.
\end{lemma}

\begin{proof}
Recall that \(Q=-\mathcal T^2\), \(Z=-\zeta^2\), \(P=\Re Z\)
and \(\rho=k^4=e^{-8L/d}\). Since \(\mathcal T\) takes values in
the lower half-plane and omits \(\zeta\), we have \(w\ne0\).
By Lemma~\ref{green17:petal} we can move back \(N\) double steps
with \(X-447\le4LN\le X\) to a point where \(\Re Q\ge1\)
and \(|w|\le1\). By \eqref{green17:petalstep} each forward step
sends \(Q\) to \(G(Q)\) and multiplies \(w\) by \(C(Q)\).
The first inequality in \eqref{green17:petalcoarse} gives
\[
 \Re Q(q-4L(N-j))
 \ge \rho^j+.23\,\frac{1-\rho^j}{1-\rho}
 \ge \frac{1+.23j}{1+(1-\rho)j}\qquad(0\le j\le N),
\]
where we used \(\rho^j\le1/(1+(1-\rho)j)\).
The second inequality gives
\(d\log |C(z)|\le -8L+10.23/\Re z\), since
\(.096d/(\rho P)<.096/(.9829\cdot.00955)<10.23\).
Summing the logarithms and
bounding \(\sum_{j=0}^{N-1}(1+.23j)^{-1}\) by its first term and
an integral, we obtain
\[
 \begin{aligned}
 d\log |w(q)|
 &\le -8LN+10.23\left(\frac{(1-\rho)N}{.23}+1+
                     \frac{\log(1+.23N)}{.23}\right)\\
 &\le -1.951(X-447)+10.23+44.49\log(1+.23X/15.672).
 \end{aligned}
\]
Indeed \(4L>15.672\) and \(10.23\cdot.0171/(.23\cdot15.672)<.049\).
After division by \(X\) the last expression decreases. At \(X=3000\)
it is less than \(-1.60\), using \(\log(1+690/15.672)<3.81\).
It follows from \eqref{green17:petalZ} that
\begin{equation}\label{green17:radius17}
 \Re Q(q)\ge .00955d(1-e^{-4800/d})-.0077>17.35,\qquad
 |Q(q)-Z|\le P .
\end{equation}
For the first bound, \(d(1-e^{-4800/d})\) is increasing and
\(e^{-2.4}<.0908\). Both exponential comparisons follow by summing
through degree twelve in the series for \(e^{3.81}\) and \(e^{2.4}\).
For the second bound we used
\(\log(|Z|/P)\le(\Im Z/P)^2/2<.33/d^2\).

We next locate the mean phase in the Koenigs coordinate. In the
second moment formula \eqref{green17:localmoments} we have
\(.2611<1/2-\beta_{\infty}<.2765\), \(m_0/k>.08333\) and
\(0\le\eta\le.06037\). Thus
\(\mathbb E_\eta[\eta(\eta-m_\eta)^2]\le.06037v_\eta\)
and \(v_\eta\le.06037^2/4\). Keeping the indicated
lower bounds gives
\[
 \begin{aligned}
 m_2\ge .9957\bigg(&.2611^2\cdot.08333
      -2\cdot.2765\cdot.06037\,\frac{.06037^2}{4}\\
  &+\frac1{180}-\frac1{144\cdot2000^2}
           -\left(\frac{.06037^2}4\right)^2\bigg)>.01115 .
 \end{aligned}
\]
By \eqref{green17:petalmoments} and \eqref{green17:petalZ}
we have \(|p_*|\le.20\epsilon\),
\(y_*^2\le m_0/\epsilon\), \(m_0<.08425\), \(0<m_1<.0234\)
and \(|t-p_*|<.782\) on the support of \(\sigma\).
The imaginary part of \(\mathcal L(\zeta)=\bar\zeta\) gives
\(\int|\zeta-t|^{-2}\,d\sigma(t)=\epsilon\), so
\[
 \begin{aligned}
 -\Re\mathcal L'(\zeta)
 &=1-2\epsilon+
        2\int\frac{(t-p_*)^2}{|\zeta-t|^4}\,d\sigma(t)\\
 &\ge 1-2\epsilon+
       \frac{2(.01115-.40\epsilon\cdot.0234)\epsilon^2}
            {(.08425+.782^2\epsilon)^2}
 > k^2+1.94\epsilon^2.
 \end{aligned}
\]
Since \(k^2+1.94\epsilon^2\le1\), the inequality
\(\log(1+x)\ge x/(1+x)\) for \(x\ge0\) and
\eqref{green17:petalmult} give
\[
 3.88\epsilon^2\le 2\log(1+1.94\epsilon^2/k^2)
 \le -4\log k-b_*\le5.8\epsilon^2 .
\]
For \(\mathfrak h=\pi d/(4L)\) we obtain
\[
 .97\pi k\epsilon\le\pi-b_*\mathfrak h/2\le1.45\pi\epsilon,
 \qquad 2\pi(1-1.45\epsilon)\le db_*\pi/(4L)\le 2\pi,
\]
by using \(\epsilon\le-\log k\le\epsilon/k\).
In particular, \(7.82<d\epsilon<8.594\) implies
\begin{equation}\label{green17:meanphase}
 29.9<C_0:=d\left(\pi-\frac{b_*\mathfrak h}2+
                           \frac{b_*\pi}{4L}\right)<45.5 .
\end{equation}
By Lemma~\ref{green17:fourier}, \(\Im\mathcal B_0-b_*\mathfrak h/2\)
is within \(1.25/d\) of \(\pi\) modulo \(2\pi\). On both rays
\[
 \left|\Im\big(\mathcal B(q/(4L))+b_*q/(4L)-\mathcal B_0\big)\right|
 \le .061 b_* .
\]
Use the principal arguments. Substituting the two values of \(Y\)
gives
\[
 \begin{aligned}
 \left|-d\arg\chi_*(\mathcal T(q))-C_0\right|&<3.35
       &&(Y=\pi),\\
 \left|d\arg\chi_*(\mathcal T(q))-C_0\right|&<3.35
       &&(Y=\pi d-\pi),
 \end{aligned}
\]
since \(1.25+.061\cdot34.376<3.35\).

We transfer this estimate to \(w\) along the orbit
\(z_n:=Q(q+4Ln)\), \(r_n:=\Re z_n\). By
\eqref{green17:petalder} and \eqref{green17:radius17},
\[
 |z_n-Z|\le P\rho^{.97n},\qquad
 2P\ge r_n\ge R_n:=17\rho^n+R_\infty(1-\rho^n),\qquad
 R_\infty:=\frac{.31}{1-\rho}\in(18,P).
\]
For \(p>0\), replacing \(\rho^n\) in the denominator by
\(\rho^{.97n}\) increases each summand. The resulting function
of \(n\) decreases, so integration gives
\[
 S_p:=\sum_{n\ge0}\frac{\rho^{.97n}}{R_n^p}
 \le17^{-p}+\frac{R_\infty}{.97\cdot.31(R_\infty-17)}
                    \int_{17}^{R_\infty}u^{-p}\,du .
\]
Indeed the substitution is \(u=R_\infty-(R_\infty-17)\rho^{.97n}\)
and \(-\log\rho\ge1-\rho\). Thus
\begin{equation}\label{green17:sums}
 \begin{gathered}
 S_2\le17^{-2}+\frac1{.97\cdot.31\cdot17}<.20,\qquad
 S_{3/2}\le17^{-3/2}+\frac2{.97\cdot.31\sqrt{17}}<1.64,\\
 S_1/d<.00215,\qquad S_1/\sqrt d<.105 .
 \end{gathered}
\end{equation}
For the last two bounds use \(R_\infty<.0108d\) and respectively
\(\log x\le x-1\) and \(\sqrt x\log x\le x-1\) at
\(x=R_\infty/17>1\).

Put \(J:=d\sup_{n\ge0}|\arg w(q+4Ln)|\), which is finite.
As \(z_n-Z=-Z w(q+4Ln)\), \eqref{green17:petalZ} gives
\[
 |\Im(z_n-Z)|\le (J+.82)|z_n-Z|/d .
\]
Along the segment from \(z_n\) to \(Z\) the real part lies
in \([R_n,2P]\) and the imaginary part has modulus at most
\(.0077+.0108(J+.82)\). We use
\[
 \begin{aligned}
 C(z_n)-e^{-b_*}&=(z_n-Z)\int_0^1 uG''((1-u)z_n+uZ)\,du,\\
 \int_0^1\frac{u\,du}{((1-u)r_n+uP)^3}&=\frac{1}{2r_nP^2}.
 \end{aligned}
\]
Estimating the imaginary parts of the two factors in the first
line by \eqref{green17:petalder17} yields
\[
 \begin{aligned}
 |\Im C(z_n)|\le \frac{|z_n-Z|}{2r_nP^2}\bigg(
   &\frac{.111(J+.82)}d+.108\epsilon\sqrt{2P}\\
   &+\frac{.048}{\sqrt{R_n}}
     +\frac{.365\big(.0077+.0108(J+.82)\big)}{R_n}\bigg).
 \end{aligned}
\]
The Koenigs limit gives
\(\chi_*(\mathcal T(q))/w(q)=\prod_{n\ge0}e^{b_*}C(z_n)\).
The integral formula above and the geometric bound on \(|z_n-Z|\)
give absolute convergence of the logarithms near the limit.
As \(\Re C(z_n)>.98\), the modulus of each argument is at most
\(|\Im C(z_n)|/.98\). Summing and using \eqref{green17:sums} gives
\[
 \begin{aligned}
 1.96\cdot.00955\,d\left|\arg
          \frac{\chi_*(\mathcal T(q))}{w(q)}\right|
 &\le .111(J+.82)\cdot.00215
      +.108\cdot8.594\sqrt{.0216}\cdot.105\\
 &\quad +.048\cdot1.64
      +.365\big(.0077+.0108(J+.82)\big)\cdot.20 .
 \end{aligned}
\]
Dividing by \(1.96\cdot.00955\) bounds the scaled argument by
\(.055J+5.05\). The same bound holds starting at any \(z_n\).
The triangle inequality for angular distance now gives
\(J\le45.5+3.35+.055J+5.05\). Hence \(J<58\) and the scaled
argument of the quotient is less than \(9\). In particular
\begin{equation}\label{green17:signedphase}
 \begin{aligned}
 |-d\arg w(X+i\pi)-C_0|&<12.35,\\
 |d\arg w(X+i(\pi d-\pi))-C_0|&<12.35 .
 \end{aligned}
\end{equation}

Interchanging the endpoints in the integral for the divided
difference gives
\[
 |C(z_n)-G'(z_n)|\le\frac{.111|z_n-Z|}{2r_n^2 P}.
\]
Differentiating the iterates and using locally uniform convergence
in the Koenigs limit, we obtain
\[
 \frac{w'(q)/w(q)}{\mathcal B'(q/(4L))/(4L)}
   =\prod_{n\ge0}\frac{C(z_n)}{G'(z_n)} .
\]
Indeed \(w(q+4Ln)\) is \(w(q)\) times the product of the first
\(n\) divided differences, while \(w'(q+4Ln)\) is \(w'(q)\)
times the product of the corresponding derivatives.
Both \(C(z_n)\) and \(G'(z_n)\) have real part greater than \(.98\).
Integrating \(1/z\) between them and summing gives a logarithm of
the quotient with modulus at most \(.111 S_2/1.96<.0114\).
The derivative bounds in Lemma~\ref{green17:fourier} therefore give
\[
 d|w'/w|\le 2\cdot1.465 e^{.0114}<3.03,\qquad
 |\arg(-w'/w)|<.686+.0114<.698 .
\]

It remains to determine the sign of the integral. On each ray define
\[
 a(X):=\frac{|w|}{|1-w|},\qquad
 W_0(X):=\frac{X-\log\omega}{|Q|},\qquad
 \vartheta(X):=|\arg(1-w)|.
\]
The series for \(\log(1-w)\) gives
\(\vartheta\le (71/d)/(e^{1.60X/d}-1)\le71/(1.60X)<.0148\).
Since \(\sin\vartheta=a|\sin\arg w|\) and \(|\arg w|\le.0355\),
\eqref{green17:signedphase} and
\(1-t^2/6\le \sin(t)/t\le1\) for \(0<t\le.0355\) give
\[
 \frac{C_0-12.5}{d}a\le\vartheta\le\frac{C_0+12.5}{d}a .
\]
The argument of \(Q'/Q=(-w'/w)w/(1-w)\) has modulus at most
\(.698+.0355+.0148<\pi/2\). We deduce
\[
 \begin{aligned}
 -a'/a&=\Re(-w'/w)+\Re(Q'/Q)>\Re(Q'/Q)>0,\\
 (X-\log\omega)\Re(Q'/Q)
 &\le \frac{3.03(X+5.28)}{d(e^{1.60X/d}-1)}
 \le\frac{3.03}{1.60}(1+5.28/3000)<1.898 .
 \end{aligned}
\]
As \(-W_0'/W_0=\Re(Q'/Q)-1/(X-\log\omega)\), this implies
\(a(-W_0')_+\le.475W_0(-a')\), using \(1-1/1.898<.475\).

Finally \(|v|^2=1/|Q|\), and the Cauchy--Riemann equations give
\(\partial_Y|v|^2=\partial_X\arg(Q/Z)/|Q|\).
By \eqref{green17:signedphase} the argument of \(Q/Z=1-w\)
is \(\vartheta\) below and \(-\vartheta\) above. The outward normal thus
gives the same expression on each ray. Since \(a,\vartheta\) and their
derivatives decay exponentially for fixed \(d\), integration by
parts gives
\[
 \begin{aligned}
 \int_R^\infty W_0(-\vartheta')\,dX
 &=W_0(R)\vartheta(R)+\int_R^\infty W_0'\vartheta\,dX\\
 &\ge\frac{C_0-12.5}{d}\int_R^\infty W_0(-a')\,dX
      -\frac{25}{d}\int_R^\infty a(-W_0')_+\,dX\\
 &\ge \frac{C_0-12.5-25\cdot.475}{d}
                  \int_R^\infty W_0(-a')\,dX>0 .
 \end{aligned}
\]
The second line uses the lower bound for \(\vartheta\) at \(R\) and
where \(W_0'\ge0\), and the upper bound where \(W_0'<0\).
The final strict inequality follows from \eqref{green17:meanphase}.
\end{proof}

Thus the term with weight \(\log\omega-X\) and potential \(|v|^2\)
contributes \(-I_R<0\) to the Green integral.

\section{Bounds for the horizontal tails}\label{root:bounds}
\subsection{The two horizontal edges in degrees 130 to 2000}

The Fourier estimate controls the change of the logarithm of the Koenigs
function across the strip. To bound the distance between the images of
the edges we also need the real part of its constant Fourier coefficient.
We fix the scale by evaluating the map on the middle line. The required
estimate there follows from the orbit of the real point \(1\).

We use the moments and fixed point estimates of
Lemma~\ref{green17:modelinput}.
Recall that \(\widehat T(w)=(1-\kappa(w)/\omega)^{-1}-\beta_{\infty}\).
This function maps the upper half-plane into the lower half-plane.
On \((-1/k,k^{-2})\) it has just one pole, at \(0\), with residue
\(A_*:=-\omega/\kappa'(0)>0\). In the Herglotz representation of
\(-\widehat T\), separate the atom at zero. For the remaining measure
at \(\xi\), subtract the value of the kernel at \(w=0\) and use
\[
 \frac{1}{\xi-w}-\frac{1}{\xi}
 =\frac{w}{\xi^2(1-w/\xi)} .
\]
Pushing the measure weighted by \(\xi^{-2}\) forward by
\(\xi\mapsto1/\xi\) gives a finite positive measure on \([-k,k^2]\).
Include the nonnegative coefficient of the linear term as an atom at
zero and denote the resulting measure by \(\tau_0\). Comparing the
constant and linear terms in
\(\widehat T(-w/k)=\mathcal L(\widehat T(w))\), with
\(\mathcal L(u)=-ku+m_0/u+O(u^{-2})\) at infinity, gives
\begin{equation}\label{green17:residue}
 \widehat T(w)=\frac{A_*}{w}-w\int\frac{d\tau_0(r)}{1-wr},
 \qquad A_*\int d\tau_0=\frac{km_0}{1-k^2}.
\end{equation}
Indeed the constant equals \(-k\) times itself and the two linear
coefficients are \(k^{-1}\int d\tau_0\) and \(k\int d\tau_0+m_0/A_*\).
As \(\widehat T(1)=1-\beta_{\infty}>0\), we have
\(A_*>(1+k)^{-1}\int d\tau_0\), so
\[
 \frac{A_*}{Q_*}>\frac{\sqrt{k}}{1+k}>.499 .
\]

For the upper bound put \(R_j:=(-1)^j\widehat T((-k)^j)\) for \(j\ge0\).
The real normalisations \(\kappa(1)=0\), \(\kappa(-k)=s\) and
\(\kappa(k^2)=\omega e^{-\delta}\) give
\[
 R_0=1-\beta_{\infty},\qquad
 R_1=\frac1{e^\ell-1}+\beta_{\infty}>.825,\qquad
 R_2=\frac1{1-e^{-\delta}}-\beta_{\infty}>.9769 .
\]
Here we used \(\ell<.9776\), \(0<\delta<1.7286\) and
\(.2235<\beta_{\infty}<.2389\). Since \(\widehat T\) decreases on each side
of the pole in \((-1/k,k^{-2})\), both parity subsequences increase.
Thus for \(j\ge1\) the
point \((-1)^jR_j\) lies outside \([-.24,.78]\).
Taking real boundary values of the functional equation yields
\[
 I_j:=kR_j-R_{j-1}
   =\int\frac{d\sigma(r)}{R_j-(-1)^j r}>0 .
\]
Consequently \(R_j\) increases also between consecutive indices.
Put \(t_j:=.24\) for odd \(j\) and \(t_j:=.78\) for even \(j\).
Expanding the kernel through its first moment and bounding the
remainder by the second moment gives
\begin{equation}\label{green17:markincrements}
 R_j I_j
 \le m_0+\frac{(-1)^j m_1}{R_j}+\frac{m_2}{R_j(R_j-t_j)}
 \le
 \begin{cases}
 m_0 & (j\ \text{odd}),\\
 2.04m_0 & (j\ \text{even}).
 \end{cases}
\end{equation}
The odd and even cases use, respectively,
\[
 \frac{.145}{.825-.24}<.260,\qquad
 1+\frac{.2765}{.9769}+\frac{.145}{.9769(.9769-.78)}<2.04.
\]
By \eqref{green17:residue}, \(\displaystyle\lim_{j\to\infty} k^jR_j=A_*\).
We multiply \(k^2R_j^2-R_{j-1}^2=2kR_jI_j-I_j^2\) by \(k^{2j-2}\)
and sum. The two geometric series give
\[
 \frac{A_*^2}{Q_*^2}
 \le \frac{.7765^2\cdot.062}{.07816}
       +\frac{2k(1+2.04k^2)}{(1+k)(1+k^2)}
 \le \frac{.7765^2\cdot.062}{.07816}+1.52<2 .
\]

For \(d\ge1000\) we improve this estimate by retaining the signs of
the first moments. Jensen's inequality gives
\[
 \frac{R_jI_j}{m_0}\ge
 \frac{R_j}{R_j-(-1)^j m_1/m_0}\ge
 \begin{cases}
 .825/(.825+.2765)& (j\ \text{odd}),\\
 1& (j\ \text{even}).
 \end{cases}
\]
From \eqref{green17:markincrements},
\(I_j/(kR_j)\) is at most \(.08425/(.9914\cdot.825^2)\) for odd
indices and \(2.04\cdot.08425/(.9914\cdot.9769^2)\) for even indices.
Using \(k>.9914\) and \(m_0>.08261\) gives
\[
 R_j^2-R_{j-1}^2\ge kR_j I_j\bigl(2-I_j/(kR_j)\bigr)>.11 .
\]
Since \(R_0>.7611\), we have \(R_j\ge s_j\) for \(j\ge1\), where \(s_j\) is the
larger of \(\sqrt{.7611^2+.11j}\) and the bound \(.825\) for odd \(j\)
or \(.9769\) for even \(j\).
Rounding each square root down to a multiple of \(10^{-6}\) before
taking reciprocals gives
\[
 \sum_{j=1}^{16}\frac{.145}{s_j(s_j-t_j)}<3.91,\qquad
 \frac{.145}{s_{17}(s_{17}-.78)}<.1181 .
\]
The latter bound applies to every \(j\ge17\) by the increasing square
root bound. In the weighted sum, each odd index \(j\) and its successor
give a negative coefficient \(k^{2j-2}(-1/R_j+k^2/R_{j+1})\) of \(m_1\)
in \eqref{green17:markincrements}. Summing the constant terms and the
remaining second moments gives
\[
 \frac{A_*^2}{Q_*^2}
 \le\frac{.7765^2(1-k)}{m_0}+\frac{2k}{1+k}
       +2(1-k)\cdot3.91+.1181<1.25 ,
\]
where \(1-k<.008594\).

We now evaluate \(\widehat T\) at \(ia\), with \(a=.6\) in the first
row below and \(a=.3\) in the second. Write
\(\widehat T(ia)=\xi-i h_a\) with \(\xi\) real.
Equation \eqref{green17:residue} gives
\[
 \begin{gathered}
 \frac{A_*}{a}+\frac{a}{1+a^2}\int d\tau_0\le h_a
       \le\frac{A_*}{a}+a\int d\tau_0,\\
 |\xi|\le\frac{a^2}{1+a^2}\int d\tau_0,\qquad
 \frac{A_*\int d\tau_0}{Q_*^2}=\frac{k}{1+k}.
 \end{gathered}
\]
Indeed, \(r/(1+a^2r^2)\) increases on \([-1,1]\).
The arithmetic--geometric mean inequality gives
\(h_a/Q_*\ge 2\sqrt{k/((1+k)(1+a^2))}>1.19\).
The upper bound follows by maximising \(u/a+a/(2u)\) at the endpoints
of the interval for \(u=A_*/Q_*\). For the real part use
\[
 \frac{|\xi-p_*|}{Q_*}
 \le \frac{|p_*|}{Q_*}+\frac{a^2}{2\cdot.499(1+a^2)}.
\]
This gives the following bounds, with either row available at \(d=1000\).
The last column bounds \(|\theta(\widehat T(ia))|\) from above.
\[
\begin{array}{c|c|c|c|c|c}
 d&a&A_*/Q_* & h_a/Q_* & |\xi-p_*|/Q_* & |\theta(\widehat T(ia))|\\ \hline
 130\text{--}1000  & .6 & <\sqrt2    & <2.57  & <.28  & <.472\\
 1000\text{--}2000 & .3 & <\sqrt{1.25} & <3.861 & <.084 & <.592
\end{array}
\]
To see the last column, in
\[
 |\theta(\xi-i h_a)|^2
  =\frac{(\xi-p_*)^2+(h_a-y_*)^2}{(\xi-p_*)^2+(h_a+y_*)^2}
\]
use the upper bounds for \(|\xi-p_*|/Q_*\) and \(h_a/Q_*\), and the
lower bounds \(.9358\) and \(.991\), respectively, for \(y_*/Q_*\).
These substitutions increase the quotient since \(y_*/Q_*\le1\)
and \(h_a^2>y_*^2+(\xi-p_*)^2\).

Let \(q_1:=X+i\pi\), \(q_2:=X+i(\pi d-\pi)\), and
\(v_j:=v(q_j)\). In the first row choose any
\(1.765\le\alpha\le2-7L/d\), and in the second take \(\alpha:=1.977\).
Write \(r_X:=e^{-\alpha X/d}\).
For this estimate return to the normalisation
\(\mathcal G(q):=g_*(\theta(\mathcal T(q)))\) with \(g_*'(0)=1\).
Use \(\mathcal B(\tau)=\log \mathcal G(4L\tau)\) and the corresponding constant
coefficient \(\mathcal B_0\) of \(\mathcal B(\tau)+b_*\tau\).
At \(q=d\log a+i\pi d/2\), Koebe's growth theorem and
\eqref{green17:smallerrors} imply
\[
 e^{\Re\mathcal B_0}
 \le e^{10^{-25}}a^{b_*d/(4L)}
       \frac{|\theta(\widehat T(ia))|}{(1-|\theta(\widehat T(ia))|)^2}.
\]
Here \(b_*\le8L/d<1\) by the area estimate preceding
\eqref{green17:area}. Denote the bounds
in \eqref{green17:smallerrors} for the Fourier remainder and its
derivative, divided by \(b_*\), by \(e_0,e_1\), respectively.
By \eqref{green17:multiplier},
\(b_*d/(4L)\ge2-\Gamma L/d\ge\alpha\).
Using \(L<4.297\), we can take the constants in the table below so that
\[
 e^{\Re\mathcal B_0+e_0b_*}\le M_*,\qquad
 \Gamma\pi L+4\pi+16e_0L\le J_* .
\]
\[
\begin{array}{c|c|cc|cc|cc}
 d&\Gamma&e_0&e_1&M_*&J_*& X/d\ \text{required}&r\\ \hline
 130\text{--}1000  &7&.326&2.22&.765&144&\ge 3&.0039\\
 1000\text{--}2000 &5.25&.266&1.81&.333&102&\ge 1.5&.0179
\end{array}
\]
For \(X\ge0\) the bounds on \(\mathcal B\) and \(\mathcal B'\) now give
\[
 |\mathcal G(q_j)|\le M_* r_X,\qquad |\mathcal G'(q_j)|\le2(1+e_1)M_* r_X/d .
\]
The phase change of the linear term across the two edges is within
\((\Gamma\pi L+4\pi)/d\) of a full turn, since
\[
 0\le 2\pi-\frac{b_*\pi(d-2)}{4L}
   \le \frac{\Gamma\pi L+4\pi}{d}.
\]
With the two Fourier remainders included this gives
\[
 \left|\mathcal B(q_2/(4L))-\mathcal B(q_1/(4L))+2\pi i\right|
 \le J_*/d .
\]
Integrate the exponential along the segment from
\(\mathcal B(q_1/(4L))\) to \(\mathcal B(q_2/(4L))+2\pi i\).
Its modulus on the segment is bounded by the larger endpoint modulus,
so \(|\mathcal G(q_2)-\mathcal G(q_1)|\le J_*M_* r_X/d\).

For \(X/d\) in the indicated ranges, \(M_*r_X<r/(1+r)^2<1/4\).
By Koebe's quarter theorem and the lower growth bound,
\(g_*^{-1}\) is defined on the whole disc \(|\mathcal G|\le M_*r_X\) there and
\(|g_*^{-1}(\mathcal G)|<r\). Write \(V_\zeta:=1/|\zeta|\). Inverting \(\theta\)
and taking the reciprocal gives, throughout this disc,
\[
 \begin{gathered}
 v=\frac{1-g_*^{-1}(\mathcal G)}{\zeta-\bar\zeta g_*^{-1}(\mathcal G)},\qquad
 |v-1/\zeta|\le\frac{2r}{1-r}V_\zeta,\\
 \left|\frac{dv}{d\mathcal G}\right|
 \le 2V_\zeta\left(\frac{1+r}{1-r}\right)^3 .
 \end{gathered}
\]
The derivative estimate uses
\(|(g_*^{-1})'(\mathcal G)|\le(1+r)^3/(1-r)\) from Koebe's distortion theorem.
Applying it to the straight segment between the two values of \(\mathcal G\)
and to the two tangent vectors, respectively, proves
\begin{equation}\label{green17:smallinput}
 \begin{aligned}
 |v_j-1/\zeta|&\le(P_0-1)V_\zeta,\\
 |v_2-v_1|&\le A_0 V_\zeta r_X/d,\qquad
 |v'_j|\le A_1 V_\zeta r_X/d .
 \end{aligned}
\end{equation}
Here the prime denotes differentiation in \(X\), and we use
\[
\begin{array}{c|c|ccc}
 d&X/d&P_0&A_0&A_1\\ \hline
 130\text{--}1000&\ge3&1.008&226&10.1\\
 1000\text{--}2000&\ge1.5&1.037&76&4.2
\end{array}
\]
Indeed, the upper bounds for \(A_0,A_1\) result from multiplying
\(2M_*((1+r)/(1-r))^3\) by \(J_*\) and by \(2(1+e_1)\), respectively.
We will also use
\[
 \begin{gathered}
 V_\zeta^2\le\frac{12(1-k)}{k(1-d^{-2})(2k-1)},\\
 \frac{|\Re(1/\zeta)|}{V_\zeta}=|p_*|V_\zeta
 <\begin{cases}.0143& (130\le d\le1000),\\ .0006& (1000\le d\le2000).
 \end{cases}
 \end{gathered}
\]
The first inequality follows from \eqref{green17:height} and
\(m_0\ge k(1-d^{-2})/12\). Using \(k>.938\) gives \(V_\zeta<.952\).
For \(d\ge1000\) use \(k\ge e^{-8.594/1000}>.9914428\) in the first
inequality to obtain \(V_\zeta<.325\). The bounds on the real part
follow from \(|p_*|<.015\) and \(|p_*|<.00169\), respectively.

For reproducibility, the decimal comparisons in this calculation can
all be made with rational bounds. In the estimate for \(M_*\) use
\(.6^{1.765}<.406\) and \(.3^{1.977}<.09253\), verified by taking
the thousandth power on both sides. For each remaining exponential
\(e^x\), \(|x|\le6\), use the Taylor polynomial of degree \(40\)
with error at most \(3^6|x|^{41}/41!\). Use \(\pi<3.141593\) for
\(J_*\) and bound square roots by squaring the proposed endpoints.

\subsubsection*{The paired normal derivatives}

We now return to the harmonic weight \(t(q)=\Re\Phi(q)-X\) and
the potential \(W\) of \eqref{green17:potential}. For the estimates
in degree \(d\ge2000\) we use the normalisation \(\chi_*\) in
Lemma~\ref{green17:fourier}.

Fix a chart \(j\) and \(b\in\mathcal S\). Write
\[
 q_-(X):=X+i\pi,\qquad q_+(X):=X+i(\pi d-\pi),\qquad
 v_\pm(X):=v(q_\pm(X)).
\]
The two omitted integrals, with the normalisation of
\eqref{green17:boundary}, have sum
\begin{equation}\label{green17:taildef}
 \mathcal E_R(b,j):=\frac1{2L}
 \sum_{\nu\in\{-,+\}}\int_R^\infty
 \big(t\,\partial_n W-W\partial_n t\big)(q_\nu(X))\,dX .
\end{equation}
Here \(n=n_\nu\), with \(n_-=-i\) and \(n_+=i\). The limiting vertical
integral is a separate term.

\begin{lemma}\label{green17:taillemma}
For every even \(d\ge130\), every \(R\ge3000\), each of the four
charts and every \(b\in\mathcal S\), we have
\begin{equation}\label{green17:tailbound}
 \mathcal E_R(b,j)<0.233 .
\end{equation}
\end{lemma}

\begin{proof}
We first put all four potentials in a common coordinate. Since
\(v=1/\mathcal T(q)\), the inverse change of variable and the
normalised primitive are
\[
 \widetilde x(v):=\omega\frac{1-(1-\beta_{\infty})v}{1+\beta_{\infty} v},\qquad
 f_j(v):=-\frac{b(p_j(\widetilde x(v)))}{g_j(\omega)} .
\]
We have \(\widetilde x(0)=\omega\), \(\widetilde x'(0)=-\omega\), \(f_j(0)=0\) and
\(f_j'(0)=1\). By the real symmetry in Lemma~\ref{green17:slits},
\[
 \mathcal W(v):=\frac{|f_j(v)|^2+|f_j^*(v)|^2}{2},\qquad
 f_j^*(v):=\overline{f_j(\bar v)},\qquad W(q)=\mathcal W(v(q)).
\]

Lemmas~\ref{model17:scales} and~\ref{green17:modelinput} give
\(s^2/\omega<0.053\), \(h/\omega>3\) and
\(0.2235<\beta_{\infty}<0.2389\). Thus the moduli of the images of the endpoints under
the inverse of \(v\mapsto \widetilde x(v)\) satisfy
\[
 \begin{aligned}
 \frac{1-s^2/\omega}{1-\beta_{\infty}(1-s^2/\omega)}
   &>\frac{0.947}{1-0.2235\cdot0.947}>1.19,\\
 \frac{h/\omega-1}{1+\beta_{\infty}(h/\omega-1)}
   &>\frac{2}{1+2\cdot0.2389}>1.19.
 \end{aligned}
\]
The pole \(-1/\beta_{\infty}\) is on the deleted negative ray. Hence \(\widetilde x(v)\)
maps the plane cut along \((-\infty,-1.19]\cup[1.19,\infty)\)
into \(\mathcal D_*\), and \(f_j\) is univalent there. The function
\[
 p(v):=\frac{v/1.19}{1+\sqrt{1-(v/1.19)^2}}
\]
maps this cut plane conformally onto the unit disc. Indeed its inverse
\(2\cdot1.19\,p/(1+p^2)\) maps the unit circle onto the two
cuts together with infinity. For any nonzero value off the cuts the
two roots are reciprocal, so precisely one lies in the disc.
Rationalising the denominator shows
that all Taylor coefficients of \(p\) are nonnegative. Apply the
coefficient theorem of de Branges~\cite{dB} to
\(p'(0) f_j(p^{-1}(z))\). Substitution of the series for \(p\)
preserves the coefficientwise majorant, so
\begin{equation}\label{green17:tailcoefficient}
 \big|[v^n]f_j\big|
 \le [v^n]\frac{p(v)}{p'(0)(1-p(v))^2}
 = [v^n]\frac{v}{1-v/1.19}=1.19^{1-n},\qquad n\ge1.
\end{equation}

\subsubsection*{The chord integral for \(130\le d\le2000\)}
Use \(V_\zeta:=1/|\zeta|\). By \eqref{green17:smallinput},
for \(X\ge R\) we have
\begin{equation}\label{green17:tailchord}
 \begin{aligned}
 |v_+-v_-|&\le A_0 V_\zeta e^{-\alpha X/d}/d,\qquad
 |v_\pm'|\le A_1 V_\zeta e^{-\alpha X/d}/d,\\
 |v_\pm-1/\zeta|&\le (P_0-1)V_\zeta.
 \end{aligned}
\end{equation}
The constants \((A_0,A_1,P_0)\) are \((226,10.1,1.008)\) for
\(d\le1000\) and \((76,4.2,1.037)\) for \(1000\le d\le2000\).
In the first range \(X\ge3d\), and in the second \(X\ge1.5d\).
We use the lower bounds for \(\alpha\) in the table below.

Every point of the chord from \(v_-\) to \(v_+\) belongs to the disc
in \eqref{green17:tailchord}. In the two ranges the respective bounds
for \(|\Re(1/\zeta)|/V_\zeta\) following \eqref{green17:smallinput}
are \(0.0143\) and \(0.0006\).
Consequently on the chord
\[
 \begin{array}{c|ccc}
 d & |\Re v|/V_\zeta &|\Im v|/V_\zeta
    & ((\Im v)^2-(\Re v)^2)/V_\zeta^2\\
 \hline
 130\text{--}1000 &<0.0223&>0.9918&>0.982\\
 1000\text{--}2000&<0.038 &>0.962 &>0.919
 \end{array}
\]
Write \(\phi(v):=\operatorname{Log} \widetilde x(v)\). In both ranges
\(|\Re v|<0.022\) and \(|v|<0.96\). We obtain
\(0.79<|\widetilde x(v)|/\omega<2\) and
\[
 |\Re\phi(v)|<6,\qquad
 |\phi'(v)|=\frac1{|(1+\beta_{\infty} v)(1-(1-\beta_{\infty})v)|}<1.03.
\]
For the derivative bound the denominator is at least \(1-|\Re v|\).

Let \(\eta_0\) be the last column's lower bound in the appropriate
row. On the chord we have
\[
 \begin{gathered}
 \Re\sqrt{1-(v/1.19)^2}\ge S,\qquad |p(v)|\le l,\\
 S:=\sqrt{1+\eta_0(V_\zeta/1.19)^2},\quad
 l:=\frac{P_0V_\zeta}{1.19(1+S)} .
 \end{gathered}
\]
Since \(|p'(v)|\le 1/(1.19 S(1+S))\), the Koebe growth and
distortion theorems applied to \(p'(0) f_j(p^{-1}(z))\) give
\[
 \begin{gathered}
 |f_j|\le C_0V_\zeta,\qquad |f_j'|\le C_1,\\
 C_0:=\frac{2P_0}{(1+S)(1-l)^2},\quad
 C_1:=\frac{2(1+l)}{S(1+S)(1-l)^3}.
 \end{gathered}
\]
Both constants increase with \(V_\zeta\). Indeed \(l\) increases,
\(l<0.356\), and \(S=(1+\theta l^2)/(1-\theta l^2)\) with
\(\theta:=\eta_0/P_0^2<1\). After substitution the only factors
whose monotonicity needs checking are
\((1-\theta l^2)/(1-l)\) and \((1+l)/(1+\theta l^2)\).
Their derivatives have positive numerators
\(1-2\theta l+\theta l^2\) and \(1-2\theta l-\theta l^2\).

For the summand \(|f_j|^2\) define the real differential form
\[
 \Omega_X:=2(\Re\phi-X)\Re(i\overline{f_j}\,df_j)
             -|f_j|^2\Re(i\,d\phi).
\]
The upper integral of \(\Omega_X\) minus the lower one gives the
sum in \eqref{green17:taildef} before division by \(2L\) for this
summand. The Cauchy--Riemann equations cancel the mixed terms in
the exterior derivative, giving
\[
 d_v\Omega_X=-4(\Re\phi-X)|f_j'|^2\,dA,\qquad
 \partial_X\Omega_X=-2\Re(i\overline{f_j}\,df_j).
\]
Pull this form back by
\((X,a)\mapsto (1-a)v_-(X)+a v_+(X)\) on
\([R,M]\times[0,1]\). In Stokes' formula the chord at \(M\)
contributes \(O_d((M+6)e^{-\alpha M/d})\), which tends to zero.
At \(R\) the chord contributes at most
\[
 \big(2(R+6)C_0C_1V_\zeta+1.03 C_0^2V_\zeta^2\big)
       A_0V_\zeta e^{-\alpha R/d}/d .
\]
The explicit derivative in \(X\) contributes at most
\(2C_0C_1 V_\zeta\int_R^\infty |v_+-v_-|\,dX\).
The absolute area Jacobian is at most
\(A_0A_1V_\zeta^2e^{-2\alpha X/d}/d^2\).
Integrating and averaging with the same estimate for \(f_j^*\)
therefore gives
\begin{equation}\label{green17:chordestimate}
 \begin{aligned}
 |\mathcal E_R(b,j)|\le\frac{A_0V_\zeta^2}{Ld}
 \bigg[&\Big(C_0C_1(R+6+d/\alpha)+0.515 C_0^2V_\zeta\Big)
                      e^{-\alpha R/d}\\
 &+\frac{A_1}{\alpha}C_1^2(R+6+d/(2\alpha))e^{-2\alpha R/d}\bigg].
 \end{aligned}
\end{equation}

In each row of the following table let \(d_0,d_1\) denote the two
endpoints. The first row uses \(128\) as a lower bound for \(d\).
Since \(k=e^{-2L/d}\) and \(L<4.297\), put
\[
 a:=8.594/d_0,\qquad
 k_0:=\max\{0.938,1-a+a^2/2-a^3/6\}\le k .
\]
By Lemma~\ref{green17:modelinput},
\[
 V_\zeta^2\le\frac{1-k}{m_0(2k-1)}
 \le\frac{12(1-k_0)}{k_0(1-d_0^{-2})(2k_0-1)} .
\]
For \(dV_\zeta^2\) replace \(1-k_0\) in the last numerator by
\(8.594\), using \(d(1-k)\le 2L\). In the first four rows choose
\(\alpha\le2-7\cdot4.297/d_0\) as displayed, and use \(1.977\)
in the remaining rows. Evaluate \(C_0,C_1\) at the listed upper
bound for \(V_\zeta\). To obtain the last column, factor \(d\) out
of the brackets in \eqref{green17:chordestimate}, write
\(V_\zeta^2=(dV_\zeta^2)/d\), and use \(1/d\le1/d_0\) and \(L>3.918\).
In the terms with exponential factors replace \(R/d\) by
\(3000/d_1\), since \((x+c')e^{-\alpha x}\) and
\((x+c')e^{-2\alpha x}\) decrease for \(x\ge1.5\), \(c'\ge0\).
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(d\)&\(V_\zeta\)&\(dV_\zeta^2\)&\(\alpha\)&\(C_0\)&\(C_1\)&
\(\lvert\mathcal E_R(b,j)\rvert\)\\
\midrule
128--256   &.952&126&1.765&2.126&3.465&.00000537\\
256--512   &.663&115&1.882&1.730&2.570&.01202\\
512--800   &.459&109&1.941&1.477&2.003&.10772\\
800--1000  &.364&107&1.962&1.368&1.760&.18461\\
1000--1400 &.325&106&1.977&1.379&1.701&.19149\\
1400--1600 &.274&106&1.977&1.319&1.573&.18839\\
1600--1800 &.256&105&1.977&1.299&1.530&.22083\\
1800--1900 &.241&105&1.977&1.282&1.495&.21882\\
1900--2000 &.235&105&1.977&1.275&1.480&.23270\\
\bottomrule
\end{tabular}
\end{center}
The entries following the degree range are upper bounds except
for the lower bounds on \(\alpha\). The rational enclosures used
in both tables are specified at the end of the proof. This proves
the assertion through degree \(2000\).

\subsection{The quadratic term from degree 2000 onwards}
For these degrees, the quadratic term \(|v|^2\) of \(\mathcal W\)
can be integrated with its sign. We write
\[
 w(q):=1-\mathcal T(q)^2/\zeta^2=1-Q(q)/Z,\qquad
 w_\pm(X):=w(q_\pm(X)),\qquad \eta:=|\Re\zeta|/|\zeta| .
\]
By Lemma~\ref{green17:largeinput} and \eqref{green17:petalZ}, for \(X\ge R\ge3000\),
\begin{equation}\label{green17:tailphase}
 \begin{gathered}
 |w_\pm|\le e^{-\gamma X/d},\qquad |\arg w_\pm|<71/d,\qquad
 |w_\pm'|\le3.03|w_\pm|/d,\qquad \gamma:=1.60,\\
 V_\zeta^2\le105/d,\qquad \eta\le36d^{-3/2},\\
 I_R=\frac1{2L}\sum_{\nu\in\{-,+\}}
 \int_R^\infty (X-\log\omega)
       (\partial_n |v|^2)(q_\nu(X))\,dX>0 .
 \end{gathered}
\end{equation}
Here \(V_\zeta^2=1/|Z|\le1/P\) and
\(\eta=|p_*|V_\zeta\le0.20(8.594/d)\sqrt{105/d}\).
In the expression for \(\mathcal E_R\) split the weight as
\[
 t=(\log\omega-X)+\Re(\Phi-\log\omega).
\]
The first summand times \(\partial_n|v|^2\) gives \(-I_R\).
We bound \(\lvert\mathcal E_R+I_R\rvert\).

We shall need both pointwise bounds on each edge and a sharper
bound on the difference of their imaginary parts. For the former put
\[
 \begin{aligned}
 r(X)&:=\sqrt{\frac{105}{d(1-e^{-\gamma X/d})}},&
 r_R&:=r(R),& \xi_R&:=e^{-\gamma R/d},\\
 h_R&:=\frac{\gamma R/d}{e^{\gamma R/d}-1},&
 \Lambda_p&:=\frac{1-(1-\xi_R)^{p/2}}{p},&
 J_{\Re}&:=\frac{71+2d\eta}{\gamma}.
 \end{aligned}
\]
Then \(r_R<0.24029\), since \(d(1-e^{-\gamma R/d})\) increases
with \(d\) and \(R\). Both edges satisfy
\begin{equation}\label{green17:tailradial}
 \begin{gathered}
 |v_\pm|\le r,\qquad |v_\pm'|\le\frac{3.03}{\gamma}(-r'),\qquad
 2X(-r')\le h_R r,\\
 |\Re(v_\pm-1/\zeta)|\le J_{\Re}(-r'),\qquad
 |\Re v_\pm|\le\eta r+\frac{71}{\gamma}(-r').
 \end{gathered}
\end{equation}
Indeed \(v_\pm=\zeta^{-1}(1-w_\pm)^{-1/2}\), with the branch
determined at infinity. Write \((1-z)^{-1/2}=\sum_{n\ge0}a_nz^n\).
The coefficients are positive, and
\[
 \sqrt{105/d}\sum_{n\ge1}n a_n e^{-\gamma nX/d}
       =\frac d\gamma(-r').
\]
This gives the derivative estimate, and
\(2X(-r')/r=(\gamma X/d)/(e^{\gamma X/d}-1)\).
The real part estimates follow from
\(\lvert\sin(n\arg w_\pm)\rvert\le71n/d\) and
\(\lvert\Re(1/\zeta)\rvert=\eta V_\zeta\), omitting the constant
term for the first one and using \(1\le n\) for every remaining term.

For \(p>0\) we have
\begin{equation}\label{green17:tailmoments}
 \int_R^\infty r^{p-1}(-r')\,dX=\Lambda_p r_R^p,\qquad
 \int_R^\infty Xr^2(-r')\,dX\le\frac{105}{\gamma}r_R\sqrt{\xi_R}.
\end{equation}
For the first identity use \(r(\infty)^2=105/d\). For the second
use \(s'\le2\sinh(s'/2)\) with \(s'=\gamma X/d\), which gives
\(X\le105/(\gamma r\sqrt{r^2-105/d})\), and integrate in \(r\).

\subsubsection*{Comparison at a common abscissa}
We next prove
\begin{equation}\label{green17:tailpair}
 |v_+-v_-|\le\frac{143}{\gamma}(-r'),\qquad
 |\Im(v_+-v_-)|\le5.2(-r').
\end{equation}
The second estimate will control the odd part of the potential.
For this we need the difference of the logarithmic moduli of
\(w_+\) and \(w_-\). We first compare their limits in the Koenigs
coordinate and then sum the change of this difference along the
two orbits.

Use \(\tau=q/(4L)\) and the notation of \eqref{green17:annulus}
on the lower horizontal line \(\Im\tau=\pi/(4L)\). In particular,
\[
 \xi=e^{2\pi i\tau}=\frac{4u}{(1+u)^2},\qquad
 e^{-2\pi i\mathcal B(\tau)/b_*}=g_0(p(u)),\qquad
 |u|,|p(u)|<0.096 .
\]
In these formulas \(p\) is the annulus map of
\eqref{green17:annulus}. Since \(g_0\) is univalent on the disc
with \(g_0(0)=0\), the coefficient theorem of de Branges gives
\[
 \left|\frac{g_0(z)}{z g_0'(0)}-1\right|
 \le(1-|z|)^{-2}-1<.224<\sin(.226)
 \qquad (0<|z|\le.096).
\]
The quotient therefore has principal argument of modulus below
\(.226\). Also \(\Re(1+u)>0\), and \(|\xi|<.318\) gives
\[
 \sin|\arg(1+u)|\le\frac{|u|}{|1+u|}
 =\frac{\sqrt{|\xi u|}}2<\sin(.088).
\]
Both comparisons use \(\sin t\ge t-t^3/6\). Take continuous
logarithms on the lower line in the identity
\[
 e^{-2\pi i(\mathcal B(\tau)+b_*\tau)/b_*}
 =\frac{g_0(p(u))}{p(u)g_0'(0)}
    \frac{g_0'(0)}4\,\frac{p(u)}{u}(1+u)^2 .
\]
By \eqref{green17:annulus}, the logarithm of \(p(u)/u\) differs
from a constant by less than \(10^{-60}\). Taking arguments, we
find that \(\Re(\mathcal B(\tau)+b_*\tau)\) differs from a fixed
real number by at most
\[
 \frac{b_*}{2\pi}(.226+2\cdot.088+10^{-60})<.0644 b_* .
\]

By \eqref{green17:petalshift}, the value of \(\mathcal T\) on
the upper edge at \(X\) is the image under
\(z\mapsto\overline{\mathcal L(z)}\) of its lower value at
\(X-2L\). This antiholomorphic map multiplies the modulus in the
Koenigs coordinate by \(\lvert\mathcal L'(\zeta)\rvert=e^{-b_*/2}\).
By \eqref{green17:reflection}, the values of
\(\Re(\mathcal B(\tau)+b_*\tau)\) on the two edges at the same
abscissa are precisely its lower values at \(X-2L\) and \(X\).
Using the Koenigs limit of \(e^{nb_*}w_\pm(X+4Ln)\) gives
\begin{equation}\label{green17:taillimit}
 \lim_{n\to\infty}d\big|\log|w_+(X+4Ln)|-\log|w_-(X+4Ln)|\big|
 \le .1288\,d b_*<4.44 ,
\end{equation}
since \(d b_*\le8L<34.376\).

Fix \(X\ge R\) and let \(D_X\) be the supremum of the sequence
in \eqref{green17:taillimit}. It is finite. Write
\(z_{\pm,n}:=Q(q_\pm(X+4Ln))\). By
\eqref{green17:radius17}, \eqref{green17:petalder} and the iteration
leading to \eqref{green17:sums},
\[
 \begin{aligned}
 |z_{\pm,n}-Z|&\le P\rho^{.97n},\\
 2P\ge\Re z_{\pm,n}&\ge R_n
 =17\rho^n+.31(1-\rho^n)/(1-\rho).
 \end{aligned}
\]
The logarithms of \(w_\pm(X+4Ln)\) differ by at most
\((D_X+142)/d\) by \eqref{green17:tailphase}. Integrating the
exponential along their joining segment and using the larger
endpoint modulus gives
\[
 |z_{+,n}-z_{-,n}|\le |Z|\rho^{.97n}(D_X+142)/d .
\]
On the chord from \(z_{-,n}\) to \(z_{+,n}\), the divided
difference \(C(z)\) of \(G\) has real part greater than \(0.98\).
By \eqref{green17:petalder},
\[
 \begin{aligned}
 |(\log C)'(z)|
 &\le\frac{1}{.98}\int_0^1(1-u)
              |G''((1-u)z+uZ)|\,du\\
 &\le\frac{.147}{.98}\int_0^1
              \frac{1-u}{((1-u)R_n+uP)^3}\,du
 =\frac{.147}{1.96\,P R_n^2}.
 \end{aligned}
\]
By \eqref{green17:petalstep} each change in the difference of
logarithmic moduli is the difference of \(\log|C|\) at the two
points. Sum from any starting index to infinity and use
\(|Z|/P<1.000001\), \eqref{green17:sums} and
\eqref{green17:taillimit}. We find
\[
 \begin{aligned}
 D_X&\le4.44+\frac{.147\cdot1.000001}{1.96}
    \left(\frac1{17^2}+\frac1{.97\cdot.31\cdot17}\right)(D_X+142)\\
 &\le4.44+.01494(D_X+142).
 \end{aligned}
\]
Consequently \(D_X<6.7\).

Let \(\xi_X:=e^{-\gamma X/d}\) and
\(\theta_\pm:=\arg w_\pm(X)\). Integrating the exponential between
\(n\log w_-\) and \(n\log w_+\) now gives
\[
 |w_+^n-w_-^n|\le\frac{n\xi_X^n}{d}\sqrt{142^2+6.7^2}.
\]
Insertion in the binomial series gives the first bound in
\eqref{green17:tailpair}. For the imaginary part first vary the
modulus, at a cost of at most \(6.7n\xi_X^n/d\) for the \(n\)-th
power. At fixed modulus use
\[
 |\cos(n\theta_+)-\cos(n\theta_-)|\le \tfrac12 n^2(71/d)^2,\qquad
 |\sin(n\theta_+)-\sin(n\theta_-)|\le142n/d .
\]
The first bound holds because both cosines lie between
\(1-n^2(71/d)^2/2\) and \(1\). The sine difference is multiplied
by \(\lvert\Re(1/\zeta)\rvert=\eta V_\zeta\). Since
\[
 \frac{\sum n^2a_n\xi_X^n}{\sum n a_n\xi_X^n}
    =\frac{1+\xi_X/2}{1-\xi_X},
\]
the coefficient of \(-r'\) for this estimate is at most
\[
 \frac1\gamma\left(6.7+142\eta+
    \frac{71^2(1+\xi_X/2)}{2d(1-\xi_X)}\right)<5.2 .
\]
For the last term the maximum is at \(X=3000\) and \(d=2000\).
Indeed it decreases with \(X\), and for fixed \(X\) its dependence
on \(s'=\gamma X/d\) is proportional to
\(s'+3s'/(2(e^{s'}-1))\). This function is increasing, since
\(s'/(e^{s'}-1)+s'/2=(s'/2)\coth(s'/2)\) is increasing by
\(\sinh s'\ge s'\). This proves \eqref{green17:tailpair}.

\subsection{Even and odd terms of the potential}
Write \(v=a+iy\) and split the homogeneous expansion into
\[
 \mathcal W(v)=|v|^2+\mathcal W_e(v)+\mathcal W_o(v),
\]
where \(\mathcal W_e\) contains the even degrees from four onwards
and \(\mathcal W_o\) the odd degrees from three onwards. The symmetry
\(\mathcal W(\bar v)=\mathcal W(v)\) makes these parts even and odd,
respectively, as functions of \(a\).
On \(|v|\le r\sqrt{1+\eta^2}\) we have
\begin{equation}\label{green17:tailderivatives}
 \begin{aligned}
 |\nabla\mathcal W_e|&\le9.5r^3,&
 \|\nabla^2\mathcal W_e\|&\le30.3r^2,&
 |\Delta\mathcal W_e|&\le32.8r^2,\\
 |\nabla\mathcal W_o|&\le5.8r^2,&
 \|\nabla^2\mathcal W_o\|&\le13.3r,&
 |\partial_a\Delta\mathcal W_o|&\le23.6 .
 \end{aligned}
\end{equation}
To prove these bounds, observe that the degree \(n\) part consists
of \(n-1\) ordered products \(v^m\bar v^{n-m}\), with coefficients
bounded by \(1.19^{2-n}\) in \eqref{green17:tailcoefficient}.
A derivative along a unit vector has at most \(n\) terms, and a
second derivative at most \(n(n-1)\). For the Laplacian the sum of
the factors is \(4\sum_{m=1}^{n-1}m(n-m)=2n(n^2-1)/3\).
Thus the gradient, Hessian and Laplacian have majorants with
respective coefficients
\[
 n(n-1),\qquad n(n-1)^2,\qquad 2n(n^2-1)/3
\]
times \(1.19^{2-n}\) and the appropriate power of the radius.
For the derivative of the Laplacian multiply its coefficient by
\(n-2\) and lower the power by one.

Here are explicit summation bounds. Since
\(\eta<.000403\) and \(r\le r_R<.24029\), the enlarged radius is
less than \(.241\). After taking out the indicated powers of \(r\)
in \eqref{green17:tailderivatives}, sum each coefficient times
\(.241^{n-4}\) for even \(n\) and \(.241^{n-3}\) for odd \(n\),
retaining the factor \(1.19^{2-n}\).
Stop at degrees \(42\) and \(43\), multiplying the last term in
each sum by \(10/9\). The ratio of consecutive terms of a fixed
parity thereafter is at most
\((.241/1.19)^2(42/38)^4<.1\). Multiplying each sum by
\((1+.000403^2)^3\) covers the enlargement of the powers taken out
and gives \eqref{green17:tailderivatives}.

The Cauchy--Riemann equations give the normal derivative of any
real potential \(B(a,y)\), multiplied by \(dX\) on the lower edge,
as \(B_a\,dy-B_y\,da\). On the upper edge the sign is reversed.
For a real base point \(a_0\) put
\[
 K(a,y):=\int_0^y B_a(a_0,z)\,dz-\int_{a_0}^a B_y(u,y)\,du .
\]
Differentiating in the two variables gives
\begin{equation}\label{green17:tailprimitive}
 B_a\,dy-B_y\,da=dK+\left(\int_{a_0}^a\Delta B(u,y)\,du\right)dy .
\end{equation}

For \(B=\mathcal W_e\) use \(a_0=\Re(1/\zeta)\), and retain only
the second integral with its minus sign as the primitive \(K_e\).
This choice makes \(K_e\) vanish at the common endpoint. The horizontal
segment of integration lies in \(|v|\le r\sqrt{1+\eta^2}\), since
\(|a_0|\le\eta V_\zeta\). The first integral contributes
\(B_a(a_0,y)\,dy\) to the remainder, where \(B_a(0,y)=0\) by
evenness. By \eqref{green17:tailradial} and
\eqref{green17:tailderivatives}, on either edge we get
\begin{equation}\label{green17:taileven}
 \begin{aligned}
 |K_e|&\le9.5r^3 J_{\Re}(-r'),\\
 \left|B_a(a_0,y)+\int_{a_0}^a\Delta B(u,y)\,du\right|
 &\le30.3r^2\eta V_\zeta+32.8r^2 J_{\Re}(-r').
 \end{aligned}
\end{equation}

For \(B=\mathcal W_o\) use \(a_0=0\) and both terms of \(K\),
writing \(K_o\) for the resulting primitive. Now \(\Delta B\) and
\(B_y\) vanish at \(a=0\). The remainder coefficient in
\eqref{green17:tailprimitive} has modulus at most \(11.8a^2\)
by integration of the last bound in
\eqref{green17:tailderivatives}. Put
\[
 \delta_R:=\eta+\frac{71}{2\gamma R}<.008 .
\]
By \eqref{green17:tailradial} we have \(|a|\le\delta_R r\)
on both edges and their joining chord. Along the chord,
\[
 |(K_o)_a|=|B_y(a,y)|\le13.3\delta_R r^2,\qquad
 |(K_o)_y|\le(5.8+11.8\delta_R^2)r^2<5.802r^2 .
\]
Here the first bound uses \(B_y(0,y)=0\) and the second follows
by comparing coefficients of \(dy\) in \eqref{green17:tailprimitive}.
Combining them with \eqref{green17:tailpair} gives
\begin{equation}\label{green17:tailodd}
 |K_o(v_+)-K_o(v_-)|
 \le \left(5.802\cdot5.2+13.3\delta_R\frac{143}{\gamma}\right)
                     r^2(-r').
\end{equation}

\subsubsection*{Integration of the remaining terms}
Put
\[
 F_R:=1+5.3/R,\qquad M_R:=(1-r_R/1.19)^{-2}.
\]
We have \(0<X-\log\omega\le F_R X\) for \(X\ge R\), since
\(-\log\omega=L+\ell<5.3\). On \(|v|\le r\) we have
\[
 |\phi'(v)|\le\frac1{(1-\beta_{\infty} r)(1-(1-\beta_{\infty})r)}<1.31,
 \quad |\mathcal W|\le M_R^2r^2,\quad
 |\nabla\mathcal W|\le2M_R^2r .
\]
The last two estimates follow by summing \eqref{green17:tailcoefficient}
for \(f_j,f_j^*\) and their derivatives. Thus
\(\lvert\Re(\Phi-\log\omega)\rvert\le1.31r\) and
\(\lvert\partial_n t\rvert\le1.31|v_\pm'|\) on the horizontal
edges. Their contributions to
\(L\lvert\mathcal E_R+I_R\rvert\) are bounded in total by
\[
 3\cdot1.31 M_R^2\,\frac{3.03}{\gamma}\Lambda_3 r_R^3
\]
using \eqref{green17:tailradial} and \eqref{green17:tailmoments}.

For the first term of \eqref{green17:tailprimitive} integrate by
parts against \(X-\log\omega\). If the modulus of a primitive, or
of the difference of two primitives, is at most
\(A r^{p-1}(-r')\), its weighted integral of the differential has
modulus at most
\[
 A\left(F_RR r_R^{p-1}(-r'(R))+\Lambda_p r_R^p\right)
 \le A(F_Rh_R/2+\Lambda_p)r_R^p .
\]
Indeed the term at infinity vanishes exponentially for fixed \(d\).
For \(K_e\) apply this to each edge with \(p=4\), then average.
For \(K_o\) the opposite signs in \eqref{green17:tailprimitive}
give a single difference. Thus \eqref{green17:tailodd} enters with
a factor \(1/2\) and \(p=3\).

In the remainder terms of \eqref{green17:tailprimitive} use
\(|dy|\le(3.03/\gamma)(-r')\,dX\).
For the even part, \eqref{green17:taileven} gives the two integrals
\[
 \begin{aligned}
 \int_R^\infty Xr^2(-r')^2\,dX
    &\le (h_R/2)\Lambda_4 r_R^4,\\
 V_\zeta\int_R^\infty Xr^2(-r')\,dX
    &\le(105/\gamma)r_R^2\sqrt{\xi_R},
 \end{aligned}
\]
by \eqref{green17:tailradial}, \eqref{green17:tailmoments}
and \(V_\zeta\le r_R\). For the odd part use
\[
 \begin{aligned}
 X a^2(-r')&\le
 X\left(\eta r+\frac{71}{\gamma}(-r')\right)^2(-r')
 \\
 &\le \eta^2 Xr^2(-r')+
  \left(\frac{71\eta}{\gamma}+
           \frac{71^2}{4\gamma^2R}\right)r^2(-r') ,
 \end{aligned}
\]
where \(X(-r')\le r/2\) and \(1/X\le1/R\).
Combining these bounds and enlarging \(30.3\) to \(32.8\) in
the even remainder yields
\begin{equation}\label{green17:tailhigh}
 \begin{aligned}
 L|\mathcal E_R+I_R|
 &\le3\cdot1.31 M_R^2\frac{3.03}{\gamma}\Lambda_3 r_R^3\\
 &\quad+9.5J_{\Re}(F_Rh_R/2+\Lambda_4)r_R^4\\
 &\quad+32.8F_R\frac{3.03}{\gamma}
      \left(\frac{J_{\Re}h_R}2\Lambda_4 r_R^4+
          \frac{105\eta}{\gamma}r_R^2\sqrt{\xi_R}\right)\\
 &\quad+\frac{5.802\cdot5.2+13.3\delta_R\cdot143/\gamma}{2}
          (F_Rh_R/2+\Lambda_3)r_R^3\\
 &\quad+11.8F_R\frac{3.03}{\gamma}
      \left[\left(\frac{71^2}{4\gamma^2R}+
          \frac{71\eta}{\gamma}\right)\Lambda_3r_R^3+
            \frac{105\eta^2}{\gamma}r_R\sqrt{\xi_R}\right].
 \end{aligned}
\end{equation}

Every term on the right is nonincreasing in \(R\).
Use \(R=3000\) and \(L>3.918\). On a row \(d_0\le d\le d_1\),
bound \(r_R,M_R\) at \(d_0\) and use
\(\eta\le36d_0^{-3/2}\), \(d\eta\le36d_0^{-1/2}\)
in \(J_{\Re},\delta_R\) and the remaining terms.
Bound \(\xi_R,h_R,\Lambda_p\) at \(d_1\), taking
\(\xi_R=h_R=1\) for the last row. This gives the following upper
bounds.
\begin{center}
\small
\begin{tabular}{@{}rr@{\qquad\quad}rr@{\qquad\quad}rr@{}}
\toprule
\(d\)&\(|\mathcal E_R+I_R|\)&
\(d\)&\(|\mathcal E_R+I_R|\)&
\(d\)&\(|\mathcal E_R+I_R|\)\\
\midrule
2000--2600&.154&4500--6000&.148&11000--16000&.127\\
2600--3400&.156&6000--8000&.140&16000--25000&.120\\
3400--4500&.154&8000--11000&.134&\(d\ge25000\)&.120\\
\bottomrule
\end{tabular}
\end{center}

For completeness, the two tables use the following rational
enclosures. Replace each \(e^{-x}\) for \(0\le x\le22\) by the
reciprocal of \(\sum_{n=0}^{100}x^n/n!\), rounded up to a multiple
of \(10^{-25}\). This is an upper bound by positivity. For the
first table \(x=\alpha\cdot3000/d_1\) has maximum
\(1.765\cdot3000/256<22\). Square the resulting upper bound for
\(e^{-x}\) to bound \(e^{-2x}\) in \eqref{green17:chordestimate}.
For the second table \(x\le2.4\). Use the same enclosure
in \(h_R=(\gamma R/d)\xi_R/(1-\xi_R)\). Enclose each square root
between consecutive multiples of \(10^{-25}\) by integer squaring.
Use the lower square root for \(S\) and for \(\sqrt{1-\xi_R}\)
in \(\Lambda_3\), and upper square roots for the remaining
majorants. The routines \texttt{low}, \texttt{coefficients},
\texttt{transfer(False)} and \texttt{high(False)} in
\texttt{limit491/edge380.py} give these finite calculations.
Since \(I_R>0\), the last table gives \(\mathcal E_R(b,j)<.156\)
for \(d\ge2000\). Together with \eqref{green17:chordestimate} this
proves the lemma.
\end{proof}

Taking \(R=758L\) as in \eqref{green17:cutoff} and integrating
\eqref{green17:tailbound} against the positive measures of
Proposition~\ref{green17:representation} gives
\[
 \sum_{j=1,3,4,5}\int_{\mathcal S}\mathcal E_R(b,j)\,d\sigma_j(b)
 <.233\sum_{j=1,3,4,5}\sigma_j(\mathcal S)=.233u(\omega).
\]

\subsubsection*{Reduction to four boundary integrals}

\begin{proposition}\label{green17:reductionlemma}
For every even \(d\ge130\), let \(\sigma_j\) be the measures in
\eqref{green17:density} and let \(J_j(b)\) be given by
\eqref{green17:cutoff}. Then
\begin{equation}\label{green17:reduction}
 \int_A g\,d\mu
 \le \sum_{j\in\{1,3,4,5\}}\int_{\mathcal S}J_j(b)\,d\sigma_j(b)
       +.653\,u(\omega).
\end{equation}
\end{proposition}

\begin{proof}
Split \eqref{green17:integral} into the integral over \(\Omega\)
and the remaining integral over \(\mathcal D\setminus\Omega\).
The latter is bounded above by \eqref{green17:realbound}.
For the former, integrate \eqref{green17:boundary} against
\(\sigma_j\) and sum over \(j\). For each \(j,b\) the right side
is \(J_j(b)\) plus the two integrals over \(X>758L\).
By \eqref{green17:tailbound} their sum is at most \(.233\).
The total mass is \(u(\omega)\) by \eqref{green17:density}.
Adding the two allowances proves \eqref{green17:reduction}.
\end{proof}

The potential in \eqref{green17:potential} already averages the
two squared moduli for \(b\) and \(b^*\). Thus
\(J_j(b)=J_j(b^*)\), and the symmetry of \(\sigma_j\) preserves
the integral under this averaging. Since \(u(\omega)>0\), it
suffices to prove \(J_j(b)<-.653\) for each chart and every
conjugate pair \(b,b^*\) in \(\mathcal S\).

\section{Interval evaluation of the boundary integrals}\label{high17:main}

Fix an even degree \(d\geq130\). The reduction
\eqref{green17:reduction} leaves a boundary integral \(J_j(b)\) for
each chart \(j\in\{1,3,4,5\}\) and each normalised univalent function
\(b\in\mathcal S\). In \eqref{green17:boundary} we retain the right
endpoint and stop the two horizontal integrals at \(R=2L(N-1)=758L\),
where \(N=380\) as in \eqref{green17:cutoff}. We shall bound all
these integrals by a finite calculation. The main difficulty is that
the coefficients of \(b\) are unknown. Their separate absolute bounds
give control of the tails. For the first 32 coefficients we also use
the second coefficient inequality after moving the origin to each of
44 points of the disc.

Write
\[
 b(z)=\sum_{m\geq0}(m+1)a_m z^{m+1},\qquad
 G_{m\ell}:=\Re(a_m\overline{a_\ell}).
\]
Here \(a_0=1\) and \(|a_m|\leq1\) by the coefficient theorem
of de Branges~\cite{dB}. The average of the two potentials for
\(b\) and \(b^*(z):=\overline{b(\bar z)}\) depends on the coefficients
only through the real Gram matrix \(G\). Indeed, the coefficient
of \(z^{m+1}\bar z^{\ell+1}\) in
\((|b(z)|^2+|b^*(z)|^2)/2\) is
\((m+1)(\ell+1)G_{m\ell}\). In particular, the pairing takes place
before one replaces complex products by real inner products.

\subsection{The matrix of the quadrature sum}\label{high17:nodes}
On each vertical side we use the 24-point Gauss--Legendre formula
on the full interval. On each horizontal side we divide every interval
of length \(2L\) into two equal parts and apply the same formula on
each part. Let \(v\in(-1,1)\) and \(w_v>0\) be a node and its weight
on the reference interval. The two vertical nodes are
\[
 -2L+\mathrm i\pi(1+v)/2,\qquad
 \mathrm i\bigl(\pi d-\pi(1+v)/2\bigr).
\]
The outward normal is \(1\) on both sides. The weight including the
normalisation in the Green formula is \(w_v\pi/(4L)\).
The horizontal nodes have abscissae
\begin{equation}\label{high17:abscissa}
 X=2L\left(k+\frac{v+2l-3}{4}\right),
 \qquad l\in\{0,1\},\qquad 0\leq k<380 ,
\end{equation}
and weights \(w_v/4\). The lower side has ordinate \(\pi\) and
normal \(-\mathrm i\). The upper side has ordinate \(\pi d-\pi\)
and normal \(\mathrm i\). We omit \(k=0\) on the upper side.

For the two initial ordinates, start at the abscissa in
\eqref{high17:abscissa} with \(k=0\). As in Section~\ref{green17:ends},
the value after \(k\) iterations, starting from \(x=\kappa(e^{q/d})\), is
\[
 \kappa\bigl((-1)^k e^{(q+2kL)/d}\bigr).
\]
For odd \(k\), reflection in the real axis interchanges the two
ordinates modulo \(2\pi d\) and conjugates the normals. The paired
potential is invariant under this reflection. Thus one can retain
the initial normal throughout a chain, using the lower half-plane
of \(x\) at even steps and the upper half-plane at odd steps.
This covers both horizontal sides once up to the same right endpoint.
There are \(24[2+2(380+379)]=36\,480\) finite nodes per chart.

The enclosures in Appendix~\ref{root:complex}, in particular
Proposition~\ref{model17:greenchain}, supply \(x\) and
\(\Phi':=d\log x/dq\) at the nodes. In the notation of that appendix
the positive and negative initial values are respectively
\(sI(e^{q/d})\) and \(sI(-e^{(q-\mathrm i\pi d)/d})\), where the
second expression uses \(q\) on the upper side. The chain advances
\(x\) by \(I((x/s)^{1/d})\). Its derivative is taken with respect to
the initial complex variable \(q\). The argument in the exponential
changes only by translation. At odd steps the subsequent reflection
conjugates the logarithmic derivative together with the normal.

\subsubsection*{The matrix at a node}
At a finite node of weight \(w\) and outward normal \(n\), set
\begin{align}
 V_m&:=(m+1)p_j(x)^{m+1},\notag\\
 W_m&:=\frac{w(m+1)p_j(x)^m}{g_j(\omega)^2}
 \left((m+1)t\, n\Phi' g_j(x)
       +\tfrac12\Re(n-n\Phi')p_j(x)\right).
 \label{high17:weights}
\end{align}
The normal derivatives of \(p_j(x)\) and \(t\) are
\(n\Phi' g_j(x)\) and \(\Re(n\Phi'-n)\), respectively.
Differentiating the paired potential in \eqref{green17:potential}
therefore gives the matrix entry
\begin{equation}\label{high17:outer}
 \Re(V_m\overline{W_\ell}+W_m\overline{V_\ell}).
\end{equation}
Each of the two products contributes half of the term containing
the normal derivative of \(t\).

At the right endpoint use instead
\begin{equation}\label{high17:infinity}
 V_m:=(m+1)p_j(x_\infty)^m
       \frac{\sqrt d\,p_j(x_\infty)}{g_j(\omega)},\qquad
 W_m:=\frac{\pi(1-2/d)}{4L}V_m .
\end{equation}
Then \eqref{high17:outer} gives the positive endpoint term with
factor \(\pi(d-2)/(2L)\). Keeping \(\sqrt d\,p_j(x_\infty)\)
together permits an enclosure on intervals of \(128/d\) with
left endpoint zero.

\subsection{Outward rounding}\label{high17:arith}

Both programs use the same interval operations in
\texttt{model491/green\_interval.hpp}.  A real interval has two finite,
ordered binary64 endpoints.  A complex interval is a Cartesian product
of two real intervals.  A single floating-point argument denotes its
exact dyadic value.  We describe how the operations preserve inclusion,
including at points where the quantities being multiplied are very small.

We use IEEE binary64 arithmetic on every thread, with round to nearest,
ties to even, signed zeros and gradual underflow.  The four arithmetic
operations and square root are correctly rounded, with no excess
precision, reassociation or contraction of products and sums.  Decimal
literals are rounded to the nearest binary64 value.  We use C++17 on
Linux x86-64 with at least 32-bit integers, assertions enabled and the
compiler options \texttt{-fno-fast-math} and \texttt{-ffp-contract=off}.
The tests below apply to runs in which all assertions pass.

Write \(\operatorname{fl}\) for this rounding and let \(u:=2^{-53}\) be
the unit roundoff.  For a finite result \(x:=\operatorname{fl}(y)\),
\[
 |x-y|\le u|y|+2^{-1075}
 \quad\text{and hence}\quad
 |x-y|\le\frac{u|x|+2^{-1075}}{1-u}<1.01u|x|+2^{-1074}.
\]
The program encloses \(y\) by rounding \(x-t\) and \(x+t\), where the
computed increment is
\[
\begin{aligned}
 t&:=\operatorname{fl}\bigl(\operatorname{fl}(4u|x|)+2^{-1010}\bigr)\\
  &\ge (1-u)^2\,4u|x|+(1-u)(2^{-1010}-2^{-1075})-2^{-1075}\\
  &>3.99u|x|+.99\cdot2^{-1010}.
\end{aligned}
\]
In either direction the final rounding leaves a displacement of at least
\((1-u)t-u|x|-2^{-1075}>2.98u|x|+.98\cdot2^{-1010}\).
This exceeds the error in \(x\) even when \(4u|x|\) underflows.

For a sum we add corresponding endpoints, and for a product we take
the extrema of the four corner products.  Rounding is monotone, so the
preceding enlargement need only be applied to the selected extrema.
Subtraction uses exact negation.  For reciprocals we first check that
the interval excludes zero, then reverse the endpoints.  Squaring uses
the interval of absolute values.  For a real square root we check that
the lower endpoint is nonnegative.  In both operations the lower bound
may be increased to zero.  The interval constructors reject nonfinite
or reversed endpoints.  In particular, an overflowing corner product
gives either a positive infinite upper bound or a negative infinite
lower bound.  If both squared endpoints overflow, the upper endpoint
still detects the overflow.

The centre \(m\) of \([a,b]\) is computed by halving \(a\) and \(b\) separately
and adding the results.  This keeps the centre finite.  Enlarging the
larger of the two rounded differences \(m-a\) and \(b-m\) upwards gives a
radius about the actual computed centre.  For a rectangle we take the
upper bound for the Euclidean norm of its two radii.  Enlarging both
coordinate intervals by a given nonnegative radius encloses the
corresponding disc enlargement.  A radius that overflows may be used
as the upper bound \(+\infty\) in a range test.  Conversion to a finite
interval requires the endpoint checks above.

Interpreting each endpoint as its nearest binary64 value gives
\[
\begin{aligned}
 \pi &\in [3.1415926535897927,3.141592653589794],\\
 \log 2 &\in [.6931471805599452,.6931471805599455].
\end{aligned}
\]
For the first interval use \(16\arctan(1/5)-4\arctan(1/239)\), bounding
each arctangent by the partial sums with 21 and 22 terms.  For the
second use \(2\sum_{j=0}^{20}3^{-2j-1}/(2j+1)\) and a positive remainder
at most \(2\cdot3^{-43}/(43(1-1/9))\).  These rational bounds lie
strictly between the respective endpoints.  The supplementary program
\path{model491/moment/green_interval_exact.py} checks these endpoint conversions by
comparing the decimal rational with the midpoints between the proposed
binary64 value and its two neighbours.  It then compares the bounds
with the resulting dyadic endpoints by rational arithmetic.

For \(e^a\) the program requires \(|a|<680\) and chooses an integer \(n\)
near \(a/\log 2\).  It checks the interval for \(a-n\log 2\) before
evaluating its exponential and multiplying by the exact factor \(2^n\).
The multiplier used to choose \(n\) is less than \(1.443\), so \(|n|<1000\).
For \(\log a\), \(a>0\), binary decomposition and exact scaling by two give
\(a=m2^{n-1}\) even for subnormal \(a\).  We evaluate
\(2\operatorname{arctanh}((m-1)/(m+1))\) and add \((n-1)\log 2\).
Monotonicity gives the two interval extensions.

For sine and cosine the program returns the full range \([-1,1]\) when
the radius exceeds the stored value of \(1.6\).  Otherwise it reduces the
centre \(m\) by \(n\pi/2\), checks the reduced interval and restores the
quadrant by \(n\) modulo four.  The test \(|m|<10^8\) and the multiplier
less than \(.637\) keep the integer conversion in range.  For the
computed radius \(h\) and \(|v|\le h\) we use
\[
 |\sin(m+v)-\sin m|\le h\min\{1,|\cos m|+h/2\}.
\]
The two bounds follow from the first derivative bound and Taylor's
formula with second derivative bounded by one.  The same argument
applies to cosine.  The lower bound on the enlargement ensures that
\(h/2\) is exactly representable.  The sum and the final product are
enlarged upwards separately, and we intersect the result with \([-1,1]\).

The table gives rational upper bounds for the
absolute reduced argument, the last degree retained in the Maclaurin
series and the absolute remainder.  The last column is the radius
added by the program.  All polynomials are evaluated by interval
Horner iteration.
{\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{lcccl}
 \text{function}& |z|\text{ bound}&\text{degree}&
 \text{remainder bound}&\text{radius}\\ \hline
 \exp z &.361&16& .361^{17}/(17!(1-.361/18)) &10^{-20}\\
 2\operatorname{arctanh}z &.181&27&
 2\cdot .181^{29}/(29(1-.181^2)) &10^{-21}\\
 \sin z &.801&21& .801^{23}/23! &10^{-21}\\
 \cos z &.801&20& .801^{22}/22! &10^{-21}\\
 \sinh z &.501&19&
 .501^{21}/(21!(1-.501^2/(22\cdot23))) &10^{-24}\\
 \arctan z &.422&45& .422^{47}/47 &10^{-18}
\end{array}
\]
}
The bounds follow by the alternating series estimate for sine, cosine
and arctangent, and by a geometric majorant for the other tails.
The argument bounds include the rounding of the thresholds
\(.36,.18,.8,.5,.421\).  Each remainder is less than a tenth of the
corresponding stored radius.  Outside the small range for \(\sinh\) we
use \((e^a-e^{-a})/2\), and for real \(a\) we use
\(\cosh a=\sqrt{1+\sinh^2 a}\).  The addition formulae now give rectangular
bounds for the complex exponential, hyperbolic sine and hyperbolic
cosine.  For \(|z|\le1/2\), the series for \(\sinh(z)/z\) also covers its
removable value at zero.  Through degree 18 its tail has modulus at most
\(2^{-20}/(21!(1-1/(4\cdot22\cdot23)))<1.87\cdot10^{-26}\),
below the added radius \(2\cdot10^{-26}\).

Complex multiplication uses the two real coordinate formulae.
Division multiplies by the conjugate and divides by the squared
modulus, whose lower bound must be positive.  For \(z=x+iy\), the
principal square root has real part \(\sqrt{(|z|+x)/2}\) and imaginary
part of modulus \(\sqrt{(|z|-x)/2}\).  We intersect both radicands with
the nonnegative half-line.  The sign of the imaginary part is positive
or zero for \(y\ge0\) and negative for \(y<0\).  When both cases occur we
include both signs.  If the real part of the square root has positive
lower bound, the identity \(2\Re\sqrt z\,\Im\sqrt z=y\) also gives an
enclosure.

For the principal logarithm the real part is \(\tfrac12\log |z|^2\).
The program requires a positive lower bound for \(|z|^2\) and takes
argument \(\pi\) on the negative real axis.  A rectangle meeting that
axis from below receives the full argument interval \([-\pi,\pi]\).
Otherwise the argument is continuous, has no interior critical point
and is monotone on every edge, since its partial derivatives are
\(-y/|z|^2\) and \(x/|z|^2\).  It suffices to enclose the four corner values.
At a corner, divide the smaller of \(|x|,|y|\) by the larger to obtain
\(r\).  The optional reduction
\(\arctan r=\pi/4-\arctan((1-r)/(1+r))\) is followed by the argument
test in the table.  Interchanging the coordinates and restoring the
signs gives the required quadrant.  For a prescribed boundary value
from the lower half-plane, conjugation before and after evaluation
gives the opposite determination on the cut.

\subsection{Interval evaluation in the four charts}\label{high17:charts}

The boundary integral requires both \(p_j(x)\) and \(g_j(x)=xp_j'(x)\)
at every quadrature node. Near \(\omega\), the direct formula for
\(p_j\) subtracts two nearly equal quantities. We therefore compute
the Taylor coefficients in the variable \(\operatorname{Log}(x/\omega)\)
once for each parameter interval and use them also at the right endpoint.
We describe the two versions of \texttt{charts491.hpp} in the supplement.
The interval operations are those of Section~\ref{high17:arith}.

\subsubsection*{Direct evaluation}

We use the coordinates in \eqref{green17:charts} and the derivatives in
\eqref{green17:derivatives}. At the interior nodes of the vertical sides
and at the initial nodes of both horizontal chains, \(x\) lies in the
lower half-plane, since
\(\kappa\) reverses half-planes. Each application of \(\psi\) exchanges
the two half-planes. Thus for the \(k\)-th iterate, counting the initial
value as \(k=0\), the evaluator takes the lower boundary value for even
\(k\) and the upper one for odd \(k\). We can intersect an input rectangle
with the corresponding closed half-plane before taking a root or logarithm.
If the side is unspecified and the rectangle straddles the real axis,
we use the common analytic continuation through \((s^2,h)\) when its
real projection lies there. Otherwise we enclose the two sides separately
and take their rectangular hull.

In Chart~1 the identity
\[
 w(x)=\operatorname{Log}x-\log h-
             2\operatorname{Log}(1+\sqrt{1-x/h})
\]
holds first on \((s^2,h)\) and then by continuation throughout
\(\mathcal D_*\). Replacing \(v_1(x)\) by \(\exp(w(x)/d)\) gives
\[
 \begin{aligned}
 p_1(x)&=\frac{d\sinh((w(x)-w(\omega))/(2d))}
                    {d\sinh((w(x)+w(\omega))/(2d))},\\
 g_1(x)&=\frac{d\sinh(w(\omega)/d)}
   {2\sqrt{1-x/h}\,[d\sinh((w(x)+w(\omega))/(2d))]^2}.
 \end{aligned}
\]
We evaluate \(d\sinh(z/d)\) by multiplying \(z\) by the even Taylor
polynomial of \(\sinh u/u\) through degree \(18\) at \(u=z/d\).
The evaluator checks \(|u|\le1/2\) and adds the error radius
\(2\cdot10^{-26}\) justified in Section~\ref{high17:arith}.

In Chart~3 we use
\(v_3(x)=\sqrt{\sqrt{x}-s^{3/2}}/\sqrt{.99-\sqrt{x}}\).
The two outer roots lie on opposite sides of the real axis for nonreal
\(x\). Their quotient agrees with the principal root of the ratio on
\((s^2,h)\), hence on \(\mathcal D_*\). Substituting the quotient in
\(p_3\) and clearing its denominator gives the derivative in the form
\[
 g_3(x)=
 \frac{\sqrt{x}\,v_3(\omega)(.99-s^{3/2})}
 {2\sqrt{\sqrt{x}-s^{3/2}}\,\sqrt{.99-\sqrt{x}}\,
  \big(\sqrt{\sqrt{x}-s^{3/2}}+v_3(\omega)\sqrt{.99-\sqrt{x}}\big)^2}.
\]
Here \(.99\) is evaluated as the rational number \(99/100\).
In Chart~4 we take two successive principal square roots of \(x/\omega\)
and use
\[
 p_4(x)=\frac{(x/\omega)^{1/4}-1}{(x/\omega)^{1/4}+1},
 \qquad g_4(x)=\frac{1-p_4(x)^2}{8}.
\]

For Chart~5 put \(y:=-\operatorname{Log}x-2L\) and
\(y_0:=-L-\log c\), where \(c=I(0)\). Using
\(U_+(y)=I(e^{-y/d})\) from Section~\ref{model17:green}, we have
\(\chi(x)=sU_+(y)\) and
\[
 p_5(x)=\frac{\sqrt{U_+(y)/U_+(y_0)}-1}
                   {\sqrt{U_+(y)/U_+(y_0)}+1},
 \qquad
 g_5(x)=-\frac{1-p_5(x)^2}{4}\frac{U_+'(y)}{U_+(y)} .
\]
The ratio under the square root lies on the same side of the real axis
as \(x\), since \(U_+(y_0)<0\). Appendix~\ref{root:complex} supplies the
intervals for \(U_+\) and \(U_+'\). For each chart we evaluate the signed
real derivative \(g_j(\omega)\) by substituting \(x=\omega\) and check
that its interval excludes zero. In particular \(g_1(\omega)<0\).

\subsubsection*{The common real parameter in Chart~5}

For a parameter interval of positive width, let \(\tau_0\) be its computed
midpoint clipped to the interval, and let \(r\) bound the distance from
\(\tau_0\) to either endpoint. The version in \texttt{r4wide} uses a common
real parameter \(\xi:=(\tau-\tau_0)/r\), where \(\tau=128/d\). Each quantity is
enclosed as \(A_0+\xi A_1\), with \(A_0,A_1\) in complex rectangles.
The representatives in these rectangles may depend on \(\tau\). For a
singleton we can use \(\xi =0\).

For each real centre polynomial or real analytic coefficient function \(a\),
the constant part encloses \(a(\tau_0)\). The coefficient of \(\xi\) encloses
\[
 r\left(\sum_{k=1}^{5}\frac{a^{(k)}(\tau_0)}{k!}(\tau-\tau_0)^{k-1}
        +\frac{a^{(6)}(\theta)}{6!}(\tau-\tau_0)^5\right)
\]
by evaluating the sixth Taylor coefficient on the entire interval.
Here \(\theta\) lies between \(\tau_0\) and \(\tau\).
For \(L,c\) we add the model error at the given \(\tau\) to the constant
part. In particular the segment for computing \(s=e^{-L}\) joins
\(L_*(\tau_0)+L-L_*(\tau)\) to \(L\). The interval for \(L\) contains both
endpoints even after intersection with \([4.0099,4.2381]\).
Indeed, for the coefficients \(a_k\) of \(L_*\) in \(2\tau-1\), the
second row of \texttt{green\_data.inc} gives
\[
 a_1+\sum_{k=2}^{15} k|a_k|<-.09437 .
\]
Thus the two endpoint sums at \(2\tau-1=\pm1\) give
\(4.0110244<L_*<4.2371314\), leaving room for the error
\(2.2\cdot10^{-11}\). These three comparisons use the listed dyadic
endpoints, taking the upper bound in the derivative sum and the lower
and upper bounds in the two endpoint sums. The mean value theorem now
allows the negative of the interval for \(s\) as the exponential
derivative factor.

For \(A=A_0+\xi A_1\) and \(B=B_0+\xi B_1\), the exact identities
\[
 AB=A_0B_0+\xi (A_1B_0+AB_1),\qquad
 \frac AB=\frac{A_0}{B_0}
   +\xi\,\frac{A_1-(A_0/B_0)B_1}{B}
\]
give the multiplication and division rules. For the square root the
coefficient is \(A_1/(\sqrt A+\sqrt{A_0})\). For the logarithm it is
\(\int_0^1 A_1/(A_0+v\xi A_1)\,dv\). We use these last two rules on
rectangles in the right half-plane. The rectangle enclosing the integrand
also contains its average by convexity.

Suppose that \(|\operatorname{Log}(x/\omega)|\le1.5\).
Lemma~\ref{model17:left} places the root \(z_*\) of \(E(z_*)=y\)
in \(|z_*+1.5|\le.95\), where \(E\) is the corrected centre polynomial.
The initial rectangle is
\([-2.451,-.549]+i[-.951,.951]\). With any fixed seed \(w\) we have
\[
 z_*=w+\frac{y-E(w)}
                {\int_0^1 E'(w+v(z_*-w))\,dv}
\]
whenever the denominator is nonzero. We evaluate \(E'\) on the
rectangular hull of \(w\) and the current enclosure of \(z_*\) and
require a strictly positive real part. This encloses the denominator.
We keep the common parameter in the numerator and intersect the resulting
rectangle with the previous one three times, re-evaluating the denominator
each time. The identity makes the enclosure independent of the accuracy
of the seed.

The evaluator requires a lower bound of \(1.4\) in binary64 for
\(\Re E'(z_*)\) before enlarging its interval, and a positive real part
for the ratio under the square root before accepting the chart.
We enlarge the intervals for \(z_*\) and \(E'(z_*)\) in each component
by \(3.41\cdot10^{-8}\) and \(9.71\cdot10^{-8}\), respectively.
By Lemma~\ref{model17:left} the first encloses \(U_+(y)/s\), and
the reciprocal of the second encloses \(U_+'(y)/s\). The common factor
cancels in the ratios for \(p_5,g_5\). At the centre we multiply the
first enclosure by \(s^2\) to recover \(\chi(\omega)\).
Whenever two enclosures are available for the same centre value or
circular sample we can intersect them. If the local procedure declines the sample, we use the direct
evaluation. All required interval and division checks must pass.

\subsubsection*{Taylor coefficients from circular samples}

For a fixed chart write
\[
 \mathcal P(v):=p_j(\omega e^v)=\sum_{n\ge1}c_nv^n,\qquad
 \mathcal P'(v)=g_j(\omega e^v).
\]
We try the radii \(R_0=2.375\) and \(2.125\) in this order, requiring
\[
       s^2<\omega e^{-R_0},\qquad
       \omega e^{R_0}<\min(h,.99^2).
\]
Since \(R_0<\pi\), only the real diameter of the disc maps to the
real axis. Thus \(\omega e^v\in\mathcal D_*\) throughout the disc.
By Lemma~\ref{green17:slits}, \(\mathcal P\) is holomorphic there,
\(|\mathcal P|<1\), the coefficients are real and \(|c_n|\le R_0^{-n}\).
If either the radius selection or the sampling fails, we use the
direct formula for finite nodes.

The linear coefficient is \(g_j(\omega)\). To enclose \(c_n\) for
\(2\le n\le28\), take the \(48\)-th roots of unity and sample at
radius \(3/2\). The two sums are
\[
 \frac{\sum_{\zeta^{48}=1}\mathcal P(3\zeta/2)\bar\zeta^n}
      {48(3/2)^n},
 \qquad
 \frac{\sum_{\zeta^{48}=1}\mathcal P'(3\zeta/2)\bar\zeta^{n-1}}
      {48n(3/2)^{n-1}} .
\]
Conjugate pairs contribute twice the real part of the upper sample,
and each real sample occurs once. The exact arguments \(3\zeta/2\)
satisfy the closed-disc hypothesis of the local inverse even when
their rectangular enclosures extend slightly beyond the circle.
Orthogonality leaves the terms of degree \(n+48m\), \(m\ge0\).
Their multipliers are \((3/2)^{48m}\) and
\((1+48m/n)(3/2)^{48m}\), respectively. With
\(\delta:=(3/(2R_0))^{48}\), the two sums differ from \(c_n\) by at most
\[
 R_0^{-n}\frac{\delta}{1-\delta},\qquad
 R_0^{-n}\left(\frac{\delta}{1-\delta}
                 +\frac{48\delta}{n(1-\delta)^2}\right).
\]
We intersect the two enlarged intervals with the Cauchy bound.

\subsubsection*{Evaluation near the centre}

Let \(v_0\) be the computed midpoint of the rectangle enclosing
\(v=\operatorname{Log}(x/\omega)\), let \(\rho\) bound \(|v-v_0|\),
and let \(u\) be its computed modulus bound. We use the polynomial
only for \(u\) at most the binary64 value of \(.801\).
Write \(f_n,e_n\) for the midpoint and outward radius of the interval
for \(c_n\). Put
\[
 \mathcal P_{28}(v):=\sum_{n=1}^{28}f_nv^n,\qquad
 M_2(u):=\sum_{n=2}^{28}n(n-1)|f_n|u^{n-2}.
\]
Taylor's formula on the segment from \(v_0\) to \(v\), followed by the
Cauchy bound for the tail, gives, with \(t:=u/R_0\),
\[
 \begin{aligned}
 |\mathcal P(v)-\mathcal P_{28}(v_0)|
 &\le \sum_{n=1}^{28}e_nu^n
      +\rho\bigl(|\mathcal P_{28}'(v_0)|+\rho M_2(u)/2\bigr)
      +\frac{t^{29}}{1-t},\\
 |\mathcal P'(v)-\mathcal P_{28}'(v_0)|
 &\le \sum_{n=1}^{28}ne_nu^{n-1}
      +\rho M_2(u)
      +\frac{t^{28}}{R_0(1-t)}\left(29+\frac{t}{1-t}\right).
 \end{aligned}
\]

Here the implementation evaluates the two polynomials and the three
nonnegative sums by Horner's rule in binary64 arithmetic. We justify
the additional \(2\cdot10^{-11}\) in each component.
In \texttt{r4wide} the test \(|f_1|,e_1\le1\) is explicit.
In \texttt{r4fixed}, \texttt{chart\_norm.cpp} reconstructs the centre
before circular sampling, using \(128/[d,d]\) for each even
\(130\le d\le8192\). For each of the four signed intervals the test
takes the minimum and maximum of the absolute values over these
\(4032\) inputs, giving
\[
              .08514< |g_j(\omega)| < .14042 .
\]
It also checks \(|f_1|,e_1<1\) directly. For \(n\ge2\) the outward
calculation of \(R_0^{-n}\) uses at most \(28\) divisions of positive
normal numbers. The relative expansion per division is below
\(10^{-14}\) by Section~\ref{high17:arith}, so
\(|f_n|,e_n\le(1+10^{-12})(8/17)^n<2^{-n}\).
In particular the absolute value of each added term in the five
recurrences is at most one.

We have \(u<.802\), \(\rho<.803\) and \(t<.378\). The modulus bound
includes the computed midpoint, since the outward expansion in the
squared norm covers a possible subnormal rounding error in halving
the endpoints. If the preceding Horner value has modulus at most six,
one step uses at most eight elementary operations on real components
with intermediate absolute values below twelve. Each rounding error
is at most \(12\cdot2^{-53}+2^{-1074}\). The product errors enter the
sums with coefficients of modulus one, so the error per step is below
\(2\cdot10^{-14}\). Since
\(.802\cdot6+1+2\cdot10^{-14}<6\), induction gives this bound at every
step. The accumulated error is below
\(2\cdot10^{-14}/(1-.802)<1.1\cdot10^{-13}\), including the final
multiplication by \(v_0\) in \(\mathcal P_{28}\).

The two squares, addition and square root used for the derivative
modulus contribute less than \(4\cdot10^{-15}+10^{-150}\). Indeed the
relative part is bounded by \(4\cdot2^{-53}\) times six, and taking
the square root of the accumulated subnormal error costs less than
\(10^{-150}\). In the tail terms the initial division for \(t\)
costs less than \(10^{-16}\). The error in each successive power is
at most \(.378\) times the preceding error plus \(3\cdot10^{-16}\),
hence below \(10^{-15}\). Since \(1-t>.62\), the multiplier of
\(t^{28}\) in the derivative tail is below \(23\). The error in
\(1-t\) is below \(3\cdot10^{-16}\), whence division gives errors below
\(10^{-15}\) in \(t/(1-t)\) and \(5\cdot10^{-14}\) in the multiplier.
Each tail therefore costs less than \(10^{-13}\).
The remaining additions and multiplications in either bound take at
most twelve operations on quantities of modulus below \(25\).
Using \(u<.802\) and \(\rho<.803\) to propagate the preceding errors
gives a total loss below \(3\cdot10^{-12}\) in each component, within
the stated allowance.

\subsubsection*{The right endpoint}

Lemma~\ref{green17:endpoint} supplies enclosures of \(x_\infty\)
and \(w_\infty:=\sqrt d\,\operatorname{Log}(x_\infty/\omega)\).
Put \(z:=w_\infty/\sqrt d\). The routine \texttt{chart\_end491.hpp}
evaluates
\[
 B_j:=\frac{\sqrt d\,p_j(x_\infty)}{g_j(\omega)}
 = w_\infty\left(1+
       \frac{1}{g_j(\omega)}\sum_{n=2}^{\infty}c_nz^{n-1}\right).
\]
Here \(c_n\) are the coefficients of the chart being evaluated.
When \(|z|<R_0\) the tail of the sum after \(n=28\) is at most
\[
 \frac{(|z|/R_0)^{28}}{R_0(1-|z|/R_0)}.
\]
This uses the full coefficient intervals. The quotient \(\mathcal P(z)/z\)
extends holomorphically to zero with value \(g_j(\omega)\), so the
formula works on the interval containing \(1/d=0\) without dividing
by its square root. At \(z=0\) the parenthesis in this formula equals one.
If the series is unavailable or the lower endpoint of \(\tau\) is at
least \(1/4096\), we also try the direct quotient, requiring a positive
lower bound on \(1/\sqrt d\). We intersect the two results when both
are available. At least one evaluation must succeed.

The routine \texttt{infinity} in \texttt{g491.hpp} recovers the chart
coordinate as \(p_j(x_\infty)=g_j(\omega)B_j/\sqrt d\). Hence
\(V_m=(m+1)p_j(x_\infty)^mB_j\) in \eqref{high17:infinity} is the
coefficient of \(a_m\) in the scaled primitive. The two terms in
\eqref{high17:outer} together give the weight \(\pi(1-2/d)/(2L)\)
on its squared modulus after pairing the conjugate coefficients.

\section{The sign of the drift in high degrees}\label{root:highsign}
\subsection{The quadrature error}\label{high17:gauss}

We estimate the quadrature error before restricting the power series of
\(b\) to finitely many terms.  For a fixed chart \(j\), let
\(E_{\ell m}\) denote the difference between the integral and the exact
24-point Gauss--Legendre sum for entry \((\ell,m)\) of the matrix of
the finite edges in \(J_j(b)\), including the factor \(1/(2L)\).
We call each interval on which the rule is applied a panel.

\begin{lemma}\label{high17:gauss-bound}
For every even \(d\geq130\), if
\(\lvert p_j(x)\rvert\leq .48\) at the quadrature nodes, then
\[
    \sum_{\ell,m\geq0}|E_{\ell m}|<3.18\cdot10^{-7}.
\]
\end{lemma}

\begin{proof}
We first specify the exact rule enclosed by the numerical tables.
Write \(P_n\) for the Legendre polynomial normalised by \(P_n(1)=1\).
For a zero \(\alpha\) of \(P_{24}\) the weight is
\[
     \frac{2}{(1-\alpha^2)P_{24}'(\alpha)^2}.
\]
Indeed, the three-term recurrence gives
\[
 \sum_{r=0}^{23}\frac{2r+1}{2}P_r(v)P_r(\alpha)
     =12P_{23}(\alpha)\frac{P_{24}(v)}{v-\alpha}.
\]
The integral of this kernel is one.  Dividing by its value at
\(v=\alpha\) gives the Lagrange polynomial for that node, and
\((1-\alpha^2)P_{24}'(\alpha)=24P_{23}(\alpha)\) gives the weight.
Division by \(P_{24}\) and orthogonality prove exactness through
degree \(47\).  The weights are positive and sum to two.

The following integer test identifies the nodes and weights in the
common order-24 table in \texttt{gauss491.hpp}.
Use the denominator \(D:=2^{144}\) for the hexadecimal endpoints.
Rodrigues' formula gives the integer polynomial
\[
  2^{24}D^{24}P_{24}(m/D)=
  \sum_{r=0}^{12}(-1)^{12-r}\binom{24}{12-r}
        \binom{24+2r}{24}D^{24-2r}m^{2r}.
\]
The twelve positive node intervals are disjoint and strictly ordered
in \((0,1)\).  Evaluating this polynomial at their left endpoints
gives alternating signs starting with \(+\), and the right endpoints
give the opposite signs.  Reflection therefore accounts for all
24 zeros.  The smallest positive node is less than \(.065\).
Bisect the intervals in the integer variable \(m\) until each has
width one, retaining opposite signs.  This takes 1085 bisections
in total.  On each resulting interval \([l,u]\), sum the lower and
upper bounds of the differentiated monomials separately and take
the absolute value of the resulting interval.  This gives an enclosure
\([A,B]\) of the modulus of the derivative with respect to \(m\).
In all twelve cases \(A>0\),
and the tabulated weight interval strictly contains
\[
  \left[
  \frac{2^{49}D^{48}}{(D^2-l^2)B^2},
  \frac{2^{49}D^{48}}{(D^2-u^2)A^2}
  \right].
\]
These tests use only integer evaluation and cross multiplication.

By Lemma~\ref{model17:scales} we have \(3.918<L<4.297\).
By Lemma~\ref{green17:slits}, \(1/|g_j(\omega)|<14\) and
\(p_j\) maps the common slit domain into the unit disc.

Use a Bernstein ellipse of parameter \(3\) on every panel.
For a panel of half-length \(a\) its semiaxes in the \(q\)-plane
are \(5a/3\) along the panel and \(4a/3\) perpendicular to it.
Write \(r\) for \(|p_j(x(q))|\) at a point of the ellipse or its
interior.  We claim that on all these closed ellipses
\begin{equation}\label{high17:gauss-ellipse}
   \frac{1+r}{1-r}<54,\qquad
   |(p_j\circ x)'|\leq 2(1-r^2),\qquad
   |x'/x|\leq4 .
\end{equation}
The first quotient is the exponential of the hyperbolic distance
from \(0\) in the unit disc, with curvature \(-1\).

For a horizontal panel, \(a=L/2<2.15\).
On the strip \(0<\Im q<\pi d\), the function \(x(q)=\kappa(e^{q/d})\)
is univalent and takes values in the lower half-plane.
The strip has hyperbolic density \(1/(d\sin(\Im q/d))\).
On the panel it is less than \(.319\).  The nearest Gauss node
to the centre is within \(.065a\), so Schwarz--Pick bounds the
quotient at the centre by
\[
      \frac{1.48}{.52}\exp(.319\cdot.065\cdot2.15)<3 .
\]
By symmetry we may compute the strip distance on the lower edge.
Write \(u+iv\) for the displacement from the centre, so that
\(u^2+v^2<3.6^2\) and \(|v|<2.87\).
The map \(q\mapsto e^{q/d}\) gives the distance \(\delta\) by
\[
  \cosh\delta
  =1+\frac{\cosh(u/d)-\cos(v/d)}
           {\sin(\pi/d)\sin((\pi+v)/d)}
  \leq 1+\frac{1.01\cdot3.6^2}{2\cdot3.14\cdot.27}<9 .
\]
Here \(\sin y\geq y(1-y^2/6)\) for \(y\geq0\),
\(\cosh y-1\leq y^2/(2-y^2)\) for \(|y|<1\), and
\(1-\cos y\leq y^2/2\).  Thus \(e^\delta<18\).
Schwarz--Pick gives the first estimate in
\eqref{high17:gauss-ellipse}.  The density on this ellipse is less
than \(4\), since \(\pi-|v|>.27\).  Applying Schwarz--Pick to the
disc-valued chart and to the half-plane-valued function \(x\)
gives the derivative bounds.

For a vertical panel the semiaxes are \(5\pi/6<2.62\)
and \(2\pi/3<2.1\).  By Lemma~\ref{green17:verticalslits}, the disc of
radius \(4\) about its centre lies in the continuation domain
of \(x\) and all four compositions \(p_j\circ x\).
In this disc, comparison with
the nearest Gauss node bounds the quotient at the centre by
\[
    \frac{1.48}{.52}\frac{4+.065\pi/2}{4-.065\pi/2}<4 .
\]
On the ellipse it is therefore less than
\(4(4+2.62)/(4-2.62)<20\).  The open unit disc about every point
of the ellipse lies in the continuation domain, since the real
part in the translated coordinate is at most \(2.1\).
Schwarz--Pick and the Koebe quarter theorem, using that \(x\)
omits zero, give the last two estimates in
\eqref{high17:gauss-ellipse}.

We now extend the matrix entries analytically in the signed
arclength parameter of the panel.  On a vertical edge
\(\bigl|\log|x|\bigr|<11\) by \eqref{green17:vertical-log}.
On a horizontal edge \(|x'/x|\leq .319\).  A panel at step \(k\)
is within horizontal distance \(2L(k+1)\) of the corresponding
vertical edge, and \(|X|\leq2L(k+1)\) there.  Thus at every
panel centre
\[
     |t|=\bigl|\log|x|-X\bigr|
           \leq 11+1.319\cdot 2L(k+1)<24+12k ,
\]
with \(k=0\) for the vertical panels.

In the panel parameter \(\xi\) extend the conjugate of a holomorphic
factor \(\varphi(\xi)\) as \(\overline{\varphi(\bar\xi)}\).  This reflection
preserves the ellipse.  In particular the real part defining
\(t=\Re(\log x-q)\) extends by averaging the holomorphic factor
and its reflection, using a branch of \(\log x\) on the ellipse.
Its derivative has modulus at most \(5\) by
\eqref{high17:gauss-ellipse}.  The same bound holds for the
extension of \(\partial_n t=\Re(n(x'/x-1))\).
Integration from the centre over a distance less than \(3.6\)
therefore bounds the modulus of the extended \(t\) by \(42+12k\).

The holomorphic factors of the matrix are
\[
       B_m(q):=\frac{m+1}{g_j(\omega)}p_j(x(q))^{m+1},
       \qquad m\geq0 .
\]
Summing geometric series and using \eqref{high17:gauss-ellipse}
gives
\[
  \sum_m |B_m|\leq \frac{14r}{(1-r)^2}<\frac{14}{4}\,54^2,
  \qquad
  \sum_m|B'_m|\leq
     28(1-r^2)\frac{1+r}{(1-r)^3}<28\cdot54^2 .
\]
The same bounds hold at the reflected point.  The matrix kernel
is the real part of
\[
   t\big(n B'_\ell\overline{B_m}
        +B_\ell\overline{n B'_m}\big)
            -(\partial_n t)B_\ell\overline{B_m}.
\]
Taking its real part by reflection and summing the moduli of
all its entries gives the uniform bound
\[
   196\cdot54^4\left(42+12k+\frac5{16}\right).
\]

For each finite square of entries, rescale the panel to \([-1,1]\).
Apply the Laurent coefficient formula after the substitution
\(\xi:=(w+w^{-1})/2\) on \(|w|=3\).
Summing absolute values inside the circle integral bounds the
sum of the moduli of the Chebyshev coefficients of degree \(s'\geq1\)
by twice the last display times \(3^{-s'}\), independently of the
size of the square.  All odd degrees cancel by symmetry, and
degrees below \(48\) are exact.  For each remaining Chebyshev
polynomial the absolute error is at most \(4\), by positivity of
the weights.  Restoring the half-length and letting the squares
increase, the sum of the absolute errors on one panel, before
division by \(2L\), is at most
\[
  \frac{8\cdot 2.15\cdot196\cdot54^4(42+12k+5/16)}
       {3^{48}(1-3^{-2})}
     <1.711\cdot10^{-11}(1+k/2).
\]
At step zero there are two horizontal panels and two vertical
panels.  At each later step there are four horizontal panels.
The sum of the factors \(1+k/2\) is \(N^2+3N\), so the required
sum is less than
\[
    \frac{(380^2+3\cdot380)\,1.711\cdot10^{-11}}{7.836}
       <3.18\cdot10^{-7}.
\]
Since \(|G_{\ell m}|\leq1\), the resulting error in \(J_j(b)\)
is less than \(10^{-6}\) for every normalised univalent \(b\).
\end{proof}

\subsubsection*{Truncation at the nodes}
The same rule applies to \eqref{high17:weights} and
\eqref{high17:infinity}. Let \(r\) be the computed upper bound
on the modulus of the chart coordinate. We keep the first \(k\)
entries of each vector. The successive choices of \(k\) are
\(7,9,11,14,17,21,26,32\), using the first strict upper threshold
for \(r\) in the list
\[
 .012,\quad .033,\quad .07,\quad .13,\quad .20,\quad .28,\quad
 .36,\quad .48 .
\]
The thresholds in the program are binary64 numbers. The tail
bound is valid for every choice of \(k\) in this list. Direct
summation gives
\begin{align*}
 \sum_{m\geq k}(m+1)r^m
 &=r^k\left(\frac{1}{(1-r)^2}+\frac{k}{1-r}\right),\\
 \sum_{m\geq k}(m+1)^2r^m
 &=r^k\left(\frac{1+r}{(1-r)^3}
             +\frac{2k}{(1-r)^2}+\frac{k^2}{1-r}\right).
\end{align*}
Apply these formulas to the absolute values of the vector entries,
using \(k=0\) for the full sums. Since \(|G_{m\ell}|\leq1\),
the loss at a node is at most
\[
 2\left(\sum_{m\geq k}|V_m|\sum_{\ell\geq0}|W_\ell|
       +\sum_{m\geq0}|V_m|\sum_{\ell\geq k}|W_\ell|\right).
\]
This counts every omitted product at least once.

We add the retained entries of \eqref{high17:outer} as intervals,
extending each local matrix by zeros to size \(32\). Let
\(\widehat A\) be the real symmetric matrix of their midpoints.
To the sum of the preceding tail bounds we add the radii about
these midpoints, once on the diagonal and twice below it. Denote
the resulting upper bound by \(e\). Lemma~\ref{high17:gauss-bound}
then gives
\begin{equation}\label{high17:finite}
 J_j(b)\leq\sum_{m,\ell=0}^{31}\widehat A_{m\ell}G_{m\ell}
                +e+10^{-6}.
\end{equation}
In particular, the truncation bound is needed only for the
discrete sum. The quadrature estimate already covers the full
series.

\subsection{Pointwise constraints and elimination}\label{high17:matrix}

We bound \(\sum_{i,j=0}^{31} \widehat A_{ij}G_{ij}\) for the midpoint matrix of each chart.
The coefficients \(a_j\) come from a single univalent function.
Moving the origin to several points of the disc gives quadratic constraints
on these coefficients that we can add to the form before completing squares.

For \(|z|<1\), the normalised univalent function
\[
 \frac{b\big((z+\zeta)/(1+\bar z\zeta)\big)-b(z)}
 {(1-|z|^2)b'(z)}
\]
has second coefficient \((1-|z|^2)b''(z)/(2b'(z))-\bar z\).
The Bieberbach bound on this coefficient gives
\[
 \big|(1-|z|^2)b''(z)-2\bar z b'(z)\big|\le 4|b'(z)|.
\]
We need an inequality involving only
\(b_{32}(z):=\sum_{j=0}^{31}(j+1)a_jz^{j+1}\).
Since \(|a_j|\le1\), the error in its first derivative on \(|z|=r\)
is at most
\[
 \mathcal R_{32}(r):=\sum_{j=32}^{\infty}(j+1)^2r^j
 =r^{32}\left(\frac{1089}{1-r}+\frac{66r}{(1-r)^2}
                     +\frac{r(1+r)}{(1-r)^3}\right).
\]
The error in its second derivative is at most \(\mathcal R_{32}'(r)\).
The triangle inequality therefore gives
\[
 \left|\frac{(1-r^2)b_{32}''(z)-2\bar z b_{32}'(z)}4\right|
 \le |b_{32}'(z)|+
 \left(1+\frac r2\right)\mathcal R_{32}(r)
       +\frac{1-r^2}{4}\mathcal R_{32}'(r).
\]
The verifier checks that each of the \(44\) points in
\texttt{policies491.hpp} has modulus less than \(0.50071\).
For \(j\ge32\) the factor \((1-r^2)r^{j-1}\) increases up to \(r=313/625\),
since \(j-1-(j+1)r^2>0\) throughout this interval.
Substitution in the rational formula above gives
\[
 (1+2^{14})\left[
 \left(1+\frac r2\right)\mathcal R_{32}(r)
       +\frac{1-r^2}{4}\mathcal R_{32}'(r)
 \right]_{r=313/625}^{\,2}<9.86\cdot10^{-7}.
\]
Let \(\eta\) be the binary64 value of \(1.01\cdot10^{-6}\), which exceeds
\(10^{-6}\). Squaring the derivative estimate and using
\(2uv\le 2^{-14}u^2+2^{14}v^2\), we obtain at every listed point
\begin{equation}\label{high17:point}
 (1+2^{-14})|b_{32}'(z)|^2-
 \left|\frac{(1-|z|^2)b_{32}''(z)-2\bar z b_{32}'(z)}4\right|^2
 +\eta\ge0 .
\end{equation}

We average \eqref{high17:point} for \(b\) and \(b^*\) at the same \(z\)
to express both squares in terms of \(G\). For any complex coefficients \(c_j\),
\[
 \frac12\left(\left|\sum_{j=0}^{31}c_ja_j\right|^2+
              \left|\sum_{j=0}^{31}c_j\bar a_j\right|^2\right)
 =\sum_{i,j=0}^{31}\Re(c_i\overline{c_j})G_{ij}.
\]
The two lists of coefficients in \eqref{high17:point} are
\((j+1)^2z^j\) and
\[
 \frac{(j+1)^2}{4}
 \big((1-|z|^2)jz^{j-1}-2\bar z z^j\big),
\]
where the derivative of \(z^0\) is zero.
Thus the two real inner products computed in \texttt{gcert491.hpp}
give exactly the matrix of the averaged constraint.

For each chart, \texttt{policies491.hpp} supplies six lists of multipliers.
The verifier takes the entries as exact binary64 numbers and checks
each for nonnegativity. It uses the first \(31\) entries to multiply
\(1-G_{jj}\), \(1\le j\le31\), and the remaining \(44\) to multiply
the averaged inequalities \eqref{high17:point} in the order of the points.
Adding these quantities to the midpoint form gives an upper bound.
We keep the constants separately, including \(\eta\) times the sum
of the point multipliers, and enclose the resulting symmetric matrix
by interval arithmetic.

Eliminate indices \(j=31,\ldots,1\) in that order.
Immediately before eliminating \(j\) we may add
\(\gamma(1-G_{jj})/j^2\) for any \(\gamma\ge0\).
This increases the constant by \(\gamma/j^2\) and subtracts the same amount
from the diagonal entry. Denote the current interval matrix by
\(\mathcal B\) and put \(r:=-\sup\mathcal B_{jj}\).
For a step with \(r>0\), take the computed midpoints \(v_k\) of
\(\mathcal B_{jk}\), \(k<j\). Increase the constant by twice the sum
of the radii of these intervals about \(v_k\), since \(|G_{jk}|\le1\).
The terms containing \(a_j\) are now bounded above by
\[
 -r|a_j|^2+2\Re\left(\bar a_j\sum_{k<j}v_ka_k\right)
 \le \frac1r\left|\sum_{k<j}v_ka_k\right|^2 .
\]
We can therefore delete row and column \(j\) and add
\(v_kv_\ell/r\) to each remaining entry \((k,\ell)\), rounding outwards.
After the last step \(G_{00}=1\), so the upper endpoint of the sum
of the constant and the remaining entry bounds the original form.

The verifier discards a trial if \(r\) falls below the binary64 threshold
\(10^{-14}\) or if the lower endpoint of the updated entry
\(\mathcal B_{00}\) exceeds \(10^5\).
It first tries all six lists with \(\gamma=0\). If the smallest returned
value exceeds \(-2\), it also tries each list with the binary64 values
of \(0.03,0.2,0.55\) in turn. A discarded trial returns \(10^{20}\),
so a negative minimum always comes from a completed elimination.
Writing \(b_{\mathrm{up}}\) for this minimum on each accepted chart, we obtain
\[
 \sum_{i,j=0}^{31}\widehat A_{ij}G_{ij}\le b_{\mathrm{up}}.
\]
The upper bound for the full discrete form is \(b_{\mathrm{up}}+e\).

\subsection{The degree intervals and the sign}\label{high17:coverage}

The two versions of the calculation use the same quadrature rule,
truncation bounds and multipliers. The files listed in
\path{r4fixed/inputs.sha} and
\path{r4wide/inputs.sha} specify the respective inputs. Each
version uses its own copy of the model and the chart routines.
The former evaluates \(128/d\) by interval division for one even
degree at a time.
The latter uses the closed intervals
\begin{equation}\label{high17:grid}
 \frac{i}{2^{20}}\leq\frac{128}{d}\leq\frac{i+1}{2^{20}},
 \qquad 0\leq i<2^{14}.
\end{equation}
Both endpoints of each interval are exact in binary64. The
estimates apply to every finite degree whose parameter belongs to
the interval.

For each input and each chart, the three outputs are an upper
bound \(b_{\mathrm{up}}\) from elimination, the error \(e\) in
\eqref{high17:finite}, and the largest upper bound on the chart
modulus over the nodes and endpoint. The last numerical entry of
the row is the upper endpoint of the maximum of the four sums
\begin{equation}\label{high17:budget}
 b_{\mathrm{up}}+e+0.658 .
\end{equation}
Here the program rounds the literal \(0.658\) to binary64 and rounds
both additions outwards. The lower bound for \(758L\) lies between
\(3000\) and \(5000\) in every row, so the program always uses
this value of the constant.
The table gives the maximum of these computed upper endpoints rounded
upwards, together with the degree or interval index attaining the
maximum before rounding.
\begin{center}
\small
\begin{tabular}{@{}lrrcr@{}}
\toprule
Degrees or indices & Rows & Upper bound & Maximiser & \(758L\) exceeds\\
\midrule
\(130,132,\ldots,1024\) & 448 & \(-1.878802\) & \(d=1022\) & 3042\\
\(1026,1028,\ldots,8192\) & 3584 & \(-0.845686\) & \(d=8186\) & 3187\\
\(0\leq i\leq16383\) & 16384 & \(-0.253278\) & \(i=5\) & 3208\\
\bottomrule
\end{tabular}
\end{center}

Here are the finite tests for the table. Compile \path{g4.cpp}
in each of the two directories with OpenMP enabled and the rounding
conventions of Section~\ref{high17:arith}. The arguments for the first two runs
are \texttt{65 512 380 0} and \texttt{513 4096 380 0} in
\path{r4fixed}. The last run takes \texttt{0 16383 380 1048576}
in \path{r4wide}. Each record begins with \(d,380,i,j'\), where
\((i,j')=(0,1)\) for a fixed degree and \((d,j')=(0,2^{20})\)
for an interval. Check that the first four entries run exactly
once through the specified sets. The next entry is the lower
bound on \(758L\). Read the following four triples and the final
numerical entry as binary64 numbers from their 17 significant
digits. For a nonzero value the relative error of correct decimal
rounding is at most \(5\cdot10^{-17}<2^{-54}\), less than half the
relative spacing to either neighbouring binary64 value. Hence
rounding back to nearest recovers the original value.
Require finite values, \(e\geq0\), and a positive upper
bound on the modulus strictly below \(0.457285\). Compare each
sum in \eqref{high17:budget}, with the constant interpreted as
the rational number \(658/1000\), to the last entry by clearing
the dyadic denominators. All \(81\,664\) comparisons have the
required direction, and the last entries are strictly below the
respective bounds in the table. The supplied \path{check491.py}
checks coverage and the rational comparisons on \path{batch1.log},
\path{batch2.log} and \path{batch3.log} and reports the extrema.
The independent test \path{verification/high17_check.py} also
compares them with the displayed bounds and checks the points,
multipliers and centre polynomial. The integer test of the quadrature
table is in \path{verification/high17_gauss.py}.
To check the centre derivatives used for polynomial evaluation, compile
\path{r4fixed/chart_norm.cpp} with the same rounding conventions
and pass it \path{batch1.log} and \path{batch2.log}.

\begin{proposition}\label{high17:sign}
For every even \(d\geq130\), the stationary measure satisfies
\[
 \int_A g\,d\mu< -0.253278\,u(\omega)<0 .
\]
\end{proposition}
\begin{proof}
For each chart, integrate \eqref{high17:finite} against
\(\sigma_j\). The matrix bound holds for each pair \(b,b^*\).
The omitted horizontal integrals cost at most
\(0.233\,\sigma_j(\mathcal S)\) by \eqref{green17:tailbound}.
After summing the histories in a chart, the real-root contribution
costs at most
\(0.42\,\sigma_j(\mathcal S)\) by the proof of \eqref{green17:realbound}.
In particular, the periodicity used for the fifth chart applies
to its full density. Since
\[
 0.42+0.233+10^{-6}<0.658,
\]
we may use in \eqref{green17:reduction} the largest of the four bounds
\eqref{high17:budget} times the sum of the masses. This sum is
\(u(\omega)>0\) by \eqref{green17:density}.

The fixed degrees exhaust the even integers from 130 to 8192.
The intervals in \eqref{high17:grid} cover \([0,1/64]\), so
they include \(128/d\) for every \(d\geq8192\). The first
interval alone contains all degrees \(d\geq134217728\).
The table gives the asserted strict inequality.
\end{proof}

\begin{example}
Take \(d=25165824\). Then \(2^{20}\cdot128/d=16/3\), which
places this degree in interval \(5\). Here the largest of the
four bounds comes from the fifth chart. The printed entries are
\(-1.6436283931836595\) and \(0.73235031586056432\).
Recovering their binary64 values gives
\[
 b_{\mathrm{up}}+e+\frac{658}{1000}
 \leq -0.2532780773230945<-0.253278 .
\]
The mean drift is therefore less than $-0.253278\,u(\omega)$, where $u(\omega)>0$.
Thus Lemma~\ref{erg17:moment} gives positive $\theta$ and $\rho<1$.
Taking $n$ steps from level zero, the probability of finishing at level at least $-1$ is at most $Ce^\theta\rho^n$.
At the radii $e^{-Bn}$ of Proposition~\ref{erg17:tube} the two terms in the model area bound are $O(\rho^n)$ and $O(e^{-\beta n/2})$.
In particular one may use the positive exponent $\min\{-\log\rho,\beta/2\}/B$ before the quasiconformal change of coordinates. The integral in Theorem~\ref{thm:main} then controls the area near the polynomial Julia set at every smaller scale.
\end{example}

\clearpage\appendix
\part*{Appendices}
\addcontentsline{toc}{part}{Appendices}

\section{The canonical model and its error bounds}\label{model17:main}

\subsection{The two branches from the inverse equation}

The sign computation calls for one specific inverse function at each degree.
In degrees \(6,8,\ldots,128\) we construct it in a Hardy space.
For larger degrees we start with an existence theorem and estimate the
distance from its solution to a polynomial in two variables. We first
establish the geometry common to both constructions.

Write \(\beta:=\lambda^2\), \(s:=\lambda^d\) and \(L:=-\log s\), with
\(0<\lambda<1\). We work on the slit plane
\[
 \Omega:=\mathbb C\setminus
  \big((-\infty,-1/\beta]\cup[1/\beta^2,\infty)\big).
\]
The letter \(\Omega\) in this appendix refers to this domain.
We seek a real-symmetric anti-Pick function \(I\) satisfying
\begin{equation}\label{model17:inverse}
 I(1)=0,\qquad I(-\beta)=1,\qquad
 I\big(I(-\beta w)^{1/d}\big)=sI(w).
\end{equation}
An anti-Pick function takes the upper half-plane into the lower half-plane.
All roots in \eqref{model17:inverse} are positive on the real interval
and continued from there. We use \(c:=I(0)\) and \(a:=-\log c\).
Here \(c\) refers to the model. We write \(P(0)\) for the polynomial parameter of Definition~\ref{def:fib}.

\begin{lemma}\label{model17:existence}
For each even \(d\ge6\) there is a pair \((\lambda,I)\) as above with
\(I\) holomorphic and univalent on \(\Omega\).
\end{lemma}
\begin{proof}
Apply \cite[preprint, Theorem~1(i), (3.4)--(3.6)]{Eps} with
\(p=1,\ \nu=1/2,\ r=d\), so that \(r\nu>1\).
Epstein's scale is \(\beta\). With his \(z_1,\psi\), set
\(I:=z_1^d\psi\). His function \(u\) then equals
\(\lambda I^{1/d}\) on the real branch. The theorem gives the
anti-Pick property and holomorphy off the real axis and across an
interval \((-1/\beta,b)\) with \(b>1\).
Its functional equation gives the last identity of
\eqref{model17:inverse} near \(1\). Since \(\psi(1)=0\) and the real
derivative of a nonconstant anti-Pick function is strictly negative on
an interval of holomorphy, the positive inner root at \(1\) must be
\(1\). This gives \(I(-\beta)=1\), and \(0<c<1\).

Put \(\phi(w):=I(-\beta w)^{1/d}\). For \(w\in\Omega\), the argument
\(-\beta w\) is nonreal or belongs to \((-1/\beta,1)\).
Thus \(\phi\) is defined on all of \(\Omega\) and preserves the two
half-planes. On \((-1/\beta,1]\) it increases from \(0\) to \(1\).
The equation extends along this interval and gives
\[
 I(-1/\beta+)=c/s>1,\qquad
 \phi\big((-1/\beta,1/\beta^2)\big)=(0,c^{1/d}/\lambda).
\]
Consequently \(\phi\) is a self-map of \(\Omega\) with fixed point \(1\)
and derivative \(s\) there. The Schwarz lemma in a disc coordinate
shows that the iterates converge locally uniformly to \(1\).
On each compact subset of \(\Omega\), extend \(I\) by
\(s^{-n}I(\phi^{\circ n}(w))\) for large \(n\).
The functional equation near \(1\) makes this independent of \(n\).
The identity theorem gives agreement with the original branch on the
intersection and the extension is anti-Pick.

To prove univalence, suppose that two distinct points have the same
image. Apply \(\phi\) to both if their images under \(\phi\) differ.
Otherwise apply \(w\mapsto-\beta w\) to both. Either choice gives
another distinct pair with equal \(I\)-values. Both maps are
non-automorphic self-maps of \(\Omega\), as seen from their real
ranges. Every two consecutive maps send the real interval of
\(\Omega\) into a fixed compact subinterval, since the range of
\(\phi\) there is relatively compact and the square of the linear map
has real range \((-\beta,1)\). Apply the same sequence to \(0\).
Its orbit remains in a real compact subinterval, so Schwarz--Pick
keeps the two other orbits in a common compact set. On this compact
set both maps decrease hyperbolic distances by a common factor less
than one. Indeed the distance ratios are strictly less than one off
the diagonal and extend there by the hyperbolic derivative.
The two orbits thus have a common subsequential limit on the real
interval. This contradicts local injectivity at that point.
\end{proof}

For the rest of the construction take any solution of
\eqref{model17:inverse} with these properties. Write
\(H_0:=I^{-1}\), \(H(x):=H_0(x/s)\) and \(\kappa:=sI\).
Thus \(H^{-1}=\kappa\) and \(\omega=\kappa(0)=sc\).
We record the boundary behaviour needed to use the two real branches
of the logarithm.

\begin{lemma}\label{model17:infinity}
The image \(I(\Omega)\) is bounded and
\(\overline{I(\Omega)}\cap(c/s,\infty)=\varnothing\).
On either closed half-plane, with the one-sided values at the slits,
\(I(w)\) has a nonreal limit at infinity.
\end{lemma}
\begin{proof}
For nonreal \(z\) put \(T_0(z):=s^{-1}I(z^{1/d})\) with the principal
root. Equation \eqref{model17:inverse} gives
\begin{equation}\label{model17:continue}
 T_0(I(w))=I(-w/\beta).
\end{equation}
The left endpoint has value \(c/s\). The right endpoint has value
\(T_0(c/s)<0\), because \(1<c/s<\beta^{-2d}\).
At the first endpoint \(\phi\) has a continuous one-sided limit
\(0\), which gives continuity of \(I\) there by
\eqref{model17:inverse}. The same identity gives continuity at the
second endpoint. Starting with \(1<w\le\beta^{-2}\), the value \(I(w)\)
is negative. The two boundary values of its \(d\)-th root are nonreal.
Thus \eqref{model17:continue} gives nonreal continuous one-sided
values on the next interval of the left slit. Iteration by
\(w\mapsto-w/\beta\) covers the interiors of both slits, since every
nonreal point has nonreal image under \(T_0\).

The square \(T_0^{\circ2}\) maps the upper half-plane into itself.
At every negative real argument its one-sided image is interior, so it
is not an automorphism. It has no boundary Denjoy--Wolff point.
Indeed, for \(x>\beta^{-2d}\) even the first image is nonreal, and
for \(1<x\le\beta^{-2d}\) that image is negative. Neither \(0\) nor
\(1\) is fixed by the square. A fixed point \(x\in(0,1)\) of the
square would have \(T_0(x)\in(0,1)\). Write \(x=I(w)\) with
\(-\beta<w<1\). The first image is \(I(-w/\beta)\), so
\(-w/\beta\in(-\beta,1)\). Applying \eqref{model17:continue} again
gives \(w/\beta^2=w\). At \(x=c\), differentiation in
\eqref{model17:continue} gives \(T_0'(c)=-1/\beta\), hence the
square repels.

For \(y\ge1\), Schwarz--Pick for \(I\), applied at \(i\) and
\((iy)^{1/d}\), gives
\[
 \frac{1+|T_0(iy)|^2}{|\Im T_0(iy)|}=O_d(y^{1/d}).
\]
Here the hyperbolic distance from \((iy)^{1/d}\) to \(i\) is at most
\((\log y)/d+O_d(1)\). Applying Schwarz--Pick for \(T_0\) on the
lower half-plane now gives \(|T_0^{\circ2}(iy)|=O_d(y^{1/d})\).
A Denjoy--Wolff point at infinity would imply
\(\Im T_0^{\circ2}(iy)\ge y\) by Julia's inequality.
The square therefore has an attracting fixed point in each half-plane.
For \(R>\beta^{-2}\), the \(I\)-image of
\(\{R\le|w|\le R/\beta^2,\ \Im w\ge0\}\) is a compact subset of the
lower half-plane. Iterating \eqref{model17:continue} twice at a time
gives uniform convergence at infinity on this side. Reflection gives
the other side. The two finite endpoints and the real interval
between them now give all real points of \(\overline{I(\Omega)}\).
\end{proof}

Write
\[
 W_0:=\{z:z^d\in I(\Omega)\},\qquad
 f(z):=H(z^d),\qquad Q_0(z):=f(\lambda^2 z).
\]
We use \(f\) on \(\lambda W_0\) and \(Q_0\) on \(W_0/\lambda\).
Let \(V\) be \(\lambda\) times the immediate basin of \(c^{1/d}\)
for \(Q_0\), and put
\[
 U^0:=\lambda V\cap f^{-1}(V),\qquad U^1:=f(\lambda^2 V).
\]

\begin{proposition}\label{model17:geometry}
The domains \(V,U^0,U^1\) are real-symmetric quasidiscs with
\(\lambda^2 V\Subset U^0\Subset\lambda V\Subset V\),
\(U^1\Subset V\) and \(U^1\cap\lambda V=\varnothing\).
The map \(f\) is holomorphic near \(\overline{\lambda V}\), proper
of degree \(d\) from \(\lambda V\) to \(V/\lambda\), and conformal
from \(\lambda U^1\) onto \(\lambda V\).
The filled set of \(z\mapsto\lambda^2 f(z)\) on \(\lambda W_0\)
is \(\overline{\lambda V}\).
\end{proposition}
\begin{proof}
Since \(I(\Omega)\) is simply connected and contains \(0\), the full
inverse image \(W_0\) by the power map is a topological disc.
It is real-symmetric and invariant under the \(d\)-th roots of unity.
By Lemma~\ref{model17:infinity} its closed real section has radius
at most \(c^{1/d}/\lambda\), whence \(W_0/\lambda\Subset\Omega\).
The maps \(z\mapsto f(\lambda z)\) on \(W_0\) and \(Q_0\) on
\(W_0/\lambda\) are proper of degree \(d\) onto \(\Omega\), each
with unique critical point \(0\) and critical value \(1\).

For \(z\in W_0\), substitution of \(w=f(\lambda z)\) in
\eqref{model17:inverse} gives
\begin{equation}\label{model17:basin}
 \lambda W_0\subset W_0,\qquad
 Q_0(z)=\phi(f(\lambda z))\in W_0,\qquad
 f(\lambda Q_0(z))=-\beta f(\lambda z).
\end{equation}
In particular the iterates on \(W_0\) converge locally uniformly to
\(c^{1/d}\), since \(Q_0^{\circ(n+1)}(z)=\phi((-\beta)^n f(\lambda z))\).
The multiplier is \(-\beta\). Thus \(W_0\subset V/\lambda\).
This basin contains the whole fibre over \(1\), so its full inverse
image is connected and equals the basin itself. Indeed each component
maps onto the basin by properness, and each must then contain \(0\).
In particular
\(V/\lambda\subset Q_0^{-1}(\overline{W_0/\lambda})\Subset W_0/\lambda\).
It inherits the rotational and reflection symmetries by complete
invariance. Consequently \(V\Subset W_0\) and \(\lambda V\Subset V\).

We give the boundary argument to fix the domain of the external
inverse branches. Choose a real-symmetric analytic Jordan disc compactly contained
in \(\Omega\) and containing \(\overline{W_0/\lambda}\), using
concentric circles in a real-symmetric Riemann coordinate.
Inside the basin choose a small round disc about \(c^{1/d}\) whose
closure maps strictly inside itself and whose boundary avoids all
forward critical images. The components of its successive preimages
containing \(c^{1/d}\) are strictly nested analytic Jordan discs.
A target disc avoiding \(1\) lifts univalently, and a disc containing
\(1\) has one degree-\(d\) lift. Every compact path in the immediate
basin eventually enters the small disc in its entirety.
We can therefore choose one of the preimage discs containing \(0,1\).
It too maps strictly inside itself. The region between this disc and
the outer Jordan curve is an annulus. Its successive full inverse
images by \(Q_0\) are annuli compactly contained in their predecessors,
and the coverings have degree \(d\). Their closed intersection is
the filled set outside the basin.

Compare these annuli with the successive inverse images of
\(\{1/2<|z|<2\}\) by \(z\mapsto z^d\). Take an orientation-preserving diffeomorphism between the first
smooth closed annuli, matching
inner boundaries. Lift it to the next pair of annuli and interpolate
on the two intervening collars, keeping the original boundary maps.
In smooth cylinder coordinates one interpolates the increasing lifts
of the boundary maps and chooses the integer twist in one collar to
make the new map homotopic to the old one relative to the two initial
boundaries. Lift this homotopy at each subsequent step and keep the
two original collar maps fixed. The lifted homotopy fixes the two
boundaries of the first preimage annulus, so the maps agree on all
seams. Inductively a homotopy stationary outside the annulus of depth
\(n\) lifts to one stationary outside the annulus of depth \(n+1\),
since a lift of a constant path is constant.
Conformal lifting preserves the dilatation bound of the first
interpolation. Extend over the complementary discs by fixed
quasiconformal maps. Compactness with three exterior points fixed in
the source and target gives a subsequential quasiconformal limit.
For each fixed depth the maps and their inverses eventually match the
closed annuli of that depth. Thus the limit sends the unit circle to
the filled set outside the basin. The basin is the bounded component
of its complement, since its boundary lies on that curve.
This proves that \(V/\lambda\) is a quasidisc and that its closure
is the filled set.

Rescaling \(Q_0\) by \(\lambda^2\) gives \(z\mapsto\lambda^2 f(z)\)
with filled set \(\overline{\lambda V}\). The outer preimage discs
in the construction decrease to that filled set after rescaling.
They furnish arbitrarily small outer neighbourhoods with a compactly
contained full preimage of degree \(d\). For a choice by external
level curves, use the limiting external conjugacy on the outer collars.
Indeed the construction agrees with its previous lift outside the
next preimage annulus at each step. Thus on every fixed outer collar
the maps stabilise, conjugating the map to the power map wherever the
image remains in the collar system. Circles close enough to the unit
circle give the required nested curves.

Rescaling once by \(\lambda\) instead shows that
\(z\mapsto f(\lambda z)=H_0(z^d)\) maps \(V\) properly onto \(V/\lambda\)
and \(I(V/\lambda)=V^d\). For \(u\in V/\lambda\),
\eqref{model17:basin} applied at \(\lambda u\) gives
\(f(\lambda^3 u)=\phi(Q_0(u))\).
Consequently \(U^1=\phi(V/\lambda)=Q_0(V)\) and
\(f(\lambda\phi(w))=-\beta w\) for \(w\in\Omega\).
The function \(\phi\) is univalent near \(\overline{V/\lambda}\),
so \(U^1\) is a quasidisc in the sector \(|\arg z|<\pi/d\).
Its closure lies in \(V\), since \(-\beta\overline{V/\lambda}\)
is compactly contained in \(V/\lambda\) and
\(\{z\in W_0:f(\lambda z)\in V/\lambda\}=V\).
On \(\lambda V\) the second iterate of \(z\mapsto f(\lambda z)\)
is conjugate via \(u\mapsto-\beta u\) to \(Q_0\) on \(V/\lambda\).
The attracting point there is \(-\beta c^{1/d}\). On \(U^1\),
\(f(\lambda f(\lambda\phi(u)))=\phi(Q_0(u))\) for \(u\in V/\lambda\),
so the attracting point is \(\phi(c^{1/d})>0\).
The two open sets are disjoint.

Since \(1\in U^1\), the pullback of \(V\) in \(\lambda V\) is a
single disc, compactly contained there. Its boundary lifts a quasicircle
through an unbranched collar and hence is a quasicircle.
Since \(f(\lambda^2\overline V)=\overline{U^1}\subset V\),
we obtain \(\lambda^2 V\Subset U^0\).
The outer neighbourhoods of \(\overline{\lambda V}\) above may now
be taken to avoid \(1\) in their closure and to contain their own
\(\lambda\)-dilate compactly. The boundaries of all three quasidiscs
have area zero and Hausdorff dimension strictly below two by
quasiconformal dimension distortion \cite[Corollary~1.3]{Ast}.
\end{proof}

In particular \([-1,1]\subset V\). Indeed \(1\in V\), the domain is
invariant under negation, and the real section of a real-symmetric
Jordan disc containing \(0\) is an interval, by a real-symmetric
Riemann map. The function \(\kappa\) is univalent and anti-Pick on
\(\Omega\), and \(f\) is decreasing on the positive real section of
\(\lambda V\). Equation \eqref{model17:basin} gives
\[
 f(\lambda f(\lambda z))=-\lambda^2 f(z),\quad z\in\lambda W_0,
 \qquad f(\lambda)=-\lambda^2,\qquad f(\lambda f(\lambda^2))=\lambda^4.
\]
For \(\epsilon=\pm1\), define \(\varphi_\epsilon\) to be \(f\) on \(U^0\)
and \(-\epsilon f(\lambda z)/\lambda\) on \(U^1\).
Its second critical image is \(\epsilon\lambda\).
Evenness and \(f(\lambda U^1)=\lambda V\) give
\(\epsilon\lambda U^1\subset U^0\). Also
\(\epsilon\lambda U^0\subset\lambda^2 V\subset U^0\) and
\(f(\epsilon\lambda U^0)\subset U^1\). Thus the two phase relations are
\[
 \varphi_\epsilon^{\circ2}(\epsilon\lambda z)
   =\epsilon\lambda\varphi_{-\epsilon}(z)\quad(z\in U^0),\qquad
 \varphi_\epsilon(\epsilon\lambda z)
   =\epsilon\lambda\varphi_{-\epsilon}(z)\quad(z\in U^1).
\]

We next describe the quotient of the basin by rotations. For this
purpose put
\[
 J(y):=sH_0(y)^d,\qquad J_0:=I(\{w:|w|<1/\beta\}).
\]
The notation \(J\) in this part denotes the quotient map.

Since \(-I\) maps the upper half-plane into itself, there is a probability
measure \(\nu_0\) on \([-\beta,\beta^2]\) such that
\begin{equation}\label{model17:kernel}
 I(w)=\frac{1-w}{1+\beta}\int\frac{1+\beta t}{1-tw}\,d\nu_0(t)
     =\mathbb E_{\nu_0}\frac{1}{1+X(\beta+w)/(1-w)},
 \qquad X:=\frac{1-t}{1+\beta t}.
\end{equation}
Indeed, the half-plane representation of \(-I\) consists of a real constant,
a term \(Bw\) with \(B\ge0\), and the integral of
\((v-w)^{-1}-v/(1+v^2)\) against a positive measure. This follows by mapping
the half-plane to the disc, representing the positive harmonic imaginary
part by the Poisson integral and recovering the real part up to a constant.
The boundary measure on the disc is the weak limit of the radial values
of the imaginary part times normalised arc length, by the Poisson formula.
Thus it vanishes on the open arc where the function extends with real
values, and the mass at infinity yields \(B\). Subtract the value at
\(w=1\), multiply the measure by \((1+\beta)/((v-1)(v+\beta))\), and
push it forward by \(t=1/v\). Adding mass \((1+\beta)B\) at zero gives
\eqref{model17:kernel}, with total mass \(I(-\beta)=1\). In the second
form the value at \(w=1\) is taken by continuity.

\begin{lemma}\label{model17:disc}
The basin of \(sc\) for \(J\) in \(I(\Omega)\) is \(V^d\), and
\[
 sJ_0\subset V^d\subset J_0\subset\{y:|y|<c/s\},\qquad
 w^d\in J_0\ \Longrightarrow\ I(w)\in V^d .
\]
In addition \(J_0\) contains the discs \(B(0,scL/2)\) and \(B(1,sL)\).
\end{lemma}
\begin{proof}
The projection \(z\mapsto(\lambda z)^d\) maps \(W_0/\lambda\)
onto \(I(\Omega)\) and intertwines \(Q_0\) and \(J\).
Conversely, for any lift \(z\),
\(Q_0(z)=H_0((\lambda z)^d)\). Hence if the projected orbit converges
to \(sc\), the lifted orbit converges to \(H_0(sc)=c^{1/d}\),
proving the basin assertion by Proposition~\ref{model17:geometry}.

For \(0<R<1/\beta\) each fractional linear function in
\eqref{model17:kernel} takes the disc of radius \(R\) to the disc
with diameter between its values at \(R\) and \(-R\).
Integrating centres and radii puts the image under \(I\) inside
the disc with diameter \([I(R),I(-R)]\).
At \(w=1/\beta\), comparison of the integrands with those at zero
gives \(-I(1/\beta)\le c/\beta<c/s\). At the other endpoint
\(I(-1/\beta+)=c/s\). This gives the claimed bound on \(J_0\).
For \(y\in I(\Omega)\), the inequality \(|J(y)|<1/s\) implies
\(|H_0(y)|<s^{-2/d}=1/\beta\), so \(y\in J_0\) and \(|y|<1/s\).
Iterating this implication backwards from the tail of any orbit
in the basin gives \(V^d\subset J_0\).

By \eqref{model17:inverse}, \(sI(w)\in I(\Omega)\) and
\(J(sI(w))=sI(-\beta w)\) for \(w\in\Omega\). Thus \(sJ_0\subset V^d\).
If \(w^d\in J_0\), then \(|w|<1/\lambda<1/\beta\) and
\(J(I(w))=sw^d\in sJ_0\), proving the remaining inclusion.

For the discs, write \(U_+(y):=I(e^{-y/d})\), \(y\ge0\).
Evaluating \eqref{model17:inverse} and its derivative at zero gives
\(U_+(a)=sc\) and \(U_+'(a)=sc/\beta\).
By \eqref{model17:kernel}, the derivative is a positive integral
of multiples of \(e^{-y/d}/(1-te^{-y/d})^2\), each strictly decreasing.
Thus \(-I'(1)=dU_+'(0)>dsc/\beta\).
Differentiation of \eqref{model17:inverse} at \(1\) gives
\(-I'(-\beta)=ds/\beta\). The respective distances of \(1,-\beta\)
to the circle \(|w|=1/\beta\) exceed \(2L/d,4L/d\).
Koebe's quarter theorem therefore puts both closed discs in \(J_0\).
\end{proof}

\subsection{The inverse equation in degrees six to 128}\label{model17:low}

Fix an even integer \(6\le d\le128\). We construct the inverse branch that
will be used in the area estimates. The unknowns are the scale parameter
\(\beta\) and a function in the Hardy space \(H^2(\mathbb D)\), with the
square sum of the Taylor coefficients as its squared norm. We keep the
coordinate in which we expand this function fixed as \(\beta\) varies.

The numerical data for this subsection are in
\path{model491/bounds/} in the supplement. Read \(B,r\) and the coefficients
of \(G_0\) from the fields \texttt{b}, \texttt{r} and \texttt{c} of
\(\texttt{I}d\texttt{\_float.json}\), using \path{I96_cert.json} for \(d=96\).
The coefficients are in ascending order, with all subsequent coefficients
zero. Each input denotes the exact dyadic number obtained by rounding to
binary64. Define
\begin{equation}\label{model17:lowchart}
 z(w):=\frac{\sqrt{1+Bw}-\sqrt{1-B^2w}}
 {r(\sqrt{1+Bw}+\sqrt{1-B^2w})},
 \qquad I_0(w):=(1-w)G_0(z(w)).
\end{equation}
All roots take the principal branch. The fractional linear map
\(w\mapsto(1+Bw)/(1-B^2w)\) takes the plane slit at
\((-\infty,-1/B]\) and \([1/B^2,\infty)\) onto the plane slit along
the nonpositive real axis. Taking its square root and then the Cayley
transform gives \(rz(w)\). In particular the inverse coordinate is
\[
 w(z):=\frac{4rz}{B(1-rz)^2+B^2(1+rz)^2},\qquad |rz|<1.
\]
The real slice of the image of the closed unit disc is the interval with
endpoints \(w(-1),w(1)\). Substitution of the 62 pairs \(B,r\) gives
\(w(-1)<-B-0.109\), \(w(1)>1.115\) and
\[
 -(B+10^{-10})w(-1)<0.993,\qquad
 (B+10^{-10})^2w(1)<0.993.
\]
Thus the whole image lies in \(\Omega\) whenever
\(|\beta-B|\le10^{-10}\) and \(\beta\) is real.

\begin{lemma}\label{model17:hardy}
For each of these degrees there are a real \(0<\beta<1\) and a series
\(G\in H^2(\mathbb D)\) with real coefficients such that
\(I(w)=(1-w)G(z(w))\) satisfies \eqref{model17:inverse} near zero and
the two prescribed normalisations. They satisfy
\[
 |\beta-B|<2.5\cdot10^{-13},\qquad
 \bigl(|\beta-B|^2+\|G-G_0\|_{H^2}^2\bigr)^{1/2}<4.7\cdot10^{-11}.
\]
\end{lemma}

\begin{proof}
We give the operator estimates first, followed by the finite tests that
supply their constants.

\smallskip\noindent\textit{The normalised composition.}
For a trial pair \((\beta,G)\) write \(I(w):=(1-w)G(z(w))\) and, at
\(w=w(z)\), set
\[
 T(w):=\left(\frac{I(-\beta w)}{I(-\beta)}\right)^{1/d},
 \qquad Y(z):=\frac{I(T(w))}{\beta^{d/2}(1-w)}.
\]
On \(\mathbb C\oplus H^2(\mathbb D)\), with its Hilbert norm, define
\[
 \mathcal F(\beta,G):=(I(-\beta)-1,G-Y),\qquad
 \mathcal K(\beta,G):=(I(-\beta)-1,-Y).
\]
The denominator in \(T\) makes \(T(1)=1\) for every trial pair.
Consequently the apparent pole in \(Y\) is removable throughout the
parameter neighbourhood. A zero of \(\mathcal F\) has \(I(-\beta)=1\),
so the normalising factor disappears from the equation.

For each degree the four entries in \texttt{params} in \path{lowball.py}
specify the number \(m\) of covering arcs, an outer radius \(R>1\),
the number \(N\) of coefficients retained, and the number \(M\) of
Fourier samples. They satisfy \(rR<1\), \(N<M\), and
\(\deg G_0<M\). For the outer circle we enclose both \(\beta-B\)
and \(G-G_0\) by complex perturbations of norm at most \(10^{-5}\).
For the unit circle we use the centre alone. On each circle the tests
enclose the composition on discs about the \(m\) equally spaced points,
with radius \(3.15/m\) times the circle radius, including the error in
the centres.

Here is why boundary tests suffice. If a function holomorphic on a
neighbourhood of a closed disc avoids the nonpositive real axis on the
circle, the number of preimages in the disc of any point on that ray is
constant along the ray, by the argument principle. This number vanishes
far out on the ray. Apply this observation first to \(1-B\beta w\)
and \(1+B^2\beta w\). The two square roots have positive real part, so
their sum never vanishes. The maximum principle then gives
\(|z(-\beta w)|<1\) throughout the disc from the same strict bound on
the circle. We check \(|z(-\beta)|<1\) and \(I(-\beta)\ne0\) separately.
Now apply the observation to \(I(-\beta w)/I(-\beta)\), then to
\(1+BT\) and \(1-B^2T\), and use the maximum principle for \(z(T)\).
The tests below verify each avoidance and strict inequality in this
order. All evaluations of the unknown series are therefore on compact
subdiscs of \(\mathbb D\). Uniform convergence there, also for
differentiated series, gives holomorphic dependence on the pair.
At \(w=1\) the factor \(1-T(w)\) is divisible by \(1-w\) holomorphically
in the pair as well. In particular \(\mathcal K\) takes values in the
direct sum of the scalar space and the Hardy space on the outer disc.

\smallskip\noindent\textit{Derivative and tails.}
The norms of the evaluation functionals for a series and its first two
derivatives at \(v\in\mathbb D\) are
\begin{equation}\label{model17:hardyeval}
 \frac1{\sqrt{1-|v|^2}},\qquad
 \frac{\sqrt{1+|v|^2}}{(1-|v|^2)^{3/2}},\qquad
 \frac{2\sqrt{1+4|v|^2+|v|^4}}{(1-|v|^2)^{5/2}}.
\end{equation}
These follow by summing the squares of the differentiated monomials.
The code can thus replace the last two numerators by \(3/2\) and 5.
In the scalar component the differential is
\(-I'(-\beta)\,\delta\beta+(1+\beta)g(z(-\beta))\), where \(g\)
denotes the increment of \(G\). On the two circles we have
\[
\begin{aligned}
 D_G(-Y)g
  &=-\frac{(1-T)g(z(T))}{\beta^{d/2}(1-w)}\\
  &\quad-\frac{I'(T)T}{d\beta^{d/2}(1-w)}
  \left(\frac{g(z(-\beta w))}{G(z(-\beta w))}
       -\frac{g(z(-\beta))}{G(z(-\beta))}\right),\\
 \partial_\beta(-Y)
  &=\frac{d}{2\beta}Y-\frac{I'(T)T}{d\beta^{d/2}(1-w)}
  \left(-\frac{w I'(-\beta w)}{I(-\beta w)}
           +\frac{I'(-\beta)}{I(-\beta)}\right).
\end{aligned}
\]
In particular the chart has no parameter derivative. Denote by
\(H_j,D_j\), \(1\le j\le3\), upper bounds for the moduli of the
three arguments of \(g\), in the displayed order, and the moduli of
their multipliers. The norm of the derivative in the series direction
is at most
\[
 \sum_{j=1}^3\frac{D_j}{\sqrt{1-H_j^2}}+
 \frac{2}{\sqrt{1-H_3^2}}.
\]
The last term accounts for the scalar component since \(B+10^{-5}<1\).
Combining this bound in quadrature with the sum of the bounds for the
two scalar-parameter derivatives gives a bound \(C\) for
\(D\mathcal K\) on the outer circle, with normalised arclength in the
output norm. Denote by \(C_Y\) an upper bound for \(|Y|\) there.
On the unit circle at the centre we use \(C_1\) for the series-direction
bound and \(H_{\max}:=\max_j H_j\) for the largest argument bound.

Let \(P_N\) project onto the scalar and the first \(N\) coefficients,
starting at degree zero. At the centre and for \(1<R_0<R\),
\[
 \|(1-P_N)D\mathcal K\|\le CR_0^{-N},\qquad
 \|D\mathcal K(1-P_N)\|\le C_1 H_{\max}^N .
\]
Indeed the outer Hardy norm weights the \(j\)-th output coefficient
by \(R^j\), and a series in the input tail has a factor \(z^N\) whose
removal preserves the norm. Throughout the closed ball of radius
\(\rho:=10^{-10}\) about \((B,G_0)\), the variation of \(D\mathcal K\)
from its central value is bounded by
\[
 \frac{C\rho}{9.99\cdot10^{-6}-\rho}.
\]
To see this, restrict the operator-valued derivative to the complex line
of the increment and sum the Cauchy bounds for its positive Taylor
coefficients on the circle of radius \(9.99\cdot10^{-6}\).

\smallskip\noindent\textit{Finite matrix and residual.}
For a function of outer Hardy norm at most \(C_Y\), its block of \(M\)
coefficients starting at \(kM\) has Euclidean norm at most
\(C_Y R_0^{-kM}\). Sampling at the \(M\)-th roots of unity adds all
these blocks, by discrete Fourier orthogonality. At the centre let
\(E\) bound the root mean square of the sampled values of \(G_0-Y\).
Only \(Y\) contributes to the blocks with \(k\ge1\). Adding the
errors in the first block and in the discarded tail gives
\[
 \|\mathcal F(B,G_0)\|\le
 \epsilon:=|I_0(-B)-1|+E+\frac{2C_Y}{R_0^M-1}.
\]
The same argument bounds the aliasing error in each column of the
derivative of \(\mathcal K\) by \(2C/(R_0^M-1)\). The identity on the
series component is added separately. The matrix in the real monomial
basis has real entries by conjugation symmetry.

Write \(J\) for the computed matrix of the finite derivative and
\(A\) for its computed approximate inverse, extended by the identity
on the tail. We verify the following bounds. Each entry of \(J\)
differs from the corresponding entry of \(P_ND\mathcal F P_N\) at the
centre by less than \(10^{-7}\), and \(\max |J_{ij}|<300\).
The observed entrywise defect of \(AJ\) is less than \(10^{-8}\).
Let \(a\ge1\) bound \(\|A\|_2\), using the square root of the product
of the maximum absolute row and column sums, and let \(a_0\) bound
the Euclidean norm of its scalar row. With
\(\gamma_k:=k2^{-53}/(1-k2^{-53})\), the rounding allowance \(\delta_{\rm dot}\) for
each entry of \(AJ\) is \(300\gamma_{2N+4}\) times an upper bound
for the maximum absolute row sum of the finite inverse. The program
rounds this row sum upwards to an integer.

On the ball of radius \(\rho\), a bound for
\(\|1-AD\mathcal F\|\) is
\begin{equation}\label{model17:lowcontract}
\begin{aligned}
 \theta:={}&(N+1)(a\,10^{-7}+10^{-8}+\delta_{\rm dot})+CR_0^{-N}\\
 &+a\left(C_1 H_{\max}^N+\frac{C\rho}{9.99\cdot10^{-6}-\rho}\right).
\end{aligned}
\end{equation}
The finite matrix has size \(N+1\). On the high output coordinates
the preconditioner is the identity, which explains the coefficient of
\(R_0^{-N}\). For high inputs the identity cancels before applying the
bound for \(D\mathcal K\).

\smallskip\noindent\textit{Enclosures for the finite tests.}
Here and below use binary64 arithmetic rounded to nearest, with gradual
underflow, real square roots and ordinary real or complex dot products.
For squares, cubes and fifth powers in the real radius bounds it
suffices to use successive multiplications, or a routine with relative
error below \(2^{-47}\) on these normal values.
The disc operations in \path{model491/ball.py}
store a complex centre and a Euclidean radius. Each radius is multiplied
by \(1+2^{-43}\) and increased by \(10^{-140}\). Before this enlargement,
addition adds \(2^{-49}\) times the modulus of the resulting centre to
the sum of the radii. For multiplication of discs about \(x,y\) with
radii \(t,u\), respectively, the radius before enlargement is
\[
 (t+2^{-49}|x|)|y|+u(|x|+t).
\]
Indeed the centre errors for an addition and an ordinary complex product
are at most \(2^{-49}|x+y|\) and \(2^{-49}|x||y|\), respectively, up
to an absolute underflow error below \(10^{-300}\). For the product
this follows by bounding each component by \(\gamma_3\) times the sum
of the absolute products and using Cauchy--Schwarz. Moduli are computed
by squaring the two components, adding and taking the square root, with
a floor of \(10^{-140}\). Above the floor the relative error is below
\(8\cdot2^{-53}\), since even an underflow in a squared component costs
less than \(2^{-1022}\) in the sum. The enlargement covers these errors
and fewer than 32 further elementary operations on nonnegative terms.
A lower bound for a denominator modulus uses the centre modulus multiplied
by \(1-2^{-43}\) minus the enlarged radius. If the floor is active this
bound is nonpositive. Division requires a positive lower bound and
uses the residual of the proposed quotient multiplied back by the
denominator, divided by that lower bound.

For a square root of a disc about \(x\) of radius \(t\), require
\(\Re x>t\) or \(|\Im x|>t\). For a candidate \(y\), take the enlarged
upper bound for the residual divided by \(1.70|y|\) as radius
\(\delta\), and test \(\delta<0.29|y|\) and \(\delta<\Re y\).
On the boundary of this disc the linear term of the square has
modulus \(2|y|\delta\), larger than the sum of the residual and
\(\delta^2\). Rouch\'e's theorem and the positive real part give the
principal root. The routine \texttt{droot} in \path{lowball.py}
first takes square roots for all factors of two in \(d\). If an odd
factor \(l\ge3\) remains, the input \(V\) and the power \(y^l\) of
the candidate are checked to lie in the right half-plane. The test
\(|\Im y|<(1.57/l)\Re y\) puts \(y\) on the correct branch. For a
verified upper bound \(e<0.45\) on \(|V-y^l|/|y^l|\), integration
of the principal root derivative along the segment gives
\[
 |V^{1/l}-y|\le\frac{|y|e}{l(1-e)}.
\]
In the series evaluations the centre and its derivatives are evaluated
by Horner's rule on discs. To add the unknown series increment we use
\eqref{model17:hardyeval}, subtracting \(10^{-13}\) from
\(1-|v|^2\) before taking the square root, and requiring the result of
the square root to exceed \(10^{-5}\).

For \(k=m\) or \(M\) the proposed roots \(\zeta_i\) of unity are
checked by powering. If
\(e:=\max_i|\zeta_i^k-1|<10^{-8}\), integration of the principal
\(k\)-th root near 1 places each candidate within \(1.11e/k\) of
a root. This radius and \(|\zeta_0-1|\) must be below \(10^{-12}\).
We also check
\[
 \max_i|\zeta_{i+1}-\zeta_i\zeta_1|<10^{-10},\qquad
 |\zeta_1-1|<7/k,\qquad \Im\zeta_1<-5/k
\]
with indices modulo \(k\). Distinct roots are separated by at
least \(4/k\), and the chord from 1 to any root other than 1 or its
two neighbours is at least \(8/k\). Since \(2048\le k\le65536\),
the last two tests select the negative first neighbour and the product
test proves the entire ordering. The distance from a point on a unit
arc to its midpoint is at most \(\pi/k\), as required by the covering.

The routines \path{lowcert.py} and \path{lowfft.py} form the columns
from the displayed derivatives, inserting \(g(z)=z^j\) for
\(0\le j<N\). They require the radii of all derivative samples to be
less than \(5\cdot10^{-8}\) and the moduli of the function-component
centres to be less than 200. The normalised Fourier transform propagates
the sample error with factor at most one in the maximum norm. For
\(N\le800\) the transform uses direct dot products with the conjugate
roots. After division by \(M\) the root errors contribute less than
\(2.1\cdot10^{-10}\), and the arithmetic contributes at most
\(410\gamma_{8M+5}\), by summing the absolute real products in the two
components. For \(N>800\) a radix-two transform takes half-sums and
half-differences of opposite samples. The half-sums give the even
coefficients. Multiplication of the half-differences by the conjugate
roots gives the odd coefficients after the next transform. This
recursion gives the bit-reversed output order. Each stage adds at most
\(201(10^{-12}+20\cdot2^{-53})\) to the maximum absolute error, since
the exact stage has norm one and the computed moduli remain below 201
by induction. There are at most 14 stages. Their total contribution is
below \(3\cdot10^{-9}\).

For each row of parameters form the rational
\[
 R_0:=10^{-7}\bigl(\lfloor\operatorname{fl}(10^7 R)\rfloor-1\bigr)
\]
and test \(1<R_0<R\) and \(2C/(R_0^M-1)<10^{-9}\).
Including the error in adding the identity gives the asserted
\(10^{-7}\) entry bound in both transforms. For the product \(AJ\),
a real dot product of length \(N+1\) costs at most
\(\gamma_{2N+4}\sum_k|A_{ik}J_{kj}|\) in absolute error, giving the
allowance \(\delta_{\rm dot}\) above. The observed defect is below
\(1.1\cdot10^{-13}\), leaving room for the final diagonal subtraction
in the \(10^{-8}\) allowance. The norms arising from sums of nonnegative
terms, including the sampled root mean square, are enlarged by
\(1.00001\). The contour bounds \(C,C_1,C_Y\) are multiplied by
\(1.000001\) and rounded upwards to integers. These factors dominate
the corresponding summation errors, with \(M\le16384\) and
\(N\le3400\).

\smallskip\noindent\textit{Contraction and parameter error.}
The remaining comparisons in \path{lowcert.py} use rational arithmetic,
rounding selected positive upper bounds upwards to multiples of
\(10^{-18}\). For all 62 degrees the tests give
\[
 \theta<0.114,\qquad a\epsilon/\rho<0.436.
\]
Thus \(X\mapsto X-A\mathcal F(X)\) maps the closed ball into itself
and is a contraction there. The finite part of the defect in
\eqref{model17:lowcontract} is less than one, so the square finite
block of \(A\) is invertible. The fixed point is therefore a zero of
\(\mathcal F\). Conjugation preserves the equation and the ball, so
uniqueness there gives real coefficients and a real parameter.

The distance from the centre is at most \(a\epsilon/(1-\theta)\).
Let \(\sigma\) be this bound rounded upwards. The scalar row of \(A\)
annihilates the high output coordinates. Integrating that row of the
derivative of the contraction along the segment from the centre to the
zero gives
\[
\begin{aligned}
 |\beta-B|\le{}& a_0\epsilon+
 (1+\lfloor\sqrt{N+1}\rfloor)(10^{-8}+\delta_{\rm dot})\sigma\\
 &+a_0\left((N+1)10^{-7}+C_1H_{\max}^N+
       \frac{C\rho}{9.99\cdot10^{-6}-\rho}\right)\sigma .
\end{aligned}
\]
Here the entrywise product defect contributes only a row norm.
The per-degree tests bound \(\sigma\) and the right hand side by
\(4.7\cdot10^{-11}\) and \(2.5\cdot10^{-13}\), respectively, with
strict inequalities. For example, degree 128 uses
\((m,R,N,M)=(65536,1.003,2800,16384)\). The bounds are \(a=17\),
\(\theta<0.067600\) and \(a\epsilon/\rho<0.435422\), giving
\(a\epsilon/(1-\theta)<4.6700\cdot10^{-11}\).
The scalar row has norm below \(0.09159\) and gives
\(|\beta-B|<2.428\cdot10^{-13}\). Since \(B\) lies between
\(0.379\) and \(0.940\), we have \(0<\beta<1\). The chart contains
\(1\) and \(-\beta\) by the endpoint inequalities, so
the two normalisations follow from the factor \(1-w\) and the scalar
equation.
\end{proof}

\subsubsection*{From the sector to the slit plane}

\begin{lemma}\label{model17:lowglobal}
The solution in Lemma~\ref{model17:hardy} extends to a bounded,
real-symmetric, univalent function on \(\Omega\) which interchanges
the two half-planes and satisfies \eqref{model17:inverse} there.
\end{lemma}

\begin{proof}
For each input, round \(\sqrt{B-10^{-10}}\) down to ten decimal
places and divide \(1.015\) by the result in binary64. Denote the
resulting radius by \(R_s\). The rational tests
\[
 R_s>1,\qquad (B-10^{-10})R_s^2>1,\qquad
 (B+10^{-10})^2R_s<0.924
\]
place the closed sector
\[
 \{0\}\cup\{w:0<|w|\le R_s,\ |\arg w|\le\pi/d\}
\]
in \(\Omega\) and give \(sR_s^d>1\). On this sector the disc tests
in \path{lowconseq.py} give
\begin{equation}\label{model17:lowsector}
 |z(w)|<0.805,\qquad |I(w)|<0.715,\qquad
 \Re I'(w)<-0.279.
\end{equation}
For completeness, the covering uses 128 equal subintervals of
\([0,R_s]\). For a subinterval with right endpoint \(X\), cover the
part in the upper half-plane by 24 equal vertical subdivisions up to
height \(X\) times a slope strictly larger than
\((22/(7d))/(1-(22/(7d))^2/2)\). This bounds \(\tan(\pi/d)\) from
above by the elementary sine and cosine bounds. The code multiplies
the indicated slope by \(1.000001\) and checks the strict comparison
as a rational inequality. About each rectangle centre take the sum
of the half side lengths times \(1.00001\), plus \(10^{-12}\), as
radius. This covers rounding of the coordinates as well. On each
disc use \eqref{model17:hardyeval} with series error \(10^{-10}\)
rounded outwards. Conjugation gives the lower half-sector.
The separate test \(|z(-\beta)|<1\) covers the negative segment up to
zero by monotonicity of the real coordinate.

Integrating \(I'\) along a chord of this convex sector shows that
the difference quotient has strictly negative real part. Vertical
segments from the real axis show that the imaginary part changes sign.
In particular \(0<c<0.715\) since \(I(1)=0\).
By continuity the same injectivity and half-plane properties hold on
a small disc about zero, where we can also impose \(|I|<R_s^d\)
and the inverse equation.

Suppose we have such a univalent continuation on
\(\Omega\cap\{|w|<a\}\), decreasing on its real slice and positive
there for \(w<1\). For \(w\in\Omega\) with \(|w|<a/\beta\) set
\[
 I_{\rm new}(w):=s^{-1} I\!\left(I_{\rm old}(-\beta w)^{1/d}\right),
\]
using the original sector function on the outside.
Indeed \(-\beta w\) belongs to the previous domain, and for real \(w\)
we have \(-1/\beta<-\beta w<1\). For nonreal \(w\) the inner value
lies in the same half-plane as \(w\). Thus the principal root is
defined, belongs to the sector and has modulus \(<R_s\).
Every map in the composition is injective on the indicated image.
The new function interchanges the half-planes and has modulus
\(<0.715/s<R_s^d\). It agrees with the old one near zero, hence
throughout their connected overlap. Its real derivative is negative
since it cannot vanish and is negative at zero. Agreement with the
original sector function along the positive real interval gives
positivity for \(0\le w<1\), and monotonicity gives it for \(w<0\).
This completes the induction. The radii are unbounded since \(\beta<1\).
Agreement with the original chart on its entire image follows by
connectedness and the identity theorem.

The inner root at \(w=1\) equals 1 and its derivative there is \(s\),
by differentiating \eqref{model17:inverse} and using \(I'(1)\ne0\).
At the left endpoint the root tends to zero, whence
\(\displaystyle\lim_{w\to-1/\beta+} I(w)=c/s\).
It follows that \(w\mapsto I(-\beta w)^{1/d}\) maps the real slice
increasingly onto \((0,c^{1/d}/\lambda)\).
\end{proof}

\subsubsection*{The discs used for the area bounds}

For \(0<R<1/B\) put
\[
 \ell_R:=\min_{x=\pm R}
 \bigl(\sqrt{1+Bx}+\sqrt{1-B^2x}\bigr).
\]
The real part of a principal square root is at least the square root
of the real part when the latter is nonnegative. The sum of the two
real roots is concave. Thus \(\ell_R\) bounds the modulus of their
complex sum from below on \(|w|\le R\). Define
\[
 Q_R:=\frac{B(1+B)R}{r\ell_R^2},\qquad
 W_R:=\frac{Q_R}{R\sqrt{1-BR}\sqrt{1-B^2R}}.
\]
Rationalising the numerator of \eqref{model17:lowchart} gives
\(|z(w)|\le Q_R\). Differentiating gives
\[
\begin{aligned}
 z'(w)&=\frac{B(1+B)(1-r^2z(w)^2)}
 {4r(1+Bw)(1-B^2w)}\\
 &=\frac{B(1+B)}
 {r\sqrt{1+Bw}\sqrt{1-B^2w}
       (\sqrt{1+Bw}+\sqrt{1-B^2w})^2}.
\end{aligned}
\]
In particular \(|z'|\le W_R\). Whenever \(Q_R<1\), the product rule
and \eqref{model17:hardyeval} give
\begin{equation}\label{model17:lowdisk}
\begin{aligned}
 |I-I_0|&\le \frac{(1+R)10^{-10}}{\sqrt{1-Q_R^2}},\\
 |I'-I'_0|&\le
 \frac{10^{-10}}{\sqrt{1-Q_R^2}}
 +\frac{3(1+R)W_R\,10^{-10}}{2(1-Q_R^2)^{3/2}}.
\end{aligned}
\end{equation}
Thus uncertainty in \(\beta\) enters the scale \(s\) separately
from the series error in this fixed chart.

For the outer radii \(R\) in the area computation the four geometry
tables are \path{area491_geom.json} and its variants with suffixes
\texttt{\_more}, \texttt{\_mid} and \texttt{\_large}. The row of
degree 48 occurs twice with identical parameters. For each distinct
row read \texttt{D\_outer} as an exact decimal, check the centre's
SHA-256 digest and require
\[
 \texttt{beta\_lo}<B-10^{-10}<B+10^{-10}<\texttt{beta\_hi},\qquad
 R\,\texttt{beta\_hi}<1.
\]
In \path{area491_geom.py} each positive square root in a denominator
is bounded from below by taking the integer square root after scaling
its argument by \(2^{210}\) and dividing the result by \(2^{105}\).
The resulting bounds in all 62 rows give \(Q_R<0.933947\).
The two right hand sides in \eqref{model17:lowdisk} are smaller than
the respective row entries \texttt{I\_error} and \texttt{Ip\_error},
with maxima below \(5.694\cdot10^{-10}\) and \(1.22780\cdot10^{-7}\).
Thus the original Taylor series controls every one of these discs.

The alternative degree-32 table \path{model491/I32_wide.json} uses the
same \(B\) and a smaller chart scale. In this coordinate the series
is \(G(tz)\), where \(t:=r_{\rm wide}/r_{\rm float}<1\), so the change
does not increase the Hardy norm. Appending 48 zeros to the 96
coefficients of the original centre, rational squaring gives
\[
 \sum_{i=0}^{143}|t^ic_{i,\rm float}-c_{i,\rm wide}|^2
       <(8.34\cdot10^{-16})^2.
\]
The joint error for the wide table is therefore below
\(4.701\cdot10^{-11}\). Substitution of this radius in place of
\(10^{-10}\) in \eqref{model17:lowdisk} at \(R=1.159\) gives errors
below \(3.1\cdot10^{-10}\) and \(2.5\cdot10^{-8}\), respectively.

\subsubsection*{A larger disc by one substitution}

A second choice of radius in \path{lowconseq.py} uses the downward
ten-place approximation to \(\sqrt{B-10^{-10}}\) in the denominator
and numerator \(1.03\) for \(d\le70\) and \(d=96\), or \(1.01\) for
the remaining degrees. With these radii \eqref{model17:lowdisk} gives
errors below \(8.5\cdot10^{-10}\) and \(5.4\cdot10^{-7}\).
For every even \(72\le d\le128\) the disc of radius \(1.03/\lambda\)
can also be treated with the centre
\[
 \widehat I_0(w):=B^{-d/2}I_0\bigl(I_0(-Bw)^{1/d}\bigr).
\]
We give the verification because the centre changes with this choice.

Join \((B,G_0)\) to the true pair by an affine path parametrised on
\([0,4.7\cdot10^{-11}]\). Along this path
\(\|\dot G\|_{H^2}\le1\) and
\(|\dot\beta|\le2.5\cdot10^{-13}/(4.7\cdot10^{-11})<0.0055\).
Write \(I\) temporarily for the series at the current point of the
path. Set \(U:=I(-\beta w)\) and \(T:=U^{1/d}\).
The function and its derivative in \(w\) to be compared at the two
ends are
\[
 \beta^{-d/2} I(T),\qquad
 -\frac{\beta^{1-d/2}T}{dU}I'(T)I'(-\beta w).
\]
At the true endpoint the first is the desired continuation by
\eqref{model17:inverse}. For differentiation in the path parameter,
the variation at fixed argument \(v\) is
\(\delta I(v):=(1-v)\dot G(z(v))\). Consequently
\[
 \dot U=\delta I(-\beta w)-w\dot\beta I'(-\beta w),\qquad
 \dot T=\frac{T\dot U}{dU}.
\]
For the first expression use the product rule with the total
variation \(\delta I(T)+I'(T)\dot T\). For the second, the logarithmic
derivative of the prefactor is
\[
 (1-d/2)\frac{\dot\beta}{\beta}
       +(1/d-1)\frac{\dot U}{U}.
\]
The derivative factors vary by
\((\delta I)'(T)+I''(T)\dot T\) and
\((\delta I)'(-\beta w)-w\dot\beta I''(-\beta w)\), respectively. The second
derivative is enclosed using \eqref{model17:hardyeval} and
\[
 I''(v)=(1-v)\bigl(G''(z(v))z'(v)^2+G'(z(v))z''(v)\bigr)
              -2G'(z(v))z'(v),
\]
where \(z''\) is obtained by differentiating the first formula for
\(z'\) above.

The test in \path{extend.py} uses 32768 arcs, the same disc arithmetic,
and the enclosing perturbation radius \(1.00001\cdot10^{-10}\).
For \(d<128\) the test circle uses \(1.03\) divided by the downward
approximation above, rounded to binary64 and increased by \(10^{-7}\).
For \(d=128\) it uses \(1.0629\). Each radius times the downward
approximation is checked to exceed \(1.03\), and its product with
\(B+10^{-10}\) is below \(0.999\), placing the disc in \(\Omega\).
The rounding error in
\(1.0629\) is below \(5\cdot10^{-17}\), whereas the arcs have radial
room exceeding \((3.15-\pi)/32768>2.5\cdot10^{-7}\).
The same boundary avoidance argument as in Lemma~\ref{model17:hardy}
applies to both chart evaluations and to \(U\). The circle tests give
\(|U|>0.00162\) and bounds \(7,2000\) on the two path derivatives.
The maximum principle applies to the differentiated expressions for
each path parameter. Integrating over the parameter interval yields
\[
 |I-\widehat I_0|<3.3\cdot10^{-10},\qquad
 |I'-\widehat I'_0|<9.4\cdot10^{-8}.
\]
At degree 128 the derivative bounds are \(6.35,1810\), giving
\(3\cdot10^{-10}\) and \(8.51\cdot10^{-8}\) on the closed disc of
radius \(1.0629\).

The inverse equation, sector and substitution tests are run by
\path{model491/verify_release.py} with the option \texttt{--low} and
Python assertions enabled. The test requires one successful row
per even degree from 6 to 128 and one substitution test per even degree
from 72 to 128. When comparing the printed bounds, add \(10^{-24}\)
to the parameter and joint radii, \(10^{-10}\) to the second path
derivative bound, and \(10^{-14}\) to the other upper bounds in the
disc, sector, contraction and substitution tests. Subtract \(10^{-14}\)
from the printed lower bounds for the substitution denominators.
The tests on the geometry tables are part of
\path{area491_validate.py} with \texttt{--last 78 --geometry}
and \path{area491_enhanced.py} with \texttt{--last 128 --geometry}.

\subsubsection*{Choice of the model}

For \(6\le d\le128\) take the solution just constructed.
For \(d\ge128\) the comparison below applies to every solution
of Lemma~\ref{model17:existence} and proves uniqueness in that class.
Thus the two procedures agree at \(128\).

For the high-degree estimates write
\[
 \ell(z):=-d\log H_0(sz),\qquad
 G(z):=\exp(-\ell(z))=H_0(sz)^d .
\]
These definitions hold on \(0\le sz<c\), with the real logarithm,
and extend locally near this interval. Since \(s<c\), the interval
contains \(0\le z\le1\). In terms of the two-branch model this is \(G(z)=H(s^2 z)^d\).
Equation \eqref{model17:inverse} gives
\[
 I(e^{-\ell(z)/d})=sz,\qquad G(I(w))=I(-\beta w),
 \qquad G(c)=c,\quad G'(c)=-\beta,\quad G(1)=I(\beta^2).
\]
The first equation uses \(0\le sz<c\), and the second holds throughout
the slit domain in the form \(H_0(sI(w))^d=I(-\beta w)\).
In particular \(G^{\circ2}(I(e^{-y/d}))=I(e^{-(y+4L)/d})\)
for \(y\ge0\).

\section{Real comparison in high degree}\label{model17:prior}
\subsection{A priori bounds from the real endpoints}

Fix a finite even degree \(d\ge128\). We shall compare the solution of
\eqref{model17:inverse} with a polynomial depending on \(\tau:=128/d\).
The multiplier of the second iterate at \(c\) is \(\beta^2\), arbitrarily
close to one. To control the comparison uniformly we use the Schwarzian
derivative and estimate the accumulated distortion in terms of the
displacements of successive points.

\subsubsection*{Bounds from the two real endpoints}

The real branch of \eqref{model17:inverse} extends to \(-1/\beta<w\le1\),
since \(0<I(-\beta w)\le1\) there. Differentiating at \(1\) and taking
the limit at the left endpoint gives
\[
 I'(-\beta)=-ds/\beta,\qquad
 \lim_{w\downarrow-1/\beta}I(w)=c/s.
\]
Consequently \(\mathbb E_{\nu_0}X=(1+\beta)ds/\beta\) and, by monotone
convergence, \(\mathbb E_{\nu_0}(1-(1-\beta)X)^{-1}=c/s\).
The support of \(\nu_0\) gives \(X\le1/(1-\beta)\), with equality on
a null set by finiteness of the last expectation. Jensen's inequality gives
\[
 e^L\ge e^a+d(\beta^{-1}-\beta)=e^a+2d\sinh(2L/d)>1+4L .
\]
In particular \(L>2.33\). Since \(X\ge1-\beta\), the inequality
\(1-\beta\le(1+\beta)d\beta^{d/2-1}\) forces \(\beta>.88\).
Otherwise its right side is at most \(1.88\cdot128\cdot.88^{63}<.077\),
as \(d\cdot.88^{d/2-1}\) decreases for \(d\ge128\).

Write \(U_+(y):=I(e^{-y/d})\) for \(y\ge0\). The value and derivative of
\eqref{model17:inverse} at zero give \(U_+(a)=sc\) and \(U_+'(a)=sc/\beta\).
In particular \(G(c)=c\) and \(c\ell'(c)=\beta\). From
\eqref{model17:kernel},
\[
 U_+'(y)=\frac1d\int\frac{(1+\beta t)(1-t)}{1+\beta}
                \frac{e^{-y/d}}{(1-te^{-y/d})^2}\,d\nu_0(t).
\]
Every integrand is positive and strictly decreasing, so \(U_+\) is strictly
concave and \(a<\beta\). At \(z:=e^{-a/d}\), the minimum ratio of the
derivative kernel to the value kernel occurs at \(t=\beta^2\). Hence
\begin{equation}\label{model17:lowera}
 a\ge d(1-z)\ge\beta z\frac{1-\beta^2}{1-\beta^2z}
       \ge\frac{\beta e^{-1/d}}{1+1/(4L)}>.785 .
\end{equation}
Here \(\beta^{-2}-1\ge4L/d\) and \(1-z\le1/d\). It follows that
\(L>2.5\), since \(e^{2.5}<e^{.785}+10\).

Set \(u:=-\log U_+(4L)\). Substituting \(w=-e^{-y/d}\) in
\eqref{model17:inverse} gives
\(U_+(-\log U_+(y+2L))=sI(-e^{-y/d})\). Evaluation and differentiation
at \(y=2L\) yield
\begin{equation}\label{model17:products}
 U_+(u)=s,\qquad U_+'(u)U_+'(4L)=s^2U_+(4L).
\end{equation}
Concavity gives \(u\ge ae^a>1\). For \(y\ge a\) the smallest ratio of
the kernels for \(U_+'(y)\) and \(U_+'(a)\) again occurs at \(t=\beta^2\).
Using the decrease of \((1-e^{-x})/x\) for \(x>0\), we obtain
\[
 \frac{U_+'(y)}{U_+'(a)}
 \ge e^{-(y-a)/d}\left(\frac{4L+a}{4L+y}\right)^2 .
\]
Integrating up to \(3.1\) gives
\[
 \frac{U_+(3.1)}{U_+(a)}
 \ge 1+\frac{e^{-(3.1-a)/d}}{\beta}\frac{(3.1-a)(4L+a)}{4L+3.1}
 >1+\frac{2.1\cdot11}{13.1}>e .
\]
Thus \(u<3.1\). Concavity now implies \(e^{L-u}\le4L/u\), so
\(L-\log(4L)\le u-\log u<5-\log20\) and \(L<5\).

The product in \eqref{model17:products} improves the lower bound twice.
Indeed \(U_+'(4L)<U_+(4L)/(4L)\) and \(U_+'(u)<sc/\beta\), whence
\[
 4Le^{-L}<c/\beta<e^{-.785+10/128}<12e^{-3}.
\]
Since \(Le^{-L}\) decreases for \(L>1\), we have \(L>3\). Substitution in
\eqref{model17:lowera} gives \(a>e^{-11/128}/(1+1/12)>.84\), and
\(4Le^{-L}<e^{-.84+10/128}<4(3.35)e^{-3.35}\) gives \(L>3.35\).

For one further inequality, weight \(\nu_0\) by
\((1+\beta t)/((1+\beta)c)\), a probability density by
\eqref{model17:kernel} at zero. Under this law the random variable
\(g:=(1-z)/(1-tz)\) satisfies
\[
 \mathbb E g=s,\qquad d(1-z)/\beta=1-\mathbb E g^2/s\le1-s .
\]
As \(\beta<1-1/d\), the bound \(-\log(1-x)\le x/(1-x)\) yields \(a<1-s\).

\subsubsection*{A finite test for the first moment}

Normalise the integrand for \(U_+'(a)\) to a probability measure and let
\(\xi:=(1+tz)/(2d(1-tz))\) under this law. From now on \(\mathbb E\)
denotes expectation with respect to this probability measure unless a
weight is specified. Subtracting the two kernels in
\eqref{model17:kernel} at \(e^{-y/d}\) and \(z\) gives
\begin{equation}\label{model17:positivekernel}
 U_+(y)=sc\left(1+\frac{Y}{\beta}A(Y)\right),
 \qquad Y:=2d\tanh\frac{y-a}{2d},\qquad
 A(Y):=\mathbb E(1+\xi Y)^{-1}.
\end{equation}
The support bound on \(t\) and \(\coth x\le1/x+x/3\) for \(x>0\)
give
\[
 0\le\xi\le \frac1{2d}\coth\frac{4L+a}{2d}
 \le K:=\frac1{4L+a}+\frac{4L+a}{12d^2}<.071 .
\]
The hyperbolic inequality follows by expanding
\((1+x^2/3)\sinh x-x\cosh x\) in powers of \(x\).

We use the mean \(m:=\mathbb E\xi\) and the transformed mean
\(m_b:=\mathbb E[\xi/(1-b\xi)]\), where \(b:=2d\tanh(a/(2d))\).
The equation \(U_+(0)=0\) gives \(\beta=b+b^2m_b\). Hence
\[
 b=\frac{2\beta}{1+\sqrt{1+4\beta m_b}},\quad
 a=2d\operatorname{atanh}\frac{b}{2d},\quad
 (1-bK)m_b\le m\le m_b\le\frac K{1-bK}<.077 .
\]
For \(t\ge0\) write \(B(t):=\mathbb E(1+t\xi)^{-2}\) and
\(k_t:=(1+tK)^{-1}\). Applying Jensen's inequality and the chord bound
first to \(v\mapsto1-tv/(1+(t+b)v)\) with \(v=\xi/(1-b\xi)\),
then to the square on \([k_t,1]\), gives
\begin{equation}\label{model17:twoMoments}
 \begin{aligned}
 1-\frac{tm_b}{1+(t+b)m_b}
 &\le A(t)\le 1-\frac{tm_b}{1+(t+b)K/(1-bK)},\\
 A(t)^2&\le B(t)\le(1+k_t)A(t)-k_t .
 \end{aligned}
\end{equation}
Use the positive arguments \(x:=2d\tanh((u-a)/(2d))\) and
\(X:=2d\tanh((4L-a)/(2d))\) in \eqref{model17:positivekernel}.
By \eqref{model17:products},
\begin{equation}\label{model17:momentConstraints}
 \begin{gathered}
 xA(x)=\beta(e^a-1),\qquad XA(X)=\beta(e^{L+a-u}-1),\\
 B(X)B(x)=\frac{\beta^2 e^{2a-u}}
 {(1-x^2/(4d^2))(1-X^2/(4d^2))}.
 \end{gathered}
\end{equation}
The additional constraint needed for the last test comes from
\(Z:=(1+X\xi)^{-1}\) and \(\gamma:=b/(X+b)\).
Since \(bK<1\), we have \(Z\ge k_X>\gamma\).
Direct substitution gives
\(\mathbb E[(Z-\gamma)^{-1}]=(1+(X+b)m_b)/(1-\gamma)\).
Thus the weighted variance
\[
 W:=\mathbb E\frac{(Z-A(X))^2}{Z-\gamma}
   =(A(X)-\gamma)
   \left((A(X)-\gamma)\frac{1+(X+b)m_b}{1-\gamma}-1\right)
\]
is nonnegative and satisfies
\[
 (k_X-\gamma)W\le B(X)-A(X)^2\le (1-\gamma)W .
\]

The moment, centre and variation tests in \path{model491/moment/} use
endpoints in \(10^{-12}\mathbb Z\) and round each operation outwards.
Division requires a strictly positive
denominator interval. Square roots use integer square roots, adding one
unit at the upper end. On \([0,6]\) the exponential is evaluated by
Horner's rule to degree \(36\), adding one unit at the upper end since
\(6^{37}\cdot38/(37!\cdot32)<10^{-12}\). For \(0\le v<1\) we use
\[
 \begin{aligned}
 v-v^3/3&\le\tanh v\le v-v^3/3+2v^5/15,\\
 v+v^3/3&\le\operatorname{atanh}v\le v+v^3/(3(1-v^2)).
 \end{aligned}
\]
The first pair follows by integrating \(1-\tanh^2 v\) twice in
succession, starting with \(\tanh v\le v\). The second follows from the
positive series. Cancelling the factor \(1/d\) before evaluation includes
\(\tau=0\) in these bounds.

The test in \path{model491/moment/finite_prior.py} starts with
\((L,m_b,\tau)\in[3.35,5]\times[0,.077]\times[0,1]\).
Compute \(\beta,b,a,K\) in that order, and discard cells violating
\(m_b\le K/(1-bK)\) or \(a\le1-s\). Accept a cell if its enclosures give
\begin{equation}\label{model17:priorBox}
 4.15\le L+30/d\le4.30,\quad
 .960\le a+7.6/d\le.982,\quad .019\le m\le.044 .
\end{equation}
For the remaining cells, the first equation of
\eqref{model17:momentConstraints} and \eqref{model17:twoMoments} give
\[
 \beta(e^a-1)\le x\le
 \frac{\beta(e^a-1)(1+bm_b)}{1+(b-\beta(e^a-1))m_b}.
\]
Intersect this interval three times with \(\beta(e^a-1)/A(x)\) and recover
\(u=a+2d\operatorname{atanh}(x/(2d))\). Intersect the bounds for \(A(X)\)
with its prescribed value, then those for \(B(X)\) with the product
constraint and finally with the weighted variance constraint, intersecting
\(W\) with \([0,\infty)\). In the upper bound on \(B(t)\) use
\(1-(1+k_t)(1-A(t))\). Evaluate the last two exponentials in the constraints
at \(L-(u-a)\) and \((u-a)-a\), using a reciprocal for the latter.
An empty intersection discards the cell.
Bisect each surviving unaccepted cell along the largest weighted length
with weights \(3,20,1\), using the lower grid point of the midpoint and
including it in both children. There are \(1707\) bisections, of maximum
depth \(19\), with \(618\) accepted cells. The exclusions number \(1\)
for \(m_b\), \(186\) for \(A(X)\), \(584\) for the second moments and
\(319\) for the weighted variance. These account for all \(1708\) leaves,
proving \eqref{model17:priorBox}. In particular \(K<.0605\).

\subsection{Comparison coordinates and the interval recursion}

Let \(J:=[-1,1.7]\). We use the coordinates
\[
 q(x):=\ell(c(1+x))-a,\qquad
 Q:=-\tfrac12\mathcal S q,\qquad
 \mathcal S q:=\frac{q'''}{q'}-\frac32\left(\frac{q''}{q'}\right)^2.
\]
Since \(2.7s<1\), the argument \(sc(1+x)\) of \(H_0\) lies in \([0,c)\).
Equation \eqref{model17:positivekernel} with \(y=\ell(c(1+x))\) gives
\[
 Y A(Y)=\beta x,\qquad
 Y=2d\tanh(q(x)/(2d)),\qquad
 q'(x)=\frac{\beta}{(1-Y^2/(4d^2))B(Y)}.
\]
Here \(A,B\) use the same kernels for negative \(Y\) with \(Y\ge-1\).
The derivative of \(Y A(Y)\) is \(B(Y)>0\). Its values at \(-1\) and
\(1.84\) are at most \(-1\) and at least \(1.84/(1+1.84m)>1.7\),
respectively. Thus the inversion covers \(J\). Differentiation at zero gives
\[
 q(0)=0,\qquad q'(0)=\beta,\qquad
 q''(0)=2\beta^2m,\qquad a=-q(-1).
\]

We compare triples \((L,m,Q)\) in the convex set
\begin{equation}\label{model17:convex}
 \begin{gathered}
 4.15\le L+30/d\le4.30,\qquad .019\le m\le.044,\\
 Q\in C^1(J),\qquad -.00003\le Q\le.0045,\qquad |Q'|\le.003 .
 \end{gathered}
\end{equation}
For the true solution, \(q'\le1.18\) by \(B(Y)\ge A(Y)^2\) and the
Jensen bound \(A(Y)\ge(1+mY)^{-1}\) for \(Y\ge0\), while \(B(Y)\ge1\)
for \(Y\le0\). Weight the probability law by
\((1+\xi Y)^{-2}/B(Y)\) and write \(v:=\xi/(1+\xi Y)\).
The Schwarzian of \(Y A(Y)\) is \(6\operatorname{Var}_Y v\).
The chain rule and differentiation of the weighted moments give
\[
 \begin{aligned}
 Q&=q'^2\left(3(1-Y^2/(4d^2))^2\operatorname{Var}_Yv-\frac1{4d^2}\right),\\
 \frac{d}{dY}\operatorname{Var}_Yv
 &=-4\mathbb E_Y\big[v(v-\mathbb E_Y v)^2\big].
 \end{aligned}
\]
Indeed, the derivative of \(\mathbb E_Y v^j\) is
\(-(j+2)\mathbb E_Yv^{j+1}+2\mathbb E_Yv^j\,\mathbb E_Yv\).
We have \(0\le v\le.0644\), so the variance is at most \(.0644^2/4\).
This gives the bounds on \(Q\). Also \(|Y'|\le1.18\) and
\(\lvert(\log q')'\rvert\le1.18(2\cdot.0644+.000057)<.153\).
Consequently
\[
 |Q'|\le 2\cdot.153\cdot.0045+
  1.18^3(6\cdot.000057+12\cdot.0644)\,.0644^2/4<.003 .
\]

The centre comes from the \(16\) rows of \path{model491/curve.json}.
Read each entry as its nearest binary64 dyadic rational and form the
linear combination of the rows with weights \(T_j(2\tau-1)\),
\(0\le j\le15\), where \(T_j(\cos t)=\cos(jt)\). In order, the \(24\)
entries give \(c_*,L_*,b_0,\ldots,b_{21}\). Put
\(a_*:=-\log c_*\), \(s_*:=e^{-L_*}\) and
\(\beta_*:=e^{-2L_*/d}\). Correct the two errors in the normalisation by
\begin{equation}\label{model17:central}
 \begin{gathered}
 b(z):=\sum_{j=0}^{21}b_j(z/1.6)^j,\\
 v:=\int_0^{c_*}b(z)\,dz-a_*,\qquad w:=c_*b(c_*)-\beta_*,\\
 E(z):=\int_0^z b(t)\,dt+(w-2v)z/c_*+(v-w)z^2/c_*^2 .
 \end{gathered}
\end{equation}
Then \(E(0)=0\), \(E(c_*)=a_*\) and \(c_*E'(c_*)=\beta_*\).
For \(q_*(x):=E(c_*(1+x))-a_*\), put
\(m_*:=q_*''(0)/(2\beta_*^2)\) and \(Q_*:=-\mathcal S q_*/2\).

Here is the finite test of \eqref{model17:convex} at the centre.
In \path{model491/moment/center_prior.py} divide \([0,1]\) into \(128\)
equal parameter intervals. Use \(T_{j+1}=2t T_j-T_{j-1}\) at \(t=2\tau-1\),
intersecting each result with \([-1,1]\). Enclose each input entry together
with its decimal representation. For \(a_*\) use the first \(18\) terms of
\(2\operatorname{atanh}((1-c_*)/(1+c_*))\), adding one upper unit since
\(2(.47)^{37}/(37(1-.47^2))<10^{-12}\).
Evaluate the corrected derivative in powers of \(z\) and its first three
derivatives by Horner's rule on \(16\) equal intervals of \([0,1.10]\).
The tests require \(2.7c_*\le1.10\) and \(E'>0\) there.
For the three ratios \(v_j:=c_*^j E^{(j+1)}/E'\), \(1\le j\le3\),
the quantities to enclose at \(z=c_*(1+x)\) are
\[
 Q_*=-v_2/2+3v_1^2/4,\qquad Q_*'=-v_3/2+2v_1v_2-3v_1^3/2.
\]
The enclosures satisfy \eqref{model17:convex} and give
\[
 .376<c_*<.403,\qquad m_*<.0297,\qquad \|Q_*\|_\infty<.001079 .
\]
For the sharper bounds \(.3779<c_*<.401\) and \(4.010<L_*<4.238\),
the coefficient of \(T_1\) in each of the first two columns has modulus
greater than the sum of \(j^2\) times the moduli of the coefficients
for \(j\ge2\). The derivative bound \(|T_j'|\le j^2\) reduces both tests
to evaluation at \(\pm1\), as in \path{model491/direct/check_koebe.py}.

We also use \(.0245<m_*<.0297\). Cancelling the constant and linear
coefficients in \eqref{model17:central} gives
\[
 \beta_*^2m_*=\log c_*+\beta_*+
  \sum_{j=2}^{21}\frac{j(j-1)b_j c_*^{j+1}}{2(j+1)1.6^j}.
\]
To check the lower bound, convert each Chebyshev column to ordinary
powers of \(2\tau-1\) and divide \([-1,1]\) into \(256\) equal pieces.
Enclose a column \(\sum_j u_j t^j\) by its midpoint value with radius
\(\sum_j j|u_j|/256\). For \(\log c_*\) use the preceding series and
for \(\beta_*\) the alternating exponential sums of degrees \(11,12\).
Using outward rounding to \(10^{-18}\) at the endpoints, the interval
hull in \path{review491/hermite_review.py} lies in
\((.0265531,.0278698)\).

\subsubsection*{Reconstruction and the fixed point equations}

For two triples in \eqref{model17:convex} use the distance
\begin{equation}\label{model17:distance}
 D:=\max\left\{|L-L_*|,\frac{|m-m_*|}{.12},
                      \frac{\|Q-Q_*\|_\infty}{.030}\right\}.
\end{equation}
The same notation applies when the second triple is another solution.
Along the line segment between the triples reconstruct \(q\) by
\[
 y''=Qy,\qquad y(0)=1,\quad y'(0)=-\beta m,\qquad
 q'=\beta/y^2,\quad q(0)=0 .
\]
This recovers both endpoint functions since \(y=(\beta/q')^{1/2}\)
satisfies the indicated differential equation. Throughout the segment
\[
 .938<\beta<1,\qquad 1-\beta^2<.121,\qquad
 \frac1d\le.069(1-\beta^2).
\]
The first bound uses the increase of \(d^{-1}(4.30-30/d)\) as a function
of \(d^{-1}\), and the last uses \(1-\beta^2\ge(4L/d)(1-2L/d)\).
Two integrations give
\(\|y\|_\infty\le(1+.044\cdot1.7)/(1-.0045\cdot1.7^2/2)<1.083\).
Thus \(|y(x)-1+\beta mx|\le.0026x^2\), which proves positivity.
Using \(Q\ge-.00003\) for the lower bound now gives
\begin{equation}\label{model17:reconstruct}
 \begin{gathered}
 1-\beta mx-.00002x^2\le y(x)\le1-\beta mx+.0026x^2,\\
 |y'(x)+\beta m|\le.0049|x|,\qquad
 .84<q'<1.18,\qquad 0<q''/q'<.116,\\
 \left|q(x)-\frac{\beta x}{1-\beta mx}\right|\le.0023|x|^3 .
 \end{gathered}
\end{equation}
For the last inequality integrate the difference of the inverse squares,
using \(y,1-\beta mx>.925\) and \(2\cdot.0026/(3\cdot.925^3)<.0023\).
In particular \(|q|<1.86\) and \(e^{-q(-1)}-1<1.7\).

Define \(F_q(x):=e^{-q(x)}-1\) and
\(R(r):=-F_q(F_q(-r))\) for \(0\le r\le1\).
Then \(0\le F_q(-r)<1.7\) and \(R'>0\).
For the true solution, \(R(r)=1-G(G(c(1-r)))/c\). The same identity
holds at the centre with \(G_*:=\exp(-E)\) and \(c_*\).
In what follows \(A,B\) will denote the following Schwarzian and
logarithmic derivative quantities, in place of the moments above.
Set
\[
 \Phi:=(R')^{-1/2},\qquad A:=-\tfrac12\mathcal S R,\qquad
 b:=\Phi'/\Phi,\qquad \Delta(r):=r-R(r).
\]
Here \(b\) is local to the real comparison.
With \(W(x):=q'(x)^2/4+Q(x)\), the Schwarzian chain rule gives
\begin{equation}\label{model17:Schwarz}
 \begin{gathered}
 A(r)=W(-r)+q'(-r)^2e^{-2q(-r)}W(F_q(-r)),\\
 \Phi''=A\Phi,\qquad \Phi(0)=1/\beta,\qquad
 \Phi'(0)=-(1-\beta)(1-2m)/2,\qquad b'=A-b^2 .
 \end{gathered}
\end{equation}
Since \(A>0\), convexity gives
\(\Phi(r)\ge1/\beta-(1-\beta)/2>1\). Thus \(0<R'<1\) and \(0<R(r)<r\)
for \(r>0\).

Let \(h\) be the real Koenigs coordinate of \(R\), normalised by
\(h(0)=0,\ h'(0)=1,\ h\circ R=\beta^2h\).
For fixed finite \(d\) its construction and differentiation can be made
locally uniform along our parameter segment. The linear initial value
problem gives both \(q\) and its parameter derivative in \(C^4(J)\),
since \(Q\) and its variation belong to \(C^1(J)\). Thus \(R\) is
\(C^4\) in space with parameter derivative in \(C^3\).
Near each parameter
choose \(\max\beta^2<\theta<\min\beta\). Since \(\sup R'<1\) locally,
all iterates enter a common interval on which \(R'<\theta\). Writing
\(r_j:=R^{\circ j}(r)\) and \(D_j:=(R^{\circ j})'(r)\), we obtain
\(r_j,D_j=O(\theta^j)\). Accordingly
\[
 h(r)=\lim_{j\to\infty}\frac{r_j}{\beta^{2j}},
 \qquad h'(r)=\prod_{j\ge0}\frac{R'(r_j)}{\beta^2}>0 .
\]
Indeed, the logarithms of the factors are \(O(r_j)\), so the derivatives
of the normalised iterates converge uniformly to the positive product.
This proves both formulas by integration. For the sum of the logarithms
we need at most three spatial derivatives, or two and one parameter
derivative. Differentiating the iteration
through order three in \(r\), the highest derivative is multiplied by
\(R'(r_j)\), and every other term contains at least two lower derivatives.
They give the same \(O(\theta^j)\) bound by induction. A parameter
derivative adds the forcing term \(\dot R(r_j)=O(r_j)\). Mixed derivatives
of order at most three in \(r\) are \(O((1+j)\theta^j)\), by the same
recurrences. In particular the parameter derivative of
\(\log R'(r_j)-\log R'(0)\) is \(O((1+j)\theta^j)\).
These bounds justify the differentiated product and series used below.

Define
\[
 B:=-\frac{h''}{2h'},\quad U:=-\tfrac12\mathcal S h,\qquad
 J_0(r):=\log\frac{(1-\beta^2)h(r)\sqrt{R'(r)}}{\beta h'(r)\Delta(r)}
\]
with the continuous value \(J_0(0):=0\).
Differentiating the conjugacy and taking the difference of consecutive
logarithms gives
\begin{equation}\label{model17:recur}
 \begin{gathered}
 B=b+R'(B\circ R),\qquad B'=U-B^2,\\
 U=A+(R')^2(U\circ R),\qquad J_0=\rho+J_0\circ R,\\
 \rho(r):=\log\frac{\Delta(R(r))}
       {\Delta(r)\sqrt{R'(r)R'(R(r))}} .
 \end{gathered}
\end{equation}
In particular \(B=\sum_{j\ge0}D_j b(r_j)\) and
\(U=\sum_{j\ge0}D_j^2 A(r_j)>0\).

At \(r(x):=1-s(1+x)\), put \(P(x):=sd\,h'(r(x))/h(r(x))\).
The point \(r(0)=1-s\) determines the two scalar components of our map.
Define
\begin{equation}\label{model17:three}
 \begin{aligned}
 \widehat L&:=\log\frac{2d\sinh(2L/d)}{\beta}
      +\tfrac12\log R'(1-s)-\log\Delta(1-s)-J_0(1-s),\\
 \widehat m&:=\frac{1}{2d}+\frac{s}{\beta}B(1-s),\\
 \widehat Q(x)&:=s^2 U(r(x))-\frac{q'(x)^2}{4d^2}.
 \end{aligned}
\end{equation}
Using \(1-\beta^2=2\beta\sinh(2L/d)\) in \(J_0\), then differentiating
\(P\) and using \(B'=U-B^2\), gives
\begin{equation}\label{model17:defect}
 \begin{aligned}
 \widehat L-L&=\log(P(0)/\beta),\\
 P'/P&=2sB(r(x))+P/d,\\
 -\tfrac12\big(P''/P-\tfrac32(P'/P)^2\big)
    &=s^2U(r(x))-P^2/(4d^2).
 \end{aligned}
\end{equation}

For a true solution, \eqref{model17:inverse} gives
\(G(I(w))=I(-\beta w)\) for \(-\beta\le w\le1\), since \(H_0(sI(w))\)
is the positive root. Applying the identity twice for \(0\le w\le1\)
gives \(H_0(G(G(y)))=\beta^2H_0(y)\) on \([0,c]\). Hence
\[
 h(r)=\frac{H_0(c(1-r))}{-cH_0'(c)},\qquad
 P(x)=-dsc\,\frac{H_0'(sc(1+x))}{H_0(sc(1+x))}=q'(x).
\]
The first formula follows by iteration, since the right side has derivative
one at zero. Thus \eqref{model17:defect} at \(x=0\) gives the first two
fixed point equations, and its last line gives the third on \(J\).

For the centre, let \(T_*:=G_*\circ G_*\), \(y_i:=T_*^{\circ i}(y)\) and
take the positive square root on the real interval. Since
\(1-y_i/c_*=R^{\circ i}(1-y/c_*)\), the two limits defining \(h,h'\)
give, for \(0\le y<c_*\),
\begin{equation}\label{model17:KoenigsV}
 V(y):=\lim_{i\to\infty}
 \frac{\beta_*(y_{i+1}-y_i)}
 {d(1-\beta_*^2)\sqrt{T_*'(y_i)}(T_*^{\circ i})'(y)}
 =\frac{c_*h(1-y/c_*)}{d h'(1-y/c_*)}.
\end{equation}
Indeed the displacement divided by \(\beta_*^{2i}\) has limit
\(c_*(1-\beta_*^2)h(1-y/c_*)\). Thus for \(S(z):=s_*/V(s_*z)\)
we have \(P_*(x)=c_*S(c_*(1+x))\). This identifies the residual to be
estimated at the centre.

\subsubsection*{Distortion along an orbit}

We next bound the derivative of \eqref{model17:three} along segments
of speed at most one in \eqref{model17:distance}. A dot denotes this
derivative at a fixed spatial argument. For each \(r>0\), the function
\[
 Y(t):=\frac{R(r)-R(r-t)}{\sqrt{R'(r)R'(r-t)}}
\]
satisfies \(Y''(t)=A(r-t)Y(t)\), \(Y(0)=0\) and \(Y'(0)=1\), by
\eqref{model17:Schwarz}. Hence \(\rho(r)=\log(Y(\Delta(r))/\Delta(r))\ge0\).
On rescaling by \(y(t):=Y(t\Delta(r))/\Delta(r)\), the coefficient of
the equation on \([0,1]\) becomes \(\Delta(r)^2 A(r-t\Delta(r))\).
For a coefficient variation \(f\), the Wronskian identity
\((y\dot y'-y'\dot y)'=fy^2\) gives the variation of \(\log y(1)\)
by integrating \(f\) against
\[
 y(t)^2\int_t^1 y(v)^{-2}\,dv\le t(1-t).
\]
Here \(y(v)/v\) is increasing by convexity. Since
\(0\le1-t\Delta'(r)\le1\), the following estimates hold with all
suprema over \([0,r]\) and all unmarked quantities evaluated at \(r\),
\begin{equation}\label{model17:rhoVariation}
 \begin{aligned}
 |\rho'|&\le\Delta^2\sup|A'|/6+\Delta(1-R')\sup A/3,\\
 |\dot\rho|&\le\Delta^2(\sup|\dot A|+\sup|A'|\,|\dot R|)/6
                  +\Delta\sup A\,|\dot R|/3 .
 \end{aligned}
\end{equation}
Multiplying the inequalities \(\exp(\rho(r_i))\ge1\) yields
\begin{equation}\label{model17:displacements}
 D_j\le\sqrt{\frac{R'(r)}{R'(r_j)}}\frac{\Delta(r_j)}{\Delta(r)},
 \qquad \sum_{j\ge0}\Delta(r_j)=r .
\end{equation}
This estimate will control the sums even when \(\beta^2\) is close to one.

\subsubsection*{Variation of the Schwarzian}

Write \(\dot q=\psi\circ q\). Linearising the Schwarzian chain rule gives
\(\psi'''(q(x))q'(x)^2=-2\dot Q(x)\). At the origin \(\psi(0)=0\),
\(\psi'(0)=-2\dot L/d\) and \(\psi''(0)=2\dot m-4m\dot L/d\).
Three integrations give
\begin{equation}\label{model17:qVariation}
 \dot q(x)=-\frac{2\dot L}{d}q(x)
       +\left(\dot m-\frac{2m\dot L}{d}\right)q(x)^2
       -\int_0^x\frac{(q(x)-q(t))^2}{q'(t)}\dot Q(t)\,dt .
\end{equation}
Differentiate in \(x\) and divide by \(q'(x)\) to obtain
\(\dot q'/q'\). The two integral terms, for \(q\) and
\(\log q'\) respectively, have bounds
\[
 \|\dot Q\|_\infty\frac{|x|^3(\max q')^2}{3\min q'},\qquad
 \|\dot Q\|_\infty\frac{x^2\max q'}{\min q'}
\]
with extrema between \(0\) and \(x\).

To keep the cancellation in the \(m\)-variation, use the values at the
two arguments of \eqref{model17:Schwarz},
\[
 a_r:=-q(-r),\qquad f:=e^{a_r}-1,\qquad l:=q'(-r),\qquad k:=q'(f).
\]
The coefficients of the variations of \(\log l,a_r,\log k\) are
\[
 \begin{aligned}
 C_l&:=l^2\big(1/2+2(1+f)^2W(f)\big),\\
 C_a&:=l^2(1+f)^2\big(2W(f)+(1+f)W'(f)\big),\\
 C_k&:=l^2(1+f)^2 k^2/2 .
 \end{aligned}
\]
Here \(C_a\) includes the variation of the argument \(f\), so \(C_k\)
multiplies the variation of \(\log q'\) at fixed \(f\).
The coefficient of \(\dot m\) in \(\dot A\) is
\[
 \begin{aligned}
 C_m&:=-2a_r C_l-a_r^2 C_a+2q(f)C_k\\
    &=-a_r l^2\big(1+4(1+f)^2 Q(f)\big)
       +2(q(f)-a_r)C_k-a_r^2 C_a .
 \end{aligned}
\]
We enclose \(q(f)-a_r\) by
\[
 (\beta-1)a_r+\beta(e^{a_r}-1-a_r)
       +\frac{\beta^2 m f^2}{1-\beta mf}
 \quad\text{with error at most } .0023 f^3
\]
by \eqref{model17:reconstruct}, using monotonicity of \(e^x-1-x\)
for \(x\ge0\). Since \(q'\) is increasing, \eqref{model17:qVariation}
and the explicit \(Q\)-terms in \(W\) give
\begin{equation}\label{model17:Abound}
 \begin{aligned}
 |\dot A|\le{}&\frac2d\big(C_l+a_r C_a+C_k+m|C_m|\big)+.12|C_m|\\
 &+.030\left(\frac{C_l r^2\beta}{l}
     +\frac{C_a r^3\beta^2}{3l}+\frac{C_k f^2 k}{\beta}
     +1+l^2(1+f)^2\right).
 \end{aligned}
\end{equation}

All subsequent finite tests of the variation are given by
\path{model491/moment/sharp_real.py}, calling
\path{model491/moment/real_compare.py} with the weight \(.030\).
The endpoints for \(40\tau\) are
\(0,1,3,6,10,15,20,25,30,35,40\). Within each parameter interval,
enclose \(\beta\) using the fact that
\(\exp(-2t(C-30t))\) decreases in both variables for
\(0\le t\le1/128,\ 4.15\le C\le4.30\).
Write \(\epsilon:=1-\beta^2\) for the gap of the multiplier, and let
\(\epsilon_{\max}\) denote its upper enclosure on that interval.
Divide \(0\le r\le1\) into \(1280\) equal cells. In each cell,
\eqref{model17:reconstruct} first encloses \(a_r\) by the range of
\(\beta r/(1+\beta mr)\) enlarged by \(.0023r^3\) and intersected with
the nonnegative half-line. Evaluate \(f\), then \(l,k\) from the two
bounds on \(y\), and use \(W'=-q'^2y'/y+Q'\).
The tests require \(W'(-r),W'(f)>0,\ A>.39\), and
\[
 0<A'=-W'(-r)+l^2(1+f)^2
   \left((2l-2q''(-r)/l)W(f)+(1+f)l W'(f)\right).
\]
Use the upper bound \(l^2(1+f)^2(2lW(f)+(1+f)lW'(f))\) for \(A'\).
On the first \(256\) cells the additional tests are
\begin{equation}\label{model17:localA}
 A<.78,\qquad A'<\min(2,3A),\qquad
 |\dot A|\le K_0:=.4\epsilon_{\max}+.45\cdot.12+3.1\cdot.030 .
\end{equation}
The last test uses the right side of \eqref{model17:Abound}.

Differentiating \(b'=A-b^2\) gives
\((\dot b/R')'=\dot A/R'\). At zero,
\(b(0)=-\beta(1-\beta)(1-2m)/2\) and
\(\beta(1-\beta)\le\epsilon/2\). It follows that
\begin{equation}\label{model17:variationIntegral}
 \begin{aligned}
 |\dot b(r)|&\le R'(r)\left(\frac{1/d+.12\epsilon/2}{\beta^2}
                       +\int_0^r\frac{|\dot A(t)|}{R'(t)}\,dt\right),\\
 |\dot R'(r)/R'(r)|&\le4/d+2\int_0^r|\dot b(t)|\,dt,\\
 |\dot R(r)|&\le\int_0^r R'(t)|\dot R'(t)/R'(t)|\,dt .
 \end{aligned}
\end{equation}

\subsubsection*{The infinite sums near the fixed point}

Suppose \(0<r\le.20\). We shall use
\(H_1(r):=.93\epsilon+.10r^2\) as a lower bound for the relative
displacement. By \eqref{model17:localA}, \(\Phi>1\), and two
integrations of \eqref{model17:Schwarz},
\[
 1-.25\epsilon r+.18r^2\le\beta\Phi(r)
     \le(1-.39r^2)^{-1}\le1+.40r^2 .
\]
For the upper bound take the supremum of \(\Phi\) on \([0,r]\)
before solving the inequality. The correction
\(u:=-.25\epsilon r+.18r^2\) satisfies \(|u|\le.008\) and
\(u^2\le.0024r^2\). Since
\((1+u)^{-2}\le1-2u+3.1u^2\) and
\(.879(.36-3.1\cdot.0024)>.30\), we obtain
\[
 \begin{aligned}
 .84&\le\beta^2-.8r^2\le R'(r)\le\beta^2+.5\epsilon r-.30r^2,\\
 H_1(r)&\le \Delta(r)/r\le\epsilon+.27r^2,\qquad
 |b(r)|\le.25\epsilon+.78r .
 \end{aligned}
\]
For the bound on \(b\), its derivative \(A-b^2\) is positive at the
lower barrier \(-.25\epsilon\), and is at most \(.78\) everywhere.

Since \(r_{j+1}\ge.84r_j\), \eqref{model17:displacements} yields
\[
 \sum_j D_j\le\frac{1.1}{H_1(r)},\qquad
 \sum_j D_jr_j\le\frac{1.1r}{1.68H_1(r)}.
\]
For the second sum use
\(r_j\Delta(r_j)\le .84^{-1}\int_{r_{j+1}}^{r_j}t\,dt\).
Substituting in \eqref{model17:recur} gives
\begin{equation}\label{model17:BUtails}
 \begin{aligned}
 |B(r)|&\le\sum_j D_j|b(r_j)|
       \le\frac{.28\epsilon+.52r}{H_1(r)},\qquad
 0<U(r)\le\frac{.86}{H_1(r)},\\
 |U'(r)|&\le
 \left(3+4\,\frac{.28\epsilon+.52r}{H_1(r)}\right)\frac{.86}{H_1(r)} .
 \end{aligned}
\end{equation}
Indeed \(D_j'/D_j=-2\sum_{i<j}D_i b(r_i)\), and \(A'<3A\)
controls the derivative of each factor \(A(r_j)\).

As \(1/d\le.069\epsilon\), \eqref{model17:variationIntegral} gives
\[
 \begin{aligned}
 |\dot b|&\le.15\epsilon+1.2rK_0,\\
 |\dot R'/R'|&\le.276\epsilon+.30\epsilon r+1.2r^2K_0
                          \le d_1 H_1(r),\\
 |\dot R|&\le r(.276\epsilon+.15\epsilon r+.4r^2K_0)
                          \le d_2 rH_1(r),\\
 d_1&:=\max(.339/.93,12K_0),\qquad d_2:=\max(.3075/.93,4K_0).
 \end{aligned}
\]
Differentiating \eqref{model17:recur}, the contributions to
\(|\dot B|\) and \(|\dot U|\) apart from the propagated terms
\(R'|\dot B(R)|\) and \((R')^2|\dot U(R)|\) are at most
\begin{equation}\label{model17:forcing}
 \begin{aligned}
 &|\dot b|+R'\left(|\dot R'/R'|\,|B(R)|
                  +|\dot R|\max(U(R),B(R)^2)\right),\\
 &|\dot A|+(R')^2\left(2|\dot R'/R'|U(R)+|\dot R|\,|U'(R)|\right).
 \end{aligned}
\end{equation}
Here \(U>0\) allows the use of \(|U-B^2|\le\max(U,B^2)\).
Since \(H_1(R)\ge.84^2H_1(r)\), the terms containing \(|\dot R|\)
are bounded by \(5.47d_2 r\) and \(38d_2\), respectively. In fact
Cauchy--Schwarz gives
\[
 \frac{(.28\epsilon+.52r)^2}{.84^4H_1(r)}
 \le\frac{.28^2\cdot.121/.93+.52^2/.10}{.84^4}<5.47 ,
\]
and \(r\epsilon/H_1(r)\le .20/.93,\ r^2/H_1(r)\le10\) give
\[
 \frac{.86}{.84^2}\left(3\cdot.20+
     \frac{4(.28\cdot.20/.93+.52/.10)}{.84^2}\right)<38 .
\]
Sum the first and second bounds in \eqref{model17:forcing} with
weights \(D_j,D_j^2\), respectively, at the successive points \(r_j\).
The propagated remainders vanish for each fixed \(d\), giving
\begin{equation}\label{model17:dotBUtails}
 \begin{aligned}
 |\dot B(r)|&\le\frac{1.1}{H_1(r)}
   \left[\left(.15+\frac{.28d_1}{.84^2}\right)\epsilon\right.\\
   &\hspace{13mm}\left.{}+\left(1.2K_0+\frac{.52d_1}{.84^2}+5.47d_2\right)
                          \frac{r}{1.68}\right],\\
 |\dot U(r)|&\le\frac{1.1}{H_1(r)}(K_0+2.45d_1+38d_2).
 \end{aligned}
\end{equation}

Finally \(\Delta\) is increasing and \(|\dot R|\le d_2\Delta\).
Summing \eqref{model17:rhoVariation} using \(\sum_j\Delta(r_j)=r\) gives
\begin{equation}\label{model17:Jtails}
 \begin{aligned}
 |J_0'(r)|&\le J_1(r):=r\left(\frac{2\Delta(r)}6+
                       \frac{.78(\epsilon+.8r^2)}3\right),\\
 |\dot J_0(r)|&\le r\left[\frac{\Delta(r)}6(K_0+2d_2\Delta(r))
                     +\frac{.78d_2\Delta(r)}3+d_2J_1(r)\right].
 \end{aligned}
\end{equation}
The first sum uses the factors \(D_j\le1\). The second sums
\(\dot\rho(r_j)+J_0'(r_{j+1})\dot R(r_j)\) without a derivative weight.
Its remainder vanishes since \(J_0(0)=0\) for every parameter and
\(h(r)/\Delta(r)\) extends differentiably at zero.

\subsubsection*{The interval recursion and uniqueness}

We give the remaining details of the finite comparison.
Proceed in increasing order through the \(1280\) cells. On a cell
\([u,r]\) of length \(\delta:=1/1280\), the bounds
\[
 \Phi(u)+\min(0,\delta\Phi'(u))\le\Phi(t)\le
 \frac{\Phi(u)+\max(0,\delta\Phi'(u))}{1-\delta^2\sup A/2},
 \qquad u\le t\le r,
\]
follow by integrating \(\Phi''=A\Phi\) and taking a supremum.
Enclose \(\Phi'\) by integration, then \(R'=\Phi^{-2}\) and
\(b=\Phi'/\Phi\). Intersect the upper bound on \(R'\) with \(1\).
Propagate \(\Phi,\Phi'\) to the right endpoint by integrating the
enclosure of \(A\Phi\) twice and once, respectively. Integrate
\(1-R'\) to advance \(\Delta\). For \eqref{model17:variationIntegral}
add each cell's width times the upper bound of its integrand before
using that integral on the same cell.

For each cell store upper bounds for
\[
 |B|,\quad U,\quad |U'|,\quad |\dot B|,\quad |\dot U|,
 \quad |J_0'|,\quad |\dot J_0|.
\]
On cells meeting \([.14,.20]\) with right endpoint at most \(.20\)
use \eqref{model17:BUtails}, \eqref{model17:dotBUtails} and
\eqref{model17:Jtails}, taking the lower end of the enclosure for
\(H_1\) in every denominator. On each later cell the test requires
\(r-\inf\Delta(r)<u\). Since \(R\) is increasing, all argument values
lie in
\[
 [u-\sup\Delta(u),\,r-\inf\Delta(r)].
\]
If any required earlier cell has no stored bounds the test fails.
For each component take the maximum of its bounds over the earlier
cells intersecting this interval. Use \eqref{model17:recur} for the
first two components, and
\[
 |U'|\le |A'|+4(R')^2|b|U(R)+(R')^3|U'(R)|
\]
for the third. For the next two, add the propagated terms to
\eqref{model17:forcing}. For the last two add
\(R'|J_0'(R)|\) and \(|\dot R||J_0'(R)|+|\dot J_0(R)|\),
respectively, to \eqref{model17:rhoVariation}. Use running maxima
from zero for the suprema in that estimate.

Differentiating \eqref{model17:three}, the first two rows use all cells
meeting the enclosure of \(1-s\). The last uses every cell meeting
\([1-2.7s,1]\). The bounds tested are
\begin{equation}\label{model17:rowtest}
 \begin{aligned}
 |\dot{\widehat L}|&\le 1/L+.001+2/d+
       |\dot R'/R'|/2+|\dot R|/\Delta+|\dot J_0|\\
 &\hspace{12mm}{}+s\left(|b|+(1-R')/\Delta+|J_0'|\right),\\
 |\dot{\widehat m}|&\le(s/\beta)\big(|B|+|\dot B|+s\max(U,B^2)\big),\\
 |\dot{\widehat Q}|&\le s^2(2U+|\dot U|+2.7s|U'|)\\
 &\hspace{12mm}{}+\frac{.75}{d^2}
      \big(2/d+3.8(.12+2\cdot.044/d)+4\cdot.030\big).
 \end{aligned}
\end{equation}
Indeed, \(2\coth(2L/d)/d\le1/L+4L/(3d^2)<1/L+.001\)
and \(|1-2/d|\le1\). For the last term use
\eqref{model17:qVariation}, \(q'^2/2<.75\) and
\(x^2\max q'/\min q'<4\). This ratio is bounded by
\(1.7^2\cdot1.18/.938\) on the positive half and by \(1/.84\)
on the negative half.

For each interval of \(40\tau\), divide the three bounds by
\(1,.12,.030\), respectively. The following entries are one plus the
integer part of \(1000\) times each resulting upper endpoint.
\[
\begin{array}{c|rrrrrrrrrr}
 \text{Right endpoint}&1&3&6&10&15&20&25&30&35&40\\ \hline
 L &568&591&620&655&694&722&747&771&793&813\\
 m &921&896&838&791&772&710&685&682&675&676\\
 Q &97&113&125&137&153&157&154&164&168&177
\end{array}
\]
The intervals start at zero and meet at successive listed endpoints.
The first interval includes \(\tau=0\) only in uniform bounds for finite
degrees. In particular the denominators involving \(H_1\) occur only
on cells separated from zero.

\begin{proposition}\label{model17:comparison}
On \eqref{model17:convex} the three components of
\eqref{model17:three}, divided by \(1,.12,.030\), respectively,
are Lipschitz with constants \(.814,.922,.178\) in the distance
\eqref{model17:distance}. For each finite even \(d\ge128\) there is at
most one normalised solution of \eqref{model17:inverse} with the
stated anti-Pick extension.
\end{proposition}
\begin{proof}
Integrate \eqref{model17:rowtest} along the segment between the two
triples, parametrised by arc length in \eqref{model17:distance}.
The table gives the three asserted constants. Any two solutions belong
to \eqref{model17:convex} and are fixed by \eqref{model17:three}.
Their distance therefore satisfies \(D\le.922D\), so they coincide
in \(L,m,Q\). The initial value problem recovers the same \(q\) and then
\(a=-q(-1)\), \(c\) and \(\ell\). The identity
\(I(\exp(-\ell(z)/d))=sz\) holds near zero with \(\ell'(0)>0\).
It fixes the germ of \(I\) at \(1\), hence \(I\) on the common slit
domain by the identity theorem.
\end{proof}

\subsection{The complex circle samples}

We estimate the residual of the polynomial centre on a circle around
the real interval used in the comparison. The multiplier of the second
iterate approaches one as the degree increases. To keep the number of
iterates fixed, we differentiate a short segment of the orbit with
respect to the iteration index. Only this finite expression will be
continued to complex values of the parameter.

In this calculation \(c,L,s,\beta\) denote the centre values
\(c_*,L_*,e^{-L_*},e^{-L_*\tau/64}\), respectively. Put
\[
 G_*(y):=e^{-E(y)},\qquad T_*:=G_*\circ G_*,\qquad
 y_i:=T_*^{\circ i}(y),\qquad y:=sz .
\]
Then \(G_*(c)=c\) and \(G_*'(c)=-\beta\). Write
\(\delta:=L\tau/32\), so that \(\beta^2=e^{-\delta}\).
The normalisation
\[
 B_d:=4L\int_0^1e^{-v\delta}\,dv
\]
equals \(d(1-\beta^2)\) for \(d=128/\tau\) and gives \(4L\) at
\(\tau=0\). For \(i\ge9\) define
\[
 V_i(y):=\frac{\beta(y_{i+1}-y_i)}
 {B_d\sqrt{T_*'(y_i)}(T_*^{\circ i})'(y)} .
\]
We take the square root with value \(\beta\) at \(c\).
For real \(0\le\tau\le1\) we shall prove that
\(\displaystyle V(y):=\lim_{i\to\infty}V_i(y)\) exists and is nonzero
for \(|z|\le2.16\). Set \(S(z):=s/V(sz)\).
For finite \(d\) on the real interval this is precisely
\eqref{model17:KoenigsV}. At \(\tau=0\) these formulas define \(V,S\).

\paragraph{A coordinate at the fixed point.}
We remove the quadratic term before taking differences. With
\[
 K:=\frac{G_*''(c)}{2\beta(1+\beta)},\qquad
 \mathcal M(u):=\frac{u}{1-Ku},\qquad
 t_i:=\mathcal M(c-y_i),
\]
the map \(\mathcal G(t):=\mathcal M(c-G_*(c-\mathcal M^{-1}(t)))\) has derivative
\(-\beta\) and second derivative zero at zero. Thus
\[
 \mathcal R(t):=\mathcal G(\mathcal G(t))
       =\beta^2t(1-\eta(t)t^2),\qquad t_{i+1}=\mathcal R(t_i),
\]
where the identity defines \(\eta\) by removal of the singularity at
zero. A dot on an orbit quantity denotes differentiation with respect
to \(y\). For \(1\le k\le24\) put
\[
 \gamma_k:=\frac{(-1)^{k-1}(24!)^2}{k(24-k)!(24+k)!},\quad
 \gamma_{-k}:=-\gamma_k,\quad \gamma_0:=0 .
\]
Differentiating the Lagrange basis for the integers from \(-24\)
to \(24\) at zero shows that these weights differentiate polynomials
of degree at most \(48\) exactly. Write
\[
 \Gamma_j:=\sum_{k=-24}^{24}\gamma_k t_{j+24+k},
 \qquad S_*(z):=\frac{4Ls\,\dot t_{1733}}{\Gamma_{1709}} .
\]

\paragraph{The first nine iterates.}
We first check entry into the coordinate disc.
For parameters with \(\dist(\tau,[0,1])\le .012\)
and initial values with \(|z|\le2.16\) we obtain
\begin{equation}\label{model17:entry}
\begin{aligned}
 &\Re c>.3765,\quad |c|<.402,\quad
   \Re L>3.99,\quad |L|<4.25,\quad |\Im L|<.005,\\
 &|\beta|^2>.88,\quad |K|<.635,\quad
   .866<a_{\eta}<1.17,\quad
   |\eta(t)-a_{\eta}|<.105\quad (|t|\le.225),\\
 &.076<|t_9|<.218,\quad |\arg t_9|<.22,\quad
 |y_{10}-y_9|>.0038,\\
 &|s/V_9|<14,\qquad |V_9/s|<4 .
\end{aligned}
\end{equation}
Here \(a_{\eta}\) is real and may vary from one parameter disc to another.
All derivatives in \(V_9\) are nonzero. On \(|x-c|\le.268\),
\(T_*'\) has no zeros and \(|\mathcal S T_*|<60\), where
\(\mathcal S\) is the Schwarzian derivative.

We give the tests in detail. The input consists of the \(16\) rows of
\(24\) binary64 numbers in \path{model491/curve.json} in the
supplement. The computation in
\path{model491/real/check_curve.py} uses discs centred on the real
axis with centres and radii in \(10^{-35}\mathbb Z\). For a product
of discs with centres \(x,y\) and radii \(r,b\) the radius before
rounding is \(|x|b+|y|r+rb\). For division with \(|y|>b\) and
rounded quotient \(w\), use
\((|x-wy|+r+|w|b)/(|y|-b)\). All radii are rounded up and the
error in the centre is included. For the exponential and logarithm
the radii before rounding are \(e^{x+r}-e^x\) and \(r/(x-r)\),
respectively, the latter with \(x>r\). The real elementary functions
use correctly rounded \(75\)-digit decimal arithmetic. With
\(|x|+r<10\) for the exponential and \(x>.1\) for the logarithm,
four and two units of the fixed mesh, respectively, cover conversion
and rounding. Square roots of bounds use integer square roots with
one extra unit for an upper bound.

Use the \(128\) discs with centres \(a_i:=(2i+1)/256\),
\(0\le i<128\), and radius \(1/256+.012\). They cover the parameter
set. Each Chebyshev term is enclosed using
\[
 |T_j(2\tau-1)-T_j(2a_i-1)|
 \le T_j(1+2|\tau-a_i|)-1 .
\]
Indeed \(T_j'(\cos\theta)=j\sum_{k=0}^{j-1}
\cos((j-1-2k)\theta)\), so each derivative has a nonnegative
Chebyshev expansion and attains its maximum modulus on the interval
at \(1\). Taylor's formula gives the inequality. To bound \(c\), apply
this estimate at a nearest real parameter with distance at most
\(.012\). The constant Chebyshev coefficient lies in
\((.38917,.38918)\), and the sum of the moduli of the remaining
coefficients weighted by \(T_j(1.024)\) is below \(.01149\),
by direct summation of the dyadic inputs.

Form \(E\) with
the two prescribed corrections. The tests bound the moduli of
both correction data \(v,w\) by \(.02\). Absolute coefficient sums
for \(E',E'',E'''\), with the nonconstant part subtracted from the
modulus of the constant for the lower bound, give
\[
 1.5<|E'(x)|<3.2\quad (|x|\le1.10),\qquad
 |E''(x)|<.6,\quad |E'''(x)|<.2\quad (|x|\le.85).
\]
The program enlarges the input discs by \(.0004\) for \(c,L\)
and allows an additional analytic perturbation of \(b\) of norm
at most \(.00056\) on \(|x|<1.10\). For the centre all these
perturbations are zero, so each of the extra nonnegative radii can
be retained in the test.

To bound \(\eta\), expand \(\mathcal U(r):=E(c)-E(c-cr)\).
We have \(\mathcal U_1=\beta\), \(2\beta(1+\beta)cK=\beta^2+2\mathcal U_2\), where
subscripts denote Taylor coefficients. For the polynomial \(b\)
before correction,
\[
 \mathcal U_2=-\log c-\beta-\sum_{j\ge2}
 \frac{j(j-1)c^{j+1}}{2(j+1)}[x^j]b(x).
\]
Writing \(Y(z):=\mathcal G(cz)/c\), the chain rule for the Schwarzian
gives
\[
 \mathcal S Y(z)=
 \left(\frac{\mathcal U'''}{\mathcal U'}-\frac32\left(\frac{\mathcal U''}{\mathcal U'}\right)^2
                    -\frac{(\mathcal U')^2}{2}\right)
 \left(\frac{z}{1+cKz}\right)(1+cKz)^{-4}.
\]
This follows by writing \(G_*(c-cr)=c e^{\mathcal U(r)}\) and observing that
\(\mathcal M\) is fractional linear. Solve
\(a''=-(\mathcal S Y)a/2\), \(a(0)=1,\ a'(0)=0\), by coefficient
comparison, then integrate \(Y'=-\beta/a^2\) through degree \(44\).
These identities follow by differentiating
\(a=\sqrt{-\beta/Y'}\) at the origin and in its neighbourhood.

For \(|t|\le.35\) bound \(|\mathcal U(\mathcal M^{-1}(t)/c)|\) by the absolute
coefficient sum of \(\mathcal U(u/c)\) at \(.35/(1-.35|K|)\).
If this sum is bounded by \(M\), the resulting bound for
\(|\mathcal G|\) is
\[
 M_1:=\frac{|c|(e^M-1)}{1-|K||c|(e^M-1)} .
\]
The denominator is checked positive. At radius \(.30\) the sum
through degree \(44\) for \(\mathcal G\), increased by
\(M_1(.30/.35)^{45}/(1-.30/.35)\), is less than \(.35\).
Consequently \(|\mathcal R|\le M_1\) there. Compose the two
polynomials through degree \(44\) and divide the nonlinear part by
\(-\beta^2t^3\). The omitted part of \(\eta\) on \(|t|\le.225\)
is bounded by
\[
 \frac{M_1(.225/.30)^{45}}{|\beta|^2(.225)^3(1-.225/.30)} .
\]
For \(a_{\eta}\) take the disc centre of the constant coefficient.
The sum of the constant radius, the nonconstant absolute coefficient
sum at \(.225\) and this tail is below \(.105\).
Using the same expansion of \(\mathcal U(u/c)\) at radius \(.268\)
gives \(|G_*(c-u)|<.85\). Thus both arguments of \(E\) in \(T_*\)
have modulus below \(.85\). Its derivative is nonzero, and
\[
 |\mathcal S T_*|
 \le\left(\frac{.2}{1.5}+\frac32\left(\frac{.6}{1.5}\right)^2+
                    \frac{3.2^2}{2}\right)(1+(.85\cdot3.2)^2)<60 .
\]
This also gives a single square root on the local disc.

Start with the disc about zero of radius \(2.16|s|\) and apply
\(G_*\) twice by polynomial evaluation and exponentiation. For the
remaining eighteen single steps, in the coordinate \(r=1-x/c\)
use \(r_{\rm new}=1-e^{\mathcal U(r)}\) and
\(G_*'(x)=-e^{\mathcal U(r)}\mathcal U'(r)\). All inputs \(x\) have modulus below
\(1.10\). To enclose the product of two consecutive derivatives,
evaluate the sum of their exponents as \(v+\mathcal U(1-e^v)\) at the
centre of the disc for \(v=\mathcal U(r)\), increasing the radius by the
input radius times the bound for \(|1-e^v\mathcal U'(1-e^v)|\).
The exponential image of the entire disc was used for the second
argument, so this derivative bound holds along every segment from
the centre. Keep the first eighteen derivative factors for
\((T_*^{\circ9})'\) and the last two for \(T_*'(y_9)\).
The tests give strictly positive lower bounds for each modulus.

The disc for \(t_9\) has positive centre \(x\) and radius
\(r<.218x\). Hence \(|\arg t_9|<.22\) since \(\sin(.22)>.218\).
To enclose the displacement use
\[
 y_{10}-y_9=
 \frac{t_9(1-\beta^2+\beta^2\eta(t_9)t_9^2)}
      {(1+Kt_9)(1+Kt_{10})}.
\]
If \(\beta^2\) has disc centre \(\mu_0>0\) and radius \(r_0\),
the real part of the factor in parentheses in the numerator is
at least
\[
 1-\mu_0-r_0+(x-r)^2
 \left[\mu_0 a_{\eta}(1-2r^2/x^2)-r_0 a_{\eta}-(\mu_0+r_0)\cdot.105\right].
\]
Here \(|\sin\arg t_9|\le r/x\). The test uses the actual upper
bound for \(|\eta-a_{\eta}|\) on each disc in place of \(.105\)
and checks positivity of the bracket. Direct disc evaluation gives
the other side. Since \(|\delta|<.135\) and \(\Re\delta>-.0016\),
the integral defining \(B_d\) gives
\(14<|B_d|\le1.002\cdot4|L|\), using
\(\int_0^1|e^{-v\delta}-1|\,dv\le.135e^{.135}/2\).
The resulting maxima over the \(128\) discs, rounded upwards,
are \(.632509\) for \(|K|\), \(.216616\) for \(|t_9|\),
\(12.825575\) for \(|s/V_9|\) and \(2.877328\) for \(|V_9/s|\).
This proves \eqref{model17:entry}.

\paragraph{Continuation of the finite difference.}
Write \(\delta=\xi+i\chi\), with \(\xi_+:=\max(\xi,0)\). In the
parameter set of \eqref{model17:entry} impose
\[
 -.0001\le\xi\le.14,\qquad |\chi|\le.30\xi_++ .00012 .
\]
We shall show that \(S_*\) is holomorphic and \(|S_*|<28\)
throughout this set for \(|z|\le2.16\).
For nonzero \(t\) with \(|t|\le.225\) one has
\[
 \mathcal R(t)^{-2}=e^{2\delta}(t^{-2}+\Psi(t)),\qquad
 \Psi(t):=\frac{\eta(t)(2-\eta(t)t^2)}{(1-\eta(t)t^2)^2}.
\]
Since \(|\eta|\le1.29\), putting \(w:=1.29\cdot.225^2\) gives
\[
 |\Psi-2a_{\eta}|\le.22+1.29(3w+2w^2)/(1-w)^2<.523 .
\]
As long as the preceding points are in this punctured disc, the
next point is nonzero and
\[
 t_{9+n}^{-2}=e^{2\delta n}
   \left(t_9^{-2}+\sum_{k=0}^{n-1}e^{-2\delta k}\Psi(t_{9+k})\right).
\]
For \(1\le n\le1748\) the weighted average of \(\cos(2\chi k)\)
with weights \(e^{-2\xi k}\) exceeds \(.777\).
Indeed, for \(\xi\ge0\) the weighted average of \(k^2\) is at
most the unweighted average, hence less than \(n^2/3\).
For \(\xi>0\) extending the sum to infinity also gives the bound
\((1+e^{-2\xi})/(4\sinh^2\xi)\le1/(2\xi^2)\).
By \(1-\cos v\le v^2/2\) the loss is therefore at most
\((.30+.00012n\sqrt{2/3})^2<.223\). For \(\xi<0\) use
\(2(.00012 n)^2<.223\).

The real part inside the parentheses gives
\[
 |t_{9+n}|^{-2}\ge e^{2\xi n}
 \left(18.5+.79\sum_{k=0}^{n-1}e^{-2\xi k}\right)
 \ge e^{\xi_+ n}(18.5+.55n).
\]
The first inequality uses \(\cos(.44)/.22^2>18.5\) and
\(1.7\cdot.777-.523>.79\). For the second use the geometric
mean of the exponential weights when \(\xi\ge0\). For \(\xi<0\)
bound the constant term by \(18.5(1-.0002n)\) and each summand
after multiplication by \(e^{2\xi n}\) from below by \(e^{-.35}\).
This bound keeps the orbit in the disc for \(n\ge3\).
For \(n=1\) use \(\Re(\eta(t_9)t_9^2)>.65|t_9|^2\) to obtain
\(|t_{10}|\le e^{.0001}|t_9|<.225\). For \(n=2\) the first
lower bound is at least \(e^{-.0004}(18.5+2\cdot.79)>.225^{-2}\).
This closes the induction.

Let \(\Delta t_i:=t_{i+1}-t_i\) and
\(\Delta y_i:=y_{i+1}-y_i\). Summing for \(9\le i\le1756\) gives
\[
 \sum |t_i|^2<8,\qquad \sum |t_i|^6<.00282,\qquad
 \sum \xi_+|t_i|^2<.059 .
\]
For the first two bounds add the initial term to the integral
of \((18.5+.55x)^{-1}\) up to \(1748\), or of its cube up to
infinity. The third follows from
\(\xi/(1-e^{-\xi})\le1/(1-\xi/2)\) for \(\xi>0\).
Since \(|1-e^{-\delta}|\le e^{.0001}|\delta|\), we have
\[
 |\Delta t_i|\le |t_i|(1.31\xi_++ .00023+1.30|t_i|^2).
\]
Squaring, with a factor of two to separate the last term, gives
\[
 \begin{aligned}
 \sum|\Delta t_i|^2
 &\le2(1.31^2\cdot.14+2\cdot1.31\cdot.00023)\cdot.059\\
 &\quad +16\cdot.00023^2+2\cdot1.30^2\cdot.00282<.040 .
 \end{aligned}
\]
Now \(|y_i-c|\le.225/(1-.635\cdot.225)<.268\), and the identity
\[
 \Delta y_i=-\frac{\Delta t_i}{(1+Kt_i)(1+Kt_{i+1})}
\]
gives \(|\Delta y_i|<.08\) and \(\sum|\Delta y_i|^2<.075\).

For \(x\) in this local disc the function of \(u\) given by
\[
 \frac{T_*(x+u)-T_*(x)}
 {\sqrt{T_*'(x+u)}\sqrt{T_*'(x)}}
\]
has initial data \(0,1\) and second derivative equal to
\(-\mathcal S T_*(x+u)/2\) times itself. Integrating twice along
the segment with \(x=y_i,\ u=\Delta y_i\) and iterating the
integral equation yields
\[
 \left|\frac{V_{i+1}}{V_i}-1\right|
 \le\sum_{k\ge1}\frac{30^k|\Delta y_i|^{2k}}{(2k+1)!}
 \le e^{5|\Delta y_i|^2}-1.
\]
The last inequality follows from \((2k+1)!\ge6^k k!\).
Starting with \(V_9\ne0\), this proves nonvanishing at every
step. On \(0\le v\le.08^2\) the convex function
\(-\log(2-e^{5v})\) is bounded above by \(5.2v\), as seen at the
endpoints. Hence
\[
 e^{-.390}\le |V_i/V_9|\le e^{.375}\qquad(9\le i\le1757).
\]

For the last \(49\) points, \(|t_i|^2<.0011\). On that disc
Cauchy's estimate applied to \(\eta-a_{\eta}\) gives \(|\eta'|<1\),
so \(|\mathcal R'/\beta^2-1|<.005\).
Integration along the segments between successive points bounds
\(|\Delta t_{i+1}/(\beta^2\Delta t_i)-1|\) by \(.005\).
Writing the differences in \(\Gamma_{1709}\) as sums of increments
in both directions from \(1733\) gives
\[
 \begin{aligned}
 &\left|\frac{\Gamma_{1709}}{\Delta t_{1733}}
       -\sum_{k=-24}^{24}\gamma_k\frac{\beta^{2k}-1}{\beta^2-1}\right|\\
 &\qquad\le\sum_{k=-24}^{24}|k\gamma_k|\,1.151^{|k|}
                       (.995^{-|k|}-1)<.238.
 \end{aligned}
\]
Here \(e^{.14}<1.151\), and going backwards uses the reciprocal
bound \(.995^{-1}\) per step. Quotients at \(\delta=0\) are
interpreted by continuity. The degree \(48\) Taylor polynomial
of \(e^{-k\delta}\) in \(k\) is differentiated exactly. Since
\(\sum|\gamma_k|<8\) and \(|\delta|<.147\), we get
\[
 \left|\sum_{k=-24}^{24}\gamma_k e^{-k\delta}+\delta\right|
 \le|\delta|\frac{8e^{24\cdot.147}24^{49}(.147)^{48}}{49!}
 <10^{-31}|\delta|\qquad(\delta\ne0).
\]
As \(|(1-\beta^2)/\delta|\le e^{.0001}\), the relative error
in replacing \(\Gamma_{1709}/\Delta t_{1733}\) by
\(\delta/(1-\beta^2)\) is below \(.24\).

Differentiating the coordinate change gives
\[
 \begin{aligned}
 \frac{\Delta t_i}{\dot t_i}
 &=\frac{\Delta y_i}{(T_*^{\circ i})'(y)}
                   \frac{1+Kt_{i+1}}{1+Kt_i},\\
 \mathcal R'(t_i)&=T_*'(y_i)
                  \left(\frac{1+Kt_{i+1}}{1+Kt_i}\right)^2 .
 \end{aligned}
\]
Thus \(|\Delta t_i/\dot t_i|=|B_d V_i|
\sqrt{|\mathcal R'(t_i)/\beta^2|}\). Together with the last relative
error bound this gives
\[
 .74<\left|\frac{\Gamma_{1709}}{4L\dot t_{1733}V_{1733}}\right|<1.26,
 \qquad |S_*|\le14e^{.390}/.74<28 .
\]
In particular the denominator of the finite difference does not
vanish. Every defining operation for \(S_*\) is holomorphic on a
neighbourhood of the indicated compact set.

\paragraph{The error for real parameters.}
For real \(\tau\) the reciprocal-square formula above gives an
invariant cone for all subsequent iterates. Indeed \(t_9^{-2}\)
lies in \(\{w:2|\Im w|\le\Re w\}\) since
\(2\cdot.44<1-.44^2/2\). The same holds for \(\Psi(t)\) since
\(2\cdot.523<1.7-.523\), and \(e^{2\delta}\) is positive.
Consequently
\[
 \Re(t_i^2)\ge 2|t_i|^2/\sqrt5,\qquad
 \Re(\eta(t_i)t_i^2)>.64|t_i|^2 .
\]
For \(|t_i|\le.225\), squaring the modulus using
\(|\eta|\le1.29\) proves inductively that
\[
 0<|t_{i+1}|\le e^{-\delta}|t_i|(1-.6|t_i|^2)
       \le |t_i|(1-.2(\delta+|t_i|^2)).
\]
This includes \(\tau=0\). Taking inverse squares and using the
geometric mean gives
\(|t_{9+n}|^{-2}\ge1.2\sum_{l=1}^n e^{2l\delta}
\ge1.2n e^{n\delta}\). In particular for \(j\ge1709\),
\begin{equation}\label{model17:orbitdecay}
 |t_j|^2\le .001e^{-900\delta},\qquad
 \sum_{i\ge j}|t_i|^2(\delta+|t_i|^2)
 \le5|t_j|^2 .
\end{equation}
The second inequality follows by telescoping the squared moduli.

We now estimate how well \(\Gamma_j\) transforms as a tangent vector.
Interpolate the map by
\(\mathcal R_u(t):=t+u(\mathcal R(t)-t)\) and let
\(x_l:=\mathcal R_u^{\circ l}(t_j)\). Fix \(j\ge1709\) and
put \(r:=|t_j|\). For \(|u|\le4\) and \(0\le l\le49\),
\[
 |x_l|\le
 \frac{r e^{4.04l\delta}}
 {\sqrt{1-12r^2\sum_{i=0}^{l-1}e^{8.08i\delta}}}
 \le M,\qquad M:=1.57r e^{198\delta}<.05 .
\]
Indeed \(|x_{l+1}|\le e^{4.04\delta}|x_l|(1+6|x_l|^2)\).
Apply \((1+b)^{-2}\ge1-2b\) after dividing by the exponential
factor. The squared denominator stays above or equal to
\(1-12\cdot49\cdot.001=.412\) by \eqref{model17:orbitdecay}.
This proves the estimate by induction, with zero iterates handled
directly. Also \(M^2\le2.47(r^2+.396\delta)\), since
\(r^2(e^{396\delta}-1)\le396\delta r^2e^{396\delta}\).
Summing at most \(24\) increments gives
\[
 |x_{24+k}-x_{24}|
 \le96M(1.01\delta+1.5M^2)\le360M(\delta+r^2).
\]

The cancellation occurs in the holomorphic function
\[
 \sum_{k=-24}^{24}\gamma_k
 \bigl(\mathcal R_u(x_{24+k})-\mathcal R_u(x_{24})
       -\mathcal R_u'(x_{24})(x_{24+k}-x_{24})\bigr).
\]
It vanishes to order at least \(49\) at \(u=0\). To see this, work
modulo \(u^{49}\) and let \(C_u f:=f\circ\mathcal R_u\).
The operator \(C_u-I\) increases the order in \(u\) by at least one.
Thus the polynomial in \(v\)
\[
 X(v):=\sum_{l=0}^{48}\binom vl
             ((C_u-I)^l\operatorname{id})(t_j)
\]
agrees with the truncated iterate \(x_v\) at every nonnegative
integer \(v\). The equality \(X(v+1)=\mathcal R_u(X(v))\) holds
as a polynomial identity coefficient by coefficient, since
\(X(v)=t_j+O(u)\). Differentiate in \(v\) at \(24\).
Evaluating the two derivatives of \(X\) by the exact \(49\)-point
formula proves the cancellation.

On \(|t|\le M\), Cauchy's estimates with radius \(.175\) give
\(|\eta'|<9,\ |\eta''|<100\), whence \(|\mathcal R''|\le12M\).
Use Taylor's formula in \(t\), divide the preceding holomorphic
function by \(u^{49}\), and apply the maximum modulus principle
on \(|u|\le4\). Evaluation at \(u=1\) gives
\[
 \begin{aligned}
 |\Gamma_{j+1}-\mathcal R'(t_{j+24})\Gamma_j|
 &\le 4^{-49}\,192\cdot360^2 M^3(\delta+r^2)^2\\
 &<3.1\cdot10^{-22} e^{594\delta}r^3(\delta+r^2)^2 .
 \end{aligned}
\]

For \(i\ge1709\), the decay estimate and the formula for
\(\mathcal R\) give
\[
 .2|t_i|(\delta+|t_i|^2)\le|\Delta t_i|
 \le1.5|t_i|(\delta+|t_i|^2).
\]
On \(|t|\le.032\) we have
\(|\mathcal R'|\ge e^{-.14}(1-4.5\cdot.032^2-9\cdot.032^3)>.85\).
On the segment from \(t_i\) to \(t_{i+1}\) we can use
\(|\mathcal R''|\le12|t_i|\). Therefore
\[
 \left|\frac{\Delta t_{i+1}}{\mathcal R'(t_i)\Delta t_i}-1\right|
 \le11|t_i|^2(\delta+|t_i|^2).
\]
The errors sum to at most \(.055\), and their tails tend to zero
uniformly by \eqref{model17:orbitdecay}. Every tail product of the
ratios has modulus between \(.94\) and \(1.06\).
As \(\dot t_{i+1}=\mathcal R'(t_i)\dot t_i\), the sequence
\(\Delta t_i/\dot t_i\) has a nonzero holomorphic limit on the open
disc, continuous up to the boundary. By the change of coordinate
and the choice of square root, this proves existence of \(V\) and
\[
 \lim_{i\to\infty}\frac{\Delta t_i}{\dot t_i}=B_d V(y).
\]
For \(j\ge1709\) we have
\(|t_{j+24}|\ge(1-.0015)^{24}e^{-24\delta}r>.964e^{-24\delta}r\).
Thus \(|\mathcal R'(t_{j+24})\Delta t_{j+24}|\) exceeds
\(.15e^{-72\delta}r(\delta+r^2)\). Dividing the cancellation
estimate by this bound yields
\[
 \left|\frac{\Gamma_{j+1}}{\dot t_{j+25}}-
             \frac{\Gamma_j}{\dot t_{j+24}}\right|
 \le 2.1\cdot10^{-21}e^{666\delta}r^2(\delta+r^2)
             \left|\frac{\Delta t_{j+24}}{\dot t_{j+24}}\right|.
\]
Summing and using \eqref{model17:orbitdecay} bounds the total by
\(1.2\cdot10^{-23}|B_d V(y)|\).

For \(\delta>0\), fixed offsets of the orbit have limiting ratios
\(\displaystyle\lim_{i\to\infty}t_{i+k}/t_i=\beta^{2k}\).
Consequently
\[
 \lim_{j\to\infty}\frac{\Gamma_j}{\Delta t_{j+24}}
 =\frac{\sum_k\gamma_k\beta^{2k}}{\beta^2-1}
 =\frac{\delta}{1-\beta^2}(1+\theta),\qquad |\theta|<10^{-31},
\]
by the exponential remainder estimate. For \(\delta=0\) ratios of
successive increments tend to one, and the limit is
\(\sum_k k\gamma_k=1\). Since \(B_d\delta/(1-\beta^2)=4L\) by
continuity, and \(0<B_d\le4L\) for real parameters, inversion gives
\begin{equation}\label{model17:finiteerror}
 \left|\frac{S_*(z)}{S(z)}-1\right|<10^{-20}
       \qquad (0\le\tau\le1,\ |z|\le2.16).
\end{equation}

\subsection{Finite samples, rounding and interpolation}
Partition \([0,1]\) at \(0\) and \((31+179j)/2000\),
\(0\le j\le11\). On each interval of midpoint \(a\) and
half-length \(b\) take
\[
 \begin{aligned}
 \tau_\ell&:=a+b\cos\frac{(2\ell+1)\pi}{600}
                   &&(0\le\ell<300),\\
 z_j&:=.55+1.1\exp\left(\frac{(2j+1)\pi i}{216}\right)
                   &&(0\le j<216).
 \end{aligned}
\]
The finite test is
\begin{equation}\label{model17:nodecheck}
 |E'(z_j)-S_*(z_j)|<1.82\cdot10^{-12}\quad\text{at every }\tau_\ell .
\end{equation}
Conjugation reduces the calculation to \(0\le j<108\). We explain
the enclosures used by \path{model491/complex_orbit.cpp} and
its included file \path{real_orbit.cpp}.

At each parameter compute the centre by the three-term Chebyshev
recurrence, multiply the coefficients of \(b\) by \((5/8)^j\)
to use ordinary powers, and perform the two corrections of \(E\).
Starting with \(y=sz\) and derivative one, evaluate \(G_*\) and
its derivative \(-G_*E'\) eighteen times. For the subsequent
steps use \(u_i:=c-y_i\). Define
\[
 A(u):=c-G_*(c-u),\qquad W(u):=A(A(u))/u,\qquad W(0):=\beta^2 .
\]
The series method maintains relative accuracy in the small
displacement \(u_i\). In fact
\[
 u_{i+1}=u_iW(u_i),\qquad
 \frac{\dot u_{i+1}}{u_{i+1}}=
 \frac{\dot u_i}{u_i}\left(1+\frac{u_i W'(u_i)}{W(u_i)}\right),
 \qquad \dot t_i=\frac{\dot u_i}{(1-Ku_i)^2}.
\]
The derivative is read before updating step \(1733\).
Antisymmetry gives an evaluation of the difference without
subtracting the adjacent iterates,
\[
 \Gamma_{1709}=\sum_{k=1}^{24}\gamma_k
 \sum_{i=1733-k}^{1733+k-1}
 \frac{u_i\big((\beta^2-1)+(W(u_i)-\beta^2)\big)}
 {(1-Ku_i)(1-Ku_{i+1})}.
\]
The last summand uses \(u_{1757}\). All divisions require a
strictly positive lower bound for the denominator modulus.

To obtain the coefficients, expand \(E(c-u)=\sum Z_j u^j\) by
Horner's rule. Starting with the first two coefficients
\(-c,-\beta\) of \(-G_*(c-u)\), compute the higher coefficients by
\[
 A_j=-\frac1j\sum_{l=1}^{\min(j,22)}lZ_l A_{j-l}
 \qquad(2\le j\le120),
\]
temporarily using \(A_0=-c\). This is the differential equation for
the exponential. Resetting the constant to zero gives \(A\).
Compose by descending powers, retaining through degree \(121-j\)
after multiplying the expression beginning with the \(j\)-th
coefficient by \(A\). Each remaining multiplication raises the
order of the discarded terms by at least one, so the result gives
\(W\) through degree \(119\).

The tested absolute coefficient sums of \(E'\) at radii
\(.799,1.28\) are below \(2.901,3.501\), respectively.
On \(|u|\le.39\) we have
\[
 |G_*(c-u)|\le.40301e^{.39\cdot2.901}<1.25,\qquad
 |A(A(u))|\le.40301+e^{1.28\cdot3.501}<89 .
\]
Hence \(|W|<400\) on \(|u|=.39\).
For \(x:=.20301/.39\), Cauchy's estimate gives
\[
 \sum_{j\ge120}j^2|W_j|(.20301)^{j-1}
 \le\frac{400x^{120}}{.20301}
 \left(\frac{14400}{1-x}+\frac{241x}{(1-x)^2}
                         +\frac{2x^2}{(1-x)^3}\right)
 <5.69\cdot10^{-27}.
\]
This bound covers the tails of \(W-\beta^2,uW'\) and both
derivatives. The calculation uses radii starting at the machine
value of \(.203\) and multiplied successively by the machine value
of \(.80\) while above \(10^{-10}\). Each selected radius \(r\)
is checked to contain the entire input disc for \(u_i\).

\paragraph{Roundoff in the samples.}
The input \path{curve.txt} is read to nearest binary64. For each
of the \(384\) entries the exact decimal fractions in both files
lie strictly between the midpoints to the adjacent binary64
numbers. The calculation uses binary arithmetic rounded to nearest,
including square roots, with gradual underflow, no contraction of
multiply-adds and no reassociation. The unit roundoff satisfies
\(\epsilon\le2^{-64}\) and the least normal number \(N\) satisfies
\(N\le2^{-16000}\). Each nonnegative radius is increased by the
operation \(x\mapsto(1+10^{-15})x+10^{-1200}\), with the constants
rounded to working precision.

For complex addition and multiplication the ordinary errors
relative to the exact result are bounded by \(\epsilon\) and
\((1+\sqrt2(1+\epsilon))\epsilon<2.42\epsilon\).
For the product the two pairs of real products are combined by
a linear map of norm \(\sqrt2\). The squared modulus has ordinary
relative error below \(2.01\epsilon\). Multiplication by the
conjugate followed by division by this squared modulus therefore
has ordinary relative error at most
\[
 \frac{(1+2.42\epsilon)(1+\epsilon)}{1-2.01\epsilon}-1<6\epsilon .
\]
The radii include respectively \(1,3,6\) times
\(1.2\cdot10^{-19}\) times the computed centre modulus for these
three operations. The real operations need just one such term.
For a product of two discs also include both cross products and
the product of radii. For a quotient with computed centre \(w\)
include \((r+|w|b)/l\), where \(r,b\) are the input radii and \(l\)
is a positive lower bound for the distance of the denominator
disc to zero. Indeed the centre error is multiplied by at most
\(1+b/l\), and the additional term proportional to \(|w|b/l\)
is covered by the relative enlargement. The lower bound is
computed by multiplying the denominator centre modulus by
\(1-10^{-15}\), then subtracting \(b\) and
\(10^{-1200}\). For real division the relative reduction is
applied after subtracting the radius.

For clarity, each real operation can contribute an additional
absolute error \(\epsilon N\). Squaring the components, adding
and taking a square root gives a modulus error at most
\(4\epsilon|z|+3\sqrt N\), using
\(|\sqrt x-\sqrt y|\le\sqrt{|x-y|}\).
For a complex denominator with centre \(y\), the test \(l>0\)
therefore implies
\[
 |y|-b\ge9\cdot10^{-16}|y|+10^{-1200}/2 .
\]
The squared modulus is normal. The additional error in the
quotient centre is at most \(100\epsilon N\,10^{2400}\), and
the factor \(1+b/(|y|-b)\) is below \(2\cdot10^{15}\).
In either real or complex division the spacing above the
subtracted machine value of \(10^{-1200}\) gives
\(l\ge\epsilon\,10^{-1200}/2\) whenever the test passes.
Thus underflow in a radius numerator costs at most
\(10^2 N\,10^{1200}\) after division. For real division the
absolute error in the centre is similarly harmless since
\(|y|-b\ge\epsilon|y|\) by floating-point spacing.
These terms are absorbed by \(10^{-1200}\).

In a product with both radii positive, each radius is at least
the machine value of \(10^{-1200}\). Hence the terms from
\(3\sqrt N\) times the opposite radius are absorbed by the
relative enlargement of the radius product. Apart from small
integers, the only complex factor of radius zero is the centre
of the input disc in the update of \(u_i\). For this product
the opposite radius is below \(10^{1100}\). Here is a coarse
bound to justify the exponent. Use the sum of absolute centre
and radius as the norm of each real coefficient. The tests on
\(E'\) give coefficient norms of \(E\) below \(4\). During the
shift by \(c-u\) the absolute sum at \(.2\) is multiplied by
less than \(.604\) before each new constant is added, so
\(\sum\|Z_j\|.2^j<12\). The exponential recurrence gives
\(\|A_j\|\le10^{4j}\), since after division by this bound
the sum is at most \(12\sum_{l\ge1} l(5/10^4)^l<.007\)
for \(j\ge2\). The initial bound for \(\beta\) follows from
the exponential evaluation below. In the descending composition
the coefficient of degree \(k\) after step \(j\) has norm at
most \(10^{4j+9k}\). Indeed the convolution divided by the
proposed bound is at most
\(\sum_{l\ge1}10^{4-5l}<1/9\), and the new constant has norm at
most \(10^{4j}\). These inductions allow a factor \(1.001\)
for fewer than \(300\) operations per coefficient and an additive
\(10^{-1190}\) after normalisation for the absolute enlargements,
by the same geometric sums. Thus all the \(W_j\) have norms below
\(10^{1085}\), proving the stated bound for the opposite radius.
In particular \(3\sqrt N\,10^{1100}<10^{-1300}\).

For the exponential, check that the argument has modulus less
than \(8\), divide by \(16\), use the Taylor polynomial of degree
\(27\) and add \(10^{-36}\) to the radius before squaring four
times. The error before squaring is at most
\(e^{1/2}2^{-28}/28!<2.02\cdot10^{-38}\).
For \(\log c\) expand twice the inverse hyperbolic tangent at
\((c-1)/(c+1)\) through power \(119\). Its argument has modulus
less than \(.47\), giving tail at most
\(2(.47)^{121}/(121(1-.47^2))<4.48\cdot10^{-42}\).
The angles use the decimal centre
\(3.1415926535897932384626433832795\) with radius
\(3\cdot10^{-19}\). The cosine polynomial through degree \(54\)
has error at most \(\pi^{56}/56!<10^{-47}\) on \([0,\pi]\).
Both the logarithm and cosine radii include \(10^{-38}\).
For the upper semicircle the sine is computed as the cosine of
the absolute difference from \(\pi/2\).

Finally let \(\sigma_j\) be the radius of the coefficient disc for
\(W_j\), with modulus bound \(m_j\). Horner evaluation at a
disc centre uses the stored coefficient centres and an arbitrary
cutoff \(1\le n\le119\). For \(1\le j\le119\) set
\[
 e_j:=
 \begin{cases}
 \sigma_j+1.2\cdot10^{-19}(2j+4)m_j,& j\le n,\\
 m_j,&j>n .
 \end{cases}
\]
Along the path of a retained coefficient there are at most \(j\)
complex additions and \(j\) complex multiplications, and one real
multiplication by \(j\) for the derivative. Expanding each
rounded operation with a complex relative perturbation gives
\[
 (1+\epsilon)^{j+1}(1+2.42\epsilon)^j-1
 <2(1.2\cdot10^{-19})(2j+4).
\]
The two centre error bounds for \(W-\beta^2,uW'\) are therefore
\(2\sum e_jr^j\) and \(2\sum je_jr^j\), respectively, with
derivative bounds \(\sum jm_jr^{j-1}\) and
\(\sum j^2m_jr^{j-1}\). To each sum the program adds
\(10^{-23}\) before enlargement, covering the analytic tail
and additive underflow errors. Each summand traverses fewer than
\(500\) rounding operations in these nonnegative sums, for a
relative error below \(3\cdot10^{-17}\).
Increase the pointwise bounds by the derivative bounds times
the input radius. For \(uW(u)\) take the product at the centre
and increase its radius by a bound on \(|W+uW'|\) over the
whole disc times the input radius. Integration on straight
segments proves inclusion at every step.

In the run with arguments \texttt{300 108 full}, take the
maximum of the outward bounds for the residual in each row.
The \(3600\) row indices run once through \(0,\ldots,3599\).
The largest printed bound is \(1.81950133\cdot10^{-12}\)
at index \(299\). With eight digits after the decimal point
in scientific notation, adding \(10^{-20}\) to every printed
bound covers the printing error and proves \eqref{model17:nodecheck}.

\paragraph{Interpolation in the parameter.}
Take on each of the twelve intervals the Bernstein ellipse with
parameter \(e^{.264}\). With the same midpoint \(a\) and half-length
\(b\), its semiaxes are \(r:=b\cosh(.264)\) and \(u:=b\sinh(.264)\).
Substituting the endpoints gives
\[
 u<.012,\qquad a-r>-.0007,\qquad
 (.28a+.0009)^2-u^2-(.28r)^2>9.58\cdot10^{-8}.
\]
The last inequality is the support function bound in the directions
\((-.28,\pm1)\). Thus \(\tau=x+iy\) in the ellipse has distance
at most \(.012\) from \([0,1]\), \(x>-.0007\) and
\(|y|<.28x+.0009\). For the distance estimate write
\(\tau=a+\rho(r\cos\theta+i u\sin\theta)\) with \(0\le\rho\le1\).
The point \(a+\rho b\cos\theta\) lies in the interval and is at
most \(u\) away, since \(r-b\le u\). The bounds on \(x,y\) imply
\(-.0001<\Re\delta<.14\) and
\(|\Im\delta|<.30\max(\Re\delta,0)+.00012\).
For \(x\ge0\) the latter follows from
\[
 (4.25+.30\cdot.005)(.28x+.0009)+.005x
 <.30\cdot3.99x+32\cdot.00012 .
\]
For \(x<0\) use \(4.25\cdot.0009+.005\cdot.0007<32\cdot.00012\).

For \(|z|\le2.16\), the absolute sum of the input coefficients
in row \(j\), column \(k+2\) with indices starting at zero,
weighted by \(T_j(1.024)\,1.35^k\), is less than \(3.457\)
after summation over \(0\le j\le15,\ 0\le k\le21\).
Indeed the sum is a rational test on the given dyadics using
\(T_{j+1}(x)=2xT_j(x)-T_{j-1}(x)\).
The Chebyshev weight is valid by the earlier derivative bound
applied at a nearest real parameter. Including the two corrections
gives
\[
 |E'(z)|<3.457+\frac{.06}{.3765}+
                    \frac{.08\cdot2.16}{.3765^2}<5.
\]
Thus \(S_*-E'\) is holomorphic and bounded by \(33\) on the
product of each ellipse with the spatial disc. The coefficient
and ellipse tests are given in
\path{model491/real/check_interp.py}.

Fix a spatial sample. The Chebyshev expansion in the parameter
through degree \(140\) has error on the real interval at most
\[
 66\sum_{k=141}^\infty e^{-.264k}
 =\frac{66}{e^{140\cdot.264}(e^{.264}-1)}<2\cdot10^{-14},
\]
by the Laurent coefficient bound after the Joukowski substitution.
The polynomial in the cosine variable is a trigonometric polynomial
of degree at most \(140\). For such a polynomial \(P_0\) of degree
at most \(n\), \(\|P_0''\|_\infty\le n^2\|P_0\|_\infty\).
Indeed, at the half-mesh angles
\(\theta_k:=(2k+1)\pi/(2n)\), \(0\le k<2n\), one has
\[
 P_0'(0)=\sum_{k=0}^{2n-1}
         \frac{(-1)^k P_0(\theta_k)}{4n\sin^2(\theta_k/2)} .
\]
To obtain the formula, use the kernel
\[
 \sin(n\theta)\cot(\theta/2)
 =1+2\sum_{j=1}^{n-1}\cos(j\theta)+\cos(n\theta).
\]
Average its translates by \(\theta_k\) against the sample values
and differentiate at zero.
Discrete orthogonality reproduces every term except the
\(\cos(n\theta)\) term, whose derivative vanishes at zero.
Testing on \(\sin(n\theta)\) gives absolute weight sum \(n\).
Translate and apply the derivative bound twice.

At a point of maximum modulus rotate the value to the positive
real axis. The real part has zero derivative there, and a nearest
sample is within \(\pi/600\) in the cosine variable, using evenness.
Taylor's formula gives an amplification at most
\((1-(140\pi/600)^2/2)^{-1}<1.37\).
Restoring the truncation error at the samples and on each interval
now gives
\[
 |S_*(z_j)-E'(z_j)|
 <1.37\cdot1.82\cdot10^{-12}+2.37\cdot2\cdot10^{-14}
 =2.5408\cdot10^{-12}.
\]
For real parameters, \eqref{model17:finiteerror} gives
\(|S|\le28/(1-10^{-20})\) on \(|z|\le2.16\).
In particular \(|S-E'|<34\) on \(|z-.55|\le1.6\).
At the samples the last display yields \(|S_*|<5.01\), so
\(|S-S_*|<5.02\cdot10^{-20}\). We conclude that
\begin{equation}\label{model17:circle}
 |S(z_j)-E'(z_j)|<2.54080016\cdot10^{-12}
 \qquad(0\le\tau\le1,\quad 0\le j<216).
\end{equation}

\subsection{From circle samples to the exact solution}

\begin{lemma}\label{model17:solution}
For each finite even \(d\ge128\), the distance \eqref{model17:distance}
from the solution to the corrected centre satisfies \(D<2.55\cdot10^{-11}\).
In particular
\[
 |L-L_*|<2.19\cdot10^{-11},\qquad
 |a-a_*|<3.78\cdot10^{-12},\qquad
 |c-c_*|<1.53\cdot10^{-12}.
\]
\end{lemma}
\begin{proof}
Expand \(S(z)-E'(z)\) in \(t:=(z-.55)/1.1\) and denote its Taylor
coefficients by \(p_k\). On \(|t|\le1\) the sum from degree \(216\)
onwards has modulus at most
\[
 34(11/16)^{216}/(1-11/16)<10^{-32}.
\]
The first two \(z\)-derivatives of this tail on \([0,1.10]\) have
modulus below \(10^{-30}\), by Cauchy's estimates with radius \(.55\).
At the \(216\) roots of \(t^{216}=-1\), use \eqref{model17:circle}.
Orthogonality gives
\[
 \sum_{k=0}^{215}|p_k|^2
  =\frac1{216}\sum_{t^{216}=-1}
       \left|\sum_{k=0}^{215}p_k t^k\right|^2
  <(2.55\cdot10^{-12})^2 .
\]
Since \(P_*(x)-q_*'(x)=c_*(S(z)-E'(z))\) at \(z=c_*(1+x)\),
we may use \(|t|\le1/2\) on \(J=[-1,1.7]\).
For derivative orders \(j=0,1,2\), the squared norms of the coefficient
vectors for differentiation of the series in \(t\) are bounded by
\[
 \frac1{1-t^2},\qquad
 \frac{1+t^2}{(1-t^2)^3},\qquad
 \frac{4(1+4t^2+t^4)}{(1-t^2)^5},
\]
respectively, by differentiating geometric series. Multiply the square
roots by \(c_*^{j+1}/1.1^j\) and use Cauchy--Schwarz, including the
tail just bounded. Thus
\begin{equation}\label{model17:jets}
 \begin{aligned}
 \|P_*-q_*'\|_\infty&<1.19\cdot10^{-12},\\
 \|P_*'-q_*''\|_\infty&<6.51\cdot10^{-13},\\
 \|P_*''-q_*'''\|_\infty&<8.15\cdot10^{-13}.
 \end{aligned}
\end{equation}

At \(x=0\), \(|t|<.16\) and \(q_*''(0)=2\beta_*m_*q_*'(0)\).
For the combination \(P_*'(0)-2\beta_*m_*P_*(0)\), the coefficient
of \(p_k\) is
\[
 \frac{c_*^2}{1.1}\,k t^{k-1}-2\beta_*m_*c_* t^k.
\]
Its squared norm over the \(216\) indices is bounded by
\[
 \frac{.403^4(1+.16^2)}{1.1^2(1-.16^2)^3}
 +\frac{2\cdot.06\cdot.403^3\cdot.16}{1.1(1-.16^2)^2}
 +\frac{.06^2\cdot.403^2}{1-.16^2}.
\]
We obtain
\[
 |P_*(0)-\beta_*|<1.042\cdot10^{-12},\qquad
 |P_*'(0)-2\beta_*m_*P_*(0)|<4.11\cdot10^{-13}.
\]
Use \eqref{model17:three} and \eqref{model17:defect} with the
centre as input. Since \(\beta_* >.938\) and \(P_*(0)>.937\),
\[
 \begin{aligned}
 |\widehat L_*-L_*|&=|\log(P_*(0)/\beta_*)|<1.113\cdot10^{-12},\\
 |\widehat m_*-m_*|&=
 \frac{1}{2\beta_*}\left|
 \frac{P_*'(0)-2\beta_*m_* P_*(0)}{P_*(0)}
 +\frac{\beta_*-P_*(0)}{d}\right|<2.382\cdot10^{-13}.
 \end{aligned}
\]

For \(w=q_*''/q_*'\) we have \(w'=w^2/2-2Q_*\) and \(w(0)<.0594\).
Integrating in each direction from zero, using \eqref{model17:reconstruct}
and \(-.00003\le Q_*\), \(\|Q_*\|_\infty<.001079\), gives
\[
 \begin{aligned}
 0<w&\le .0594+\max\{1.7(.116^2/2+.00006),\,2\cdot.001079\}<.071,\\
 |q_*'''/q_*'|&=|3w^2/2-2Q_*|<.010.
 \end{aligned}
\]
Since \(P_*>.83\), \eqref{model17:jets} gives
\(|P_*'/P_*-w|<.002\) and hence
\(\tfrac34|P_*'/P_*+w|<.108\). The difference
\(|P_*^2-(q_*')^2|/(4d^2)\) is at most \(10^{-4}|P_*-q_*'|\)
because \(q_*'<1.18\). The last rows of \eqref{model17:three}
and \eqref{model17:defect} now give
\[
 \begin{aligned}
 \|\widehat Q_*-Q_*\|_\infty
 &<\left(\frac{.815+.010\cdot1.19}{2\cdot.83}
    +.108\frac{.651+.071\cdot1.19}{.83}
    +10^{-4}\cdot1.19\right)10^{-12}\\
 &<5.96\cdot10^{-13}.
 \end{aligned}
\]

The solution is fixed by \eqref{model17:three}.
Apply Proposition~\ref{model17:comparison} to the component attaining
the maximum in \eqref{model17:distance} and move its Lipschitz term
to the left. It follows that
\[
 D<10^{-12}\max\left\{
 \frac{1.113}{1-.814},\
 \frac{.2382}{.12(1-.922)},\
 \frac{.596}{.030(1-.178)}
 \right\}<2.55\cdot10^{-11}.
\]
In the first component this gives
\(|L-L_*|\le.814D+1.113\cdot10^{-12}<2.19\cdot10^{-11}\).
On the comparison segment \(0<a=-q(-1)<1\) and \(q'\le1\)
on \([-1,0]\), by \eqref{model17:reconstruct}.
For unit speed, evaluating \eqref{model17:qVariation} at \(-1\)
gives
\[
 |\dot a|\le .12+\frac{1.044}{64}+\frac{.030}{3\cdot.84}.
\]
Integration gives the stated bound on \(a-a_*\).
Since \(c_*<.401\), we have \(c<.40101\) along the segment
and the bound on \(c-c_*\) follows by integration of \(\dot c=-c\dot a\).
\end{proof}

\section{Complex estimates in high degree}\label{root:complex}
\subsection{Complex domains for the high-degree profile}\label{model17:complex}

The inverse branches use values off the real axis.  Lemma~\ref{model17:solution}
controls the Schwarzian on the interval
\(J=[-1,1.7]\).  We first continue this estimate to confocal ellipses.
We then integrate the differential equation for \(q'\) along a segment
inside each ellipse.  Keeping the varying bound along this segment gives
the precision needed near the ends of \(J\).

Throughout this subsection \(d\ge128\) is a finite even integer.
The subscript \(*\) denotes the corresponding quantity for the corrected
polynomial \(E\), so that
\(q_*(x)=E(c_*(1+x))-a_*\) and \(G_*(z)=\exp(-E(z))\).
We use the upper bound \(D_{\max}:=2.55\cdot10^{-11}\) from
Lemma~\ref{model17:solution}.  In particular,
\[
 |\beta-\beta_*|\le D_{\max}/64,\qquad
 |m-m_*|\le .12D_{\max},\qquad
 \sup_J|Q-Q_*|\le .030D_{\max}.
\]
The first row of the comparison, applied once more, gives
\begin{equation}\label{model17:complexL}
 |L-L_*|\le 1.113\cdot10^{-12}+.814D_{\max}<2.19\cdot10^{-11}.
\end{equation}

\subsubsection*{The two Schwarzian bounds}

For the centre we use
\begin{equation}\label{model17:complexcentre}
 \begin{aligned}
 .3779<c_*<.401,\qquad &4.010<L_*<4.238,\\
 m_*<.0297,\qquad &\sup_J |Q_*|<.001079,\\
 |q_*'|\ge .21,\qquad |q_*''|\le .103,\qquad
 &|q_*'''|\le .0081\quad (|x|\le 8.6).
 \end{aligned}
\end{equation}
The first two lines follow from the centre tests in
Section~\ref{model17:prior}.  For the last line repeat the enclosure
of \eqref{model17:central} on the same \(128\) parameter intervals.
The exponential in \(\beta_*\) is obtained by reciprocating the Taylor
enclosure of \(\exp(L_*\tau/64)\) through degree \(36\), with upper
remainder \(10^{-12}\).  Indeed \(6^{37}\cdot38/(37!\cdot32)<10^{-12}\).
For \(z=c_*(1+x)\) and \(|x|\le8.6\) we have \(|z/1.6|\le6c_*\).
Subtract the absolute sum of the nonconstant terms of \(c_*E'(z)\)
from its constant term and use the absolute sums for \(c_*^2E''(z)\)
and \(c_*^3E'''(z)\), evaluating each majorant at \(|z/1.6|=6c_*\).
The test in \path{model491/moment/complex_prior.py} rounds outwards
to multiples of \(10^{-12}\).

By \eqref{model17:distance} this gives \(m,m_*<.02971<.03\) and
\(\max(|Q|,|Q_*|)<.001081\) on \(J\).  In what follows we use
\begin{equation}\label{model17:realQ}
 \max(|Q(x)|,|Q_*(x)|)<.0011\qquad(x\in J).
\end{equation}
For the true profile, the positive measure representation near \(0\)
gives
\[
 Y\,\mathbb E\frac{1}{1+\xi Y}=\beta x,\qquad
 q(x)=2d\operatorname{arctanh}\!\left(\frac{Y}{2d}\right),
 \qquad 0\le\xi\le .0605,\quad \mathbb E\xi=m .
\]
As \(16\cdot .0605<1\), the real part of \((1+\xi Y)^{-1}\) on
\(|Y|\le16\) is at least \((1+16\xi)^{-1}\).  Thus the left hand side
of the first equation has just one zero, simple and at the origin.
On \(|Y|=16\) its modulus is at least \(16/(1+16m)>10.8\), by Jensen's
inequality.  Rouch\'e's theorem gives one simple root for every
\(|x|\le10.8\).  This root depends holomorphically and injectively on
\(x\).  The branch of \(\operatorname{arctanh}\) at zero has a left
inverse on the indicated disc, so \(q\) is univalent there.
To identify the branch throughout the disc, use
\(|q(x)|\le16/(1-1/256)\), by the series for the inverse hyperbolic
 tangent. Since \(a>.90\) by \(c<.40101\), and \(L>4.00999\),
we obtain \(\Re(a+q(x))>-4L\) and \(|\Im q(x)|<\pi d/2\).
Thus \(w=\exp(-(a+q(x))/d)\) lies in \(\Omega\), and
\(I(w)=sc(1+x)\) by the identity theorem, starting at \(x=0\).
This also identifies the continued logarithm in \(\ell\).

For a normalised univalent function \(g(w)=w+a_2w^2+a_3w^3+\cdots\)
on the unit disc, the coefficient of \(w^{-1}\) in \(1/g(1/w)\) is
\(a_2^2-a_3\).  If \(b_j\) are the coefficients of \(w^{-j}\) in this
Laurent series, the area enclosed by the image of \(|w|=r>1\) is
\(\pi(r^2-\sum_{j\ge1}j|b_j|^2r^{-2j})\), by integration around the
circle.  Nonnegativity as \(r\) decreases to \(1\) gives
\(|a_2^2-a_3|\le1\).
Precompose \(q\) with a M\"obius map of the unit disc onto
\(\{|x|<10.8\}\) taking zero to \(x\), and normalise the image by
an affine map.  The Schwarzian chain rule and the last line of
\eqref{model17:complexcentre} now give, for \(|x|\le8.6\),
\begin{equation}\label{model17:complexQ}
 \begin{aligned}
 |Q(x)|&\le\frac{3(10.8)^2}{(10.8^2-|x|^2)^2}<.2,\\
 |Q_*(x)|&\le\frac{.0081}{2\cdot.21}
              +\frac34\left(\frac{.103}{.21}\right)^2<.2 .
 \end{aligned}
\end{equation}

\subsubsection*{The real initial data}

Take \(y=\sqrt{\beta/q'}\) with \(y(0)=1\), and use the same
normalisation for \(y_*\).  Both branches are holomorphic on
\(|x|\le8.6\).  We have \(y''=Qy\) and \(y'(0)=-\beta m\).
On \(J\), two integrations of \eqref{model17:realQ} first give
\(\sup|y|\le (1+.03\cdot1.7)/(1-.0011\cdot1.7^2/2)<1.053\).
Thus \(|y'+\beta m|\le.0011\cdot1.053\cdot1.7<.002\), and
\(y'<0\) since \(\beta>.938\) and \(m\ge .019\).
The upper bound at \(-1\) and the lower bound at \(1.7\), using
\(Q\ge-.00003\) for the latter, yield
\[
 .948< y,y_*<1.047,\qquad |y'|,|y_*'|<.032
 \quad\text{on }J,\qquad y,y_*\ge1\quad\text{on }[-1,0].
\]
Write \(\Delta\) for differences at a common argument.
For \(0\le r\le1.7\) define
\begin{align*}
 A_0(r)&:=\frac{r(.12+.03/64)+1.047\cdot.030r^2/2}
                   {1-.0011r^2/2}\,D_{\max},\\
 A_1(r)&:=(.12+.03/64)D_{\max}
            +r\bigl(.0011 A_0(r)+1.047\cdot.030D_{\max}\bigr),\\
 B_0(r)&:=\frac{r^2(.12+.03/64)/2+1.047\cdot.030r^3/6}
                   {1-.0011r^2/2}\,D_{\max}.
\end{align*}
On a real segment of length \(r\) from zero in \(J\), these bound
\(|\Delta y|\), \(|\Delta y'|\) and the integral of \(|\Delta y|\),
respectively.  Indeed
\((\Delta y)''=Q\Delta y+(\Delta Q)y_*\), with
\(\Delta y(0)=0\) and \(|\Delta y'(0)|\le(.12+.03/64)D_{\max}\).
Integrating the equation twice and taking the supremum gives \(A_0\).
Integrating once gives \(A_1\).  For \(B_0\), integrate the twice
integrated inequality over the segment.  The coefficient of
\(|\Delta y(t)|\) under the resulting integral is at most
\(.0011(r-t)^2/2\le.0011r^2/2\).

Since \(q'=\beta/y^2\), if \(y,y_*\ge b>0\) on that segment, then
\[
 |\Delta q|\le\frac{rD_{\max}}{64b^2}+\frac{2B_0(r)}{b^3}.
\]
At \(-1\) take \(b=1\).  On all of \(J\) take \(b=.948\).
We obtain
\[
 \begin{aligned}
 |a-a_*|&=|\Delta q(-1)|\le D_{\max}/64+2B_0(1)<3.74\cdot10^{-12},\\
 \sup_J|\Delta q|&<.50D_{\max}.
 \end{aligned}
\]
For the finite tests we may therefore use the slightly larger bounds
\begin{align*}
 a_{\rm err}&:=\left(.12+\frac{1.044}{64}
              +\frac{.030}{3\cdot.84}\right)D_{\max}<3.78\cdot10^{-12},\\
 A_2&:=\left(\frac{1.86}{64}
       +\left(.12+\frac{.044}{64}\right)1.86^2
       +\frac{.030\cdot1.7^3\cdot1.18^2}{3\cdot.84}\right)D_{\max}.
\end{align*}
The identity \(c=e^{-a}\), together with \eqref{model17:complexcentre},
gives
\begin{equation}\label{model17:complexc}
 .37789<c,c_*<.40101,\qquad |c-c_*|\le .403a_{\rm err}<1.53\cdot10^{-12}.
\end{equation}

\subsubsection*{The real derivatives and the value at the second marked point}

For a given \(z\), set \(x:=z/c-1\) and \(x_*:=z/c_*-1\).
Then \(\ell(z)=a+q(x)\), \(E(z)=a_*+q_*(x_*)\), and
\[
 |x-x_*|\le1.001a_{\rm err}|1+x|.
\]
On \([0,1]\) we have \(|x|,|x_*|\le1.65\), \(|1+x|\le2.65\).
At \(z=0\) both arguments are \(-1\).  The following entries are upper
bounds for the absolute differences, in units of \(10^{-12}\).
\begin{equation}\label{model17:complexrealjets}
 \begin{array}{c|rrrr}
 z & \ell-E & \ell'-E' & \ell''-E'' & \ell'''-E'''\\ \hline
 [0,1]&27&53&88&79\\
 0&0&30&63&60
 \end{array}
\end{equation}
To check the first row take \(r:=1.65\), \(b:=.948\) and
\(X:=2.65\cdot1.001a_{\rm err}\).  For the second take
\(r:=1\), \(b:=1\) and \(X:=0\).
In the first column the upper bound on the interval is
\[
 a_{\rm err}+\frac{rD_{\max}/64+X}{b^2}+\frac{2B_0(r)}{b^3},
\]
and the value at zero follows from the normalisation.
At the respective arguments \(x,x_*\) the errors in \(y,y',Q\)
are at most
\[
 A_0(r)+.032X,\qquad
 A_1(r)+.0011\cdot1.047X,\qquad
 .030D_{\max}+.003X,
\]
by \eqref{model17:convex} and the real derivative bounds.  In the identities
\[
 \ell'=\frac{\beta}{cy^2},\qquad
 \ell''=-\frac{2\beta y'}{c^2 y^3},\qquad
 \ell'''=\frac{\beta}{c^3}
          \left(\frac{6(y')^2}{y^4}-\frac{2Q}{y^2}\right)
\]
the error in \(\beta c^{-k}y^{-j}\) is at most
\[
 \frac{D_{\max}/64+k a_{\rm err}+j(A_0(r)+.032X)/b}
      {.37789^k b^j}.
\]
This follows by varying one factor at a time and using \(c^{-k}=e^{ka}\).
Multiplying by the remaining factors and using \(|y'|,|y_*'|\le.032\)
and \eqref{model17:realQ} gives the last three columns.

At \(z=1\), both \(x\) and \(x_*\) exceed \(1.49\), and
\(.40101e^{.913}<1\) gives \(a,a_*>.913>.90\).
Both profiles \(q,q_*\) are increasing on \(J\).  Applying
\eqref{model17:reconstruct} at \(x=1.49\) gives
\[
 \min\{\ell(1),E(1)\}>
 .90+\frac{.938\cdot1.49}{1-.938\cdot.019\cdot1.49}
          -.0023\cdot1.49^3>2.328137 .
\]
Since \(H_0(G(1))=-\beta H_0(1)=\beta^2\), the marked value is
\(I(\beta^2)=G(1)=\exp(-\ell(1))\).  By \eqref{model17:complexrealjets}
and \(e^{2.32}>10\),
\begin{equation}\label{model17:complexh}
 |I(\beta^2)-\exp(-E(1))|<2.70\cdot10^{-12}.
\end{equation}
The errors in \eqref{model17:complexL}, \eqref{model17:complexc} and
\eqref{model17:complexh} fit the radii \(2.2\cdot10^{-11}\),
\(1.54\cdot10^{-12}\) and \(2.71\cdot10^{-12}\) used for the three
parameters in both versions of the quadrature.

\subsubsection*{From the interval to ellipses}

The substitution \(x=.35+.675(\zeta+\zeta^{-1})\) maps the unit circle
onto \(J\).  The circle \(|\zeta|=12\) maps inside \(|x|<8.6\), since
\(.35+.675(12+1/12)<8.6\).  The sum of the distances from \(x\) to
\(-1\) and \(1.7\) is \(1.35(|\zeta|+|\zeta|^{-1})\).
For any bound \(2.7u\) on this sum with
\(1\le u\le(12+1/12)/2\), define
\[
 \sigma(u):=\frac{\log(u+\sqrt{u^2-1})}{\log12},\qquad
 \begin{aligned}
 B(u)&:=(.030D_{\max})^{1-\sigma(u)}(.4)^{\sigma(u)},\\
 M(u)&:=(.0011)^{1-\sigma(u)}(.2)^{\sigma(u)} .
 \end{aligned}
\]
The three-circles theorem on \(1\le|\zeta|\le12\), with
\eqref{model17:realQ} and \eqref{model17:complexQ}, gives
\[
 |\Delta Q(x)|\le B(u),\qquad
 \max(|Q(x)|,|Q_*(x)|)\le M(u).
\]
For instance \(\operatorname{dist}(x,J)\le .27\) allows
\(u=1+.27/1.35\) and gives
\begin{equation}\label{model17:complexQnear}
 |\Delta Q(x)|<6.86\cdot10^{-10}.
\end{equation}

We give the choices of segments and ellipses used below.  They apply to
\(x,x_*\) and to every point between them.  Each segment is parametrised
at constant speed at most one on \([0,\rho]\).  At time \(t\) the
sum of the focal distances is at most \(2.7u(t)\).

For a closed disc of radius \(r\) about \(c\) or \(c_*\), take
\(\rho:=(r+10^{-9})/.37789\) and start at the origin.
By \eqref{model17:complexc} both arguments have modulus at most \(\rho\).
At a point \(w\) of the segment the weighted Cauchy--Schwarz inequality gives
\[
 (|w+1|+|w-1.7|)^2
 \le 2.7\left(|w+1|^2+\frac{|w-1.7|^2}{1.7}\right)
 = 2.7^2(1+|w|^2/1.7).
\]
We may therefore take \(u(t):=\sqrt{1+t^2/1.7}\).  The displacement
\(|x-x_*|\) is bounded by \(X:=1.001a_{\rm err}(1+\rho)\).

For the other sets, start at the nearest point of \(J\).
For a closed \(r\)-neighbourhood of \([0,1]\) or the closed disc of
radius \(r\) about zero, take \(\rho:=r/.37789\) and
\(u(t):=1+t/1.35\), since \(2.7\cdot.37789>1\).
For a rectangle \([w_0,w_1]+i[-v,v]\), let \(g:=2.7\cdot.37789\)
be the right endpoint of the common interval \([0,g]\) in the
\(z\)-plane.  Use
\[
 \begin{aligned}
 \rho&:=\frac{\sqrt{\max(0,-w_0,w_1-g)^2+v^2}}{.37789},\\
 \rho_{\rm ell}&:=\frac{\displaystyle\max_{w\in\{w_0,w_1\}}
 \bigl(\sqrt{w^2+v^2}+\sqrt{(w-g)^2+v^2}\bigr)-g}{2\cdot.37789},\\
 u(t)&:=1+\frac{t}{1.35\rho}\min\{\rho,\rho_{\rm ell}\}.
 \end{aligned}
\]
Indeed, \(\theta\mapsto|\theta z|+|\theta z-2.7|\) is convex and
minimal at zero, hence nondecreasing for \(\theta\ge0\).
We may use \(\theta=1/.37789\), then maximise over the four corners
by convexity.  The other bound on the focal sum is \(2.7+2\rho\).
Convexity along the segment gives the stated interpolation.
For all these sets take \(X:=1.001a_{\rm err}\max|z|/.37789\).
All the choices satisfy \(\rho<2.8\) and \(u(\rho)<(12+1/12)/2\).

\subsubsection*{Integration along the segments}

Let \(Y_-,Y_+\) bound the moduli of \(y,y_*\) from below and above
along a segment.  For segments from \(J\) we can take
\[
 Y_+:=\frac{1.047+.032\rho}{1-M(u(\rho))\rho^2/2},\qquad
 Y_-:=.948-.032\rho-M(u(\rho))Y_+\rho^2/2 .
\]
These follow by two integrations of \(y''=Qy\), first bounding
the supremum of \(|y|\) and then bounding the departure from its
initial value.  For the discs centred at \(c\) or
\(c_*\), replace \(1.047,.948\) by \(1,1\) and \(.032\) by \(.03\),
using the initial values at the origin.  The denominators are positive
and \(Y_->.80\) for the sets below.

At the start of the segment use bounds \(e_0,e_1,e_2\) for the errors
in \(y,y',q\), respectively.  For the segments from \(J\) these are
\(A_0(1.7),A_1(1.7),A_2\), and for the radial segments they are
\(0,(.12+.03/64)D_{\max},0\).
The equation for \(\Delta y\) gives
\[
 |\Delta y(t)|\le e_0+te_1+
 \int_0^t(t-v)\bigl(M(u(\rho))|\Delta y(v)|+Y_+ B(u(v))\bigr)\,dv,
\]
where the functions are evaluated along the segment.
Taking a supremum, and separately integrating in \(t\) and reversing
the order of integration, gives
\begin{align*}
 \sup|\Delta y|&\le
 \frac{e_0+\rho e_1+Y_+\int_0^\rho(\rho-t)B(u(t))\,dt}
      {1-M(u(\rho))\rho^2/2},\\
 \int_0^\rho|\Delta y(t)|\,dt&\le
 \frac{\rho e_0+\rho^2 e_1/2+
        (Y_+/2)\int_0^\rho(\rho-t)^2B(u(t))\,dt}
      {1-M(u(\rho))\rho^2/2}.
\end{align*}
In the second inequality the kernel multiplying \(|\Delta y(t)|\)
is bounded using \((\rho-t)^2\le\rho^2\).
We retain the quadratic kernel on \(B\), which is largest near the
outer end of the segment.

Since \(|y^{-2}-y_*^{-2}|\le 2|\Delta y|/Y_-^3\), comparing first
at a common argument and then integrating between \(x\) and \(x_*\)
gives
\begin{align*}
 |\ell-E|&\le a_{\rm err}+e_2+
    \frac{\rho D_{\max}/64+X}{Y_-^2}
    +\frac{2}{Y_-^3}\int_0^\rho|\Delta y(t)|\,dt,\\
 |\ell'-E'|&\le\frac{1}{.37789}\left(
    \frac{D_{\max}/64+1.001a_{\rm err}}{Y_-^2}
    +\frac{2\sup|\Delta y|}{Y_-^3}+.103X\right).
\end{align*}
Here the displacement in \(q_*'\) uses
\(|q_*''|\le.103\) from \eqref{model17:complexcentre}.
If \(C_0,C_1\) denote these two upper bounds, the two derivatives
\(\ell',E'\) have modulus at least \(.938/(.403Y_+^2)\).  Consequently
\[
 \max\left\{\left|\frac{G'}{G_*'}-1\right|,
             \left|\frac{G_*'}{G'}-1\right|\right\}
 \le \frac{C_0+.403Y_+^2 C_1/.938}{1-C_0}.
\]
For the discs centred at zero the value error can also be bounded
by \(rC_1\), since both functions vanish at zero.

\subsubsection*{Closed domains and finite tests}

All entries in the error columns of Tables~\ref{model17:complexregions}
and~\ref{model17:complexdiscs} are upper bounds in units of \(10^{-12}\).
The first two columns of errors are absolute.  The last column of
Table~\ref{model17:complexregions} bounds both relative errors above.
The same relative errors are less than \(466\cdot10^{-12}\) on the
discs of radius \(.45\) in Table~\ref{model17:complexdiscs}.

\begin{table}[htbp]
\centering
\caption{Profile errors on closed neighbourhoods, discs and rectangles.}
\label{model17:complexregions}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Domain in \(z\) & \(\ell-E\) & \(\ell'-E'\) & \(G'\) relative\\
\midrule
\(\operatorname{dist}(z,[0,1])\le .06\) &32&63&62\\
\(\operatorname{dist}(z,[0,1])\le .08\) &33.2&68.4&65.8\\
\(\operatorname{dist}(z,[0,1])\le .10\) &35&82&74\\
\(\operatorname{dist}(z,[0,1])\le .15\) &41&196&136\\
\(\operatorname{dist}(z,[0,1])\le .20\) &61&693&398\\
\(\operatorname{dist}(z,[0,1])\le .30\) &371&7790&4240\\
\midrule
\(|z|\le .075\) &4.78&63.7&51.9\\
\(|z|\le .10\) &7.85&78.5&60.9\\
\(|z|\le .118\) &11.9&101&73.2\\
\midrule
\([0,1.1]+i[-.12,.12]\)&38.3&122&96.6\\
\([-.1,1.1]+i[-.12,.12]\)&40.1&161&118\\
\([.982,1.264]+i[-.179,.179]\)&293&5755&3160\\
\([.987,1.281]+i[-.181,.181]\)&412&8210&4510\\
\([.98,1.3]+i[-.19,.19]\)&634&12700&6960\\
\([-.15,1.4]+i[-.12,.12]\)&2700&51600&29000\\
\([-.075,.075]+i[-.075,.075]\)&23.7&77.5&60.8\\
\([-.118,.118]+i[-.118,.118]\)&31.5&211&134\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Profile errors for \(|z-c|\le r\) or \(|z-c_*|\le r\).}
\label{model17:complexdiscs}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{}}
\toprule
\(r\)& \(\ell-E\)&\(\ell'-E'\)&
\(r\)& \(\ell-E\)&\(\ell'-E'\)\\
\midrule
.025&7.9&13.4 &.55&310&5040\\
.05 &8.3&14.6 &.60&720&11600\\
.10 &9&17.4   &.65&1670&26300\\
.15 &10&21    &.70&3790&57400\\
.20 &11.1&26.9&.75&8410&123000\\
.25 &12.7&39.5&.80&18300&257000\\
.30 &15.4&70.4&.85&39400&532000\\
.35 &20.7&151 &.90&83100&1080000\\
.40 &32.8&355 &.95&173000&2160000\\
.45 &62.3&867 &1&363000&4350000\\
.50 &135&2110 &1.03&559000&6560000\\
\bottomrule
\end{tabular}
\end{table}

For the two integrals involving \(B\), take \(n:=128\) equal
subintervals and use its value at the right endpoint.  For \(j=1,2\)
the exact integrated weights give
\[
 \int_0^\rho(\rho-t)^jB(u(t))\,dt
 \le \frac{\rho^{j+1}}{(j+1)n^{j+1}}
 \sum_{i=1}^{n}
 \big((n-i+1)^{j+1}-(n-i)^{j+1}\big)B(u(i\rho/n)).
\]
At each node round \(\sigma(u)\) upwards to a multiple of \(1/512\).
For a rational upper bound \(v\) on \(u+\sqrt{u^2-1}\), the test
\(v^{512}\le12^k\) permits the exponent \(k/512\).
A candidate \(w>0\) for the upper bound on
\(a_1^{1-k/512}a_2^{k/512}\), \(0<a_1<a_2\), is accepted exactly when
\(w^{512}\ge a_1^{512-k}a_2^k\).
The routines in \path{model491/moment/complex_compare.py} use integer square
roots rounded upwards to multiples of \(10^{-10}\).
The rational comparisons in \path{model491/moment/sharp_complex.py} test
\eqref{model17:complexrealjets}, \eqref{model17:complexQnear} and
every entry of the two tables before rounding for display.
In particular, the rectangle \(1.01\le\Re z\le1.108\),
\(|\Im z|\le.05\) lies in \([.982,1.264]+i[-.179,.179]\).  The
corresponding row of Table~\ref{model17:complexregions} gives
\begin{equation}\label{model17:complexsmall}
 |\ell-E|<2.93\cdot10^{-10}<7.8\cdot10^{-10},\qquad
 |\ell'-E'|<5.755\cdot10^{-9}<7.7\cdot10^{-9}.
\end{equation}

The estimates hold for every finite even \(d\ge128\) with the same
constants.  A closed parameter interval meeting \(\tau=0\) encloses
the polynomial data for every positive \(\tau=128/d\) in that interval.
The estimates apply to each such \(d\) directly.  At the left endpoint
the centre uses \(\beta_*=1\) and the continuous value \(4L_*\) of
\(d(1-\beta_*^2)\).  Thus the first interval covers arbitrarily large
finite degrees.

\begin{lemma}\label{model17:scales}
For \(h:=I(\beta^2)\) and every finite even \(d\ge128\),
\[
 \begin{gathered}
 4.011<L<4.238,\qquad .37789<c<.40101,\\
 .913<a<.974,\qquad .019\le m<.03,\\
 h/s>4.45,\qquad \omega/h<.085 .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
The endpoint test in Section~\ref{model17:prior} gives decreasing
\(L_*\), increasing \(c_*\), and
\(4.0110244<L_*<4.2371314\). Together with \eqref{model17:priorBox},
\eqref{model17:complexcentre} and Lemma~\ref{model17:solution}
this gives the bounds on \(L,c,m\). The bounds on \(a\) follow from
\(.40101e^{.913}<1<.37789e^{.974}\).

For the remaining inequalities we keep the correlation of the two scale
parameters with \(1/d\). The following finite rational check gives
\[
 4.2307<L_*+30/d<4.2472,\qquad
 .9722<a_*+7.6/d<.9758 .
\]
On each interval \([i/128,(i+1)/128]\) in \(\tau\), for \(0\le i<128\),
use the endpoint values of the two monotone functions \(L_*,c_*\).
At endpoint \(j/128\) evaluate the Chebyshev polynomials by the
recurrence at \(j/64-1\), using the dyadic entries of the first two
columns. In the two tests for \(L_*\) add \(30i/128^2\) to the right
endpoint value and \(30(i+1)/128^2\) to the left one.
For \(c_*\), with \(P_{14}(v):=\sum_{k=0}^{14}v^k/k!\), the tests are
\[
 \begin{aligned}
 c_*(i/128)\,P_{14}\bigl(.9758-7.6(i+1)/128^2\bigr)&>1,\\
 c_*((i+1)/128)\bigl(P_{14}(.9722-7.6i/128^2)+2/15!\bigr)&<1 .
 \end{aligned}
\]
They suffice since the arguments are in \((0,1)\). These comparisons
are given in \path{verification/model17_check.py}.

Thus \(L+30/d>4.23069\) and \(a+7.6/d<.97581\).
Writing \(\eta:=1/d\), we obtain
\[
 x:=1/c-1<\frac{2.654}{1+7.6\eta}-1
 \le 1.654-19\eta,\qquad
 \beta\le\frac1{1+8\eta}.
\]
Here \(e^{.97581}<2.654\) by the same exponential bound.
Since \(m<.03\), \eqref{model17:reconstruct} now gives
\[
 L-q(x)>
 4.23069-30\eta-\frac{1.654-19\eta}{.95038+8.57\eta}
              -.0023\cdot1.654^3>2.47.
\]
Indeed the derivative of the right side before the last inequality
is \(-30+32.232/(.95038+8.57\eta)^2>1\) for \(0\le\eta\le1/128\),
so the minimum occurs at zero. Since \(h=\exp(-a-q(x))\), this gives
\(h/s>e^{2.47-.97581}>4.45\) and \(\omega/h<e^{-2.47}<.085\).
Both last inequalities follow from the positive exponential series
through degree \(14\).
\end{proof}

\subsection{Inverse branches and interpolation on the positive side}\label{model17:green}

We give the value and the complex derivative together, since both enter
the boundary integrals of Section~\ref{high17:gauss}.  For the rest of this appendix
\(d\ge128\) is a finite even integer.  Write
\[
 U_+(y):=I(e^{-y/d}),\qquad U_-(y):=I(-e^{-y/d}),\qquad
 X(y):=2d\tanh(y/(2d)).
\]
The \(h\) of the boundary charts is \(I(\beta^2)=G(1)\).
For an initial point \(\zeta\) set \(y=-\zeta\) in the positive phase
and \(y=-\zeta+i\pi d\) in the negative phase.  The two initial data are
\[
 x_0=sU_\pm(y),\qquad \frac{\partial_\zeta x_0}{x_0}
       =-\frac{U_\pm'(y)}{U_\pm(y)}.
\]
If \(y=-\operatorname{Log}(x/s)\), the successor is
\(\psi(x)=U_+(y)\), and \(\chi(x)=sU_+(y-L)\).  Their logarithmic
derivatives with respect to \(x\), multiplied by \(x\), are respectively
\(-U_+'(y)/U_+(y)\) and \(-U_+'(y-L)/U_+(y-L)\).
We use the principal logarithm in the slit plane, taking the specified
one-sided value at a bank of the slit.

\subsubsection*{Positive kernels and the real data}

The inverse equation \eqref{model17:inverse} and \(H_0=I^{-1}\) give
\begin{equation}\label{model17:greenshift}
 U_+(\ell(z))=sz,\qquad
 G(U_+(y))=U_-(y+2L),\qquad G(U_-(y))=U_+(y+2L).
\end{equation}
The first identity holds near zero.  The last two hold on the real
intervals where the compositions are defined and extend by analytic
continuation.  In particular \(U_+(y+4L)=G^{\circ2}(U_+(y))\) along
the positive real axis, since \(0\le U_+(y)<c\) there and
\(c<G(U_+(y))\le1\).

In \eqref{model17:kernel} use \(v\) as the integration variable.
Subtracting at \(1\) and at \(-\beta\), respectively, gives
\begin{equation}\label{model17:greenkernels}
\begin{aligned}
 U_+(y)&=\frac{s}{\ell'(0)}\,\mathbb E_+
                       \frac{X(y)}{1+\lambda_+X(y)},&
 \lambda_+&:=\frac{1+v}{2d(1-v)},\\
 U_-(2L+y)&=1-s\,\mathbb E_-
                       \frac{X(y)}{1+\lambda_-X(y)},&
 \lambda_-&:=\frac{1-\beta v}{2d(1+\beta v)} .
\end{aligned}
\end{equation}
The probabilities are obtained by weighting \(\nu_0\) by
\((1+\beta v)/(1-v)\) and its reciprocal and normalising.  The two
slopes at the origins follow from \eqref{model17:greenshift}.  Both
parameters lie in \([0,K]\), where for the rest of this appendix
\[
 K:=\frac{\coth(2L/d)}{2d}\le\frac{1}{4L}+\frac{L}{3d^2}<\frac1{16}.
\]
The first inequality follows by comparing the power series after
multiplication by \(\sinh(2L/d)\).  Put \(b:=\ell'\),
\(\gamma:=b'(0)/b(0)^2\) and \(\theta:=b''(0)/b(0)^3\).
The second derivatives in \eqref{model17:greenshift} now give
\[
 \mathbb E_+\lambda_+=\gamma/2<.033,\qquad
 \mathbb E_-\lambda_-=(s+(1-s)\gamma)/2<.0411.
\]

Here are the real bounds used in these inequalities and in the
interpolation.  They apply to both \(\ell\) and its corrected centre
\(E\), with the corresponding parameters in each case.  We have
\[
 \begin{gathered}
 4.00999<L<4.23801,\quad .0144<s<.01814,\quad
 .37789<c<.40101,\quad \beta>.938,\\
 2.19<b<3.13,\qquad 0<b'<.97,\qquad |b''|<.66\quad(0\le z\le1),\\
 b<2.65\quad(0\le z\le c).
 \end{gathered}
\]
In fact, in the coordinate \(x=z/c-1\) the positive square root
\(f_q:=(\beta/q')^{1/2}\) satisfies \(f_q''=Qf_q\),
\(f_q(0)=1\), \(f_q'(0)=-\beta m\).
The real bounds in Section~\ref{model17:complex} and
\eqref{model17:reconstruct}, namely \(m<.02971,\ |Q|<.001081,\
|f_q|<1.083\), give \(|f_q''|<.001171\),
\(f_q(-1)<1.033\) and \(-f_q'(-1)<\beta m+.001171\).
Use \(cb=q'\), \(0<q'<1.18,\ 0<q''/q'<.116,\
|q'''/q'|\le2|Q|+\tfrac32(.116)^2<.030\) to obtain the
displayed bounds.  In particular
\[
 0<\gamma=-2f_q(-1)f_q'(-1)/\beta
       <2(1.033)(.02971+.001171/.938)<.064 .
\]
In particular \((s+(1-s)\gamma)/2<.01814/2+.032=.04107\).
Let \(u_j:=U_+(4jL)\) and let \(u_j^{(k)}\) denote the \(k\)-th
\(y\)-derivative there.  Use the same notation with a star for the
data obtained by starting with \(s_*E^{-1}\) near zero and composing
\(2j\) times with \(G_*=\exp(-E)\).  In either case
\[
 .043<u_1<.10,\qquad u_2<.188,\qquad u_3<.265,\qquad
 G(u_1),G(u_2)<.912 .
\]
For the first pair use \(.913+.938(1.49)<\ell(1)<3.13\), since
\(q'(x)\ge\beta\) for \(x\ge0\) in this interval.
For the others use \(G^{\circ2}(t)\le\exp(-2.19\exp(-2.65t))\)
for \(0\le t\le c\), and \(u_2\ge u_1\) by monotonicity of
\(G^{\circ2}\).

\subsubsection*{Interpolation on the positive side}

Change variable to
\[
 u:=\frac{\sqrt{1+X(y)/16}-1}{\sqrt{1+X(y)/16}+1},
 \qquad X(y)=\frac{64u}{(1-u)^2},\qquad
 \mathcal P(u):=(1/u-u)U_+(y(u)).
\]
The singularity at \(0\) is removable.  Given \(\lambda_+\), choose
either of the conjugate unit numbers \(T\) with
\(\Re T=1-32\lambda_+\) with equal probability.  Formula
\eqref{model17:greenkernels} becomes
\begin{equation}\label{model17:greenpoisson}
 \mathcal P(u)=64U_+'(0)\,\mathbb E\left(\frac{2}{1-Tu}-1\right).
\end{equation}
Take the four nodes \(\xi_j:=u(4jL_*)\), \(0\le j\le3\), with
multiplicities \(3,4,2,1\), respectively.  All Taylor data below are
coefficients, so that the derivatives are divided by the corresponding
factorials.  The centre data at \(\xi_j\) are the coefficients of
\[
 (1/u-u)\,G_*^{\circ 2j}
      \big(s_* E^{-1}(y(u)-4jL_*)\big)
\]
through order one less than the multiplicity.  Only the germ of
\(E^{-1}\) at zero is used.

\begin{lemma}\label{model17:greenjets}
The differences between the centre data and the Taylor coefficients
of \(\mathcal P\) at the same four nodes have the following absolute
bounds in units of \(10^{-9}\).
\[
\begin{array}{c|rrrr}
 j & 0 & 1 & 2 & 3\\ \hline
 0 & .019 & .292 & 6.2 & \\
 1 & .0195 & .489 & 13.3 &219\\
 2 & .087 &1.83&&\\
 3 & .208&&&
\end{array}
\]
\end{lemma}

\begin{proof}
We give the scalar calculations behind the rational tests in
\path{model491/direct/check_hermite.py}, function
\texttt{verify(True)}.  Write \(\Delta\) for the difference
from the centre, measuring absolute errors, including errors of
logarithms, in units of \(10^{-9}\).  Lemma~\ref{model17:solution}
and \eqref{model17:complexL}, \eqref{model17:complexrealjets}
give the respective bounds
\[
\begin{aligned}
 |\Delta L|&<.0219,\qquad |\Delta s|<.022(.01814),\\
 \sup_{[0,1]}(|\Delta\ell|,|\Delta b|,|\Delta b'|,|\Delta b''|)
   &\le(.027,.053,.088,.079),\\
 (|\Delta b(0)|,|\Delta b'(0)|,|\Delta b''(0)|)
   &\le(.030,.063,.060).
\end{aligned}
\]
For a product, sum the error of each factor multiplied by the common
upper bounds for the other factors.  For a logarithm divide the
absolute error by the common lower bound.  For the exponentials in
the scalar tests, bound \(e^t\), \(0\le t\le5\), by the sum through
degree \(39\) with remainder between \(0\) and \(2t^{40}/40!\).

At zero, series reversion in \eqref{model17:greenshift} gives
\[
 \frac{64s}{b(0)}
 \left(1,\ 2-32\gamma,\
 2-128\gamma+4096\left(\frac{3\gamma^2-\theta}{6}
                          +\frac{1}{12d^2}\right)\right).
\]
The bounds for \(|\Delta\gamma|,|\Delta\theta|\) are
\[
 \frac{.063}{2.19^2}+\frac{2(.066)(.030)}{2.19},\qquad
 \frac{.060}{2.19^3}+\frac{3(.66)(.030)}{2.19^4}.
\]
For the first of these use the larger denominator when subtracting
numerators and \(1-t^2\le2(1-t)\) for \(0\le t\le1\) for the ratio.
The common prefactor is below \(.531\), its logarithmic error is at
most \(.0219+.030/2.19\), and the exact entries in parentheses have
modulus at most \(2\) by \eqref{model17:greenpoisson}.  A logarithmic
error \(r\) bounds the relative error by \(r/(1-10^{-9}r)\) in our
units.  Substitution gives the first row.

At the other nodes first compare data at their respective real
arguments.  Put \(V_-(y):=G(U_+(y))\).  At \(0\) the derivatives of
\(V_-\), obtained from \eqref{model17:greenshift}, satisfy
\[
 \begin{aligned}
 V_-(0)&=1,\qquad V_-'(0)=-s,\qquad V_-''(0)=s^2+s(1-s)\gamma,\\
 -V_-'''(0)&=s^3+3s^2(1-s)\gamma
        +s(1-s)(3\gamma^2-(1+s)\theta).
 \end{aligned}
\]
Now \(U_+(4L+y)=G(V_-(y))\), so with \(b,b',b''\) on the
right evaluated at \(1\),
\[
\begin{aligned}
 u_1'&=u_1 s b,\qquad
 u_1''=u_1\big((b^2-b')s^2-bV_-''(0)\big),\\
 u_1'''&=u_1\big((b^3-3bb'+b'')s^3
       -3(b^2-b')sV_-''(0)-bV_-'''(0)\big).
\end{aligned}
\]
The same formulae apply to the centre.  In estimating \(V_-''(0)\)
use \((2(.01814)+.066)|\Delta s|+.01814|\Delta\gamma|\) for its
error.  For \(V_-'''(0)\) keep the cancellation
\[
 3\gamma^2-(1+s)\theta
 =\tfrac32(1-s)\gamma^2+2(1+s)Q(-1)f_q(-1)^4/\beta^2 ,
\]
which follows by differentiating \(q'=\beta/f_q^2\).
Use \(|\Delta\beta|<.0255/64,\ |\Delta Q|\le.030(.0255)\).
Twice integrating the equation for \(f_q\) on \([-1,0]\) yields
\[
 |\Delta f_q(-1)|\le
 \frac{(.12+.03/64+.030(1.047)/2)(.0255)}{1-.0011/2}<.0035 .
\]
For the cubic term one can take \(|b''|<.081\) by
\(|E'''|<.080\) and the real error bound.  Apply the product rule
above to the displayed formulae, using \(|\Delta u_1|\le.10(.027)\).

For \(u_2,u_3\) each application of \(G\) costs at most \(.027\)
in logarithmic error plus the input error times \(2.65\) for
\(u_1,u_2\) and \(3.13\) for their images.  For the remaining derivative
use
\[
 u_2'=u_2\, b(G(u_1))G(u_1)b(u_1)u_1'.
\]
Sum the five logarithmic errors, allowing \(.053+.97|\Delta z|\)
for the absolute error in \(b(z)\).
The true function \(U_+\) is increasing and concave on the positive
axis by \eqref{model17:greenkernels}.  Thus \(u_2'\le u_1'\le
.10(.01814)(3.13)\), which converts the logarithmic error into an
absolute one.

To move the true arguments to \(4jL_*\), add \(4j(.0219)\)
times the next derivative bound to each error.  Bounds for the first
four derivatives of \(U_+\) on the positive axis are \(.01814/2.19\)
times the following entries evaluated at \(K=1/16\) and \(d=128\).
\[
 1,\quad d^{-1}+2K,\quad
 \tfrac32d^{-2}+6K/d+6K^2,\quad
 3d^{-3}+18K/d^2+36K^2/d+24K^3 .
\]
These follow by differentiating \eqref{model17:greenkernels}, using
\(X'=1-X^2/(4d^2)\) and \(0\le X<2d\).
Finally use \(v-v^3/(12d^2)\le X(v)\le v\) for \(v\ge0\)
to enclose the three nonzero nodes in
\((.171,.180),(.266,.279),(.330,.346)\).
At each node multiply the series in \(y-4jL_*\) by
\(g(u):=1/u-u\) after substituting the Taylor series of \(y(u)-4jL_*\).
For reproducibility,
\[
 y'=\frac{64(1+u)}{(1-u)^3(1-X^2/(4d^2))},\qquad
 \frac{y''}{y'}=\frac1{1+u}+\frac3{1-u}+\frac{X y'}{2d^2}.
\]
For the cubic coefficient at \(\xi_1\) set \(J_y:=y''/y'\).
The four weights of the successive \(y\)-derivatives of orders
\(0,1,2,3\) are
\[
 -u^{-4},\quad
 y'\left(u^{-3}+\frac{g'J_y}{2}
               +\frac{g(J_y^2+J_y')}{6}\right),\quad
 \frac{(y')^2}{2}(g'+gJ_y),\quad \frac{g(y')^3}{6}.
\]
Here \(J_y>4,\ J_y'>0,\ u^{-3}>|g'|J_y/2,\ |g'|>gJ_y\)
on the stated node interval.  Use the lower bound \(4\) for \(J_y\)
in the two subtractive terms when bounding the absolute weights.
The sum of the four weighted errors is less than \(219\).
The corresponding products through order two give the other
entries in the table.
\end{proof}

Write \(m_j\) for the four multiplicities and set
\[
 D_H(u):=\prod_j(1-\xi_j u)^{m_j},\qquad
 B_H(u):=\prod_j\left(\frac{u-\xi_j}{1-\xi_j u}\right)^{m_j},
 \qquad R_i(u):=\prod_{j\ne i}(u-\xi_j)^{m_j}.
\]
Let \(N_H\) be the sum over \(i\) of \(R_i\) times the Taylor
polynomial through degree \(m_i-1\) at \(\xi_i\) of \(D_H/R_i\)
multiplied by the centre data there, truncating the product to the
same order.  This has degree at most \(9\) and \(D_H\) has degree \(7\).
The approximation to \(U_+\) is
\[
 \widehat U(y):=\frac{u}{1-u^2}\frac{N_H(u)}{D_H(u)} .
\]

\begin{lemma}\label{model17:greenpositive}
On \(0\le\Re y\le17.02,\ |\Im y|\le3.142\) one has
\[
 |\widehat U-U_+|\le23535\cdot10^{-12}|\widehat U|,\qquad
 |\widehat U'-U_+'|\le158643\cdot10^{-12}|\widehat U'|.
\]
The smaller multipliers specified below apply on the corresponding
subsets of this rectangle.
\end{lemma}

\begin{proof}
For exact data let \(\mathcal A\) be the rational interpolant of
\(\mathcal P\) with denominator \(D_H\).  Then
\[
 \mathcal P-\mathcal A=
 128U_+'(0)B_H(u)\,
 \mathbb E\left[\frac{1}{1-Tu}
      \prod_j\left(\frac{T-\xi_j}{1-T\xi_j}\right)^{m_j}\right].
\]
Indeed, for \(D_H(u)/(1-Tu)\) multiply the polynomial interpolation
error by \(1-Tu\).  The result has degree at most \(10\) and the
prescribed ten zeros with multiplicities.  Evaluation at \(1/T\)
gives the factor displayed above.  The constant in
\eqref{model17:greenpoisson} is interpolated exactly.
The product inside the expectation has modulus one.  Thus at
\(|u|\le r<1\) the factor multiplying \(B_H\) and its derivative
have bounds \(1.2/(1-r)\) and \(1.2/(1-r)^2\), respectively.

The formula for the hyperbolic tangent gives
\(0\le\Re X\le17.02\sec^2(3.142/256)<17.03\).
For \(|\Im y|\le3.142,1.5,.651\), bounds for \(|\Im X|\) are,
respectively, \(H=3.143,1.51,.66\).
The square root in the definition of \(u\) has real part between
\(1\) and \(1.443\) and imaginary part of modulus below \(.099\).
It follows that \(\Re u\ge0,\ |u|<.19,\ |\Im u|<.05\), using also
\(|du/dX|\le1/64\).  Taking imaginary parts in the inverse formula gives
\[
 |\Im u|\le H\,\frac{|1-u|^4}{64(1-|u|^2)}.
\]
Since \(.34<64U_+'(0)<.60\), the real part in
\eqref{model17:greenpoisson} is at least \(.34(1-r)/(1+r)\).
For the derivative divide out the common factor
\((1+u^2)(1-u^2)^{-2}\,du/dy\).  Pairing conjugates, we get
\[
 \mathcal P+\frac{u(1-u^2)}{1+u^2}\mathcal P'
 =64U_+'(0)\frac{(1-u^2)^3}{1+u^2}
       \mathbb E(1-2u\Re T+u^2)^{-2}.
\]
Inside the inverse square the real part exceeds \(.8^2-.0032\)
and the imaginary part has modulus at most \(2(1.2)(.05)\).
Thus the real part of each inverse square exceeds \(.92\) times
its modulus.  The modulus of the displayed expression is at least
\(.34(.92)(1-r)^3/((1+r)(1+r^2))\).

Here is the finite test for the relative errors.  It uses the
multiplicities and errors of Lemma~\ref{model17:greenjets} with
\(219\) increased to \(417\).  Subdivide \(4\le L_*\le4.24\)
into eight equal intervals.  Enclose each \(\xi_i\) by substituting
\(v-v^3/(12\cdot128^2)\) and \(v\) for \(X(v)\) at the lower and
upper endpoints of \(v=4iL_*\), respectively.
For each \(H\) and \(0\le n<76\), put
\(l=n/400,\ t=(n+1)/400\).
On \(l\le\Re u\le t\) take
\[
 h_n:=\frac{H((1-l)^2+.0032)^2}{64(1-t^2-.0032)},\qquad
 r:=\sqrt{t^2+h_n^2}<.20.
\]
For each factor store bounds for absolute value and absolute
derivative.  Multiply these pairs by the product rule and add them
componentwise.  For \(\xi_i\in[A_i,B_i]\) the pairs for \(u-\xi_i\)
and \((1-\xi_i u)^{-1}\) are
\[
 \left(\sqrt{\max(|l-B_i|,|t-A_i|)^2+h_n^2},1\right),
 \qquad \left((1-B_i t)^{-1},B_i(1-B_i t)^{-2}\right).
\]
Apply these rules to the exact remainder and add the contributions
of the data errors by the same formula as for \(N_H/D_H\).
For the Taylor coefficients of \(D_H/R_i\) bound its constant
by the product of the numerator bounds at the node divided by
the minimum separations with multiplicity.  The coefficients
of its logarithmic derivative of order \(k-1\) are
\[
 -\sum_jm_j\left(\frac{\xi_j}{1-\xi_i\xi_j}\right)^k+
 \sum_{j\ne i}m_j\left(\frac{-1}{\xi_i-\xi_j}\right)^k .
\]
Take the modulus after interval summation.  If these bounds are
\(a_k\), multiply the constant bound by the coefficients obtained
from \(p_0=1,\ np_n=\sum_{k=1}^n a_kp_{n-k}\).
These bounds follow by differentiating \(D_H/R_i\).

If the resulting absolute errors for the rational interpolant and
its derivative are \(v,w\), divide \(v\) and
\(v+wr(1+r^2)/(1-r^2)\) by the respective lower bounds above.
The first comparison also covers the common zero at \(u=0\).
Each quotient \(\delta\) uses the true denominator, so the factor
for the computed value is \(\delta/(1-\delta)\).
The test in \path{model491/moment/frozen_replay.py} uses rational
arithmetic and outward rounding on the mesh \(10^{-32}\).
For each column it takes the maximum over the eight intervals
and all columns to its right, including itself.  For every integer
\(M\) in \path{r4wide/model491/green_errors.inc} it tests
\[
 0\le\delta<1,\qquad
 \frac{\delta}{1-\delta}< M\,10^{-12}(1-10^{-12}).
\]
The first-column pairs in the three rows are
\((23535,158643),(6309,64520),(5573,58250)\).
In particular column \(52\), numbered from zero, in the second
row uses \((1541,33129)\).
The selection uses \(3.142,1.5,.65\) for the height and a lower
bound for \(\Re u\) for the column.  Indeed
\(\Re X(y)\ge X(\Re y)\), and for \(w=\sqrt{1+X/16}\) one has
\(\Re(1-2/(1+w))\ge1-2/(1+\Re w)\).
Thus we may use the lower real endpoint \(v\) of \(y\) and the
lower bound \(v-v^3/(12\cdot128^2)\) for \(X(v)\).
This proves the asserted estimates and the validity of the table.
The constant factors \(1.41\cdot10^{-7},8.71\cdot10^{-7}\)
used for single degrees dominate the same quotients.
\end{proof}

\subsubsection*{Dependence on the parameter}

In both versions of \texttt{green\_coeff.hpp} the interpolation is
performed with interval Taylor coefficients of orders \(0\) through
\(6\) in \(\tau\).  To check the input, the coefficient of \(x^k\)
in \(T_n(x)\), for \(l=(n-k)/2\) a nonnegative integer, is
\[
 (-1)^l\sum_{j=l}^{\lfloor n/2\rfloor}\binom n{2j}\binom jl .
\]
All other coefficients vanish.  This follows by expanding
\(\Re((x+i\sqrt{1-x^2})^n)\).
The test in \path{model491/moment/green_coeff_exact.py}
applies this formula to the binary coefficients of
\texttt{curve.json} in \(2\tau-1\), multiplying the coefficient
of spatial degree \(k\) in the derivative by \((5/8)^k\).
It checks all \(24\cdot16\) intervals in
\texttt{green\_data.inc} against the resulting rationals,
requiring equal or consecutive binary endpoints.
The correction to \(E\) then fixes \(E(0)=0,\ E(c_*)=-\log c_*\)
and \(c_*E'(c_*)=\beta_*\).

The parameter intervals are split with successive right endpoints
given by the smaller of the final endpoint and the rounded sum of
the left endpoint and \(1/128\).  Use Taylor coefficients through
order five at a point of each interval and order six over the
whole interval, and take the hull over the pieces.  Taylor's theorem
applies componentwise.  The recurrences for square root, logarithm
and exponential follow by equating coefficients in
\(f^2=a,\ af'=a'\) and \(f'=a'f\), respectively.
For \(X(y)\) use
\(y(\sinh v/v)/\cosh v\), \(v=y\tau/256\).
With \(y=4jL_*\), the coefficient sum of \(|L_*|\) at
\(|2\tau-1|\le1.02\) is below \(4.5\), so \(|v|<.22\) on every
complex parameter disc of radius \(.01\) about \([0,1]\).
Taking both even series through degree \(36\) gives, by Cauchy's
inequality, a bound
\(2(.22)^{38}100^6/38!<10^{-56}\) for each omitted Taylor coefficient
through order six, covered by \(10^{-30}\).
In pointwise evaluation on the positive rectangle \(|v|<.068\),
so degree \(12\) suffices with remainder \(2(.068)^{14}/14!<10^{-23}\).
The derivative uses \(X'=1-X^2/(4d^2)\).
The code adds the respective errors before division.
More explicitly, Horner evaluation gives \(N_H,D_H\) and their
first derivatives in \(u\), so the derivative returned before
enlargement is
\[
 \widehat U'(y)=
 \frac{(1-u)^3X'(y)}{64(1+u)}
 \frac{N_H+uN_H'-\widehat U((1-u^2)D_H'-2uD_H)}
      {(1-u^2)D_H}.
\]
This formula also applies at the origin.  The two roundings in
\(M\cdot10^{-12}\) cost less than the relative margin \(10^{-12}\)
in the table test.  The subsequent product with the computed
modulus bound is rounded upwards.  In the fixed version the test
for a binary multiplier \(a\) is
\(a(1-2^{-53})>\delta/(1-\delta)\), allowing for the last product.
The upper bound for the modulus includes at least \(2^{-505}\)
from the additive enlargement of its square, so these products
remain in the normal range.
Finally the bounds for \(L,c,h\) in Section~\ref{model17:complex}
are covered by the inflations \(2.2\cdot10^{-11},1.54\cdot10^{-12},
2.71\cdot10^{-12}\).  For \(h\) one can use directly
\(|\ell(1)-E(1)|<27\cdot10^{-12}\) and both exponentials below
\(.10\).  All elementary interval operations here and below use
the enclosures of Section~\ref{high17:arith}.

\subsection{The negative side and local inversion}

\begin{lemma}\label{model17:greenlocal}
For \(|\Im y|\le3.142\) the following equations determine the indicated
branches by continuation from real arguments.
\[
\begin{array}{ll}
 \ell(U_-(y))=-\operatorname{Log}U_+(y+2L),
                       &-.001\le\Re y\le8.51,\\
 \ell(U_+(y))=-\operatorname{Log}U_-(y+2L),
                       &-2L-.001\le\Re y\le.001 .
\end{array}
\]
In the first equation \(U_-(y)\in[.982,1.264]+i[-.179,.179]\).
In the second, \(|U_+(y)|<.118\), improving to \(.075\) for
\(\Re y\ge-6.001\).
\end{lemma}

\begin{proof}
Enlarge \(.001,8.51,\allowbreak3.142,6.001\)
to \(.0011,8.511,3.1421,6.0011\), respectively, to include rounding
at the cutoffs.  In the first equation \(v=y+2L\) satisfies
\(8<\Re v<17\).  Thus \(7.99<\Re X(v)<17.03,\ |\Im X(v)|<3.143\)
and \(|X'(v)|<1.005\) by \(\sec^2(3.1421/256)<1.000151\).
Writing \(Z=x+it\), \(x\ge0\), and \(0\le\lambda\le K\), we have
\[
 \frac{x}{1+\lambda x}\le\Re\frac Z{1+\lambda Z}
       \le x+\lambda t^2,\qquad
 \left|\Im\frac Z{1+\lambda Z}\right|\le |t| .
\]
Apply \eqref{model17:greenkernels} to obtain
\[
 .022<\Re U_+(v)<.152,\qquad |\Im U_+(v)|<.027,\qquad
 |U_+'(v)|<.0085 .
\]
In the second kernel write \(X(y-2L)=-r+it\).
Then \(-.492<r<8.479,\ |t|<3.143\) and
\[
 Kr\le1.000151(1/2+2L^2/(3d^2)+.0011/16)<.501 .
\]
For \(r\ge0\) the real part of \(Z/(1+\lambda Z)\), \(Z=-r+it\),
lies between \(-r/(1-\lambda r)\) and \(\lambda t^2\), since it
decreases with \(r\) when \(1-\lambda r>|\lambda t|\).
The imaginary part is bounded in modulus by \(|t|/(1-\lambda r)^2\).
On \(0\le w\le.501\), the secant bounds for \((1-w)^{-1}\)
and \((1-w)^{-2}\) are \(1+w/.499\) and
\(1+1.499w/.499^2\).  With \(w=\lambda_-r\) this gives
\[
\begin{aligned}
 1-.01814(3.143)^2/16
   &\le\Re U_-(y)\le
   1+.01814(8.479)(1+.0411(8.479)/.499),\\
 |\Im U_-(y)|&\le.01814(3.143)(1+1.499(.0411)(8.479)/.499^2).
\end{aligned}
\]
For \(r<0\) use the first kernel inequality to obtain the lower bound
\(1-.01814(.492+.0411(3.143)^2)\), with upper bound \(1\) and
imaginary part of modulus at most \(.01814(3.143)\).
They give the asserted rectangle.

For the second equation apply the same secant bound with
\(\mathbb E_+\lambda_+<.033\) to \(X(y)\).  This gives
\[
 |U_+(y)|\le\frac{.01814}{2.19}
       \sqrt{8.479^2+3.143^2}\,(1+.033(8.479)/.499)<.118 .
\]
The smaller domain allows \(6.003\) and \(1-6.003/16\) in place of
\(8.479\) and \(.499\), giving \(.075\).
Both images lie in the analyticity domains of Section~\ref{model17:complex},
and both arguments of the logarithm have positive real part.
Now \eqref{model17:greenshift} and the identity theorem give the
equations throughout the rectangles.
\end{proof}

To solve either equation \(\ell(z)=-\operatorname{Log}A\), start
with its enclosing rectangle \(B\), using the circumscribed square
for a disc.  Write \(\mathcal R(e):=[-e,e]+i[-e,e]\).
Let \(e_0,e_1\) bound \(|\ell-E|,|\ell'-E'|\) at the true
preimage.  The initial pairs in units of \(10^{-12}\) are
\((294,5760),(4.79,63.8),(12,102)\), respectively, for the rectangle
at \(1\), the smaller disc at \(0\), and the larger disc there.
Enclose \(E'(B)\) by interval evaluation intersected with
\([2,3.6]+i[-.4,.4]\), calling the result \(D_B\).
Indeed on the first rectangle \(|z-1|<.32,\ \Re(z-1)>-.019\)
and on the two squares \(|z|<.167\).
Expand at \(1\) or \(0\), using \(2.19<E'<3.13,\ 0<E''<.97\)
at the expansion point and \(|E'''|<.080\) on \(|z|\le1.44\).
For the latter bound take the sums \(B_j\) of the absolute values of
the Chebyshev coefficients for \(b_j\) in \eqref{model17:central}.
The quadratic correction drops out, so the bound follows from
\[
 \sum_{j=2}^{21}j(j-1)B_j(5/8)^j1.44^{j-2}<.080,
\]
as tested in \texttt{audit\_base} in \path{model491/moment/frozen_replay.py}.
For any centre \(w\in B\), integrate \(E'\) along the line segment
from \(w\) to the preimage.  Its mean lies in \(D_B\) by convexity,
so each of the at most six intersections
\[
 B\ \longleftarrow\ B\cap
 \left(w+\frac{-\operatorname{Log}A-E(w)+\mathcal R(e_0)}{D_B}\right)
\]
retains the true solution.  After recomputing \(D_B\) the derivative
is in \(-A'/(A(D_B+\mathcal R(e_1)))\).
On containment in a disc about \(1\) of radius
\(.06,.08,.10,.15,.20\) the corresponding smaller pairs, in the
same units, are
\[
 (32.1,63.1),\ (33.3,68.5),\ (35.1,82.1),\
 (41.1,197),\ (61.1,694).
\]
About \(0\), for radii \(.06,.075,.10\), take
\((32.1,63.1),(4.79,63.8),(7.86,78.6)\).
There one may also replace \(e_0\) by the smaller of itself and
\(e_1\sup_B|z|\), by integration from \(0\) in the applicable disc.
The polynomial intervals use the whole box, while these error
estimates apply at the true point.

For successors it is useful to invert directly in the coordinate
\(z=U_+(y)/s\).  On \(|\Re y|\le5,\ |\Im y|\le3.142\) this is the
unique solution of \(\ell(z)=y\) in \(|z-c|\le10.8c\).
Indeed the inverse representation of Section~\ref{model17:complex}
at \(x=z/c-1\) has the form
\[
 \beta x=Y\mathbb E(1+\lambda Y)^{-1},\qquad
 Y=2d\tanh((y-a)/(2d)),\qquad
 0\le\lambda\le.0605,\quad\mathbb E\lambda<.03 .
\]
Here \(|y-a|<6.76\) and \(|Y|<6.77\), by integration along a
radius, so
\[
 |x|\le\frac{6.77}{.938}
       \left(1+\frac{.03(6.77)}{1-.0605(6.77)}\right)<10.8.
\]
The univalence of \(q\) on this disc fixes the solution.
The expression agrees near zero with \eqref{model17:greenshift},
and hence throughout the rectangle by continuation.

For \(|y|\le.57\) the estimate \(|X(y)|\le1.000006|y|\) follows
by integrating \(X'\).  Thus
\[
 |z|\le
 \frac{1.000006|y|}{2(1-.064(1.000006)|y|)}
 <\begin{cases}.077&(|y|\le.15),\\ .296&(|y|\le.57).\end{cases}
\]
Starting with the corresponding square, intersect at most nine times
with \(y/\int_0^1\ell'(tz)\,dt\), then use \(z'=1/\ell'(z)\).
Both denominators use \(E'\) with errors \(9.81\cdot10^{-10}\)
and \(6.41\cdot10^{-8}\) in the two cases.  The integral
divides the coefficient of degree \(j\) by \(j+1\).
These errors cover the \(.08\) and \(.30\) neighbourhood bounds in
Section~\ref{model17:complex}.  At \(y=0\) the value is exactly zero.

For the rest of the rectangle a candidate point \(w\) is tested
against the \(22\) radii about \(c\) in Section~\ref{model17:complex}.
For a row \((r,e_0,e_1)\), choose a lower bound \(m_0\ge1.5\)
for \(\Re E'(w)\), and round upwards to obtain
\[
 \rho_0:=\frac{\sup|y-E(w)|+e_0}{m_0-.1}.
\]
Require \(\rho_0\le.25\) and \(\sup|w-c|+\rho_0<r\).
Since \(r\le1.03\), we have \(|z|<1.44\) on the test disc.
There \(|E''|\le.103/.376^2<.73\) by the bound on \(q_*''\),
and \(|E''-E''(0)|<.099\) by the absolute coefficient sum
in \path{model491/direct/check_koebe.py}.  For
\(|\delta|=\rho_0\),
\[
 |\ell(w+\delta)-y-E'(w)\delta|
 \le(m_0-.1+.365\rho_0)\rho_0<m_0\rho_0 .
\]
Rouch\'e's theorem and uniqueness put \(z=w+\delta\) in this disc.
Twice intersect the initial square for \(\delta\) with the first
of the following enclosures, then apply the second.
\[
 \delta\in\frac{y-E(w)+\mathcal R(e_0)}
   {E'(w)+E''(0)\delta/2+\mathcal R(.05\rho_0)},\qquad
 z'\in\frac1{E'(w)+E''(0)\delta+\mathcal R(.10\rho_0+e_1)} .
\]
These follow by integration along the segment, using the
\(.099\) bound.  All interval reciprocals in these inversions
require a positive real part and use
\((u+iv)^{-1}=(1-iv/u)/(u+v^2/u)\).

If a candidate fails the disc tests, use
Lemma~\ref{model17:greenpositive} or the second part of
Lemma~\ref{model17:greenlocal} according to the sign of \(\Re y\),
then divide both outputs by \(s\).  Split a box crossing the imaginary
axis there and take the hull.  This also gives the unscaled
evaluation of \(U_+,U_+'\) outside the direct inversion rectangle
whenever the respective input tests hold.  In
\path{model491/moment/frozen_replay.py} the \(22\) rows, the
eight smaller discs, the three initial pairs and the two squares
near zero are checked against the rational bounds above.
For every strict radius test the predecessor of the binary cutoff
must lie below its exact decimal value, and the binary error
allowances must exceed the stated analytic estimates.

\subsection{The successor near its fixed point}

To follow many iterates we work with \(z=x/s\).  A successor then
sends \(z\) to \(z^+=I(z^{1/d})/s\).  At its fixed point \(c\)
we choose the fractional linear coordinate
\[
 k:=\frac{\beta(1/2-m)}{1+\beta},\qquad
 t:=\frac{c-z}{c+k(z-c)},\qquad
 u:=\frac{t}{1-(1/2-k)t}=\frac{2(c-z)}{c+z}.
\]
Here \(u\) is the symmetric coordinate for the successor.  It satisfies
\(-\operatorname{Log}z-a=2\operatorname{arctanh}(u/2)\) near \(c\).
Define
\[
 w(u):=\frac1{sc} I\left(c^{1/d}
                 \left(\frac{1-u/2}{1+u/2}\right)^{1/d}\right)-1,
 \qquad
 \mathcal H(u):=\frac1u\left(\frac1u+m-\frac1{\beta w(u)}\right).
\]
Near zero \(q(w(u))=2\operatorname{arctanh}(u/2)\) by
\eqref{model17:greenshift}.  Since \(1-z^+/c=-w(u)\) and
\(k/\beta+m=1/2-k\), elementary substitution gives
\begin{equation}\label{model17:greentail}
 t^+=-\frac{t}{\beta(1-t^2\rho(t))},\qquad
 \rho(t):=\frac{\mathcal H(u)}{1-(1/2-k)t}.
\end{equation}
In particular this choice of \(k\) cancels the quadratic term.

\begin{lemma}\label{model17:greenmeasure}
There is a positive measure \(\sigma\) carried by
\([-.500001,.500001]\) such that
\[
 \mathcal H(u)=\int\frac{d\sigma(v)}{1-vu},\qquad
 .0833<\sigma(\mathbb R)=\frac1{12}+\frac{Q(0)}{3\beta^2}<.0838 .
\]
\end{lemma}

\begin{proof}
The fractional linear expression inside the root defining \(w\)
maps the upper half-plane into the lower half-plane.  The principal
root preserves the latter, and \(I\) is anti-Pick.  Hence both \(w\)
and \(-1/(\beta w)\) are Pick functions.  The function \(w\) is
real analytic and strictly increasing on
\[
 -2\frac{1-e^{-4L-a}}{1+e^{-4L-a}}<u<2
\]
because the argument of \(I\) is then between \(0\) and
\(\beta^{-2}\).  Its only zero there is \(0\).  Inverting
\[
 q(y/\beta)=y+my^2+
        \left(m^2-\frac{Q(0)}{3\beta^2}\right)y^3+O(y^4)
\]
gives
\[
 -\frac1{\beta w(u)}=-\frac1u-m+
       \left(\frac1{12}+\frac{Q(0)}{3\beta^2}\right)u+O(u^2).
\]
Remove the atom at zero from the Herglotz representation of this
function.  The remaining measure is supported outside the displayed
real interval, by the same boundary argument as in
\eqref{model17:kernel}.  After subtraction of the constant and
division by \(u\), each kernel with parameter \(b\ne0\) becomes
\(b^{-2}/(1-u/b)\), and the linear part contributes mass at zero.
Use \(e^{-4L-a}<10^{-7}\) for the support and
\(-.00003<Q(0)<.0011,\ \beta>.938\) for the mass.
\end{proof}

It follows that
\[
 \rho(t)=\int\frac{d\sigma(v)}{1-(v+1/2-k)t},\qquad
 |v+1/2-k|<.78
\]
since \(.227<k<.25\).  We next estimate the change in the
coefficients of \(\mathcal H\) when \(q,\beta,m\) are replaced by
their centre values.  Define the centre germ by inverting \(q_*\)
in \(q_*(w_*(u))=2\operatorname{arctanh}(u/2)\) and using the
same formula for \(\mathcal H_*\).  Only the true \(\mathcal H\)
requires a positive measure.

The following two columns give the bounds used by the respective
implementations.  The first column uses \(D<3\cdot10^{-10}\) and
the second uses \(D<2.55\cdot10^{-11}\), both consequences of
Lemma~\ref{model17:solution}.  All errors here are in ordinary units.
\[
\begin{array}{c|cc}
 &\texttt{r4fixed}&\texttt{r4wide}\\ \hline
 |L-L_*|&3\cdot10^{-10}&2.19\cdot10^{-11}\\
 \delta_\beta\ \text{for }|\beta-\beta_*|
   &4.7\cdot10^{-12}&3.43\cdot10^{-13}\\
 \delta_m\ \text{for }|m-m_*|
   &3.6\cdot10^{-11}&3.06\cdot10^{-12}\\
 \delta_Q\ \text{for }\sup_J|Q-Q_*|
   &9\cdot10^{-12}&7.65\cdot10^{-13}\\
 |k-k_*|&1.88\cdot10^{-11}&1.58\cdot10^{-12}
\end{array}
\]
Indeed \( |\beta-\beta_*|\le2|L-L_*|/d\), the next two
rows follow from \eqref{model17:distance}, and
\[
 |k-k_*|\le\delta_m/2+\delta_\beta/(2(1+.938)^2).
\]

For \(0\le b\le2.75\) use the three-circles estimate of
Section~\ref{model17:complex} in the form
\[
 \eta(b):=\frac{\operatorname{arsinh}(b/\sqrt{1.7})}{\log12},
 \qquad M(b):=.0011^{1-\eta(b)} .2^{\eta(b)},\qquad
 A(b):=\delta_Q^{1-\eta(b)} .4^{\eta(b)} .
\]
On \(|x|\le b\) both functions \(Q,Q_*\)
are bounded by \(M(b)\) in modulus, and their difference is bounded by
\(A(b)\).  Indeed the ellipse over \([-1,1.7]\) with parameter
\(e^\alpha\) has boundary at distance at least
\(\sqrt{1.7}\sinh\alpha\) from zero, by completing the square in
\[
 (.35+1.35\cosh\alpha\cos\theta)^2+
                (1.35\sinh\alpha\sin\theta)^2 .
\]

Let \(Y,Z\) be the solutions of \(f''=Qf\) with data
\((1,0),(0,1)\) at zero.  Their Wronskian is one and
\(q'=\beta/(Y-\beta mZ)^2\).  Consequently
\[
 C_q(x):=\frac1x-\frac{Y(x)}{Z(x)},\qquad
 C_q'(x)=\frac1{Z(x)^2}-\frac1{x^2},\qquad
 \frac{\beta}{q(x)}=\frac1x-\beta m-C_q(x).
\]
The singularity of \(C_q\) is removable with \(C_q(0)=0\).
Fix a radius \(b\) as above.  Twice integrating the equation for
\(Z\) along a radius and taking the supremum of \(|Z(x)/x|\) gives
\[
 \left|\frac{Z(x)}x-1\right|
  \le\frac{M(b)|x|^2}{6-M(b)b^2}\le
  B:=\frac{M(b)b^2}{6-M(b)b^2}.
\]
The same estimate holds for initial data \((0,1)\) at the other
endpoint of any segment of length at most \(b\) inside the disc.
For the radii below \(B<1\), so
\[
 |C_q'(x)|\le C:=\frac{M(b)(2+B)}{(6-M(b)b^2)(1-B)^2},
 \qquad |C_q(x)|\le C|x|.
\]
The same estimates apply to the centre.

Fix \(x\ne0\).  The function \(f(\xi)=Y(\xi)-Y(x)Z(\xi)/Z(x)\)
has values \(1,0\) at \(0,x\).  Starting instead with data \((0,1)\)
at \(x\) and dividing by the value at zero gives the same function.
Thus \(|f(tx)|\le(1-t)(1+B)/(1-B)\) for \(0\le t\le1\), and
the same holds for \(f_*\).  Integrating the derivative of
\(f'f_*-ff_*'\) from \(0\) to \(x\) gives
\[
 |C_q(x)-C_{q_*}(x)|\le B_\Delta|x|,\qquad
 B_\Delta:=\left(\frac{1+B}{1-B}\right)^2
       \int_0^1(1-t)^2 A(bt)\,dt .
\]
This weight allows the coefficient comparison on discs appreciably
larger than the evaluation region.

For \(0<R<2\) put \(W:=2\operatorname{arctanh}(R/2)\).
The two tests
\begin{equation}\label{model17:greencontraction}
 W(1+.03b+Cb^2)<.938b,\qquad W(.03+2Cb/.938)<1
\end{equation}
give a strict contraction of \(|x|\le b\) into itself for
\[
 x\longmapsto 2\operatorname{arctanh}(u/2)
           \left(\frac{1-x C_q(x)}{\beta}-mx\right),
       \qquad |u|\le R .
\]
Its fixed point agrees with \(w\) near zero, and therefore throughout
the disc.  The same construction continues \(w_*\).  Subtract the two
fixed point equations and use the contraction bound to obtain
\[
 |w-w_*|\le T_\Delta:=
 \frac{W\delta_\beta(1+Cb^2)/.938^2+Wb\delta_m+WB_\Delta b^2/.938}
 {1-W(.03+2Cb/.938)} .
\]
The reciprocal formula above gives
\[
 \mathcal H(u)=\frac1u\left(\frac1u-
          \frac1{2\operatorname{arctanh}(u/2)}
             -\frac{C_q(w(u))}{\beta}\right).
\]
On \(|u|=R\), and hence also inside, it follows that
\begin{equation}\label{model17:greencauchy}
 |\mathcal H-\mathcal H_*|
 \le \frac{B_\Delta b+CT_\Delta}{.938 R}
              +\frac{Cb\delta_\beta}{.938^2R}.
\end{equation}

For clarity we specify the rational tests in
\path{model491/real/check_r4_tail.py} and
\path{model491/real/green_tail.py}.  The pairs
\((1000R,1000b)\) are
\[
\begin{array}{rrrr}
 (10,11)&(50,60)&(100,110)&(200,220)\\
 (300,330)&(400,440)&(500,560)&(600,680)\\
 (700,800)&(800,930)&(900,1070)&(1000,1220)\\
 (1100,1380)&(1200,1560)&(1300,1780)&(1400,2020)\\
 (1500,2320)&(1600,2750)&&
\end{array}
\]
Take upper square roots by integer comparison with mesh \(10^{-15}\).
Use an upper exponent \(j/512\) for \(\eta(b)\) by checking
\[
 (\sqrt{1+b^2/1.7}+b/\sqrt{1.7})^{512}\le12^j,
 \qquad 0\le j\le512 .
\]
Check the proposed geometric means defining \(M,A\) by raising to
the power \(512\).  For the integral use \(32\) equal subintervals,
take \(A\) at their right endpoints and integrate the polynomial
weight exactly.  Bound \(W\) by
\[
 R\sum_{j=0}^{49}\frac{(R/2)^{2j}}{2j+1}
 +\frac{R(R/2)^{100}}{101(1-(R/2)^2)} .
\]
Check \(B<1\) and \eqref{model17:greencontraction} at every pair.
For coefficient \(j\), \(1\le j\le37\), divide the bound
\eqref{model17:greencauchy} by \(R^j\) and take the minimum over
the pairs, by Cauchy's estimate.  For the constant term take
\((\delta_Q+2(.0011)\delta_\beta/.938)/(3(.938)^2)\) from
Lemma~\ref{model17:greenmeasure} and the corresponding series
identity at the centre.  Each result must be strictly less than
the corresponding integer in \path{real/green_tail.inc} times
\(10^{-14}\) or \(10^{-15}\), respectively, in the two versions.
The factors in the implementation include a further multiplier
\(1.001\).

To obtain the centre coefficients, expand the degree \(22\) polynomial
\(q_*(y/\beta_*)\) at zero, whose linear coefficient is \(1\).
Equate its value to \(2\operatorname{arctanh}(u/2)\) and solve
successively for the coefficients of \(y=u+O(u^2)\) through degree
\(40\).  Divide to obtain
\(u/y=1+m_*u-u^2\mathcal H_*(u)\) through degree \(39\).
Here the interval for \(c\) includes \(c_*\), and the exponent
in \(\beta_*\) uses \(L_*\) before enlargement.  Enlarge the
\(38\) coefficients by the bounds just proved and intersect with
the bounds \(.084(.500002)^j\) in modulus and the mass interval
of Lemma~\ref{model17:greenmeasure} at \(j=0\).

At an evaluation centre the program requires \(|u|\le1.151\).
It uses \(n=17\) or \(20\) terms for \(|u|\le.41\) in the two
versions, then \(25,31,38\) terms up to \(.7,.9,1.151\),
respectively.  For \(p=.500002|u|\) the remaining value and
derivative have bounds
\[
 .084\frac{p^n}{1-p},\qquad
 .084(.500002)\frac{p^{n-1}}{1-p}
                 \left(n+\frac p{1-p}\right).
\]
These are the geometric majorant and its derivative from
Lemma~\ref{model17:greenmeasure}.  For \(D_u=1-(1/2-k)t\), evaluate
\(\rho=\mathcal H(u)/D_u\) and
\(\rho'=\mathcal H'(u)/D_u^3+(1/2-k)\mathcal H(u)/D_u^2\).

\subsubsection*{Propagation along the chain}

\begin{proposition}\label{model17:greenchain}
For each accepted input to \texttt{chain.hpp} in either version, the
\(n+1\) output pairs enclose
\[
 (x_j,\partial_\zeta x_j/x_j),\quad 0\le j\le n,\qquad
 x_0=sU_\pm(y),\qquad x_{j+1}=I((x_j/s)^{1/d}).
\]
The assertion holds simultaneously for every parameter and argument
in the input intervals.
\end{proposition}

\begin{proof}
For a fixed parameter use separate discs for \(z=x/s\) and
\(\dot z=\partial_\zeta z\), initially centred from the rectangles for
\(U_\pm(y)\) and \(-U_\pm'(y)\).  A rectangle is enclosed by the
disc about its computed midpoint with radius bounded using its four
corners.  For the product of two discs of centres \(a,b\) and radii
\(r_a,r_b\), add \(r_a(|b|+r_b)+|a|r_b\) to the enclosing radius
for the product of the centres.  For their quotient, require
\(|b|>r_b\) and add
\((r_a+|a/b|r_b)/(|b|-r_b)\) to the enclosure of \(a/b\).
These are the triangle inequality applied to the differences from
the centre values.  Output \(sz,\dot z/z\).

For an ordinary step set \(F_s(z):=I(z^{1/d})/s\).
With centre \(a\) and radius \(r\) for \(z\), require \(|a|<256\)
and \(r<\Delta\), where \(\Delta\) is a lower bound for \(|a|\)
if \(\Re a\ge0\) and for \(|\Im a|\) otherwise.
The open disc of radius \(\Delta\) avoids the cut of the principal
root, and within it \(|z|<512<e^{4L}\).  Thus the root takes values
in the right half-plane of modulus less than \(\beta^{-2}\)
and \(F_s\) is univalent there by Lemma~\ref{model17:existence}.
At \(a\) use the preceding inversions with \(y=-\operatorname{Log}a\)
to compute \(U_+(y)/s\) and \(-U_+'(y)/(sa)\).
For \(\alpha=r/\Delta\), the extra radii needed for value and
derivative are
\[
 |F_s'(a)|\frac{r}{(1-\alpha)^2},\qquad
 |F_s'(a)|\frac{\alpha(4-3\alpha+\alpha^2)}{(1-\alpha)^3}.
\]
Indeed the normalised univalent function on the unit disc has
coefficients of modulus at most their index by \cite{dB}.
Sum the series and the differentiated series, omitting the constant
in the latter.  Multiply the derivative disc by that of \(\dot z\).
Both versions use the direct inversion test for
\(|\Re y|\le5,\ |\Im y|\le3.142\), with the fallback above.
Outside this box both use the unscaled evaluation followed by division
by \(s\).

For the remaining iterates the program can instead enter the
coordinate \(t\) of \eqref{model17:greentail}.  Its inverse is
\(z=c(1-(1-k)t)/(1+kt)\).
In either direction the difference quotient between \(a\) and \(b\)
is \(-c/(D(a)D(b))\), where \(D\) is the denominator of the
corresponding fraction.  On a disc of centre \(a\) and radius \(r\)
require \(|D(a)|-kr>0\).  For value and derivative add the radii
\[
 \frac{cr}{|D(a)|(|D(a)|-kr)},\qquad
 \frac{2ckr}{(|D(a)|-kr)^3} .
\]
The second follows by integrating the second derivative.

For each step in this coordinate take \(a,r\) to be the current
centre and radius of \(t\) and require
\[
 R_0:=|a|+r\le1.4,\qquad X_0:=|\Re a|+r\le.60,\qquad r\le.12 .
\]
Throughout this disc both \(1+kt\) and \(1-(1-k)t\) have positive
real part.  Their quotient avoids the cut, and
\[
 |u|\le1.4/(1-.273(.60))<1.68 .
\]
Consequently the representation by the positive measure uses the
same principal root as the ordinary step.  The identity follows
throughout this region by continuation from \(t=0\), or directly
from the defining formula for \(w(u)\).  The smaller test
\(|a/(1-(1/2-k)a)|\le1.1509\) at the centre permits the series
evaluation of \(\rho,\rho'\) there.

Write
\[
 D_t(t):=1-t^2\rho(t),\qquad
 N_t(t):=1+t^2(\rho(t)+t\rho'(t)).
\]
In the integral representation of \(\rho\) put \(\lambda=v+1/2-k\).
Differentiating yields
\[
 D_t'=-t\int\big((1-\lambda t)^{-1}+(1-\lambda t)^{-2}\big)
                                      \,d\sigma(v),\qquad
 N_t'=2t\int(1-\lambda t)^{-3}\,d\sigma(v).
\]
With \(h_j:=.084/(1-.78X_0)^j\) this gives
\[
 |D_t|\ge D_0:=|D_t(a)|-rR_0(h_1+h_2),\qquad
 |N_t|\le N_0:=|N_t(a)|+2rR_0h_3 .
\]
Require \(D_0>.25\) and exclude zero in the denominator used
at the centre.  The map \(f_t(t)=t^+\) has
\(f_t'=-N_t/(\beta D_t^2)\), whence
\[
 |f_t''|\le M_2:=
 \frac{2R_0}{\beta D_0^2}
       \left(h_3+\frac{N_0(h_1+h_2)}{D_0}\right).
\]
For the value and its derivative add
\(r(|f_t'(a)|+M_2r/2)\) and \(M_2r\) to the enclosing radii
at the centre.  Multiply the derivative disc by the current
disc of \(\dot t\).  Invert the change of variable for each output
and exclude zero in the \(z\)-disc before dividing.
Scaling the ordinary derivative by powers of \(2^{12}\) is undone
at each output.  The accumulated binary exponent is required to
have modulus at most \(996\).

The tail calculation uses copies of its input discs.  If any
acceptance test for this alternative fails before the last step,
all its outputs are discarded and the ordinary step is applied to
the original discs.  Thus each retained pair follows by induction.
All estimates were pointwise in the parameter and all evaluations
at the centres include the full parameter intervals, which proves
the simultaneous assertion.
\end{proof}

For the boundary integrals the two phases are indexed by
\(\epsilon=1,-1\).  At a quadrature node \(v\in(-1,1)\) the
vertical calls use \(y=-X-i\epsilon(v+1)\pi/2\), with
\(X=-2L,0\), respectively.  The horizontal calls take
\(r=(v+2l-3)/4\), \(l=0,1\), and
\(y=-2Lr-i\epsilon\pi\).  Thus both sets of initial data lie in the
rectangles just proved.  On the horizontal edges the coordinate
of the \(j\)-th output is \(2L(r+j)\) and its normal in the initial
coordinate is \(-i\epsilon\).  Both initial images are in the lower
half-plane by the anti-Pick property, and the principal root and
\(I\) reverse the side once per successor.  The inputs to the
four charts of Section~\ref{high17:charts} therefore have side
\(-1\) for even \(j\) and \(+1\) for odd \(j\).
This gives the values and the full logarithmic derivatives used in
\texttt{g491.hpp}, including the initial term on the positive
horizontal edge and starting at \(j=1\) on the negative one.

\subsection{The inverse used near the centre of the fifth chart}

In the fifth chart \(x=\omega e^r\), the argument of \(U_+\) is
\(q_0-r\), where \(q_0:=-L-\log c\). For this calculation only, \(q\)
denotes this argument. We need a more accurate enclosure near \(r=0\)
than the one on the entire chart. We obtain it by comparing after a
shift of \(4L\) into the region of positive real part.

\begin{lemma}\label{model17:left}
For \(|r|\le1.5\), put \(q:=q_0-r\) and \(Z(q):=U_+(q)/s\).
There is a unique solution \(z_*\) of \(E(z_*)=q\) in
\(|z_*+1.5|\le.95\), and
\[
 \ell(Z(q))=q,\qquad
 |Z(q)-z_*|<3.4\cdot10^{-8},\qquad
 |\ell'(Z(q))-E'(z_*)|<9.7\cdot10^{-8}.
\]
At \(r=0\) one has
\(\big|g_5(\omega)+1/(4z_*E'(z_*))\big|<6.5\cdot10^{-9}\).
\end{lemma}

\begin{proof}
Set \(T:=G\circ G\) and \(W:=\ell\circ G\) locally in this proof,
and use \(T_*,W_*\) for the corresponding functions of the centre.
Thus \(T=e^{-W}\). We first bound a function involving only the
centre and the rational interpolant of Lemma~\ref{model17:greenpositive},
\[
 R(z):=T_*(s_*z)-\widehat U(E(z)+4L_*).
\]
Both terms are evaluated in the same two variables to keep their
cancellation in the coefficients.

\smallskip\noindent\textit{Finite tests at the centre.}
The test in \path{drift491/left_residual.py} uses
\(t=2\tau-1\) and \(z+1.5\) as formal variables on the closed unit
bidisc. Keep the terms of degrees at most \(24,20\), respectively,
with coefficients rounded to multiples of \(2^{-112}\). Carry one
upper bound on the sum of absolute error coefficients, adding every
omitted coefficient and each rounding error in absolute value.
For two retained polynomials \(p,q\), with errors \(e_p,e_q\), the
product error before truncation is bounded by
\[
 e_p(\|q\|_1+e_q)+e_q\|p\|_1 .
\]
For integer convolution the index is \(i+49j\) at bidegree \((i,j)\),
so that no two product bidegrees have the same index. Pack the signed
integers as digits to base \(2^{320}\) by adding \(2^{319}\) to
each and then subtracting the sum of the corresponding place values
times \(2^{319}\). The test requires the product of the two integer
coefficient norms to be below \(2^{319}\). Adding back the offsets to
the product and removing them from the individual digits therefore
recovers every coefficient exactly.

For a reciprocal, a candidate polynomial \(v\) is accepted when
\(\delta=\|1-fv\|_1<1\), including stored errors, with error
\(\|v\|_1\delta/(1-\delta)\). For the inverse square root use
\(\delta=\|1-fv^2\|_1<1\), the same error bound by the binomial
series, and positive constant terms for \(f,v\). Multiplication by
\(f\) then gives the chosen square root. For exponentials halve until
the norm is at most \(1/8\), take the series through degree \(16\)
with error \(2/(8^{17}17!)\), and square back.
For \(\log c_*\), use \(\log(1+(3c_*-1))-\log 3\) with
\(\|3c_*-1\|_1<1/4\). Take degree \(54\) in the logarithm and
\(64\) terms of \(2\operatorname{arctanh}(1/2)\) for \(\log3\),
adding \(2/4^{55}+2/4^{64}\). For \(\tanh v\), divide the expansions
of \(\sinh(v)/v\) and \(\cosh v\), then multiply by \(v\).
The test requires \(\|v^2\|_1<1/20\), allowing degree \(16\) and
error \(2/(20^9 18!)\) in both expansions.

Compute the corrected \(E\) of \eqref{model17:central} and the
numerator \(N_H\) and denominator \(D_H\) at the four interpolation
nodes, using the multiplicities \(3,4,2,1\).
For the final bounds replace each \(t^i\) by
\(2^{-i}\sum_{k=0}^i\binom ik T_{|i-2k|}(t)\). Since
\(|T_j(t)|\le1\) on the real interval, the same absolute sums remain
upper bounds. Subtracting the sum of all other terms and the error
from the modulus of the constant term gives a lower bound.
On \(|z+1.5|\le b<1\), bound the derivative by differentiating the
retained terms and adding the error divided by \(1-b\), by Cauchy's
estimate.

Writing \(\sigma=s_*z\), the tests on \(|z+1.5|\le1\) yield
\begin{equation}\label{model17:leftchecks}
 \begin{gathered}
 \Re E'(z)>1.533,\qquad |E'(z)|<2.33,\qquad |E''(z)|<.55,\\
 |\sigma|<.0455,\qquad |G_*(\sigma)-1.06|<.049,\qquad
 |G_*(\sigma)|<1.107,\\
 |E'(\sigma)|>2.211,\qquad |E'(G_*(\sigma))|>2.52,\\
 |W_*'(\sigma)|>5.638,\qquad |s_*T_*'(\sigma)|>.0058,\qquad
 |T_*(\sigma)|>.047 .
 \end{gathered}
\end{equation}
On \(|z+1.5|\le.10\) one also has \(|E'(z)|>1.81\).
The majorants for \((|E'|,|E''|)\) on the discs about zero
of radii \(.046,1.108\) are respectively \((2.55,.4),(3.1,.5)\).
The real part in \eqref{model17:leftchecks} uses the positive
constant term. For radii \(b=.10,.35,.95\), the following expression
exceeds \(.069,.513,1.502\), respectively,
\[
 \begin{aligned}
 b|E'(-1.5)|&-|E(-1.5)+L_*+\log c_*|\\
 &-\max_{|z+1.5|=b}
 |E(z)-E(-1.5)-(z+1.5)E'(-1.5)|.
 \end{aligned}
\]
By Lemma~\ref{model17:solution},
\(|q+L_*+\log c_*|\le1.5+4\cdot10^{-10}\).
Rouch\'e's theorem comparing with the linear term gives \(z_*\) in
the stated disc and \(|z_*+1.5|<.10\) at \(r=0\).
The derivative has positive real part on the unit disc about \(-1.5\),
so this root is unique and depends holomorphically on \(r\).

For the residual let \(u\) be the interpolation coordinate at
\(E(z)+4L_*\). Form
\[
 (1-u^2)D_H(u)R(z)
  =(1-u^2)D_H(u)T_*(s_*z)-uN_H(u).
\]
On \(|z+1.5|\le.95\) this expression and its derivative have
moduli below \(8.70\cdot10^{-14}\) and \(1.84\cdot10^{-13}\).
The multiplier has modulus above \(.734\) and its derivative has
modulus below \(.027\). Differentiating the quotient gives
\begin{equation}\label{model17:leftresidual}
 |R(z)|<1.2\cdot10^{-13},\qquad |R'(z)|<2.8\cdot10^{-13}.
\end{equation}

\smallskip\noindent\textit{Comparison on two small domains.}
From here on take \(\sigma:=s_*z_*\).
Table~\ref{model17:complexregions} on \(|v|\le .075\), and
\eqref{model17:complexsmall}, give the following weaker bounds
in units of \(10^{-9}\),
\[
\begin{array}{l|rr}
 &|\ell-E|&|\ell'-E'|\\ \hline
 |v|\le.046 &.0451&.98\\
 1.01\le\Re v\le1.108,\quad|\Im v|\le.05 &.78&7.7
\end{array}
\]
The first row and \eqref{model17:leftchecks} give
\(|G(\sigma)-G_*(\sigma)|<.0501\cdot10^{-9}\), so the second row and
\(|E'|<3.1\) give \(|W(\sigma)-W_*(\sigma)|<.94\cdot10^{-9}\).
On \(|v-\sigma|\le4.7\cdot10^{-10}\) the first row gives
\[
 |\ell(v)-E(\sigma)|<1.25\cdot10^{-9},\qquad
 |G(v)-G_*(\sigma)|<1.39\cdot10^{-9}.
\]
In particular \(G(v)\) lies in the second rectangle and has modulus
below \(1.108\). Compare the three factors in
\(W'(v)=-\ell'(G(v))G(v)\ell'(v)\).
In units of \(10^{-9}\), the relative errors of the two derivative
factors are bounded by
\((7.7+.5\cdot1.39)/2.52\) and \((.98+.4\cdot.47)/2.211\),
and the logarithmic error of the middle factor is below \(1.25\).
Using \(|\operatorname{Log}(1+w)|\le|w|/(1-|w|)\), and then
\(|e^w-1|\le|w|/(1-|w|)\) for \(|w|<1\), gives
\begin{equation}\label{model17:leftderivative}
 \left|\operatorname{Log}\frac{W'(v)}{W_*'(\sigma)}\right|
    <5.3\cdot10^{-9},\qquad
 |W'(v)-W_*'(\sigma)|<5\cdot10^{-8}.
\end{equation}

\smallskip\noindent\textit{Shift to the positive interval.}
Take \(Y=q+4L\), \(Y_*=q+4L_*\), so \(|Y-Y_*|<1.21\cdot10^{-9}\).
The entire segment from \(Y\) to \(Y_*\) satisfies
\[
 \begin{gathered}
 11.438<\Re Y<15.21,\qquad |\Im Y|\le1.5,\\
 \Re X>11.43,\qquad |\Im X|<1.501,\qquad |X|<15.5,\qquad \Re u>.13 .
 \end{gathered}
\]
Indeed \(Y=3L-\log c-r\) has \(11.4385<\Re Y<15.193\),
using \(4.0099<L<4.2381\) and \(.376<c<.403\). This leaves the
stated margin for the segment of length below \(1.21\cdot10^{-9}\). For \(X=2d\tanh(Y/(2d))\) the real part is
at least its value for real input \(\Re Y\) and at most
\(\Re Y\sec^2(1.5/256)\). The lower bound follows from
\(\tanh x\ge x-x^3/3\) for \(x\ge0\).
The imaginary part has modulus at most \(256\tan(1.5/256)\).
Finally \(\Re\sqrt{1+X/16}\ge\sqrt{1+11.43/16}\), which gives
the stated lower bound for the Cayley coordinate \(u\).

In \eqref{model17:greenkernels} all denominators for \(U_+\)
have arguments of modulus below \(.056\), and
\(|X'|<1.001,\ |X''/X'|=|X|/(2d^2)<.0005\).
Using the real parts of the individual terms to bound the moduli of
their averages from below, we find
\[
 \left|\frac{U_+'}{U_+}\right|
 \le\frac{1.001}{11.43\cos(.056)}<.089,\qquad
 \left|\frac{U_+''}{U_+'}\right|
 \le.0005+\frac{2\cdot1.001}{27.43\cos(.112)}<.078 .
\]
Indeed differentiation of \(X/(1+\lambda_+X)\) gives
\(X'/(1+\lambda_+X)^2\), and
\(\lambda_+/|1+\lambda_+X|\le1/27.43\).
Use row \(52\), numbered from zero, of the middle block in
Lemma~\ref{model17:greenpositive} at \(Y_*\). Its multipliers
\((1541,33129)10^{-12}\) are less than \((1.55,33.13)10^{-9}\).
Together with \eqref{model17:leftresidual} and the derivative bounds
on the segment, this gives
\begin{equation}\label{model17:leftshift}
 \begin{aligned}
 \left|\operatorname{Log}\frac{U_+(Y)}{T_*(\sigma)}\right|
      &<1.68\cdot10^{-9},\\
 \left|\operatorname{Log}
 \frac{U_+'(Y)E'(z_*)}{s_*T_*'(\sigma)}\right|
      &<3.34\cdot10^{-8}.
 \end{aligned}
\end{equation}
In units of \(10^{-9}\), the three contributions to the first bound
are \(1.55,.089\cdot1.21,.00012/.047\), and to the second
\(33.13,.078\cdot1.21,.00028/.0058\).
Here the first and last relative errors in each triple are converted
to logarithmic bounds by \(v\mapsto v/(1-10^{-9}v)\) in these units.
For the last derivative term use
\(R'(z_*)=s_*T_*'(\sigma)-\widehat U'(Y_*)E'(z_*)\).

\smallskip\noindent\textit{Identification of the zero.}
We have
\(\operatorname{Log}T_*(\sigma)=-W_*(\sigma)\), since
\(|\Im W_*(\sigma)|\le.049\cdot3.1\).
Consequently \(|W(\sigma)+\operatorname{Log}U_+(Y)|<2.62\cdot10^{-9}\).
On \(|v-\sigma|=4.7\cdot10^{-10}\) use
\eqref{model17:leftderivative} to subtract \(W_*'(\sigma)(v-\sigma)\)
from \(W(v)+\operatorname{Log}U_+(Y)\).
The remainder has modulus below
\[
 2.62\cdot10^{-9}+5\cdot10^{-8}\cdot4.7\cdot10^{-10}
 <5.638\cdot4.7\cdot10^{-10}.
\]
Rouch\'e's theorem gives one simple zero in the disc.
The strict inequalities and uniqueness make this zero holomorphic
in \(r\) on a neighbourhood of the closed parameter disc.

For real \(q\in[-3.34,0]\), \eqref{model17:greenkernels} gives
\[
 |U_+(q)|\le (.60/64)\,3.34/(1-3.34/16)<.04 .
\]
Thus \(|U_+(q)/(sc)-1|<8.4\). The function \(\ell\) is univalent
on \(|z/c-1|<10.8\) by Section~\ref{model17:complex}.
On \([-.046,0]\) we have \(1\le G(v)<1.13\) by the small disc
estimates. The real functions involved in \eqref{model17:greenshift}
therefore continue from a neighbourhood of zero to give
\[
 \ell(U_+(q)/s)=q,\qquad T(U_+(q))=U_+(q+4L)
 \quad(-3.34\le q\le0).
\]
At \(r=0\), \(q_0\in[-3.34,0]\). By real symmetry the zero just
constructed is real, and it belongs to \([-.046,0]\), as does
\(U_+(q_0)\). Since \(\ell'\) is positive at both real arguments,
\(W\) is strictly decreasing on this interval. Hence these two points
agree. The same holds for real \(r\) sufficiently close to zero.
The identity theorem gives the equality throughout the disc, since
\(U_+(q)\) is holomorphic there by \(\Re q>-4L\), \(|\Im q|\le1.5\) and the slit
domain of \(I\).

We have proved
\[
 |U_+(q)-s_* z_*|<4.7\cdot10^{-10}.
\]
In particular \(|Z(q)|<2.451\), so \(\ell(Z(q))=q\) also continues
to the full disc. Differentiating \(T(U_+(q))=U_+(Y)\) gives
\[
 U_+'(q)=-\frac{U_+'(Y)}{U_+(Y)W'(U_+(q))}.
\]
Combining \eqref{model17:leftderivative}, \eqref{model17:leftshift}
and \(T_*'=-T_*W_*'\) bounds
\(\left|\operatorname{Log}(U_+'(q)E'(z_*)/s_*)\right|\)
by \((33.4+1.68+5.3)10^{-9}<4.1\cdot10^{-8}\).
Since \(s,s_* >.0144\) and \(|L-L_*|<3.01\cdot10^{-10}\), we conclude
\[
 \begin{aligned}
 |Z(q)-z_*|&\le
 \frac{4.7\cdot10^{-10}}{.0144}
 +\frac{2.45\cdot3.01\cdot10^{-10}}{1-3.01\cdot10^{-10}}
 <3.4\cdot10^{-8},\\
 |\ell'(Z(q))-E'(z_*)|&=
 |s/U_+'(q)-E'(z_*)|
 \le2.33\frac{4.1301\cdot10^{-8}}{1-4.1301\cdot10^{-8}}
 <9.7\cdot10^{-8}.
 \end{aligned}
\]
At \(r=0\), \(|z_*|>1.4\) and \(|E'(z_*)|>1.81\).
The logarithmic error of \(U_+'(q_0)/U_+(q_0)\) relative to
\(1/(z_*E'(z_*))\) is bounded by
\[
 4.1\cdot10^{-8}+
 \frac{4.7\cdot10^{-10}}{.0144\cdot1.4-4.7\cdot10^{-10}}
 <6.44\cdot10^{-8}.
\]
Converting this to a relative error and dividing by \(4\cdot1.4\cdot1.81\)
gives the assertion for \(g_5(\omega)=-U_+'(q_0)/(4U_+(q_0))\).
\end{proof}

\smallskip\noindent\textit{Evaluation in the two versions.}
The tests of the scalar inequalities in this proof and the two sets
of coefficients are in \path{drift491/left_audit.py}.
The version \texttt{r4fixed} uses the preceding general inverse
routine for the fifth chart. Its positive-branch relative radii
\(1.41\cdot10^{-7},8.71\cdot10^{-7}\) dominate the global bounds
of Lemma~\ref{model17:greenpositive}.
The version \texttt{r4wide} uses Lemma~\ref{model17:left} also,
through \path{r4wide/charts491.hpp}. We detail how the extra
calculation preserves the enclosures.

For a parameter interval of radius at most \(.0021\), let \(t\) be
its computed midpoint clamped to that interval, and let \(\rho\)
bound \(|\tau-t|\) on the interval. Write \(u=(\tau-t)/\rho\), with
\(u=0\) when \(\rho=0\). Each value is represented by
\(a=a_0+u a_1\), with interval coefficients that may depend on the
actual \(\tau\). For a function of the centre, the routine
\texttt{pull} uses the value at \(t\) and encloses
\[
 a_1=\rho\left(
 \sum_{k=1}^{5}\frac{a^{(k)}(t)}{k!}(\tau-t)^{k-1}
 +\frac{a^{(6)}(\xi)}{6!}(\tau-t)^5\right)
\]
by Taylor's theorem on the real parameter interval.
For \(L,c\) put the model error at the actual parameter into \(a_0\).
Products and quotients use the exact identities
\[
 (ab)_1=a_1b_0+ab_1,\qquad
 (a/b)_1=(a_1-(a_0/b_0)b_1)/b .
\]
Square roots use the denominator \(\sqrt a+\sqrt{a_0}\) and the
logarithm of the positive real \(c\) uses the real mean value theorem.
For \(s=e^{-L}\) the interval for \(s\) contains the exponential
along the entire segment from the perturbed \(L_*(t)\) to \(L\).
Indeed the interval for \(L_*\) encloses both centre values, and
after enlargement by \(2.2\cdot10^{-11}\) the intersection with
\([4.0099,4.2381]\) retains both perturbed values by
Lemma~\ref{model17:scales} and its endpoint bounds. Thus the slope
of the exponential can be enclosed using \(-s\) times the slope of \(L\).

The initial rectangle for the root is
\([-2.451,-.549]+i[-.951,.951]\), which contains the disc in
Lemma~\ref{model17:left} and lies in \(|z|<3\).
For the columns defining \(b_j\) in \eqref{model17:central}, let
\(B_j\) be the sum of the absolute values of the \(16\) dyadics.
The finite sum \(\sum_{j=2}^{21}B_j(3/1.6)^j<.329\).
In view of \eqref{model17:leftchecks} and the majorant \(.4\)
for \(|E''|\) near zero, \(E'(0)>2.192\).
As the correction changes only the first two coefficients of \(E'\),
\(\Re E'(z)>2.192-3\cdot.4-.329>.66\) on \(|z|\le3\).
At each of three steps the routine \texttt{solve} encloses
\[
 z_* = z_c+
 \frac{q-E(z_c)}{\displaystyle\int_0^1 E'(z_c+t(z_*-z_c))\,dt}
\]
by evaluating \(E'\) on the interval hull of a seed \(z_c\) and
the current rectangle. The denominator is used when its real part
has a positive lower bound. Each intersection preserves the root.

The routine \texttt{central} requires a lower bound \(1.4\) on
\(\Re E'(z_*)\), inflates the root by \(3.41\cdot10^{-8}\) and
the derivative by \(9.71\cdot10^{-8}\), then reciprocates the latter.
Thus its outputs contain \(Z(q)\) and \(Z'(q)=1/\ell'(Z(q))\).
At \(r=0\) intersect with the general estimates using
\[
 \chi(\omega)=s^2Z(q_0),\qquad
 4g_5(\omega)=-Z'(q_0)/Z(q_0).
\]
At a point \(x=\omega e^r\) take
\[
 y=\sqrt{Z(q)/Z(q_0)},\qquad p_5(x)=\frac{y-1}{y+1},\qquad
 g_5(x)=-\frac{1-p_5(x)^2}{4}\frac{Z'(q)}{Z(q)} .
\]
The routine checks positivity of the real part of the ratio before
taking the principal square root. The three uses have respectively
\(r=0\), \(|r|\le1.5\), and \(r\) equal to a point on the sampling
circle of radius \(1.5\). On the last circle the interval arguments
contain the exact trigonometric values, which satisfy the hypothesis
of Lemma~\ref{model17:left}. When one of the extra tests fails the
general estimate is retained.

\clearpage\section{Reproducing the finite inequalities}\label{root:guide}

The supplementary archive
\href{https://github.com/Nero-17/Some-conjectures/blob/main/Area\%20and\%20dimension\%20of\%20Fibonacci\%20Julia\%20sets/certificates.zip}{\texttt{certificates.zip}}
contains the inputs, the verification programs and a list of commands in \path{README.md}. The names below are relative to its root.
The coefficient arrays are trial polynomials. Their residuals, the inverse bounds and the resulting enclosures enter the proof. The method used to find the trial polynomials plays no role.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.30\linewidth}@{}}
\toprule
Input to the proof & Calculation & Coverage\\
\midrule
Model in Appendices~\ref{model17:main}--\ref{root:complex}
& \path{model491/verify_release.py}
& 62 low degrees, 216000 real and 388800 complex samples for the high degrees\\[3pt]
Real bounds in Section~\ref{green17:real}
& \path{review491/chi_input.py}, \path{area491_chi.py}
& 16 rows in the reciprocal degree parameter\\[3pt]
Inverse near the fifth centre
& \path{drift491/left_residual.py}, \path{drift491/left_audit.py}
& One bound on a closed bidisc, followed by error propagation\\[3pt]
Proposition~\ref{low17:sign}
& \path{area491_validate.py}, \path{area491_enhanced.py}
& 37 degrees up to 78 and 25 degrees from 80 to 128\\[3pt]
Proposition~\ref{high17:sign}
& \path{r4fixed/g4.cpp}, \path{r4wide/g4.cpp}
& 4032 degrees and 16384 closed parameter intervals, each tested in four charts\\
\bottomrule
\end{tabular}
\end{center}

Use a fresh copy on a binary machine with the arithmetic specified in Sections~\ref{low17:quad} and~\ref{high17:arith} and Appendices~\ref{model17:main}--\ref{root:complex}.
The reference environment is x86-64 Linux with GCC 9.4.0, Python 3.12.1 and NumPy 2.2.5.
Use round-to-nearest, gradual underflow, the extended precision specified in the archive and the supplied compiler flags. In particular, contraction of floating-point expressions and fast-math transformations must be disabled. Keep assertions enabled in Python and C++.

The following commands reproduce the main tests. A comparison of the saved transcripts alone omits the recomputation of the integrals.
\begin{small}
\begin{verbatim}
set -euo pipefail
unset PYTHONOPTIMIZE PYTHONPATH
export LC_ALL=C.UTF-8 PYTHONUTF8=1 PYTHONDONTWRITEBYTECODE=1
sha256sum --quiet -c SHA256SUMS
python3 -B model491/verify_release.py --low --center --grids --green
python3 -B review491/chi_input.py | cmp - review491/chi_input.txt
python3 -B drift491/left_residual.py
python3 -B drift491/left_audit.py
python3 -B verification/low17_geom.py --root . --main --extra \
    --omit-polygon
bash REPLAY.sh kernels
\end{verbatim}
\end{small}
Each command must exit successfully. In the geometry test the last option omits a polygon test, so the covering argument uses only the disc estimates.
The two versions of the high-degree program have different local headers. Compile each in its own directory, as in the shell script.

To repeat the last comparisons independently of the summation order, the directory \path{verification} includes two readers.
The first, \path{low17_check.py}, recomputes the inequalities with rational bounds and checks the moment products.
The second, \path{high17_check.py}, checks the degree indices and all four bounds in every row. It can also compare the fresh output with the saved rows after sorting by index.
The upper bound in the last batch is a bound on intervals of $128/d$, including the interval adjacent to zero. Passing from that batch to all finite even degrees above the cutoff uses the interval inclusions of Section~\ref{high17:coverage}.

\section*{Acknowledgements}
We thank Bermuda (Alibaba) for its support. Most of the work in this paper was carried out on Bermuda.


\begin{thebibliography}{99}\bibitem{Julia}
G.~Julia, \emph{M\'emoire sur l'it\'eration des fonctions rationnelles}, J. Math. Pures Appl. \textbf{8} (1918), 47--245.

\bibitem{FatouA}
P.~Fatou, \emph{Sur les equations fonctionnelles}, Bull. Soc. Math. France \textbf{47} (1919), 161--271, and \textbf{48} (1920), 33--94.

\bibitem{Brolin}
H.~Brolin, \emph{Invariant sets under iteration of rational functions}, Ark. Mat. \textbf{6} (1965), 103--144.

\bibitem{Beard}
A.~F. Beardon, \emph{Iteration of Rational Functions}, Graduate Texts in Mathematics 132, Springer, 1991.

\bibitem{CG}
L.~Carleson and T.~W. Gamelin, \emph{Complex Dynamics}, Springer, 1993.

\bibitem{DH}
A.~Douady and J.~H. Hubbard, \emph{On the dynamics of polynomial-like mappings}, Ann. Sci. Ecole Norm. Sup. (4) \textbf{18} (1985), 287--343.

\bibitem{DH2}
A.~Douady and J.~H. Hubbard, \emph{Etude dynamique des polynomes complexes}, Publications Mathematiques d'Orsay 84-02 and 85-04, Universite de Paris-Sud, 1984--1985.

\bibitem{Sullivan}
D.~Sullivan, \emph{Quasiconformal homeomorphisms and dynamics I. Solution of the Fatou--Julia problem on wandering domains}, Ann. of Math. (2) \textbf{122} (1985), 401--418.

\bibitem{MSS}
R.~Mane, P.~Sad and D.~Sullivan, \emph{On the dynamics of rational maps}, Ann. Sci. Ecole Norm. Sup. (4) \textbf{16} (1983), 193--217.

\bibitem{Lyubich86}
M.~Lyubich, \emph{The dynamics of rational transforms: the topological picture}, Russian Math. Surveys \textbf{41} (1986), 43--117.

\bibitem{Lyubich97}
M.~Lyubich, \emph{Dynamics of quadratic polynomials, I--II}, Acta Math. \textbf{178} (1997), 185--247 and 247--297.

\bibitem{Lyubich02}
M.~Lyubich, \emph{Almost every real quadratic map is either regular or stochastic}, Ann. of Math. (2) \textbf{156} (2002), 1--78.

\bibitem{McM}
C.~T. McMullen, \emph{Complex Dynamics and Renormalization}, Annals of Mathematics Studies 135, Princeton University Press, 1994.

\bibitem{Shi}
M.~Shishikura, \emph{The Hausdorff dimension of the boundary of the Mandelbrot set and Julia sets}, Ann. of Math. (2) \textbf{147} (1998), 225--267.

\bibitem{Tan}
Tan Lei, \emph{Hausdorff dimension of subsets of the parameter space for families of rational maps}, Nonlinearity \textbf{11} (1998), 233--246.

\bibitem{Yoc}
J.-C. Yoccoz, \emph{Petits diviseurs en dimension 1}, Asterisque \textbf{231} (1995), 311--334.

\bibitem{KahnLyubich}
J.~Kahn and M.~Lyubich, \emph{Local connectivity of Julia sets for unicritical polynomials}, arXiv:math/0505194 (2005).

\bibitem{BH1}
B.~Branner and J.~H. Hubbard, \emph{The iteration of cubic polynomials, I: The global topology of parameter space}, Acta Math. \textbf{160} (1988), 143--206.

\bibitem{BH2}
B.~Branner and J.~H. Hubbard, \emph{The iteration of cubic polynomials, II: Patterns and parapatterns}, Acta Math. \textbf{169} (1992), 229--325.

\bibitem{CJY}
L.~Carleson, P.~W. Jones and J.-C. Yoccoz, \emph{Julia and John}, Bol. Soc. Brasil. Mat. (N.S.) \textbf{25} (1994), 1--30.

\bibitem{Pet}
C.~L. Petersen, \emph{Local connectivity of some Julia sets containing a Siegel disk}, Acta Math. \textbf{177} (1996), 163--186.

\bibitem{Zak}
S.~Zakeri, \emph{Dynamics of cubic Siegel polynomials}, Comm. Math. Phys. \textbf{206} (1999), 185--220.

\bibitem{InoShi}
H.~Inou and M.~Shishikura, \emph{The renormalization for parabolic fixed points and their perturbation}, arXiv:math/0406102 (2004).

\bibitem{Che}
A.~Ch\'eritat, \emph{Near parabolic renormalization of quadratic polynomials}, arXiv:math/0401044 (2004).

\bibitem{Pry}
F.~Przytycki, \emph{Hausdorff dimension of harmonic measure on the boundary of an attractive basin for a rational map}, Invent. Math. \textbf{80} (1985), 161--179.

\bibitem{Urb}
M.~Urba\'nski, \emph{Measures and dimensions in conformal dynamics}, Bull. Amer. Math. Soc. (N.S.) \textbf{35} (1998), 319--336.

\bibitem{Ruelle}
D.~Ruelle, \emph{Repellers for real analytic maps}, Ergodic Theory Dynam. Systems \textbf{2} (1982), 99--107.

\bibitem{Bowen}
R.~Bowen, \emph{Hausdorff dimension of quasi-circles}, Inst. Hautes Etudes Sci. Publ. Math. \textbf{50} (1979), 11--25.

\bibitem{Bishop}
C.~J. Bishop, \emph{Conformal welding and Koebe's theorem}, Ann. of Math. (2) \textbf{166} (2007), 613--656.

\bibitem{Rempe}
L.~Rempe, \emph{Rigidity of escaping dynamics for transcendental entire functions}, Acta Math. \textbf{203} (2009), 235--267.

\bibitem{BY}
B.~Braverman and M.~Yampolsky, \emph{Computability of Julia sets}, Algorithms and Computation in Mathematics 23, Springer, 2009.

\bibitem{Dev}
R.~L. Devaney, \emph{An Introduction to Chaotic Dynamical Systems}, 2nd ed., Addison--Wesley, 1989.

\bibitem{Moro}
S.~Morosawa, Y.~Nishimura, M.~Taniguchi and T.~Ueda, \emph{Holomorphic Dynamics}, Cambridge University Press, 2000.

\bibitem{Shlei}
D.~Schleicher (ed.), \emph{Complex Dynamics: Families and Friends}, A K Peters, 2009.

\bibitem{McMMan}
C.~T. McMullen, \emph{Self-similarity of the Mandelbrot set and Julia sets}, in \emph{The Mandelbrot Set, Theme and Variations}, London Math. Soc. Lecture Note Ser. 274, Cambridge University Press, 2000, 211--257.

\bibitem{TanBook}
Tan Lei (ed.), \emph{The Mandelbrot Set, Theme and Variations}, London Math. Soc. Lecture Note Ser. 274, Cambridge University Press, 2000.

\bibitem{LyubichSurvey}
M.~Lyubich, \emph{Renormalization ideas in conformal dynamics}, in \emph{Current Developments in Mathematics 1995}, International Press, 1995, 155--184.

\bibitem{AvilaLyubich}
A.~Avila and M.~Lyubich, \href{https://doi.org/10.4007/annals.2022.195.1.1}{\emph{Lebesgue measure of Feigenbaum Julia sets}}, Ann. of Math. (2) \textbf{195} (2022), 1--88.

\bibitem{BuffChe}
X.~Buff and A.~Ch\'eritat, \href{https://doi.org/10.4007/annals.2012.176.2.1}{\emph{Quadratic Julia sets with positive area}}, Ann. of Math. (2) \textbf{176} (2012), 673--746.

\bibitem{BuffGeo}
X.~Buff, \emph{Geometry of the Feigenbaum map}, Conform. Geom. Dyn. \textbf{3} (1999), 33--50.

\bibitem{Feig}
M.~J. Feigenbaum, \emph{Quantitative universality for a class of nonlinear transformations}, J. Stat. Phys. \textbf{19} (1978), 25--52.

\bibitem{HolDyn}
M.~J. Feigenbaum, \emph{The universal metric properties of nonlinear transformations}, J. Stat. Phys. \textbf{21} (1979), 669--706.

\bibitem{Thurston}
W.~P. Thurston, \emph{On the geometry and dynamics of iterated rational maps}, in \emph{Complex Dynamics: Families and Friends}, A K Peters, 2009, 3--137.

\bibitem{Rees}
M.~Rees, \emph{A possible approach to a complex renormalization problem}, in \emph{The Mandelbrot Set, Theme and Variations}, London Math. Soc. Lecture Note Ser. 274, Cambridge University Press, 2000, 145--170.

\bibitem{Epstein2}
A.~L. Epstein, \emph{Infinitesimal Thurston rigidity and Julia sets}, in \emph{Complex Dynamics and Related Topics}, 2001, 1--26.
\bibitem{Ast}
K.~Astala,
\href{https://doi.org/10.1007/BF02392568}{\emph{Area distortion of quasiconformal mappings}},
Acta Math. \textbf{173} (1994), 37--60.

\bibitem{AL}
A.~Avila and M.~Lyubich,
\href{https://doi.org/10.1090/S0894-0347-07-00583-8}{\emph{Hausdorff dimension and conformal measures of Feigenbaum Julia sets}},
J. Amer. Math. Soc. \textbf{21} (2008), 305--363.
Preprint \href{https://arxiv.org/abs/math/0408290v1}{arXiv:math/0408290v1} (2004).

\bibitem{dB}
L.~de Branges,
\href{https://doi.org/10.1007/BF02392821}{\emph{A proof of the Bieberbach conjecture}},
Acta Math. \textbf{154} (1985), 137--152.

\bibitem{Err}
X.~Buff,
\href{https://www.numdam.org/item/SB_1996-1997__39__7_0/}{\emph{Ensembles de Julia de mesure positive}},
S\'eminaire Bourbaki, Exp.~820, Ast\'erisque \textbf{245} (1997), 7--39.
\href{https://www.numdam.org/article/SB_1996-1997__39__7_0.pdf}{Corrigendum on p.~7}.

\bibitem{Buff}
X.~Buff,
\href{https://doi.org/10.1017/S0143385700000705}{\emph{Fibonacci fixed point of renormalization}},
Ergodic Theory Dynam. Systems \textbf{20} (2000), 1287--1317.
Author's manuscript \href{https://www.math.univ-toulouse.fr/~buff/Preprints/Fibonacci/Fibonacci.pdf}{\emph{Fixed points of renormalization}}.

\bibitem{CDKS}
T.~Clark, K.~Drach, O.~Kozlovski and S.~van Strien,
\href{https://doi.org/10.1007/s40598-022-00200-7}{\emph{The dynamics of complex box mappings}},
Arnold Math. J. \textbf{8} (2022), 319--410.
\href{https://armj.math.stonybrook.edu/pdf-Springer-final/022-0200.pdf}{Corrected journal text} and
\href{https://arxiv.org/abs/2105.08654v2}{arXiv:2105.08654v2}.

\bibitem{Eps}
H.~Epstein,
\href{https://doi.org/10.1007/s002200000311}{\emph{Existence and properties of $p$-tupling fixed points}},
Comm. Math. Phys. \textbf{215} (2000), 443--476.
Preprint \href{https://arxiv.org/abs/math-ph/0004001v1}{arXiv:math-ph/0004001v1}.

\bibitem{Prob}
M.~Lyubich, \emph{Measure and dimension of Julia sets},
in B.~Bielefeld and M.~Lyubich (eds.), \emph{Problems in holomorphic dynamics},
Stony Brook IMS Preprint 1992/7 (1992), \S3, 26--28,
\href{https://arxiv.org/abs/math/9205209v1}{arXiv:math/9205209v1}.

\bibitem{LM}
M.~Lyubich and J.~Milnor,
\href{https://doi.org/10.1090/S0894-0347-1993-1182670-0}{\emph{The Fibonacci unimodal map}},
J. Amer. Math. Soc. \textbf{6} (1993), 425--457.
Preprint \href{https://arxiv.org/abs/math/9201291v1}{arXiv:math/9201291v1} (1991).

\bibitem{M}
J.~Milnor,
\emph{Dynamics in one complex variable: Introductory lectures},
Stony Brook IMS Preprint 1990/5 (1990), revised September 1991,
\href{https://arxiv.org/abs/math/9201272v1}{arXiv:math/9201272v1}.

\bibitem{NS}
S.~van Strien and T.~Nowicki,
\emph{Polynomial maps with a Julia set of positive Lebesgue measure: Fibonacci maps},
Stony Brook IMS Preprint 1994/3 (1994),
\href{https://arxiv.org/pdf/math/9402215v1}{arXiv:math/9402215v1}.

\bibitem{Z}
R.~Zhang,
\emph{Zero area of quartic Fibonacci Julia sets},
\href{https://arxiv.org/abs/2611.18993v1}{arXiv:2611.18993v1} (2026).
\end{thebibliography}
\end{document}